\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={Robust Nonattainment of Nash Equilibrium in a Four-Player Quitting Game},pdfauthor={Tohid Atashbar}]{hyperref}
\usepackage{etoolbox}
\DeclareTextCommandDefault{\textasteriskcentered}{\ensuremath{*}}
\DeclareTextCommandDefault{\textbullet}{\ensuremath{\bullet}}
\DeclareTextCommandDefault{\textsection}{\ensuremath{\mathsection}}
\renewcommand{\baselinestretch}{1.213}
\AtBeginEnvironment{table}{\renewcommand{\baselinestretch}{1}\selectfont}
\makeatletter
\renewcommand\@biblabel[1]{}
\renewenvironment{thebibliography}[1]{\section*{References}%
  \list{}{\usecounter{enumiv}\setlength{\labelwidth}{0pt}\setlength{\labelsep}{0pt}\setlength{\leftmargin}{1.5em}%
  \setlength{\itemindent}{-1.5em}\setlength{\itemsep}{3pt}\setlength{\parsep}{0pt}}%
  \sloppy\clubpenalty4000\widowpenalty4000\sfcode`\.=\@m}{\endlist}
\makeatother
\newtheorem{mainthm}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Prm}{\mathrm{Pr}}

\title{Robust Nonattainment of Nash Equilibrium\\ in a Four-Player Quitting Game\thanks{This paper is Part~4 of a series on undiscounted quitting games. Part~1: \emph{A Finite Certificate for Exact-Equilibrium Nonexistence in Cyclic Quitting Games}, \href{https://doi.org/10.5281/zenodo.25037246}{doi:10.5281/zenodo.25037246}. Part~2: \emph{Logarithmic-Period Approximation in Tournament Quitting Games}, \href{https://doi.org/10.5281/zenodo.25039623}{doi:10.5281/zenodo.25039623}. Part~3: \emph{Game 201/2: Exact Nonexistence and the Unattained Zero-Regret Infimum}, \href{https://doi.org/10.5281/zenodo.25059070}{doi:10.5281/zenodo.25059070}. Three further parts are in preparation: a note on finite-horizon bounds for the regret, a paper on logarithmic periods and an exact equilibrium boundary in cyclic games, and a paper on approximate equilibria in fifteen four-player games. Each part can be read on its own. The current list of parts, with a link to the repository of each (paper, programs and saved outputs), is at \url{https://github.com/tatashbar/tatashbar/blob/main/REPOSITORIES.md} (section Quitting games).}}
\author{Tohid Atashbar\thanks{The views expressed in this paper are those of the author and do not necessarily
represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version v1.1, 14 December 2026}

\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\begin{document}
\lefthyphenmin=2 \righthyphenmin=3
\maketitle

\begin{abstract}
\noindent
In an undiscounted quitting game each player decides at every date whether to quit, and the game ends when somebody does. We study a four-player game with integer payoffs, labelled 201/9668, and the games with payoff tables near its own. The table is outside the classes of the companion papers and is not among the four-player tables of earlier notes of Gershuni. First, on a neighbourhood of the table in all $56$ free entries, a game has an exact Nash equilibrium in independent strategies if and only if no player strictly prefers quitting alone to perpetual continuation; game 201/9668 has none. The proof assumes neither stationarity nor periodicity and gives no explicit radius. When only nine entries change, the same statement is proved with explicit bounds: $\frac1{100}$ for one entry and $\frac1{1000}$ for eight. Second, on a neighbourhood every game has, for every $0<\varepsilon\le\frac12$, a periodic profile with period at most $23+9\log(1/\varepsilon)$ whose regret is at most $\varepsilon$ at every phase; the construction is certified within $7\times10^{-25}$ of the table in every entry. Hence, on the intersection of the two neighbourhoods and on an explicit set of tables in the nine entries, the infimum of the regret is zero and is not attained whenever some player strictly prefers quitting alone. These statements are not new in kind: for other four-player tables those notes state open sets without exact equilibrium, one with an explicit bound, the condition on perpetual continuation, and logarithmic periods. Approximate equilibria of the base game follow from a theorem of Simon, subject to a finite verification, and from a later theorem of Schiffner. The proofs are computer-assisted. No other game is classified, and no positive lower bound on regret is claimed.
\end{abstract}



\section{Introduction}\label{sec:intro}

In a quitting game each of finitely many players chooses at every date to continue or to quit. The game ends as soon as somebody quits, with rewards that depend on the set of players who quit at that date; if nobody ever quits, the players receive a fixed vector. There is no discounting. Since the only history at which anybody acts is ``everybody has continued so far'', a strategy is a probability law of the date at which the player intends to quit, and an equilibrium is a profile of such laws, chosen independently.

\hyperlink{cite.solan2001}{Solan} (\hyperlink{cite.solan2001}{2001}) showed that a three-player quitting game need not have an exact Nash equilibrium, although it has $\varepsilon$-equilibria for every $\varepsilon>0$ by \hyperlink{cite.solan1999}{Solan} (\hyperlink{cite.solan1999}{1999}). Three companion papers continue this line. \hyperlink{cite.atashbar2026a}{Atashbar} (\hyperlink{cite.atashbar2026a}{2026a}) gives finitely many inequalities on the payoff table of a game with a cyclic or tournament arrangement of the players under which there is no exact equilibrium, and \hyperlink{cite.atashbar2026b}{Atashbar} (\hyperlink{cite.atashbar2026b}{2026b}) builds periodic approximate equilibria with a logarithmic period for a subclass. Notes of \hyperlink{cite.gershuni2026notes}{Gershuni} (\hyperlink{cite.gershuni2026notes}{2026b}), which are earlier than these papers, state the absence of exact equilibrium for further four-player tables, in which the rewards are, up to corrections, sums over the players who quit; they state it on open sets of tables, and for some of these tables they state periodic profiles with a period of order $\log(1/\varepsilon)$ for regret $\varepsilon$ (Section~\ref{sec:lit}). \hyperlink{cite.atashbar2026c}{Atashbar} (\hyperlink{cite.atashbar2026c}{2026c}) treats one four-player table without such an arrangement, game 201/2, and proves that it has no exact equilibrium and that the infimum of the regret is zero; that paper varies one entry of its table only and shows no neighbourhood of it to consist of games without exact equilibrium, and the period of its approximate profiles is of order $1/\varepsilon$. This paper is about another table of the same collection, game 201/9668, which has neither such an arrangement nor the form of the tables of the notes. It asks the two questions that the third companion paper leaves open for its game: does the absence of an exact equilibrium survive every small change of the table, and can the regret be made small with a period of order $\log(1/\varepsilon)$? For other four-player tables both properties were stated before: in the notes, on open sets of tables, and, for games of the tournament class, in the first companion paper (absence of exact equilibrium on an open set) and in the second (a logarithmic period for a subclass). Here they are proved for a table outside all of these families.

\paragraph{The game.} The game has four players, $0$, $1$, $2$ and $3$. Its payoff table is Table~\ref{tab:game} in Section~\ref{sec:game}: for each of the fifteen nonempty sets of players, the rewards of the four players when exactly that set quits. In the units of the table every reward is an integer between $-3$ and $5$, a player who quits alone receives $1$, and everybody receives $0$ if nobody ever quits. The identifier 201/9668 is the label of this table in the collection of payoff tables from which it was taken. The table has no symmetry among the players, and the signs of its entries follow no cyclic or tournament pattern. After the normalization in which quitting alone pays zero, a table has $4\cdot15-4=56$ free entries, and the payoff when nobody ever quits is a further vector $\nu\in\R^4$; a neighbourhood of the table is a neighbourhood in these $56$ entries, with the largest change of an entry as the distance.

\paragraph{The results.} Theorem~\ref{thm:exact}: there is a neighbourhood of the base table such that, for every table in it and every $\nu$, the game has an exact Nash equilibrium in independent strategies if and only if every coordinate of $\nu$ is nonnegative. When all coordinates are nonnegative, the profile in which nobody ever quits is an equilibrium, for every table. When some coordinate is negative, as in game 201/9668, there is no equilibrium at all. The statement is about all profiles, including profiles that are neither stationary nor periodic and profiles in which the set of players who quit with positive probability changes from date to date without any pattern. Theorem~\ref{thm:approx}: there is a neighbourhood of the base table such that, for every table in it, every $\nu$ and every $0<\varepsilon\le\frac12$, the game has a periodic profile with period at most $23+9\log(1/\varepsilon)$ whose regret is at most $\varepsilon$ at every phase, against arbitrary unilateral deviations, including the deviation of never quitting. Together the two theorems say that for the tables in both neighbourhoods and every $\nu$ with a negative coordinate the infimum of the regret over all profiles is zero and is not attained (Corollary~\ref{cor:main}). For changes of nine entries of the table, with the other $47$ kept at their base values, the absence of exact equilibrium is proved with explicit bounds (Proposition~\ref{bn:prop:family}), and on an explicit set of such tables the infimum of the regret is again zero and not attained (Corollary~\ref{ap:cor:strip}).

\paragraph{The two neighbourhoods.} The neighbourhood of Theorem~\ref{thm:exact} is qualitative: the proof shows that some radius $\delta_1>0$ works and does not compute one. The construction of Theorem~\ref{thm:approx} is certified by a computation for every table within $7\times10^{-25}$ of the base table in every entry, and persists on an open neighbourhood by the implicit function theorem; the number $7\times10^{-25}$ is the reach of one computation that varies all $56$ entries at once, and it concerns approximation only. Section~\ref{sec:bench} shows on a family in which nine entries vary by amounts of the order of $10^{-3}$ that the same method, with a closing cycle of another shape, works for changes of a visible size. For the same family Appendix~\ref{app:bench} proves the absence of exact equilibrium with explicit bounds: by Proposition~\ref{bn:prop:family}, if the entry $r_1(\{0,1\})$ differs from its base value by at most $\frac1{100}$, the eight entries of the four players at the sets $\{0,1,2\}$ and $\{0,1,2,3\}$ by at most $\frac1{1000}$ each, and the other $47$ entries are those of the base table, then the game has no exact equilibrium whenever some coordinate of $\nu$ is negative. This is a set of tables in nine coordinates and not a neighbourhood of the base table; a quantitative radius in all $56$ entries for the absence of exact equilibrium is not established in this paper.

\paragraph{The proofs.} For Theorem~\ref{thm:exact}, suppose that some coordinate of $\nu$ is negative and that a profile is an equilibrium. Nobody quits with probability one at any date, so every date is reached and the equilibrium conditions hold at every date, and the game ends with probability one. Two inequalities on the players' values hold at every date and exclude four of the fifteen possible sets of active players. A sequence of arguments with linear forms in the values then shows that from some date on every date at which somebody is active has player $3$ among the active players, that no late date has all four players active, and that the set $\{0,1,3\}$ is the set of active players at arbitrarily late dates; between two such dates only the set $\{0,3\}$ occurs. Finally one linear form in the values increases by at least a fixed positive multiple of the quit odds at every date with active set $\{0,1,3\}$ and over every run of dates with active set $\{0,3\}$. Since values are bounded and the sum of the odds is infinite, this is a contradiction. Each step is made uniform in the table. Section~\ref{sec:overview} describes the steps, and Appendix~\ref{app:exact} contains the proof. For Theorem~\ref{thm:approx} we construct a cycle of exact one-date equilibria that closes: it has infinitely many dates and one stretch in continuous time, so it is not a profile, but it can be truncated and discretized. The number of dates needed is logarithmic in $1/\varepsilon$ for both operations (Section~\ref{sec:approx}).

\paragraph{Computer-assisted steps.} The proofs contain finite computations, most of them too long to carry out by hand: for Theorem~\ref{thm:exact}, two covers of sets of quit probabilities or odds by boxes on which an inequality is verified in exact rational arithmetic, and one polynomial identity with three numerical inequalities; for Theorem~\ref{thm:approx}, the location of a zero of a map in two unknowns and the verification of finitely many strict inequalities at it, in interval arithmetic with outward rounding, for the base table and for all tables of a cube at once; for Proposition~\ref{bn:prop:family}, two of the computations of Theorem~\ref{thm:exact} and one further cover by boxes in exact rational arithmetic. Each such step is named where it is used, with what the program checks, and Appendix~\ref{app:code} lists them all. No step of a proof uses floating-point arithmetic.

\paragraph{What is not claimed.} The existence of approximate equilibria of the base game is not claimed as new. It follows from a later theorem of \hyperlink{cite.schiffner2026lean}{Schiffner} (\hyperlink{cite.schiffner2026lean}{2026a}, \hyperlink{cite.schiffner2026paper}{2026b}). \hyperlink{cite.simon2007}{Simon} (\hyperlink{cite.simon2007}{2007}) proved it for a class that he calls escape games, and the base game belongs to this class as far as the verification described in Section~\ref{sec:lit} goes; what Theorem~\ref{thm:approx} adds is an explicit periodic profile, a logarithmic bound on its period, a bound on its regret at every phase, and the persistence of all this on a neighbourhood. Nor is it claimed as new that the absence of exact equilibrium in a four-player quitting game can hold on an open set of tables, or that the existence of an exact equilibrium is decided by the signs of the payoffs for perpetual continuation, or that periodic profiles with a period of order $\log(1/\varepsilon)$ exist on an open set of tables: for other tables all three are stated in the notes discussed in Section~\ref{sec:lit}, whose proofs we have not verified, and the tournament class of the first two companion papers contains open sets of games without exact equilibrium and a subclass with a logarithmic period. An explicit bound for a set of tables without exact equilibrium is not new either: one of these notes describes its open set by the distance $1/100$ from its table in all rewards, measured from each player's reward for quitting alone, and by further strict inequalities, whereas the explicit bounds proved here are for nine entries. The results are about one table and the tables near it, and they do not classify any other game. They concern independent strategies, without correlation and without public signals. No positive lower bound on the regret is proved, and none can hold uniformly, by Theorem~\ref{thm:approx}; no lower bound on the period of a profile with a given regret is proved either. Section~\ref{sec:limits} collects the limits.

\section{Related literature}\label{sec:lit}

\hyperlink{cite.ftv1997}{Flesch et~al.} (\hyperlink{cite.ftv1997}{1997}) gave a three-player game whose equilibrium play is cyclic: it has no stationary $\varepsilon$-equilibrium for small $\varepsilon$, and it has an equilibrium in which the players take turns, each quitting with probability $1/2$ at its turn. \hyperlink{cite.solan1999}{Solan} (\hyperlink{cite.solan1999}{1999}) proved that every three-player absorbing game has an undiscounted equilibrium payoff, so that three-player quitting games have $\varepsilon$-equilibria for every $\varepsilon>0$. \hyperlink{cite.solan2001}{Solan} (\hyperlink{cite.solan2001}{2001}) introduced a family $G_\varepsilon$ of three-player games with a cyclic payoff structure. His Theorem~2.1 implies that $G_\varepsilon$ has no exact equilibrium for $\varepsilon>0$ sufficiently small, and his Theorem~2.2 states that, for $\varepsilon>0$ sufficiently small, the minimal period of a periodic $\delta$-equilibrium of $G_\varepsilon$ tends to infinity as $\delta\to0$. For periodic profiles of that family the public Lean development of \hyperlink{cite.gershuni2026}{Gershuni} (\hyperlink{cite.gershuni2026}{2026a}) contains a theorem stating that, for $0<\varepsilon\le2$, no periodic profile of $G_\varepsilon$, of any period, in which somebody quits with positive probability in each period satisfies the one-date equilibrium conditions at every phase.

For four players, the paper of \hyperlink{cite.sv2001}{Solan and Vieille} (\hyperlink{cite.sv2001}{2001}) contains, in its Section~3, the proof that a four-player example has an equilibrium of period two; \hyperlink{cite.sv2003}{Solan and Vieille} (\hyperlink{cite.sv2003}{2003}) show that this example has no stationary equilibrium. The same paper of \hyperlink{cite.sv2001}{Solan and Vieille} (\hyperlink{cite.sv2001}{2001}) proved the existence of approximate equilibria under conditions on the payoffs: after normalization, each player weakly prefers quitting alone to quitting with others. Game 201/9668 does not satisfy this condition; for instance, player $0$ receives $4$ when it quits together with player $1$ and $1$ when it quits alone, in the units of the table. For games that satisfy the conditions of that paper, \hyperlink{cite.bit2024}{Bose et~al.} (\hyperlink{cite.bit2024}{2024}) derive from the proof of its Proposition~2.3, in their Section~8.2.3, that the cyclic $\varepsilon$-equilibrium obtained there has a cycle of length at most of order $R^k/\varepsilon^{2k}$, for a fixed number $k$ of players and rewards bounded by $R$; this bound is polynomial in $1/\varepsilon$.

\hyperlink{cite.simon2007}{Simon} (\hyperlink{cite.simon2007}{2007}) proved that a class of quitting games that he calls escape games have approximate equilibria (his Theorem~4). The definition of an escape game asks for a closed set of payoff vectors with four properties. We verified them for game 201/9668 as follows. For the set we took the convex hull of the fifteen reward vectors of Table~\ref{tab:game} and the zero vector, in the units of the table. Three of the four properties are then checked by hand. The fourth follows from this statement: if every player's payoff from joint continuation is larger than $1$, its reward from quitting alone, and at most the largest entry of that player in the table, which is $4$, $5$, $5$, $4$ for players $0$, $1$, $2$, $3$, then the one-date game in which joint continuation pays this vector has no Nash equilibrium other than joint continuation. We checked the statement with the solver Z3 for nonlinear real arithmetic, in two encodings, separately for each of the $80$ ways in which each player quits with probability zero, with a probability strictly between zero and one, or with probability one, not all with probability zero; the solver reports that none of the $80$ systems has a solution. The solver does not return a certificate that can be checked separately, and we did not re-derive Simon's theorem. Subject to this verification, his Theorem~4 gives an $\varepsilon$-equilibrium of game 201/9668 for every $\varepsilon>0$. The verification was made for the base game only, not for the tables near it. His theorem does not state that these profiles are periodic and gives no bound on a period or on the regret of a given profile. We use neither his theorem nor this verification in any proof.

\hyperlink{cite.simon2012}{Simon} (\hyperlink{cite.simon2012}{2012}) developed a topological approach in which the existence of approximate equilibria, for the games he considers, is conditional on an open question of topological dynamics. \hyperlink{cite.ss2020}{Solan and Solan} (\hyperlink{cite.ss2020}{2020}) proved that every quitting game has approximate equilibria when the players observe public sunspots; we use no public signal. \hyperlink{cite.akrs2024}{Ashkenazi-Golan et~al.} (\hyperlink{cite.akrs2024}{2024}) relate $\varepsilon$-equilibria for small $\varepsilon$ to absorption paths, under exclusions that they state, and \hyperlink{cite.akrs2026}{Ashkenazi-Golan et~al.} (\hyperlink{cite.akrs2026}{2026}) characterize a set of subgame-perfect payoffs on paths along which one player at a time quits at a positive rate, and describe the existence of approximate equilibria with four or more players as open. The closing cycle of Section~\ref{sec:approx} contains a stretch of this kind, on which one player quits at a rate, next to dates at which two or three players are active. A later theorem of \hyperlink{cite.schiffner2026lean}{Schiffner} (\hyperlink{cite.schiffner2026lean}{2026a}, \hyperlink{cite.schiffner2026paper}{2026b}) on finite stochastic games with public states and realized actions gives approximate equilibria in independent strategies in every quitting game, with any number of players; see also \hyperlink{cite.schiffner2026quit}{Schiffner} (\hyperlink{cite.schiffner2026quit}{2026c}), a paper on quitting games. \hyperlink{cite.cowgill2026}{Cowgill} (\hyperlink{cite.cowgill2026}{2026}) treats quitting games whose singleton reward vectors span at most a plane, which includes all three-player games; the four singleton reward vectors of game 201/9668 are affinely independent, and linearly independent after normalization, so the game is not of this kind. In all of these works the object is the approximate equilibrium.

\paragraph{Companion papers.} The first companion paper, \hyperlink{cite.atashbar2026a}{Atashbar} (\hyperlink{cite.atashbar2026a}{2026a}) (``A Finite Certificate for Exact-Equilibrium Nonexistence in Cyclic Quitting Games'', version v1.1, doi 10.5281/zenodo.25059771), gives two sufficient conditions for the absence of exact equilibrium. Its Theorem~1 is for three-player tables with a cyclic structure and covers a ball of radius $9/100$ centred at the member $\varepsilon=1/4$ of Solan's family and every member with $\varepsilon\in(0,1)$. Its Theorem~2 is for $n\ge3$ players arranged in a tournament and gives, for every $n$, a ball of games without exact equilibrium (its Corollary~5); for $n=4$ these are four-player games without exact equilibrium. Its Proposition~1 is an exact recursion for the regret of a given periodic profile against arbitrary deviations. The second companion paper, \hyperlink{cite.atashbar2026b}{Atashbar} (\hyperlink{cite.atashbar2026b}{2026b}) (``Logarithmic-Period Approximation in Tournament Quitting Games'', version v1.1, doi 10.5281/zenodo.25059781), constructs in a subclass of the tournament games periodic profiles with period at most $3(N+1)$ and regret at most $\frac3{10}4^{-N}$ at every phase. The third companion paper, \hyperlink{cite.atashbar2026c}{Atashbar} (\hyperlink{cite.atashbar2026c}{2026c}) (``Game 201/2: Exact Nonexistence and the Unattained Zero-Regret Infimum'', version v1.0, doi 10.5281/zenodo.25059071), proves for one four-player table outside these classes that there is no exact equilibrium, gives periodic profiles with period at most $N+6+1/(10h)$ and regret at most $4h+40\,(2/5)^N$ at every phase, and determines the threshold in one payoff entry at which an exact equilibrium appears. It states that no neighbourhood of its table is shown to consist of games without exact equilibrium.

Game 201/9668 is outside the scope of the conditions of the first two companion papers, so that neither of our theorems follows from them. The first condition is for three players. The second requires an orientation of every pair of players in which, when one of the two quits alone, the other receives more than from quitting alone or less than from quitting alone according to the orientation; in game 201/9668 player $1$ receives less than from quitting alone when player $0$ quits alone, and player $0$ receives less when player $1$ quits alone, so the pair $\{0,1\}$ has no orientation. It also requires that a player who quits together with two or more others receives less than from quitting alone, whereas players $0$ and $1$ receive more when the set $\{0,1,2\}$ quits. Game 201/9668 is also not game 201/2 with the players renamed: under each of the $24$ renamings at most $23$ of the $64$ payoffs of the two tables agree. The proof of Theorem~\ref{thm:exact} shares with the proof for game 201/2 its general shape, a list of the sets of active players that can occur and a quantity that drifts, and none of its particulars.

\paragraph{Earlier notes on four-player tables.} The public repository of \hyperlink{cite.gershuni2026}{Gershuni} (\hyperlink{cite.gershuni2026}{2026a}) also contains written notes on four-player quitting games which, by the description given there, are not formalized in Lean (\hyperlink{cite.gershuni2026notes}{Gershuni}, \hyperlink{cite.gershuni2026notes}{2026b}). One of them, dated 18 November 2026, takes a table with integer rewards that is built from a $4\times4$ integer matrix $G$: when a set $T$ of players quits, a player $i$ outside $T$ receives $1+\sum_{j\in T}G_{ij}$, a player $i$ in $T$ receives $1-\sum_{j\in T}G_{ij}$, and everybody receives $0$ if nobody ever quits. The note states, with proofs, that this table has no exact equilibrium in independent strategies, with no assumption of stationarity or periodicity, and that the same holds on an open set of tables: those with positive rewards for quitting alone that are within $1/100$ of it, in the rewards measured from each player's reward for quitting alone, and in which $r_i(T)+r_i(T\cup\{i\})>2\,r_i(\{i\})$ for every player $i$ and every nonempty set $T$ of other players. For the table and an open family of tables near it the note states a uniform-equilibrium payoff, obtained from periodic profiles that it constructs, with a period of order $\log(1/\varepsilon)$ for regret $\varepsilon$. It also states lower bounds of the same order: on this family a periodic profile with regret $\varepsilon$ needs of order $\log(1/\varepsilon)$ dates per period at which two or more players quit with positive probability, and the least period for which the regret and the distance of the payoff from the target are at most $\varepsilon$ is of order $\log(1/\varepsilon)$. Four further notes of the same folder, dated 17 and 18 November 2026, state the absence of exact equilibrium for other four-player tables, among them further open sets. The note of 17 November also states the role of the payoff for perpetual continuation in the form that Theorem~\ref{thm:exact} has: with payoff $0$ when nobody ever quits, it states for a family of tables that an exact equilibrium exists if and only if no player's reward for quitting alone is positive, and for an open set of tables near them, in all sixty rewards, that there is no exact equilibrium as soon as one player's reward for quitting alone is positive. In each of these tables there are two players who both receive more than their reward for quitting alone when the other quits alone, or both receive less, so the tables are neither cyclic nor in the tournament class of the first companion paper. The notes are earlier than the present paper and than the three companion papers. So open sets of four-player tables without exact equilibrium, for arbitrary independent profiles and outside the cyclic and tournament classes, the condition on the payoff for perpetual continuation in the form of Theorem~\ref{thm:exact}, and periods of order $\log(1/\varepsilon)$ on an open family, with lower bounds of this order, were stated before. We have not verified their proofs.

Table 201/9668 is not one of these tables. Its rewards are not of the additive form: in the units of Table~\ref{tab:game}, player $2$ receives $4$ when player $0$ quits alone, $4$ when player $1$ quits alone and $5$ when both quit, where the additive form would give $7$. Moreover, every table for which these notes state the absence of exact equilibrium has the following property: for each player $i$ there is a weight $v_i>0$ with
\[
\bigl[r_i(T\cup\{i\})-r_i(\{i\})\bigr]+v_i\,\bigl[r_i(T)-r_i(\{i\})\bigr]\ \ge\ 0\qquad\text{for every nonempty set $T$ of other players.}
\]
Game 201/9668 violates this for every player. For instance, player $1$ receives $0$ when player $0$ quits alone and $0$ when it quits together with player $0$, and both are less than the $1$ that it receives alone, so that the left-hand side is negative for every $v_1>0$. In the normalized table of Section~\ref{sec:game} these two rewards are both $-1$, so every table at distance less than $1$ from table 201/9668 violates the property as well. The number $\delta_1$ of Theorem~\ref{thm:exact} is smaller than $1$ (Definition~\ref{ex:eta}), and $\delta_2$ in Theorem~\ref{thm:approx} can be taken smaller than $1$; then no table covered by the two theorems is one of the tables for which these notes state the absence of exact equilibrium, and the family for which the note of 18 November states a logarithmic period consists of such tables.

\paragraph{What this paper adds.} For a table that is neither in the classes of the companion papers nor among the tables of \hyperlink{cite.gershuni2026notes}{Gershuni} (\hyperlink{cite.gershuni2026notes}{2026b}), it adds a neighbourhood in all $56$ free entries on which an exact equilibrium exists if and only if every coordinate of $\nu$ is nonnegative, by an argument that assumes neither stationarity nor periodicity; periodic profiles with regret at most $\varepsilon$ at every phase and with explicit constants in the bound $23+9\log(1/\varepsilon)$ on the period; a cube of tables, of radius $7\times10^{-25}$, on which this construction is certified by a computation; and a set of tables in nine coordinates, with explicit bounds $\frac1{100}$ and $\frac1{1000}$, on which the absence of exact equilibrium is proved (Appendix~\ref{app:bench}). It does not add the fact that four-player quitting games without exact equilibrium form sets with nonempty interior, nor the form of the condition on $\nu$, nor the fact that a period of order $\log(1/\varepsilon)$ can be attained on such a set: all three were stated earlier for other tables in the notes of \hyperlink{cite.gershuni2026notes}{Gershuni} (\hyperlink{cite.gershuni2026notes}{2026b}), in one case for an open set described by an explicit distance in all rewards, and the first two companion papers have, inside the tournament class, open sets of games without exact equilibrium and a subclass with a logarithmic period. It does not add the existence of approximate equilibria of the base game, for the reason given above. It proves no lower bound on the period, and it gives no radius in all $56$ entries for the first of the two neighbourhoods: the explicit bounds of Appendix~\ref{app:bench} are for nine entries, with the other $47$ fixed.

\section{Model and results}\label{sec:game}

\subsection{The payoff table}

The players are $0,1,2,3$, and $J=\{0,1,2,3\}$. At each date $t=1,2,\dots$ every player chooses Continue or Quit. If the set $S$ of players who quit at date $t$ is nonempty, the game ends and player $i$ receives the reward of Table~\ref{tab:game} in the row of $S$. If nobody ever quits, every player receives the entry of the last row. The table gives each reward twice: in the units of the collection from which the game was taken (\emph{raw} rewards), and after subtracting $1$ from every entry (\emph{normalized} rewards). \emph{Game 201/9668} is the game defined by this table.

\begin{table}[ht]
\centering
\caption{Game 201/9668. Rewards of players $0,1,2,3$ when exactly the set $S$ quits, and payoffs when nobody ever quits. Normalized reward $=$ raw reward $-1$.}\label{tab:game}
\begin{tabular}{l@{\hspace{2em}}rrrr@{\hspace{2.5em}}rrrr}
\toprule
 & \multicolumn{4}{c}{raw} & \multicolumn{4}{c}{normalized}\\
\cmidrule(r{2.5em}){2-5}\cmidrule{6-9}
Quitting set $S$ & $0$ & $1$ & $2$ & $3$ & $r^\circ_0$ & $r^\circ_1$ & $r^\circ_2$ & $r^\circ_3$\\
\midrule
$\{0\}$ & $1$ & $0$ & $4$ & $0$ & $0$ & $-1$ & $3$ & $-1$\\
$\{1\}$ & $-1$ & $1$ & $4$ & $2$ & $-2$ & $0$ & $3$ & $1$\\
$\{0,1\}$ & $4$ & $0$ & $5$ & $-1$ & $3$ & $-1$ & $4$ & $-2$\\
$\{2\}$ & $4$ & $-2$ & $1$ & $4$ & $3$ & $-3$ & $0$ & $3$\\
$\{0,2\}$ & $3$ & $2$ & $-1$ & $0$ & $2$ & $1$ & $-2$ & $-1$\\
$\{1,2\}$ & $3$ & $-1$ & $0$ & $1$ & $2$ & $-2$ & $-1$ & $0$\\
$\{0,1,2\}$ & $3$ & $4$ & $-2$ & $3$ & $2$ & $3$ & $-3$ & $2$\\
$\{3\}$ & $3$ & $5$ & $-2$ & $1$ & $2$ & $4$ & $-3$ & $0$\\
$\{0,3\}$ & $-3$ & $-2$ & $4$ & $2$ & $-4$ & $-3$ & $3$ & $1$\\
$\{1,3\}$ & $4$ & $3$ & $5$ & $3$ & $3$ & $2$ & $4$ & $2$\\
$\{0,1,3\}$ & $4$ & $-3$ & $-3$ & $4$ & $3$ & $-4$ & $-4$ & $3$\\
$\{2,3\}$ & $1$ & $2$ & $4$ & $-3$ & $0$ & $1$ & $3$ & $-4$\\
$\{0,2,3\}$ & $-2$ & $3$ & $-2$ & $-2$ & $-3$ & $2$ & $-3$ & $-3$\\
$\{1,2,3\}$ & $4$ & $4$ & $2$ & $-3$ & $3$ & $3$ & $1$ & $-4$\\
$\{0,1,2,3\}$ & $-1$ & $-3$ & $-1$ & $1$ & $-2$ & $-4$ & $-2$ & $0$\\
\midrule
nobody, ever & $0$ & $0$ & $0$ & $0$ & $-1$ & $-1$ & $-1$ & $-1$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Normalization.} Subtracting the same number from all entries of a player, including its payoff when nobody ever quits, changes no incentive. In the raw table every player receives $1$ from quitting alone, so subtracting $1$ from every entry gives the normalized game, in which quitting alone pays zero. From here on all rewards, payoffs and values are normalized unless raw units are named. Every normalized reward of the base table is an integer of absolute value at most $4$, and the payoff when nobody ever quits is $-1$ for every player: each player prefers quitting alone to perpetual continuation. A difference of two payoffs of the same player, and in particular a regret, is the same in both units.

\paragraph{Tables, games and distance.}\label{fr:tables} A \emph{table} is a family $r=(r_i(S))$ of real numbers, one for each player $i\in J$ and each nonempty set $S\subseteq J$, with $r_i(\{i\})=0$ for every $i$; the number $r_i(S)$ is the reward of player $i$ when exactly the set $S$ quits. A table has $4\cdot15-4=56$ \emph{free entries}. The distance of two tables is the largest difference of an entry,
\[
\|r-r'\|=\max_{i,\,S}\bigl|r_i(S)-r'_i(S)\bigr| .
\]
A \emph{game} is a pair $(r,\nu)$ of a table and a vector $\nu\in\R^4$, where $\nu_i$ is the payoff of player $i$ when nobody ever quits. Every four-player quitting game is of this form after subtracting from all payoffs of each player its reward from quitting alone. The \emph{base table} $r^\circ$ is the normalized part of Table~\ref{tab:game}, and game 201/9668 is the game $\bigl(r^\circ,(-1,-1,-1,-1)\bigr)$. Supports and quitting sets are written as sets; where a single index is convenient, the set $S$ has the index $\sum_{i\in S}2^i$, so that the rows of Table~\ref{tab:game} are in the order of the indices $1,\dots,15$.

\subsection{Strategies, values and regret}

\paragraph{Strategies.}\label{fr:model} Fix a game $(r,\nu)$. A strategy of player $i$ is a probability law of its first intended quit date $\tau_i\in\{1,2,\dots\}\cup\{\infty\}$; the value $\infty$ means that the player never quits. This is without loss of generality, because the only history at which a player acts at date $t$ is that everybody continued before $t$; in particular a strategy that randomizes date by date, with or without memory of the player's own earlier randomizations, induces such a law, and only the law matters. The players randomize independently: a \emph{profile} is a product of such laws, and these are the \emph{independent strategies} of Theorems~\ref{thm:exact} and~\ref{thm:approx}. The game ends at $\tau=\min_j\tau_j$ with quitting set $\{j:\tau_j=\tau\}$ if $\tau<\infty$. The payoff of player $i$ is its expected reward, with $\nu_i$ on the event that nobody ever quits. A profile is an (exact Nash) \emph{equilibrium} if no player can raise its payoff by changing its own law. There is no correlation device and no public signal.

\paragraph{Reached dates and values.} Fix a profile. Date $t$ is \emph{reached} if $\Prm(\tau_j\ge t\text{ for all }j)>0$. At a reached date $t$, $p_i(t)=\Prm(\tau_i=t\mid\tau_i\ge t)$ is the \emph{quit probability} of player $i$, and $Y_i(t)$ is its expected payoff given that date $t$ is reached, its \emph{value} at date $t$. Player $i$ is \emph{active} at date $t$ if $p_i(t)>0$, and the \emph{support} of date $t$ is the set of active players. When $p_i(t)<1$ we write $z_i(t)=p_i(t)/(1-p_i(t))$ for the \emph{odds} of player $i$. By independence, given that $t$ is reached the dates $\tau_j$ are independent. For a set $S$ of opponents of $i$, let
\[
\Prm_{-i}^t(S)=\prod_{k\in S}p_k(t)\prod_{k\notin S,\ k\ne i}\bigl(1-p_k(t)\bigr)
\]
be the probability that exactly the opponents in $S$ quit at date $t$. The payoff to $i$ from quitting at $t$, and the payoff from continuing at $t$ and then following its own law, are
\begin{equation}\label{eq:QN}
Q_i(t)=\sum_{S\subseteq J\setminus\{i\}}\Prm^t_{-i}(S)\,r_i(S\cup\{i\}),\qquad
N_i(t)=\sum_{\emptyset\ne S\subseteq J\setminus\{i\}}\Prm^t_{-i}(S)\,r_i(S)+\Prm^t_{-i}(\emptyset)\,Y_i(t+1),
\end{equation}
where the last term is read as zero when $\Prm^t_{-i}(\emptyset)=0$, and where $N_i(t)$ is defined when $p_i(t)<1$. By definition $Y_i(t)=p_i(t)\,Q_i(t)+\bigl(1-p_i(t)\bigr)N_i(t)$. This notation is that of \hyperlink{cite.atashbar2026a}{Atashbar} (\hyperlink{cite.atashbar2026a}{2026a}), with the date written as an argument. A Nash equilibrium restricts play at reached dates only; nothing is assumed at dates that are not reached, and no subgame perfection is imposed.

\paragraph{Periodic profiles and regret.}\label{fr:regret} A \emph{plan from date $t$} of player $i$ is a probability law on $\{t,t+1,\dots\}\cup\{\infty\}$: the player quits at a date drawn from this law if the game has not ended before, and never if the draw is $\infty$. For a profile and a reached date $t$, the \emph{regret of player $i$ at date $t$} is the supremum, over all plans of $i$ from date $t$, of the payoff of the plan against the opponents' laws given that date $t$ is reached, minus $Y_i(t)$. It is nonnegative, and the supremum may be taken over the plans that quit at one fixed date and the plan that never quits, since the payoff is linear in the plan. The \emph{regret of the profile} is the largest regret of a player at date $1$; a profile is an equilibrium if and only if its regret is zero, and an \emph{$\varepsilon$-equilibrium} if its regret is at most $\varepsilon$. A profile is \emph{periodic with period $\ell\ge1$} if every date is reached and $p_i(t+\ell)=p_i(t)$ for every player $i$ and every date $t$. The \emph{phase} of date $t$ is the residue of $t$ modulo $\ell$, and the regret of a player at a date depends only on the phase. We say that a periodic profile has \emph{regret at most $\varepsilon$ at every phase} if the regret of every player at every date is at most $\varepsilon$. This is the requirement of the companion papers: the profile is an $\varepsilon$-equilibrium of the game that starts at any date, not only of the game that starts at date $1$.

\subsection{The results}

\begin{mainthm}[Robust exact nonexistence]\label{thm:exact}
There is a number $\delta_1>0$ such that for every table $r$ with $\|r-r^\circ\|\le\delta_1$ and every vector $\nu\in\R^4$ the following holds. If $\nu_i\ge0$ for every $i$, the profile in which nobody ever quits is an equilibrium. If $\nu_i<0$ for some $i$, the game $(r,\nu)$ has no equilibrium in independent strategies. Hence the game $(r,\nu)$ has an exact Nash equilibrium in independent strategies if and only if $\nu_i\ge0$ for every player $i$. In particular, game 201/9668 has no exact Nash equilibrium in independent strategies.
\end{mainthm}

The theorem is Proposition~\ref{ex:main} of Appendix~\ref{app:exact}, with the same distance, the largest difference of one of the $56$ free entries, and with $\delta_1$ equal to the number $\eta_*$ of Definition~\ref{ex:eta}. This number is not computed: it is the largest number that meets four requirements, and two of them involve numbers that come from a compactness argument and are not evaluated. No radius is claimed. For changes of nine named entries, explicit bounds are proved separately in Appendix~\ref{app:bench} (Proposition~\ref{bn:prop:family}), by going through the same steps with explicit constants. The statement quantifies over all profiles in the sense of the paragraph on strategies above: no restriction to stationary, periodic or eventually periodic profiles is made, and profiles in which nobody quits at some dates, or in which the support changes at every date, are included. One direction is immediate and holds for every table: if $\nu_i\ge0$ for every $i$, then in the profile in which nobody ever quits each player receives $\nu_i$, and a player who deviates quits alone and receives $r_i(\{i\})=0\le\nu_i$. The other direction is proved in Appendix~\ref{app:exact}, and Section~\ref{sec:overview} gives an overview. The proof is computer-assisted in two places, both for the base table and both in exact rational arithmetic: the statement that nobody quits with probability one at a reached date rests on covers of the cube of the other players' quit probabilities by $84$ boxes in total (Lemma~\ref{ex:cert}), and the gain of a linear form at dates with support $\{0,1,3\}$ rests on a cover of a box of odds in which $329$ boxes are accepted and $94$ are excluded (Lemma~\ref{ex:cover}). A third finite computation, a polynomial identity and three numerical inequalities in the proof of the lower bound on the value of player $3$ (Proposition~\ref{ex:wall3}), is also done by a program and can be checked by hand. Appendix~\ref{app:code} lists all computer-assisted steps.

\begin{mainthm}[Robust approximation with a logarithmic period]\label{thm:approx}
There are a number $\delta_2>0$ and constants $A,B<\infty$ such that for every table $r$ with $\|r-r^\circ\|<\delta_2$, every vector $\nu\in\R^4$ and every $0<\varepsilon\le\frac12$ the game $(r,\nu)$ has a periodic profile in independent strategies with period at most
\[
A+B\log\frac1\varepsilon
\]
whose regret is at most $\varepsilon$ at every phase. The statement holds with $A=23$, $B=9$ and the natural logarithm, and its conclusion holds for every table $r$ with $\|r-r^\circ\|\le7\times10^{-25}$.
\end{mainthm}

The profile does not depend on $\nu$: whatever one player does, the others end the game with probability one, so the payoff $\nu$ has weight zero. The quit probabilities of the profile are explicit functions of the table and of the solution of two equations in two unknowns (Section~\ref{sec:approx} and Appendix~\ref{app:shoot}). The proof is in Section~\ref{sec:approx}. It is computer-assisted: for all tables of the cube of radius $7\times10^{-25}$, a computation in interval arithmetic shows that the two equations have a solution and that finitely many strict inequalities hold at it. The radius is that of this computation, which treats all $56$ entries as intervals at once; an open neighbourhood on which the statement holds with the same constants follows from the implicit function theorem, without a radius. The cube concerns approximation only: it is not a set on which the absence of exact equilibrium has been certified by a computation. The constants $23$ and $9$ are not sharp.

\begin{corollary}[The infimum of the regret]\label{cor:main}
Let $\delta_1$ and $\delta_2$ be as in Theorems~\ref{thm:exact} and~\ref{thm:approx}, let $r$ be a table with $\|r-r^\circ\|<\min\{\delta_1,\delta_2\}$, and let $\nu\in\R^4$ have at least one negative coordinate. Then the infimum of the regret over all profiles of the game $(r,\nu)$ is zero, and it is not attained. This holds in particular for game 201/9668.
\end{corollary}

\begin{proof}
A profile has regret zero if and only if it is an equilibrium, and by Theorem~\ref{thm:exact} the game has none. By Theorem~\ref{thm:approx}, for every $0<\varepsilon\le\frac12$ there is a profile whose regret at every date, in particular at date $1$, is at most $\varepsilon$.
\end{proof}

When every coordinate of $\nu$ is nonnegative, the infimum is attained by the profile in which nobody ever quits. Since $\delta_1$ is not computed, the corollary gives no radius either; all that is known about the set of tables to which it applies is that it contains a ball around the base table. An explicit set of tables with the same conclusion, in nine coordinates and with the other $47$ entries fixed, is the strip of Section~\ref{sec:bench} (Corollary~\ref{ap:cor:strip}).

\begin{remark}[The sixty-four raw payoffs]\label{fr:raw}
The collection from which the table was taken gives a game by $64$ raw numbers: the $60$ rewards $R_i(S)$ and the four payoffs $R_i(\emptyset)$ when nobody ever quits. Its normalized form is $r_i(S)=R_i(S)-R_i(\{i\})$ and $\nu_i=R_i(\emptyset)-R_i(\{i\})$; since every play ends in exactly one outcome, perpetual continuation included, the two forms have the same equilibria and the same regrets. If each of the $64$ raw numbers of game 201/9668 is changed by at most $\varrho$, then each entry of the normalized table changes by at most $2\varrho$ and each $\nu_i$ lies in $[-1-2\varrho,-1+2\varrho]$. Hence for $2\varrho<\min\{\delta_1,1\}$ the changed game has no exact equilibrium, by Theorem~\ref{thm:exact}; what is needed about the payoffs for perpetual continuation is only that at least one player receives less from it than from quitting alone. For $2\varrho\le7\times10^{-25}$ the changed game has the profiles of Theorem~\ref{thm:approx}, whatever the four payoffs for perpetual continuation are.
\end{remark}

\section{Proof of Theorem 1: overview}\label{sec:overview}

This section describes the proof that a game $(r,\nu)$ with $\|r-r^\circ\|\le\delta_1$ and a negative coordinate of $\nu$ has no equilibrium. The statements are proved in Appendix~\ref{app:exact}; the references below are to its parts, and the notation is that of the appendix: $\eta\le\delta_1$ is a number with $\|r-r^\circ\|\le\eta$, and the odds of players $0$, $1$, $2$, $3$ at a date are written $a$, $b$, $c$, $d$. Suppose that a profile is an equilibrium.

\paragraph{The equilibrium conditions at one date.} A profitable deviation at a reached date is a profitable deviation in the game, so at every reached date $t$ an active player $i$ with $p_i(t)<1$ has $Q_i(t)=N_i(t)=Y_i(t)$, a player who is not active has $Q_i(t)\le N_i(t)=Y_i(t)$, and a player who quits with probability one cannot gain by continuing at date $t$ and quitting at a later date. Only the Nash property is used. In terms of the odds $z_i=p_i(t)/(1-p_i(t))$ and $D=\prod_i(1+z_i)$, these conditions take the polynomial form $D\,Y_i(t)=Y_i(t+1)+\sum_{S\ne\emptyset}r_i(S)\prod_{k\in S}z_k$ for every player, together with an equation for $Y_i(t+1)$ when $i$ is active and an inequality when it is not; they hold identically in the table (Appendix~\ref{ex:sec:rows}, Lemmas~\ref{ex:splice} and~\ref{ex:rel}).

\paragraph{Step 1: nobody quits with probability one; the game ends.} At no reached date does a player quit with probability one. This is a computer-assisted step for the base table: for each player $i$ who is assumed to quit with probability one, the cube $[0,1]^3$ of the quit probabilities of the other three players is covered by finitely many boxes ($15$, $36$, $14$ and $19$ boxes for $i=0,1,2,3$), and on each box either player $i$ gains more than $\frac15$ by continuing at that date, whatever follows, or one of the other players gains more than $\frac15$ by changing its action at that date. The gains are affine in each probability, so that a box is decided by its vertices, in rational arithmetic. A change of the table by $\eta$ changes each gain by at most $2\eta$, so the conclusion holds for the tables of the neighbourhood; the vector $\nu$ does not enter. Hence every date is reached. If some $\nu_i$ is negative, the game ends with probability one: otherwise, at late dates, the probability that anybody quits later would be close to zero, so the value of player $i$ would be close to $\nu_i<0$, whereas quitting at once would pay close to $r_i(\{i\})=0$. Consequently the sum over all dates of the odds of all players is infinite, all values lie between the smallest and the largest reward of the table, and with the margin $\frac15$ one obtains that all odds are smaller than $255$ (Appendix~\ref{ex:sec:cert}: Lemmas~\ref{ex:cert}, \ref{ex:nocert}, \ref{ex:absorb} and~\ref{ex:cap}). From here on $\nu$ plays no role.

\paragraph{Step 2: two inequalities on values.} At every date, $Y_2(t)>0$ and $Y_3(t)>-\frac16$. For the first: if $Y_2$ were negative at some date, the equilibrium conditions of every later date at which somebody is active would multiply the loss $-Y_2$ by at least $1+h/2$, where $h$ is the probability that the game ends at that date; these probabilities have an infinite sum, so the loss would be unbounded. The value zero is excluded by a separate argument. For the second, let $M$ be the supremum of $-Y_3$ over all dates; if $M\ge\frac16$, the equilibrium conditions give $Y_3\ge-M+\frac1{6000}-2\varepsilon$, with $\varepsilon=2^{48}\eta$, at every date at which $Y_3$ is negative, which contradicts the definition of $M$ because $2\varepsilon<\frac1{6000}$ on the neighbourhood. The errors caused by a change of the table are bounded by explicit multiples of $\eta$ and of the sum of the odds of the date, and both inequalities hold on the neighbourhood of Theorem~\ref{thm:exact}. The first inequality excludes the four supports that contain player $2$ and not player $3$: if player $2$ is active alone, its value is $r_2(\{2\})=0$, and if it is active together with player $0$ or player $1$ and without player $3$, its indifference requires its value at the next date to be negative (Appendix~\ref{ex:sec:walls}, Propositions~\ref{ex:wall2} and~\ref{ex:wall3}).

\paragraph{Step 3: player $3$ is eventually always active.} There is a date after which every date at which somebody is active has player $3$ in its support, so that the supports $\{0\}$, $\{1\}$ and $\{0,1\}$ occur only finitely often. The proof uses a convex region of value vectors that is preserved backwards in time by the dates with the supports $\{0\}$, $\{1\}$, $\{0,1\}$, $\{0,3\}$, $\{1,3\}$, $\{0,1,3\}$, and a linear form in the values that would grow without bound if dates without player $3$ occurred arbitrarily late. It also shows that, for a fixed small $\omega>0$, no late date has $Y_0\ge0$, $Y_3\ge0$ and $Y_1+\omega Y_3\ge0$ together, a fact that is used again in Step~6. For the base table some of the inequalities of this step hold with equality at first order in the odds. In the neighbourhood these are handled by letting the coefficients of the linear forms depend on the table, so that the first-order terms in question cancel identically in the $56$ entries, and by margins that are proportional to the odds of the date (Appendix~\ref{ex:sec:cone}, Proposition~\ref{ex:active3}).

\paragraph{Step 4: no late date has full support.} A linear form $L(Y)=\sum_iw_iY_i$ with weights $w$ that depend on the table, equal to $(3,21,10,25)$ for the base table, is nonnegative at all late dates. At a date at which all four players are active the equilibrium conditions force $L$ of the next value vector to be negative. So the support $J$ does not occur at late dates. The weights must depend on the table: with the weights of the base table kept fixed, the inequality fails at first order for some tables arbitrarily close to it (Appendix~\ref{ex:sec:weights}, Proposition~\ref{ex:Lpos}).

\paragraph{Step 5: the support $\{0,1,3\}$ occurs at arbitrarily late dates.} The sum of the quit probabilities of player $3$ over all dates is infinite. If the support $\{0,1,3\}$ did not occur after some date, a linear form $\Psi(Y)=Y_1+\theta Y_3$, with $\theta>0$ depending on the table and equal to $1$ for the base table, would decrease over the late dates, grouped into finite blocks, by at least a fixed multiple of the quit probabilities of player $3$, whose sum is infinite; this contradicts its boundedness (Appendix~\ref{ex:sec:late}, Proposition~\ref{ex:reach}).

\paragraph{Step 6: what follows a date with support $\{0,1,3\}$.} After a late date with support $\{0,1,3\}$, the next date at which somebody is active has support $\{0,3\}$ or $\{0,1,3\}$. A run of consecutive active dates with support $\{0,3\}$ is finite, and the next active date after it has support $\{0,1,3\}$. Each of the other supports is excluded by the signs of the values that the equilibrium conditions of the preceding date impose, by the last statement of Step~3, or by the linear forms of Steps~4 and~5. Along a run of dates with support $\{0,3\}$ the odds $a$ of player $0$ and $d$ of player $3$ satisfy, from each date $t$ of the run to the preceding one, $a_t=\bar\alpha\,a_{t+1}/(1+a_{t+1})$ and $d_t=\bar\beta\,d_{t+1}/(1+d_{t+1})$, exactly and for every table; the ratios $\bar\alpha$ and $\bar\beta$ are the numbers $\rho$ and $\sigma$ of Section~\ref{ap:sec:cycle}, where the odds of player $3$ are written $g$. So a run of any length is described by closed formulas with geometric sums, and the estimates are uniform in the length of the run (Appendix~\ref{ex:sec:succ}, Lemma~\ref{ex:run} and Proposition~\ref{ex:grammar}).

\paragraph{Step 7: a quantity that drifts.} Let $F=\frac14(3Y_0-4Y_1+5Y_3)$. Across every late date with support $\{0,1,3\}$, $F$ increases by at least a fixed positive multiple of the sum of the odds of that date, and across every complete run of dates with support $\{0,3\}$ between two dates with support $\{0,1,3\}$ it increases by at least a fixed positive multiple of the sum of the odds of the run. The first statement is computer-assisted for the base table: on the box $[0,\frac32]\times[0,3]\times[\frac1{20},2]$ of the odds $(a,b,d)$ of players $0$, $1$, $3$, a subdivision into boxes verifies in rational arithmetic that, for the base table, $4$ times the increase of $F$ exceeds one tenth of the sum of the odds on $329$ boxes, and that on each of the remaining $94$ boxes one of the bounds on the values after the date fails, with a margin (Lemma~\ref{ex:cover}); for odds of player $3$ below $\frac1{20}$ the increase is bounded from below directly. For the tables of the neighbourhood the bound is one eleventh: at every date with support $\{0,1,3\}$, $F$ increases by at least $\frac1{44}(a+b+d)$, that is, $4$ times the increase of $F$ is at least one eleventh of the sum of the odds (Lemma~\ref{ex:F11}). Over a complete run, $F$ increases by at least $\frac1{75}$ of the sum of the odds of the run (Lemma~\ref{ex:Frun}). By Steps~3 to~6, from some date on every active date is of one of these two kinds, and by Step~1 the sum of the odds over the late dates is infinite. So $F$ is unbounded, whereas values are bounded. This contradiction proves the theorem (Appendices~\ref{ex:sec:drift} and~\ref{ex:sec:final}).

\paragraph{The one constant.} The requirements on the distance $\eta$ are collected in one place, Definition~\ref{ex:eta}; none depends on the equilibrium or on the date, and $\delta_1$ is the largest number that meets them. Only the meaning of ``late'' depends on the equilibrium. Two of the four requirements involve numbers that come from a compactness argument in Step~3 and are not evaluated. This is why the neighbourhood is qualitative (Remark~\ref{ex:rem:nbhd}).

\paragraph{The relation to Theorem~\ref{thm:approx}.} The closing cycle of Section~\ref{sec:approx} consists of dates with the supports $\{0,3\}$ and $\{0,1,3\}$, which are the supports that survive Steps~2 to~6, of one date at which only player $2$ is active, and of a stretch on which only player $3$ quits. At the date of player $2$ and at the beginning of the stretch the value of player $2$ is zero: the cycle touches the boundary of the first inequality of Step~2, which no equilibrium can do. This is one way to see why the cycle can be approximated by profiles and is not one.

\section{Proof of Theorem 2}\label{sec:approx}

The profiles of Theorem~\ref{thm:approx} are obtained from a \emph{closing cycle}: a chain of exact one-date equilibria whose last continuation value is the value at which the chain begins. Such a chain would be an exact equilibrium if it were a profile, and by Theorem~\ref{thm:exact} it is not one. It fails to be a profile in two ways: it contains infinitely many dates with support $\{0,3\}$ whose quit probabilities decrease geometrically backwards in time, so that it has no earliest such date; and on one stretch player $3$ alone quits at a rate in continuous time. The profiles keep the latest $N$ of these dates and replace the stretch by finitely many dates. Section~\ref{ap:sec:crit} gives a criterion that bounds the regret of a periodic profile at every date; Section~\ref{ap:sec:cycle} defines closing cycles; Sections~\ref{ap:sec:mesh} and~\ref{ap:sec:prof} build the profiles and bound their regret and their period; Section~\ref{ap:sec:exist} states for which tables a closing cycle is known to exist and proves the theorem. The formulas of the cycle and the computations are in Appendix~\ref{app:shoot}. Throughout, $r$ is a table in the sense of Section~\ref{sec:game}, and $J=\{0,1,2,3\}$.

\subsection{A criterion for periodic profiles}\label{ap:sec:crit}

For a vector $p=(p_0,p_1,p_2,p_3)\in[0,1)^4$ of quit probabilities, a player $i$ and a set $S$ of opponents of $i$, let $\Prm_{-i}(S;p)=\prod_{k\in S}p_k\prod_{k\notin S,\,k\ne i}(1-p_k)$, and put
\[
Q_i(p)=\sum_{S\subseteq J\setminus\{i\}}\Prm_{-i}(S;p)\,r_i(S\cup\{i\}),\quad\
\beta_i(p)=\sum_{\emptyset\ne S\subseteq J\setminus\{i\}}\Prm_{-i}(S;p)\,r_i(S),\quad\
\pi_i(p)=\prod_{k\ne i}(1-p_k).
\]
These are the payoff of player $i$ from quitting at a date with quit probabilities $p$, its expected reward at that date from the quitting of the others when it continues, and the probability that no opponent quits; in the notation of \eqref{eq:QN}, $Q_i(t)=Q_i(p(t))$ and $N_i(t)=\beta_i(p(t))+\pi_i(p(t))\,Y_i(t+1)$.

\begin{definition}\label{ap:def:link}
Let $y,x\in\R^4$, $p\in[0,1)^4$ and $\eta\ge0$. The triple $(y,p,x)$ is an \emph{$\eta$-link} of the table $r$ if for every player $i$
\begin{equation}\label{ap:eq:link}
y_i=\beta_i(p)+\pi_i(p)\,x_i,\qquad Q_i(p)\le y_i+\eta,\qquad Q_i(p)=y_i\ \text{ if }p_i>0 .
\end{equation}
A $0$-link is called a \emph{link}.
\end{definition}

A link says that $p$ is a Nash equilibrium of the one-date game in which joint continuation pays $x$, and that $y$ is its payoff vector: an active player is indifferent between quitting and continuing, and a player who is not active does not gain by quitting. In an $\eta$-link a player who is not active may gain up to $\eta$ by quitting.

\begin{lemma}[Criterion]\label{ap:lem:crit}
Let $\ell\ge1$, let $p(1),\dots,p(\ell)\in[0,1)^4$, and consider the periodic profile with period $\ell$ in which player $i$ quits with probability $p_i(t)$ at date $t$, where $p(t+\ell)=p(t)$. Let $w(1),\dots,w(\ell)$ and $w^{c}$ be vectors in $\R^4$ and let $\eta\ge0$ be such that
\[
\bigl(w(t),p(t),w(t+1)\bigr)\ \text{ for }1\le t<\ell\qquad\text{and}\qquad\bigl(w(\ell),p(\ell),w^{c}\bigr)
\]
are $\eta$-links. Let $\mu=\max_i|w_i(1)-w^{c}_i|$, and let $q<1$ be such that $\prod_{t=1}^{\ell}\pi_i(p(t))\le q$ for every player $i$. Then, for every vector $\nu$ of payoffs when nobody ever quits, the regret of every player at every date is at most
\[
\eta+\frac{2\mu}{1-q}.
\]
\end{lemma}

\begin{proof}
Extend $w$ to all dates by $w(t+\ell)=w(t)$, write $m=w(1)-w^{c}$, and fix a player $i$. Write $\beta(t),\pi(t),Q(t)$ for $\beta_i(p(t)),\pi_i(p(t)),Q_i(p(t))$. By \eqref{ap:eq:link}, for every date $t$,
\begin{equation}\label{ap:eq:step}
w_i(t)=\beta(t)+\pi(t)\,\bigl(w_i(t+1)-m_i\,\mathbf 1[\ell\text{ divides }t]\bigr).
\end{equation}
For dates $t_0\le s$ let $\Pi(t_0,s)=\prod_{t_0\le t<s}\pi(t)$ be the probability that no opponent of $i$ quits at the dates $t_0,\dots,s-1$. A date $t$ that is a multiple of $\ell$ is the last date of a period; among the dates $t\ge t_0$ the $k$-th such date has $\Pi(t_0,t+1)\le q^{k-1}$, because $k-1$ complete periods lie between $t_0$ and it.

\emph{The plans of player $i$.} The plan that quits at date $\tau\ge t_0$ pays, given that date $t_0$ is reached,
\[
P(t_0,\tau)=\sum_{s=t_0}^{\tau-1}\Pi(t_0,s)\,\beta(s)+\Pi(t_0,\tau)\,Q(\tau).
\]
Replacing $\beta(s)$ by means of \eqref{ap:eq:step}, the sum telescopes:
\[
P(t_0,\tau)=w_i(t_0)+\Pi(t_0,\tau)\bigl(Q(\tau)-w_i(\tau)\bigr)+m_i\!\!\sum_{\substack{t_0\le t<\tau\\ \ell\,\mid\,t}}\!\!\Pi(t_0,t+1)
\ \le\ w_i(t_0)+\eta+\frac{\mu}{1-q}.
\]
The plan that never quits pays the limit of $\sum_{s=t_0}^{\tau-1}\Pi(t_0,s)\beta(s)$ as $\tau\to\infty$: the event that nobody ever quits has probability $\lim_\tau\Pi(t_0,\tau)=0$, so $\nu_i$ has weight zero. By the same telescoping, and since $w$ is bounded, this limit is $w_i(t_0)+m_i\sum_{t\ge t_0,\ \ell\mid t}\Pi(t_0,t+1)\le w_i(t_0)+\mu/(1-q)$. The payoff of a plan is linear in the plan, so every plan from date $t_0$ pays at most $w_i(t_0)+\eta+\mu/(1-q)$.

\emph{The value of player $i$.} Let $s(t)=(1-p_i(t))\pi(t)$ be the probability that nobody quits at date $t$. The game ends with probability one, because $\prod_{t=1}^\ell s(t)\le q<1$, and $Y_i(t)=p_i(t)Q(t)+(1-p_i(t))\bigl(\beta(t)+\pi(t)Y_i(t+1)\bigr)$. By \eqref{ap:eq:link} and \eqref{ap:eq:step} the same identity holds with $w_i(t)$ in the place of $Y_i(t)$ and $w_i(t+1)-m_i\mathbf 1[\ell\mid t]$ in the place of $Y_i(t+1)$: if $p_i(t)>0$ both $Q(t)$ and the bracket equal $w_i(t)$, and if $p_i(t)=0$ the identity is \eqref{ap:eq:step}. Hence $e(t)=Y_i(t)-w_i(t)$ satisfies $e(t)=s(t)\bigl(e(t+1)+m_i\mathbf 1[\ell\mid t]\bigr)$, and iterating over the bounded sequence $e$,
\[
e(t_0)=m_i\sum_{t\ge t_0,\ \ell\,\mid\,t}\ \prod_{t_0\le t'\le t}s(t'),\qquad|e(t_0)|\le\frac{\mu}{1-q}.
\]
Together, the regret of player $i$ at date $t_0$ is at most $\eta+\mu/(1-q)+\mu/(1-q)$.
\end{proof}

The lemma is self-contained. It is related to the recursion of \hyperlink{cite.atashbar2026a}{Atashbar} (\hyperlink{cite.atashbar2026a}{2026a}, Proposition~1), which computes the regret of a given periodic profile exactly, whereas the lemma bounds the regret by means of the vectors $w$. The bound holds from every date $t_0$ of the period and not only from the first one: the identity \eqref{ap:eq:step} is used date by date, and the only dates at which the vectors $w$ fail to match are the last dates of the periods, which a play that starts at $t_0$ meets with the weights $1,q,q^2,\dots$ at most. In terms of a play: the profile differs from an exact chain of links only when a period ends and the next one begins, and the opponents of a player let the play reach the end of $k$ further periods with probability at most $q^{k}$.

\subsection{Closing cycles}\label{ap:sec:cycle}

We consider tables $r$ that satisfy the following sign conditions, which hold for the base table with the values shown in brackets:
\begin{equation}\label{ap:eq:signs}
\begin{gathered}
r_3(\{0,3\})>0>r_3(\{0\})\ \ [1,-1],\qquad r_0(\{0,3\})<0<r_0(\{3\})\ \ [-4,2],\qquad r_3(\{2\})>0\ \ [3],\\
r_2(\{3\})<0<r_2(\{2,3\})\ \ [-3,3],\qquad r_1(\{1,3\})\le r_1(\{3\})\ \ [2,4].
\end{gathered}
\end{equation}
For such a table put
\[
\rho=\frac{r_3(\{0,3\})}{r_3(\{0,3\})-r_3(\{0\})},\qquad\sigma=\frac{r_0(\{0,3\})}{r_0(\{0,3\})-r_0(\{3\})},\qquad
G(a,g)=\Bigl(1+\frac a{1-\rho}\Bigr)\Bigl(1+\frac g{1-\sigma}\Bigr),
\]
so that $0<\rho,\sigma<1$; for the base table $\rho=\frac12$, $\sigma=\frac23$ and $G(a,g)=(1+2a)(1+3g)$. For $j\in\{1,2\}$ let
\begin{equation}\label{ap:eq:lmn}
\lambda_j=-\frac{r_j(\{0\})}{1-\rho},\qquad\mu_j=-\frac{r_j(\{3\})}{1-\sigma},\qquad
\kappa_j=\frac{\rho\lambda_j+\sigma\mu_j-r_j(\{0,3\})}{1-\rho\sigma};
\end{equation}
for the base table $(\lambda_1,\mu_1,\kappa_1)=(2,-12,-6)$ and $(\lambda_2,\mu_2,\kappa_2)=(-6,9,0)$. For numbers $H$, $C$ and odds $a,g\ge0$ define the vector
\begin{equation}\label{ap:eq:E}
\begin{aligned}
E_0(a,g)&=\bigl(r_0(\{0,3\})-r_0(\{3\})\bigr)g, &\qquad E_3(a,g)&=\bigl(r_3(\{0,3\})-r_3(\{0\})\bigr)a,\\
E_1(a,g)&=G(a,g)H+\lambda_1a+\mu_1g+\kappa_1ag, &\qquad E_2(a,g)&=G(a,g)C+\lambda_2a+\mu_2g+\kappa_2ag .
\end{aligned}
\end{equation}
Here $E=(E_0,E_1,E_2,E_3)$, and $E(0,0)=(0,H,C,0)$.

\begin{definition}\label{ap:def:cycle}
A \emph{closing cycle} of a table $r$ that satisfies \eqref{ap:eq:signs} consists of numbers $H>0$, $C>0$, $a_0>0$, $g_0>0$, $p_*\in(0,1)$, of vectors $p^{(1)},\dots,p^{(14)}\in[0,1)^4$ with support $\{0,1,3\}$, and of vectors $w^{(1)},\dots,w^{(16)}\in\R^4$ with the following properties. Let $a_{k+1}=\rho a_k/(1+a_k)$ and $g_{k+1}=\sigma g_k/(1+g_k)$ for $k\ge0$, and let $\pi^{(k)}=\bigl(a_k/(1+a_k),0,0,g_k/(1+g_k)\bigr)$.
\begin{enumerate}[label=\textup{(C\arabic*)},itemsep=1pt,topsep=2pt]
\item $w^{(1)}=E(a_0,g_0)$, and $Q_j(\pi^{(k)})\le E_j(a_{k+1},g_{k+1})$ for $j\in\{1,2\}$ and every $k\ge0$.
\item $(w^{(j)},p^{(j)},w^{(j+1)})$ is a link for $j=1,\dots,14$.
\item $\bigl(w^{(15)},(0,0,p_*,0),w^{(16)}\bigr)$ is a link, and $w^{(16)}=(u_0,u_1,0,0)$ with $u_0>0$ and $u_1>0$.
\item The number $U=u_0/r_0(\{3\})$ is smaller than one, and $\bigl(w^{(16)}-U\,r(\{3\})\bigr)/(1-U)=(0,H,C,0)$, where $r(\{3\})$ is the vector of the rewards of the four players when player $3$ quits alone.
\end{enumerate}
\end{definition}

The cycle is read as follows. It begins at the value $(0,H,C,0)$. Then come infinitely many dates with support $\{0,3\}$, indexed by $k=\dots,2,1,0$ in the order of time, with odds $(a_k,g_k)$ of players $0$ and $3$ that increase with time; the value before the date with index $k$ is $E(a_{k+1},g_{k+1})$ and the value after it is $E(a_k,g_k)$. We call this the \emph{backward sequence}. Then come fourteen dates with support $\{0,1,3\}$, one date at which only player $2$ is active, and a stretch on which only player $3$ quits, with total probability $U$, at the end of which the value is again $(0,H,C,0)$; on the stretch, when player $3$ has quit with cumulative probability $x\in[0,U]$, the value is
\begin{equation}\label{ap:eq:V}
V(x)=\frac{w^{(16)}-x\,r(\{3\})}{1-x},\qquad V(0)=w^{(16)},\quad V(U)=(0,H,C,0).
\end{equation}
The next lemma says that the dates of the backward sequence are links; its proof is a computation with the table and is in Appendix~\ref{ap:sec:formulas}.

\begin{lemma}\label{ap:lem:back}
Let $r$ satisfy \eqref{ap:eq:signs}, let $H,C\in\R$ and $a,g>0$, and put $a'=\rho a/(1+a)$, $g'=\sigma g/(1+g)$ and $\pi=\bigl(a/(1+a),0,0,g/(1+g)\bigr)$. Then the first relation of \eqref{ap:eq:link} holds for all four players with $y=E(a',g')$, $p=\pi$ and $x=E(a,g)$, and $Q_i(\pi)=E_i(a',g')$ for $i\in\{0,3\}$. Hence, in a closing cycle, $\bigl(E(a_{k+1},g_{k+1}),\pi^{(k)},E(a_k,g_k)\bigr)$ is a link for every $k\ge0$, and $E(a_k,g_k)\to(0,H,C,0)$ as $k\to\infty$.
\end{lemma}

\subsection{The stretch and its mesh}\label{ap:sec:mesh}

Fix a closing cycle. On the stretch write $A_i=r_i(\{3\})$ for the reward of player $i$ when player $3$ quits alone and $B_i=r_i(\{i,3\})$ for its reward when it quits together with player $3$, $i\in\{0,1,2\}$. Let $0<\eta\le1$ and let $c>0$ satisfy
\begin{equation}\label{ap:eq:c}
c\,B_2\le-A_2\qquad\text{and}\qquad c\,B_2\le1-U .
\end{equation}
Define $x_0=0$ and $x_{k+1}=\min\{U,(1+c)x_k+c\eta\}$, let $m$ be the smallest index with $x_m=U$, and let $h_k=(x_k-x_{k-1})/(1-x_{k-1})$ for $k=1,\dots,m$. Then $\prod_{k\le m}(1-h_k)=1-U$.

\begin{lemma}[Mesh]\label{ap:lem:mesh}
For $k=1,\dots,m$ the triple $\bigl(V(x_{k-1}),(0,0,0,h_k),V(x_k)\bigr)$ is an $\eta$-link, and
\[
m\le\Bigl\lceil\frac{\log(1+U/\eta)}{\log(1+c)}\Bigr\rceil .
\]
\end{lemma}

\begin{proof}
Write $x=x_{k-1}$, $y=x_k$ and $h=h_k$, so that $1-h=(1-y)/(1-x)$. For $i\ne3$ we have $\beta_i=hA_i$ and $\pi_i=1-h$, and \eqref{ap:eq:V} gives $V_i(x)=hA_i+(1-h)V_i(y)$. For player $3$, $V_3\equiv0$ since $w^{(16)}_3=0$ and $r_3(\{3\})=0$, and $\beta_3=0$, $\pi_3=1$, $Q_3=0$. This is the first relation of \eqref{ap:eq:link}, and the third. For $i\ne3$ the payoff from quitting is $Q_i=hB_i$, because quitting alone pays zero, and
\begin{equation}\label{ap:eq:surplus}
Q_i-V_i(x)=\frac{B_i(y-x)-V_i(0)+xA_i}{1-x},\qquad
(1-x)\bigl(Q_i-V_i(x)\bigr)=(B_i-A_i)(y-x)-(1-y)V_i(y).
\end{equation}
\emph{Player $0$.} $B_0<0$ by \eqref{ap:eq:signs}, and $(1-x)V_0(x)=u_0-xA_0\ge0$ for $x\le U=u_0/A_0$. So $Q_0\le0\le V_0(x)$.
\emph{Player $1$.} $(1-y)V_1(y)=u_1-yA_1$ is affine in $y$, equal to $u_1>0$ at $y=0$ and to $(1-U)H>0$ at $y=U$; so $V_1\ge0$ on the stretch, and $B_1\le A_1$ by \eqref{ap:eq:signs}. The second form of \eqref{ap:eq:surplus} gives $Q_1\le V_1(x)$.
\emph{Player $2$.} $V_2(0)=0$, $A_2<0<B_2$, and $y-x\le cx+c\eta$. By the first form of \eqref{ap:eq:surplus} and \eqref{ap:eq:c},
\[
Q_2-V_2(x)\le\frac{(cB_2+A_2)x+cB_2\eta}{1-x}\le\frac{(1-U)\eta}{1-x}\le\eta .
\]
As long as the minimum in the definition of $x_{k}$ is not $U$, $x_k+\eta=(1+c)^k\eta$; this is at least $U+\eta$ as soon as $k\ge\log(1+U/\eta)/\log(1+c)$.
\end{proof}

Player $2$ is the only player whose incentive restricts the mesh. At the beginning of the stretch its value is zero and it would gain by quitting together with player $3$, so the first dates must have quit probabilities of the order of $\eta$; its value then grows in proportion to $x$, and the steps may grow in the same proportion. This is why the number of dates is of the order of $\log(1/\eta)$ and not of $1/\eta$. For players $0$ and $1$ no mesh is needed: the second form of \eqref{ap:eq:surplus} shows that a player with $B_i\le A_i$ and a nonnegative value never gains by quitting, whatever the subdivision.

\begin{remark}\label{ap:rem:lower}
For this stretch the logarithm cannot be avoided by another subdivision. If $0=x_0<x_1<\dots<x_m=U$ and player $2$ gains at most $\eta$ by quitting at each of the $m$ dates, the first form of \eqref{ap:eq:surplus} gives $B_2(x_k-x_{k-1})\le|A_2|x_{k-1}+\eta$, hence $x_k+\eta/|A_2|\le(1+|A_2|/B_2)(x_{k-1}+\eta/|A_2|)$ and $m\ge\log(1+|A_2|U/\eta)/\log(1+|A_2|/B_2)$. This concerns subdivisions of this stretch only. It is not a lower bound on the period of other profiles with small regret.
\end{remark}

\subsection{The profiles and the bound on their regret}\label{ap:sec:prof}

Fix a closing cycle of a table $r$, an integer $N\ge1$, a number $0<\eta\le1$ and a number $c$ with \eqref{ap:eq:c}, and let $m$ and $h_1,\dots,h_m$ be as in Section~\ref{ap:sec:mesh}. The profile $\sigma_{N,\eta}$ is periodic with period
\[
\ell=N+15+m .
\]
In each period the quit probabilities are, in this order: $\pi^{(N-1)},\pi^{(N-2)},\dots,\pi^{(0)}$ at the first $N$ dates, which have support $\{0,3\}$; $p^{(1)},\dots,p^{(14)}$ at the next fourteen dates, which have support $\{0,1,3\}$; $(0,0,p_*,0)$ at one date; and $(0,0,0,h_k)$, $k=1,\dots,m$, at the last $m$ dates. All quit probabilities are smaller than one. The profile does not depend on $\nu$.

\begin{proposition}\label{ap:prop:regret}
For every vector $\nu$, the regret of every player at every date of $\sigma_{N,\eta}$ is at most
\[
\eta+\frac{2\mu_N}{1-q},\qquad\text{where}\quad\mu_N=\max_i\bigl|E_i(a_N,g_N)-E_i(0,0)\bigr|,\quad q=\max\{1-p_*,\,1-U\}.
\]
\end{proposition}

\begin{proof}
We apply Lemma~\ref{ap:lem:crit} with the following vectors: $w(t)=E(a_{N-t+1},g_{N-t+1})$ for $1\le t\le N$; $w(N+j)=w^{(j)}$ for $1\le j\le15$; $w(N+15+k)=V(x_{k-1})$ for $1\le k\le m$; and $w^{c}=V(U)=(0,H,C,0)=E(0,0)$. The first $N-1$ triples and the triple $\bigl(w(N),\pi^{(0)},w^{(1)}\bigr)$ are links by Lemma~\ref{ap:lem:back} and (C1). The next fifteen are links by (C2) and (C3), where $w^{(16)}=V(0)$. The last $m$ are $\eta$-links by Lemma~\ref{ap:lem:mesh}, the last of them ending at $V(x_m)=w^c$. The vectors fail to match only between the end of a period and the beginning of the next: $w(1)-w^c=E(a_N,g_N)-E(0,0)$. For $q$: player $2$ is an opponent of players $0$, $1$ and $3$ and quits with probability $p_*$ at one date of each period; player $3$ is an opponent of player $2$, and the probability that it does not quit at the last $m$ dates is $\prod_k(1-h_k)=1-U$.
\end{proof}

The mismatch $\mu_N$ is the price of leaving out the dates of the backward sequence with index $k\ge N$, and it decreases geometrically in $N$, since $a_N\le\rho^Na_0$ and $g_N\le\sigma^Ng_0$. The next lemma makes the constants explicit for the tables that we treat. We say that a closing cycle satisfies the \emph{bounds} (K) if
\[
\textup{(K)}\qquad
\begin{gathered}
\rho\le\tfrac7{10},\qquad\sigma\le\tfrac7{10},\qquad a_0\le\tfrac1{100},\qquad g_0\le\tfrac1{100},\\
H\le1.89,\qquad C\le1.89,\qquad p_*\ge0.36,\qquad0.38\le U\le0.39 .
\end{gathered}
\]

\begin{lemma}[Constants]\label{ap:lem:const}
Let $r$ be a table with $\|r-r^\circ\|\le10^{-3}$ that has a closing cycle with the bounds \textup{(K)}. Then $c=\frac15$ satisfies \eqref{ap:eq:c}, and for all $N\ge1$ and $0<\eta\le1$ the regret of every player at every date of $\sigma_{N,\eta}$ is at most
\[
\eta+\frac{23}{10}\Bigl(\frac7{10}\Bigr)^{N}.
\]
For $0<\varepsilon\le\frac12$, the profile with $\eta=\varepsilon/2$, $c=\frac15$ and the smallest integer $N\ge1$ with $\frac{23}{10}(\frac7{10})^N\le\varepsilon/2$ has regret at most $\varepsilon$ at every date and period at most $23+9\log(1/\varepsilon)$, where $\log$ is the natural logarithm.
\end{lemma}

\begin{proof}
All free entries of $r$ are within $10^{-3}$ of integers of absolute value at most $4$. First, $B_2\le3.001$ and $-A_2\ge2.999$, so $\frac15B_2\le0.6002\le\min\{2.999,\,1-U\}$, which is \eqref{ap:eq:c}. Next, put $\theta=\frac1{100}(\frac7{10})^N$, so that $a_N\le\theta$, $g_N\le\theta$ and $\theta\le0.007$. By \eqref{ap:eq:lmn}, $1-\rho\ge0.3$, $1-\sigma\ge0.3$ and $1-\rho\sigma\ge0.51$ give $|\lambda_j|\le3.001/0.3<10.01$, $|\mu_j|\le4.001/0.3<13.34$ and $|\kappa_j|\le(0.7\cdot10.01+0.7\cdot13.34+3.001)/0.51<38$, and $G(a_N,g_N)-1\le2\theta/0.3+\theta^2/0.09<6.75\,\theta$. Hence, for $j\in\{1,2\}$,
\[
\bigl|E_j(a_N,g_N)-E_j(0,0)\bigr|\le6.75\,\theta\cdot1.89+(10.01+13.34)\theta+38\,\theta^2<36.4\,\theta ,
\]
while the coordinates $0$ and $3$ of $E(a_N,g_N)$ are at most $6.002\,\theta$ and $2.002\,\theta$ in absolute value. So $\mu_N\le36.4\,\theta<\frac25(\frac7{10})^N$. By (K), $q\le0.64$, and Proposition~\ref{ap:prop:regret} gives the bound $\eta+2\cdot\frac25(\frac7{10})^N/0.36<\eta+\frac{23}{10}(\frac7{10})^N$.

For the period, let $L=\log(1/\varepsilon)\ge\log2$. The choice of $N$ gives $N\le1+\log(4.6/\varepsilon)/\log(10/7)$. By Lemma~\ref{ap:lem:mesh} with $\eta=\varepsilon/2$ and $U\le0.39$, and since $1+0.78/\varepsilon\le1.28/\varepsilon$ for $\varepsilon\le\frac12$, $m\le1+\log(1.28/\varepsilon)/\log(6/5)$. With $1/\log(10/7)<2.804$ and $1/\log(6/5)<5.485$,
\[
\ell=N+15+m\le17+2.804\,(\log4.6+L)+5.485\,(\log1.28+L)<22.7+8.3\,L .\qedhere
\]
\end{proof}

\subsection{Tables with a closing cycle, and the proof of Theorem~\ref{thm:approx}}\label{ap:sec:exist}

\begin{proposition}[The base table; computer-assisted]\label{ap:prop:base}
The base table $r^\circ$ has a closing cycle with the bounds \textup{(K)}.
\end{proposition}

To the digits shown, evaluated in multiprecision arithmetic (an illustration; no proof uses them), this cycle has
\[
\begin{gathered}
H=0.000693917404\ldots,\qquad C=1.888089114\ldots,\qquad p_*=0.361696394\ldots,\\
U=0.386263235\ldots,\qquad a_0=0.004202597\ldots,\qquad g_0=0.000417699\ldots\,,
\end{gathered}
\]
and the probability that nobody quits during one passage through the cycle is $0.057582339\ldots$\,.

\begin{proposition}[The cube; computer-assisted]\label{ap:prop:cube}
Every table $r$ with $\|r-r^\circ\|\le7\times10^{-25}$ has a closing cycle with the bounds \textup{(K)}.
\end{proposition}

\begin{proposition}[Persistence]\label{ap:prop:ift}
There is a number $\delta>0$, which we do not compute, such that every table $r$ with $\|r-r^\circ\|<\delta$ has a closing cycle with the bounds \textup{(K)}, and this cycle depends continuously on $r$.
\end{proposition}

The proofs are in Appendix~\ref{app:shoot}. A closing cycle is determined by the odds of players $0$, $1$ and $3$ at the first date with support $\{0,1,3\}$: all other quantities follow from them by explicit formulas, and the condition (C4) becomes two equations $F=0$ in these three numbers. We fix the first of them and solve for the other two. Proposition~\ref{ap:prop:base} rests on a computation in interval arithmetic with outward rounding which shows that $F$ has exactly one zero in a square of half-width $10^{-30}$ and that, at every point of this square, the finitely many strict inequalities hold that imply (C1) to (C4); a second program, in another language and with another precision, repeats the computation; the bounds (K) of Proposition~\ref{ap:prop:base} come from the computation on the cube. Proposition~\ref{ap:prop:cube} rests on a third computation of the same kind in which every free entry of the table is an interval of half-width $7\times10^{-25}$ around its base value. What this computation proves is exactly the statement of the proposition: the existence of the cycle with its inequalities and the bounds (K), for every table of the cube. It does not evaluate a profile, and it says nothing about exact equilibria. With the same program and the same square for the unknowns, the computation does not go through for the radius $8\times10^{-25}$; the radius is the reach of this computation and not a property of the game. Proposition~\ref{ap:prop:ift} follows from the implicit function theorem and the fact, part of the first computation, that the Jacobian determinant of $F$ is not zero; it shows that the set of tables with a closing cycle is not tied to the radius of the cube, but it gives no radius.

\begin{proof}[Proof of Theorem~\ref{thm:approx}]
Let $\|r-r^\circ\|\le7\times10^{-25}$. By Proposition~\ref{ap:prop:cube}, $r$ has a closing cycle with the bounds (K), and by Lemma~\ref{ap:lem:const}, for every $\nu$ and every $0<\varepsilon\le\frac12$ the profile $\sigma_{N,\eta}$ with the parameters named there is periodic with period at most $23+9\log(1/\varepsilon)$ and has regret at most $\varepsilon$ at every date, hence at every phase. So the theorem holds with $\delta_2=7\times10^{-25}$, $A=23$ and $B=9$. By Proposition~\ref{ap:prop:ift} and Lemma~\ref{ap:lem:const} it also holds, with the same constants, on the ball of radius $\min\{\delta,10^{-3}\}$.
\end{proof}

\subsection{Examples}\label{ap:sec:examples}

For the base table and the choice of Lemma~\ref{ap:lem:const}, the profile for $\varepsilon=10^{-3}$ has $N=24$ and $m=37$, hence period $76$, and the profile for $\varepsilon=10^{-6}$ has period $134$. Evaluated in multiprecision arithmetic, their largest regrets over all dates and players are $3.0\times10^{-4}$ and $3.0\times10^{-7}$; in both cases the largest regret is that of player $2$ at the date at which it alone is active, where its best plan is to continue and to quit at the first date of the stretch; it is close to $\frac35\eta=3c\eta$, and the term of the backward sequence is much smaller than its bound. These two evaluations are illustrations in multiprecision arithmetic, not in exact arithmetic, and no statement depends on them.

Table~\ref{ap:tab:examples} reports three periodic profiles of the base game with rational quit probabilities (the denominator is $2^{64}$) whose regret has been evaluated in exact rational arithmetic, at date $1$ and at every date of the period, by the recursion of \hyperlink{cite.atashbar2026a}{Atashbar} (\hyperlink{cite.atashbar2026a}{2026a}, Proposition~1): for a periodic profile the best plan of a player from a given date either never quits or quits within one period, so that finitely many values decide. These three profiles are not instances of $\sigma_{N,\eta}$. They come from another closing cycle of the base table, which is used nowhere else in this paper, in which the backward sequence of dates with support $\{0,3\}$ is followed by nine dates with support $\{0,1,3\}$, one date with support $\{0,1\}$, a stretch on which only player $1$ quits, one date at which only player $2$ is active, and a stretch on which only player $3$ quits. The profiles keep $20$, $37$ and $54$ dates of the backward sequence, replace the stretch of player $1$ by $7$ dates and the stretch of player $3$ by $14$, $24$ and $35$ dates, and the probability that nobody quits during one period is $0.0721$. The values are valid upper bounds for these three profiles of the base game; they illustrate the order of magnitude and are not used in the proof of Theorem~\ref{thm:approx}.

\begin{table}[ht]
\centering
\caption{Three periodic profiles of game 201/9668 built from another closing cycle. Upper bounds obtained by rounding the exact rational values upward.}\label{ap:tab:examples}
\begin{tabular}{rll}
\toprule
Period & Regret at date $1$ & Largest regret over all dates\\
\midrule
$52$ & $3.8557236256\times10^{-5}$ & $2.23261993668812\times10^{-4}$\\
$79$ & $3.8551388731\times10^{-8}$ & $2.23228317749\times10^{-7}$\\
$107$ & $3.8546802\times10^{-11}$ & $2.23201757\times10^{-10}$\\
\bottomrule
\end{tabular}
\end{table}

\section{A quantitative benchmark in nine coordinates}\label{sec:bench}

Theorem~\ref{thm:exact} gives no radius, and the cube of Proposition~\ref{ap:prop:cube} is small because the computation varies all $56$ entries at once. To show that both results hold for changes of the table of a visible size, we treat a family in which nine entries vary and the other $47$ keep their base values. For approximation we use the method of Section~\ref{sec:approx}, a closing cycle that is truncated and discretized, with a cycle of another shape (Proposition~\ref{ap:prop:strip}); for the absence of exact equilibrium we go through the steps of the proof of Theorem~\ref{thm:exact} with explicit constants (Proposition~\ref{ap:prop:family}, proved in Appendix~\ref{app:bench}). The nine entries are the reward of player $1$ when the set $\{0,1\}$ quits, and the rewards of the four players when the set $\{0,1,2\}$ quits and when all four quit. The first is a natural direction to test: in the base table $r^\circ_1(\{0,1\})=r^\circ_1(\{0\})=-1$, so that the sign of the change decides whether player $1$ gains or loses by quitting together with player $0$ instead of letting it quit alone.

For a real number $\tau$ and a vector $e=(e_{i,S})$, $i\in J$, $S\in\{\{0,1,2\},J\}$, let $r^{\tau,e}$ be the table with
\[
r^{\tau,e}_1(\{0,1\})=-1+\tau,\qquad r^{\tau,e}_i(S)=r^\circ_i(S)+e_{i,S}\ \text{ for }S\in\{\{0,1,2\},J\},
\]
and with all other entries as in the base table. The \emph{strip} is the set of the tables $r^{\tau,e}$ with
\[
-0.000801\le\tau\le0.000321\qquad\text{and}\qquad|e_{i,S}|\le0.001\ \text{ for all eight pairs }(i,S).
\]

\begin{proposition}[The strip; computer-assisted]\label{ap:prop:strip}
There are constants $A',B'<\infty$, which we do not compute, such that for every table of the strip, every vector $\nu$ and every $0<\varepsilon\le\frac12$ the game $(r^{\tau,e},\nu)$ has a periodic profile in independent strategies with period at most $A'+B'\log(1/\varepsilon)$ whose regret is at most $\varepsilon$ at every phase.
\end{proposition}

The proof uses a closing cycle of another shape than that of Definition~\ref{ap:def:cycle}, the same as the one behind the nine-coordinate computation in Appendix~\ref{ap:sec:second}. After the backward sequence of dates with support $\{0,3\}$ come, in this order, two dates with support $\{0,1,3\}$, two dates with support $\{0,3\}$, ten dates with support $\{0,1,3\}$, one date with support $\{0,1\}$, one date at which only player $2$ is active, and a stretch on which only player $3$ quits and which ends at the value $(0,H,C,0)$. The backward sequence and the stretch are as in Section~\ref{ap:sec:cycle}; none of the nine entries occurs in the formulas \eqref{ap:eq:lmn}, \eqref{ap:eq:E} and \eqref{ap:eq:V}, and the sign conditions \eqref{ap:eq:signs} are those of the base table.

\begin{proof}[Proof of Proposition~\ref{ap:prop:strip}]
The interval $[-0.000801,0.000321]$ of $\tau$ is divided into $561$ closed cells of length $2\times10^{-6}$ with common endpoints. For each cell a computation in interval arithmetic with outward rounding (Appendix~\ref{ap:sec:second}) shows, for every $\tau$ of the cell: the two closing equations of the cycle just described have exactly one solution in a square around a stated centre; and at this solution $205$ strict inequalities hold, which say that all quit probabilities lie strictly between $0$ and $1$, that $H>0$ and $C>0$, that the two values at the beginning of the stretch are positive and the probability $U$ of the stretch is smaller than one, and that at every date of the cycle every player who is not active strictly loses by quitting. For the dates with support $\{0,3\}$ of the backward sequence the last statement is verified at the $32$ latest dates and, by two inequalities that cover all earlier dates, as in Appendix~\ref{ap:sec:cert}.

The eight entries $e_{i,S}$ do not enter the cycle itself. In the cycle and in the profiles built from it, player $2$ is active only at a date at which it is the only active player, so that the sets $\{0,1,2\}$ and $J$ never quit when everybody follows the profile, nor when one of the players $0$, $1$, $3$ deviates. They can quit only when player $2$ deviates by quitting at a date at which players $0$ and $1$ are both active. Its payoff $Q_2$ from doing so is nondecreasing in $e_{2,\{0,1,2\}}$ and in $e_{2,J}$, with nonnegative coefficients, and the computation takes both at their upper end $0.001$. So for every table of the strip there is a closing cycle of the second shape, with the inequalities of a link at every date.

Lemma~\ref{ap:lem:crit}, Lemma~\ref{ap:lem:back} and Lemma~\ref{ap:lem:mesh} apply as before: the periodic profile that keeps the latest $N$ dates of the backward sequence, then follows the sixteen further dates of the cycle and the mesh of the stretch of player $3$, has regret at most $\eta+2\mu_N/(1-q)$ at every date, where now $q$ is the largest probability, over the players, that no opponent quits during the sixteen dates and the stretch. The constants: $\rho=\frac12$ and $\sigma=\frac23$ for every table of the strip; the solution of the closing equations is unique in its square and therefore depends continuously on $\tau$ on each closed cell, so that $H$, $C$, $a_0$, $g_0$ are bounded on the strip, $U$ is bounded away from one and $q$ is bounded away from one. Hence $\mu_N\le K(\frac23)^N$ with one constant $K$, \eqref{ap:eq:c} holds with one constant $c>0$, and the choice $\eta=\varepsilon/2$ and $N$ of the order of $\log(1/\varepsilon)$ gives the proposition.
\end{proof}

\begin{proposition}[Exact nonexistence in nine coordinates]\label{ap:prop:family}
Let $|\tau|\le\frac1{100}$ and $|e_{i,S}|\le\frac1{1000}$ for all eight pairs $(i,S)$, and let $\nu\in\R^4$ have at least one negative coordinate. Then the game $(r^{\tau,e},\nu)$ has no Nash equilibrium in independent strategies. In particular this holds for every table of the strip.
\end{proposition}

This is Proposition~\ref{bn:prop:family} of Appendix~\ref{app:bench}, where it is proved. The proof follows the proof of Theorem~\ref{thm:exact} in Appendix~\ref{app:exact} step by step: a step in which none of the nine entries occurs is cited, and every other step is proved again with explicit constants. The two numbers of Definition~\ref{ex:eta} that come from a compactness argument are not used: the two statements that rest on them are replaced by one statement that is proved by hand for the family (Lemma~\ref{bn:guard}). The proof is computer-assisted in three places: the cover by $84$ boxes of Lemma~\ref{ex:cert} and the polynomial computation in the proof of Proposition~\ref{ex:wall3}, both for the base table, and one cover of the box $[0,\frac32]\times[0,3]\times[\frac1{20},2]$ by $329$ accepted and $94$ excluded boxes in exact rational arithmetic (Lemma~\ref{bn:cover}). When every coordinate of $\nu$ is nonnegative, the profile in which nobody ever quits is an equilibrium, as for every table.

\begin{corollary}[The strip]\label{ap:cor:strip}
Let $r$ be a table of the strip and let $\nu\in\R^4$ have at least one negative coordinate. Then the infimum of the regret over all profiles of the game $(r,\nu)$ is zero, and it is not attained.
\end{corollary}

\begin{proof}
A profile has regret zero if and only if it is an equilibrium, and by Proposition~\ref{ap:prop:family} the game has none: the strip is contained in the set of that proposition, because $0.000801<\frac1{100}$, $0.000321<\frac1{100}$ and $0.001=\frac1{1000}$. By Proposition~\ref{ap:prop:strip}, for every $0<\varepsilon\le\frac12$ there is a profile whose regret at every phase, in particular at date~$1$, is at most $\varepsilon$.
\end{proof}

Three remarks delimit the statements. First, the strip is an explicit set of tables on which the infimum of the regret is zero and is not attained when some coordinate of $\nu$ is negative; when all coordinates of $\nu$ are nonnegative the infimum is attained by the profile in which nobody ever quits. The set of Proposition~\ref{ap:prop:family} is larger than the strip in the direction of $\tau$; for its tables outside the strip we prove the absence of exact equilibrium and nothing about approximation. Second, the constants $A'$ and $B'$ are obtained by a compactness argument and are not explicit. Third, the strip is not a neighbourhood of the base table in the space of tables: $47$ entries are fixed. Its width in $\tau$ is the range on which this cycle and this computation go through, and it is not symmetric; outside it nothing is claimed about approximation. The set of Proposition~\ref{ap:prop:family} is not a neighbourhood of the base table either: the same $47$ entries are fixed, and for a change of any of them nothing is claimed beyond Theorem~\ref{thm:exact}. The bounds $\frac1{100}$ and $\frac1{1000}$ are the values for which the estimates of Appendix~\ref{app:bench} were carried out; they are not claimed to be the largest possible.

\section{Limits}\label{sec:limits}

\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item The results are about one payoff table and the tables near it. No game outside the neighbourhoods of Theorems~\ref{thm:exact} and~\ref{thm:approx} and the set of Proposition~\ref{bn:prop:family} is classified.
\item The neighbourhood of Theorem~\ref{thm:exact} is qualitative. A quantitative radius in all $56$ entries for the absence of exact equilibrium is not established: the number $\delta_1$ is defined by four requirements (Definition~\ref{ex:eta}), and two of them involve numbers that come from a compactness argument and are not evaluated. Consequently Corollary~\ref{cor:main} has no radius either. Explicit bounds are proved only for changes of nine entries (Proposition~\ref{bn:prop:family}): $\frac1{100}$ for one entry and $\frac1{1000}$ for eight, with the other $47$ entries fixed. That proof goes through the steps of Appendix~\ref{app:exact} for this family; it gives no bound for a change of any other entry, and several of its inequalities hold with no margin in entries that the family does not change.
\item The cube of radius $7\times10^{-25}$ in Theorem~\ref{thm:approx} concerns approximation only. Its radius is the reach of one computation in which all $56$ entries are intervals; the same computation does not go through for $8\times10^{-25}$, and this says nothing about the games at that distance. The open neighbourhood obtained from the implicit function theorem has no computed radius.
\item Section~\ref{sec:bench} and Appendix~\ref{app:bench} concern a family in nine coordinates. On the strip they give approximation, with constants that are not explicit, and the absence of exact equilibrium when some coordinate of $\nu$ is negative; for the tables of Proposition~\ref{bn:prop:family} outside the strip they give only the latter, and nothing about approximation. In both statements $47$ entries are fixed, and neither set is a neighbourhood of the base table. The bounds $\frac1{100}$ and $\frac1{1000}$ are the values for which the estimates were carried out; they are not claimed to be the largest possible.
\item The results are about exact Nash equilibria and regret in independent strategies. They do not cover correlated strategies or strategies that depend on public signals.
\item The proofs are computer-assisted. For Theorem~\ref{thm:exact} two covers by boxes, for Proposition~\ref{bn:prop:family} the first of these and one further cover, and for Theorem~\ref{thm:approx} the computations in interval arithmetic of Appendix~\ref{app:shoot}, cannot be checked by hand. The programs and their outputs are public (Appendix~\ref{app:code}), but a reader who wants to verify these steps must run or rewrite the programs. The second program for the base table evaluates the same formulas as the first; the formulas themselves are derived in Appendix~\ref{app:shoot}.
\item The proof of Theorem~\ref{thm:exact} is specific to this table, and the proof of Proposition~\ref{bn:prop:family} follows it step by step. The list of supports that occur, the linear forms and the constants were found for this game, and we do not have a general condition of which they are an instance. The argument of the notes of \hyperlink{cite.gershuni2026notes}{Gershuni} (\hyperlink{cite.gershuni2026notes}{2026b}) is not available for this table, which does not have the property that it uses (Section~\ref{sec:lit}).
\item Neither of the two results is new in kind, and neither is the form of the condition on $\nu$. Open sets of four-player tables without exact equilibrium, the condition on the payoff for perpetual continuation in the form of Theorem~\ref{thm:exact}, and periodic profiles with a period of order $\log(1/\varepsilon)$ on an open family, are stated for other tables in the notes of \hyperlink{cite.gershuni2026notes}{Gershuni} (\hyperlink{cite.gershuni2026notes}{2026b}), which are earlier and whose proofs we have not verified, and one of these notes describes its open set by an explicit distance in all rewards, whereas the explicit bounds of Proposition~\ref{bn:prop:family} are for nine entries; inside the tournament class, the first companion paper has open sets of games without exact equilibrium and the second a subclass with a logarithmic period. What is proved here concerns table 201/9668 and the tables near it.
\item No positive lower bound on the regret is proved, and by Theorem~\ref{thm:approx} none holds over all profiles. No lower bound on the period of a profile with regret $\varepsilon$ is proved: Remark~\ref{ap:rem:lower} concerns the subdivisions of one stretch of one cycle only. For other four-player tables the notes of \hyperlink{cite.gershuni2026notes}{Gershuni} (\hyperlink{cite.gershuni2026notes}{2026b}) state lower bounds of order $\log(1/\varepsilon)$; these use the property displayed in Section~\ref{sec:lit} with $v_i=1$, which game 201/9668 does not have. The constants $23$ and $9$ are not sharp.
\item The existence of approximate equilibria of game 201/9668 is not new: it follows from a later theorem of \hyperlink{cite.schiffner2026lean}{Schiffner} (\hyperlink{cite.schiffner2026lean}{2026a}, \hyperlink{cite.schiffner2026paper}{2026b}), and from Theorem~4 of \hyperlink{cite.simon2007}{Simon} (\hyperlink{cite.simon2007}{2007}) if the game is an escape game in his sense. Our verification that it is one, described in Section~\ref{sec:lit}, rests on the output of a solver without a certificate, and on his Theorem~4 as published; it was made for the base game only. What is proved here is the explicit profile, its period, the bound on its regret at every phase, and their persistence.
\item The quit probabilities of the profiles of Theorem~\ref{thm:approx} are given by formulas in the solution of the closing equations. They are real numbers that are enclosed by the computations and are not rational numbers in general. The three profiles of Table~\ref{ap:tab:examples} have rational quit probabilities and are evaluated exactly, but they come from another cycle and are illustrations.
\item The payoff $\nu$ when nobody ever quits enters Theorem~\ref{thm:exact} only through the signs of its coordinates, and it does not enter Theorem~\ref{thm:approx}.
\end{itemize}

\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, Claude Fable~5.2 (Anthropic) and Astra~6.2 (OpenAI), inside his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the AI systems were used to derive and check the proofs, to write the programs, to run the computations and to draft the text. The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to separate AI-assisted checks of the arguments, with corrections where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} Theorems~\ref{thm:exact} and~\ref{thm:approx}, Corollary~\ref{cor:main}, Propositions~\ref{ap:prop:strip} and~\ref{bn:prop:family} and Corollary~\ref{ap:cor:strip} are proved in the text: Theorem~\ref{thm:exact} in Appendix~\ref{app:exact}, with an overview in Section~\ref{sec:overview}; Theorem~\ref{thm:approx} in Section~\ref{sec:approx} and Appendix~\ref{app:shoot}; Proposition~\ref{ap:prop:strip} in Section~\ref{sec:bench} and Appendix~\ref{app:shoot}; Proposition~\ref{bn:prop:family}, which is restated in Section~\ref{sec:bench} as Proposition~\ref{ap:prop:family}, in Appendix~\ref{app:bench}, which cites the steps of Appendix~\ref{app:exact} in which none of the nine entries occurs and proves the others; Corollary~\ref{ap:cor:strip} in Section~\ref{sec:bench}. The proof of Theorem~\ref{thm:exact} contains two computer-assisted steps that cannot be checked by hand, both covers by boxes in exact rational arithmetic for the base table, and one polynomial computation that can. The proof of Proposition~\ref{bn:prop:family} uses the first of these covers and the polynomial computation, and one further cover by boxes in exact rational arithmetic (Lemma~\ref{bn:cover}). The proof of Theorem~\ref{thm:approx} contains the computations of Lemmas~\ref{ap:lem:cert1} and~\ref{ap:lem:cert2}, and the proof of Proposition~\ref{ap:prop:strip} that of Lemma~\ref{ap:lem:cert3}; these are in interval arithmetic with integer endpoints and outward rounding. Each of these steps is named where it is used, and Tables~\ref{fr:tabC1}, \ref{fr:tabC2} and~\ref{fr:tabC4} list them with what the program checks. Corollary~\ref{cor:main} follows from the two theorems in two lines and depends on their computer-assisted steps; Corollary~\ref{ap:cor:strip} follows in the same way from Propositions~\ref{ap:prop:strip} and~\ref{bn:prop:family}. Quoted and not proved here: the results of the works discussed in Section~\ref{sec:lit}, among them Theorem~4 of \hyperlink{cite.simon2007}{Simon} (\hyperlink{cite.simon2007}{2007}) and the statements of the notes of \hyperlink{cite.gershuni2026notes}{Gershuni} (\hyperlink{cite.gershuni2026notes}{2026b}), whose proofs we have not verified; the statement that game 201/9668 is an escape game rests on the solver computation described there. Neither is used in a proof. Proposition~1 of \hyperlink{cite.atashbar2026a}{Atashbar} (\hyperlink{cite.atashbar2026a}{2026a}) is used only for the exact evaluation of the three profiles of Table~\ref{ap:tab:examples}, on which no proof depends; the criterion that the proof of Theorem~\ref{thm:approx} needs is proved in full as Lemma~\ref{ap:lem:crit}. No statement of a theorem, proposition or lemma rests on floating-point computation. The digits displayed after Proposition~\ref{ap:prop:base} and the two evaluations at the beginning of Section~\ref{ap:sec:examples} come from multiprecision arithmetic and are marked as illustrations. There is no conjecture.

\textbf{Limits:} The limits are listed in Section~\ref{sec:limits}. In short: the results are about one table and the tables near it; the neighbourhood on which the absence of exact equilibrium is proved is qualitative, and no radius in all $56$ entries is established for it; explicit bounds for the absence of exact equilibrium are proved for changes of nine entries only, with the other $47$ fixed; the cube of radius $7\times10^{-25}$ concerns approximation only; the equilibria excluded are exact and in independent strategies, without correlation or public signals; the proofs are computer-assisted and the proof of nonexistence is specific to this table; no positive lower bound on regret or on the period is claimed; the existence of approximate equilibria of the base game is not the contribution; and open sets of four-player tables without exact equilibrium, one of them described by an explicit distance, the condition on the payoff for perpetual continuation, and periods of order $\log(1/\varepsilon)$ were stated earlier for other tables (Section~\ref{sec:lit}).

{\sloppy\textbf{Programs and saved outputs:} The programs are written in Python and in JavaScript and are at \url{https://github.com/tatashbar/quitting-game-robust-nonattainment}, in the folder \texttt{code}, with the payoff table \texttt{payoffs\_201\_9668.json} and the three example profiles of Table~\ref{ap:tab:examples}. The file \texttt{code/README.md} gives the command of each program, the statement that it supports and the last line that it prints. The saved output of each program is in the folder \texttt{code/outputs}, under the name of the program with the ending \texttt{.txt}. Appendix~\ref{app:code} lists the computer-assisted steps and names the programs for each.\par}

\textbf{Changes from version 1.0:} The passages on the existence of approximate equilibria, in the abstract (one changed sentence) and in Sections~\ref{sec:intro}, \ref{sec:lit} and~\ref{sec:limits}, now mention a theorem of \hyperlink{cite.schiffner2026lean}{Schiffner} (\hyperlink{cite.schiffner2026lean}{2026a}, \hyperlink{cite.schiffner2026paper}{2026b}), which gives approximate equilibria in every quitting game. The reference list has three new entries. No theorem, proof, number or program was changed.

\appendix

\section{Proof of Theorem~\ref{thm:exact}}\label{app:exact}

This appendix contains the complete proof of Theorem~\ref{thm:exact}. Three of its steps rest on
finite computations in exact rational arithmetic for the base table; they are stated as
Lemmas~\ref{ex:cert} and~\ref{ex:cover} and in the proof of Proposition~\ref{ex:wall3}, each with
the precise statement that is certified, and they are listed in Appendix~\ref{app:code}. Everything
else is proved in the text. The size of the neighbourhood is not computed: it is the minimum of
finitely many positive numbers, two of which are obtained from a compactness argument and are not
evaluated (Definition~\ref{ex:eta}).

\subsection{Statement, notation and standing assumptions}\label{ex:sec:setup}\label{ex:sec:rows}

\paragraph{Tables.} A \emph{table} assigns to every player $i\in\{0,1,2,3\}$ and every nonempty
set $S\subseteq\{0,1,2,3\}$ a real number $r_i(S)$, the normalized payoff of player $i$ when
exactly the players of $S$ quit at the first date at which somebody quits, with $r_i(\{i\})=0$ for
every $i$. A table has $56$ free entries. The \emph{base table} $r^{\circ}$ is the normalized table
of game 201/9668:
\begin{center}
\renewcommand{\baselinestretch}{1}\selectfont
\begin{tabular}{l@{\hskip 5pt}r@{\hskip 5pt}r@{\hskip 5pt}r@{\hskip 5pt}r@{\hskip 16pt}l@{\hskip 5pt}r@{\hskip 5pt}r@{\hskip 5pt}r@{\hskip 5pt}r@{\hskip 16pt}l@{\hskip 5pt}r@{\hskip 5pt}r@{\hskip 5pt}r@{\hskip 5pt}r}
\toprule
$S$ & $r_0^{\circ}$ & $r_1^{\circ}$ & $r_2^{\circ}$ & $r_3^{\circ}$ &
$S$ & $r_0^{\circ}$ & $r_1^{\circ}$ & $r_2^{\circ}$ & $r_3^{\circ}$ &
$S$ & $r_0^{\circ}$ & $r_1^{\circ}$ & $r_2^{\circ}$ & $r_3^{\circ}$ \\
\midrule
$\{0\}$ & $0$ & $-1$ & $3$ & $-1$ & $\{1,2\}$ & $2$ & $-2$ & $-1$ & $0$ & $\{0,1,3\}$ & $3$ & $-4$ & $-4$ & $3$ \\
$\{1\}$ & $-2$ & $0$ & $3$ & $1$ & $\{0,1,2\}$ & $2$ & $3$ & $-3$ & $2$ & $\{2,3\}$ & $0$ & $1$ & $3$ & $-4$ \\
$\{0,1\}$ & $3$ & $-1$ & $4$ & $-2$ & $\{3\}$ & $2$ & $4$ & $-3$ & $0$ & $\{0,2,3\}$ & $-3$ & $2$ & $-3$ & $-3$ \\
$\{2\}$ & $3$ & $-3$ & $0$ & $3$ & $\{0,3\}$ & $-4$ & $-3$ & $3$ & $1$ & $\{1,2,3\}$ & $3$ & $3$ & $1$ & $-4$ \\
$\{0,2\}$ & $2$ & $1$ & $-2$ & $-1$ & $\{1,3\}$ & $3$ & $2$ & $4$ & $2$ & $\{0,1,2,3\}$ & $-2$ & $-4$ & $-2$ & $0$ \\
\bottomrule
\end{tabular}
\end{center}
For $\eta\ge 0$ let $\mathcal N_\eta$ be the set of tables $r$ with $|r_i(S)-r_i^{\circ}(S)|\le\eta$
for all $i$ and $S$. The payoff vector when nobody ever quits is $\nu\in\R^4$.

\paragraph{Strategies.} Before the game ends there is only one history at each date: nobody has
quit so far. A strategy of player $i$ is therefore a probability distribution of the first date
$\tau_i\in\{1,2,\dots\}\cup\{\infty\}$ at which the player intends to quit, and in a profile of
independent strategies $\tau_0,\dots,\tau_3$ are independent. The game ends at
$\tau=\min_i\tau_i$; if $\tau<\infty$ the payoff vector is $r(S)$ with $S=\{i:\tau_i=\tau\}$, and
if $\tau=\infty$ it is $\nu$. A profile is a Nash equilibrium (in this appendix: an
\emph{equilibrium}) if no player can raise the own expected payoff by another distribution of the
own quitting date.

\begin{proposition}\label{ex:main}
There is a number $\eta_*>0$, described in Definition~\ref{ex:eta}, with the following property.
Let $r\in\mathcal N_{\eta_*}$ and $\nu\in\R^4$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If $\nu_i\ge 0$ for every $i$, the profile in which nobody ever quits is an equilibrium.
\item If $\nu_i<0$ for some $i$, the game has no equilibrium in independent strategies.
\end{enumerate}
\end{proposition}

Theorem~\ref{thm:exact} is this proposition with $\delta_1=\eta_*$: the tables $r$ with
$\|r-r^{\circ}\|\le\delta_1$ are the tables of $\mathcal N_{\eta_*}$. Part (i) holds for every table: a player
who deviates from the profile in which nobody quits ends the game alone at some date, or never, and
receives $r_i(\{i\})=0\le\nu_i$ or $\nu_i$. The rest of the appendix proves part (ii), which is
completed in Section~\ref{ex:sec:final}.

\paragraph{Dates and values.} Fix a table $r$, a vector $\nu$ and a profile of independent
strategies. Date $t$ is \emph{reached} if $\Prm(\tau_j\ge t\text{ for all }j)>0$. At a reached date
let $p_i(t)=\Prm(\tau_i=t\mid\tau_i\ge t)$ be the quit probability of player $i$, and let
$Y(t)\in\R^4$ be the vector of expected payoffs conditional on the event that the date is reached.
Conditional on this event the dates $\tau_j$ are still independent, because the event is a product
event. Player $i$ is \emph{active} at $t$ if $p_i(t)>0$; the \emph{support} of the date is the set
of active players, and a date with empty support is \emph{idle}. A date with support $S$ is called
an $S$-date. If $p_j(t)<1$ for all $j$, date $t+1$ is reached and we write $X(t)=Y(t+1)$ for the
\emph{continuation value}; in this case
\[
 z_j=\frac{p_j(t)}{1-p_j(t)}\ \ (\text{the odds}),\quad z_S=\prod_{j\in S}z_j,\quad
 D=\prod_{j}(1+z_j),\quad D_{-i}=\prod_{j\ne i}(1+z_j),\quad h=1-\frac1D .
\]
Thus $h$ is the probability that the game ends at date $t$, given that $t$ is reached. For a set
$S$ of players, $\pi(S)=\prod_{j\in S}p_j\prod_{j\notin S}(1-p_j)$ is the probability that exactly
the players of $S$ quit at $t$; when one player $i$ is left out, $\pi_{-i}(S)$ denotes the same
product over $j\ne i$. We use four polynomials in the odds, for each player $i$:
\begin{align*}
 B_i&=\sum_{S\ne\emptyset}r_i(S)\,z_S, &
 C_i&=\sum_{\emptyset\ne S\not\ni i}r_i(S)\,z_S, \\
 A_i&=\sum_{\emptyset\ne S\not\ni i}r_i(S\cup\{i\})\,z_S, &
 H_i&=A_i-C_i=\sum_{\emptyset\ne S\not\ni i}\bigl(r_i(S\cup\{i\})-r_i(S)\bigr)z_S .
\end{align*}
$A_i$, $C_i$ and $H_i$ do not contain $z_i$. The same polynomials for the base table are written
$A_i^{\circ}$, $B_i^{\circ}$, $C_i^{\circ}$, $H_i^{\circ}$. Throughout,
\[
 a=z_0,\qquad b=z_1,\qquad c=z_2,\qquad d=z_3,\qquad \sigma=a+b+c+d,\qquad
 \sigma_T=\sum_{j\in T}z_j\ \ (T\subseteq\{0,1,2,3\}),
\]
and odds of inactive players are zero. For the base table,
\begin{align*}
 H_0^{\circ}&=5b-c-6d-3cd-5bcd, & A_0^{\circ}&=3b+2c-4d+2bc+3bd-3cd-2bcd,\\
 H_1^{\circ}&=c-2d+2ac-ad+2cd-6acd, & A_1^{\circ}&=-a-2c+2d+3ac-4ad+3cd-4acd,\\
 H_2^{\circ}&=-5a-4b+6d-7ab-6ad-3bd+2abd, & A_2^{\circ}&=-2a-b+3d-3ab-3ad+bd-2abd,\\
 H_3^{\circ}&=2a+b-7c+5ab-2ac-4bc-2abc, & A_3^{\circ}&=a+2b-4c+3ab-3ac-4bc,
\end{align*}
and $C_i^{\circ}=A_i^{\circ}-H_i^{\circ}$. The polynomials for a smaller support are obtained by
setting the odds of the inactive players to zero. Note the monomials that are absent for the base
table but present, with small coefficients, for a nearby table: $bc$ and $bd$ in $H_0$, $a$ in
$H_1$, $abc$ in $A_3$. We write
\[
 h_{ij}=r_i(\{i,j\})-r_i(\{j\})\qquad(i\ne j)
\]
for the coefficient of $z_j$ in $H_i$, and $x=y\pm e$ for $|x-y|\le e$.

\begin{lemma}[Deviations at reached dates]\label{ex:splice}
Let the profile be an equilibrium and let date $t$ be reached. Then no player $i$ has a
distribution of a quitting date $\tau_i'\ge t$ which, used from date $t$ on against the conditional
distributions of the other players given that $t$ is reached, gives player $i$ an expected payoff
greater than $Y_i(t)$.
\end{lemma}
\begin{proof}
Let player $i$ use $\tau_i$ on the event $\{\tau_i<t\}$ and an independent draw of $\tau_i'$ on
$\{\tau_i\ge t\}$. On the event that $t$ is not reached the outcome is unchanged; on the event that
$t$ is reached, which has positive probability, the conditional expected payoff rises. This is a
profitable deviation.
\end{proof}

\begin{lemma}[Relations at a date]\label{ex:rel}
Let the profile be an equilibrium, let date $t$ be reached and let $p_j(t)<1$ for all $j$. Then,
with $Y=Y(t)$ and $X=X(t)$, for every player $i$:
\begin{enumerate}[label=\textup{(R\arabic*)},nosep]
\item $DY_i=X_i+B_i$, that is, $Y_i=(1-h)X_i+\sum_{S\ne\emptyset}r_i(S)\pi(S)$;
\item $D_{-i}Y_i=X_i+C_i$;
\item $Y_i\ge A_i/D_{-i}$, with equality if $i$ is active;
\item $X_i\ge H_i$, with equality if $i$ is active.
\end{enumerate}
The number $Q_i=A_i/D_{-i}=\sum_{\emptyset\ne S\not\ni i}r_i(S\cup\{i\})\pi_{-i}(S)$ is the
expected payoff of player $i$ from quitting at date $t$. If the date is idle, $Y=X$.
\end{lemma}
\begin{proof}
(R1) is the definition of $Y$ divided by $\prod_j(1-p_j)=1/D$. Let $N_i$ be the expected payoff of
player $i$ from continuing at $t$ and following the own strategy afterwards (the conditional
distribution of $\tau_i$ given $\tau_i>t$); then
$N_i=\sum_{\emptyset\ne S\not\ni i}r_i(S)\pi_{-i}(S)+\pi_{-i}(\emptyset)X_i$, that is,
$D_{-i}N_i=X_i+C_i$, and $Y_i=p_iQ_i+(1-p_i)N_i$. By Lemma~\ref{ex:splice}, $Q_i\le Y_i$ and
$N_i\le Y_i$. If $p_i=0$ then $Y_i=N_i\ge Q_i$; if $0<p_i<1$ then $Y_i$ is a proper average of two
numbers not above it, so $Q_i=N_i=Y_i$. This gives (R2) and (R3), and (R4) follows from
$X_i=D_{-i}Y_i-C_i\ge A_i-C_i$.
\end{proof}

\paragraph{The constants.} All estimates are expressed through one small number.

\begin{definition}[Standing assumptions on $\eta$]\label{ex:eta}
For $\eta>0$ put $\varepsilon=2^{48}\eta$. The number $\eta_*$ of Proposition~\ref{ex:main} is the
largest $\eta$ that satisfies the four conditions
\begin{enumerate}[label=\textup{(N\arabic*)},nosep]
\item $\varepsilon=2^{48}\eta\le 10^{-6}$;
\item $2\eta\le\rho_G$, where $\rho_G>0$ is the number of Lemma~\ref{ex:guard};
\item $\eta\le\rho_O$ and $2\eta\le\omega$, where $\rho_O>0$ is the number of
Lemma~\ref{ex:orthant} and $\omega=\min\{\rho_O,10^{-3}\}$;
\item $70\,\varepsilon\le\rho_F$, where $\rho_F>0$ is the number of Lemma~\ref{ex:cover}.
\end{enumerate}
Each condition has the form $\eta\le{}$a positive number, so the largest such $\eta$ exists and is
positive. The numbers $\rho_G$, $\rho_O$ and $\rho_F$ depend on the base table only. The first two
come from a compactness argument and are not evaluated, so that $\eta_*$ is positive but not
explicit. The third is the smallest of the $94$ margins of a computed cover,
$\rho_F=\tfrac1{80}$ (Lemma~\ref{ex:cover}), so that (N4) follows from (N1).
From now on $r\in\mathcal N_\eta$ with $0<\eta\le\eta_*$.
\end{definition}

\begin{lemma}[Perturbation of polynomials]\label{ex:pert}
Let $P=\sum_{S\ne\emptyset}\gamma_Sz_S$ and $P^{\circ}=\sum_{S\ne\emptyset}\gamma^{\circ}_Sz_S$ with
$|\gamma_S-\gamma_S^{\circ}|\le 2^{16}\eta$ for all $S$, and let $T$ be a set of players such that
$\gamma_S=\gamma^{\circ}_S$ whenever $S\cap T=\emptyset$. Then, for all odds in $[0,255]^4$,
\[
 |P-P^{\circ}|\le\varepsilon\min\{1,\sigma_T\}.
\]
In particular, with $\sigma_{-i}=\sigma-z_i$, each of $A_i$, $C_i$, $H_i$ differs from the
corresponding base polynomial by at most $\varepsilon\min\{1,\sigma_{-i}\}$, and $B_i$ from
$B_i^{\circ}$ by at most $\varepsilon\min\{1,\sigma\}$; more generally, for any set $T$ of players,
the part of one of these polynomials that consists of the monomials containing at least one $z_j$
with $j\in T$ differs from the same part of the base polynomial by at most
$\varepsilon\min\{1,\sigma_T\}$. Moreover $Q_i=Q_i^{\circ}\pm\eta\sum_{j\ne i}p_j$, where $Q_i^{\circ}=A_i^{\circ}/D_{-i}$.
\end{lemma}
\begin{proof}
The sum of the monomials $z_S$ with $S\cap T\neq\emptyset$ is at most
$\sum_{j\in T}z_j\prod_{k\ne j}(1+z_k)\le 2^{24}\sigma_T$, and the sum of all monomials is
$\prod_j(1+z_j)-1<2^{32}$. Hence $|P-P^{\circ}|\le 2^{16}\eta\min\{2^{32},2^{24}\sigma_T\}
\le\varepsilon\min\{1,\sigma_T\}$. The coefficients of $A_i$, $B_i$, $C_i$ differ from the base
coefficients by at most $\eta$ and those of $H_i$ by at most $2\eta$. For $Q_i$, each payoff in the
sum $\sum_{S\ne\emptyset}r_i(S\cup\{i\})\pi_{-i}(S)$ moves by at most $\eta$, and
$\sum_{S\ne\emptyset}\pi_{-i}(S)\le\sum_{j\ne i}p_j$.
\end{proof}

Lemma~\ref{ex:pert} will be used for odds below $255$ (Lemma~\ref{ex:cap}); the bound $2^{16}\eta$
on the coefficients leaves room for the linear combinations with weights that occur below. Since
$\eta\le 2^{-48}\cdot10^{-6}$, every bound of the form ``at most a fixed multiple of $\eta$'' is
far below $\varepsilon$; we use this without comment, and we use freely that numbers such as
$3+\eta$ or $(2\pm2\eta)^{-1}$ differ from $3$ or $\tfrac12$ by less than $10^{-20}$.

\begin{definition}[Constants that depend on the table]\label{ex:const}
The following numbers are functions of the table $r$ (and, in the case of $v$, of the fixed number
$\eta$); their values for the base table are given in brackets.
\begin{align*}
 \lambda&=-\frac{r_2(\{3\})}{r_0(\{3\})}\ \bigl[\tfrac32\bigr], &
 \alpha&=-\frac{r_2(\{3\})}{r_1(\{1,3\})}\ \bigl[\tfrac32\bigr], &
 \mu&=\max\Bigl\{0,\,-\frac{r_2(\{1\})+\lambda r_0(\{1\})}{r_3(\{1\})}\Bigr\}\ [0],\\
 u&=\frac{r_3(\{0\})}{r_1(\{0\})}\ [1], &
 v&=-\frac{r_3(\{1\})}{r_0(\{1\})}+30\eta\ \bigl[\tfrac12+30\eta\bigr], &
 \theta&=\max\Bigl\{-\frac{r_1(\{0,1\})}{r_3(\{0,3\})},\,-\frac{r_1(\{2\})}{r_3(\{2\})}\Bigr\}\ [1],\\
 \kappa&=\frac{h_{03}}{h_{13}}\ [3], &
 \bar\alpha&=\frac{r_3(\{0,3\})}{h_{30}}\ \bigl[\tfrac12\bigr], &
 \bar\beta&=\frac{r_0(\{0,3\})}{h_{03}}\ \bigl[\tfrac23\bigr],
\end{align*}
and the weights $w=(w_0,w_1,w_2,w_3)$ with $w_3=25$ and
\begin{align*}
 \Delta&=h_{20}h_{01}h_{13}+h_{10}h_{21}h_{03}-h_{10}h_{01}h_{23}\ [50],\\
 w_0&=25\,\frac{h_{30}h_{21}h_{13}+h_{10}h_{31}h_{23}-h_{20}h_{31}h_{13}}{\Delta}\ [3],\\
 w_1&=25\,\frac{h_{30}\,(h_{01}h_{23}-h_{21}h_{03})+h_{20}h_{31}h_{03}}{\Delta}\ [21],\\
 w_2&=-25\,\frac{h_{10}h_{31}h_{03}+h_{30}h_{01}h_{13}}{\Delta}\ [10].
\end{align*}
\end{definition}

\begin{lemma}\label{ex:tuned}
For $r\in\mathcal N_\eta$:
$|\lambda-\tfrac32|\le2\eta$, $|\alpha-\tfrac32|\le2\eta$, $0\le\mu\le6\eta$, $|u-1|\le3\eta$,
$|v-\tfrac12-30\eta|\le\eta$, $|\theta-1|\le3\eta$, $|\kappa-3|\le5\eta$,
$|\bar\alpha-\tfrac12|\le\eta$, $|\bar\beta-\tfrac23|\le\eta$ and $|w_i-w_i^{\circ}|\le150\eta$
for $i=0,1,2$, where $w^{\circ}=(3,21,10,25)$. Moreover the following identities hold for every
table for which the denominators do not vanish:
\begin{enumerate}[label=\textup{(T\arabic*)},nosep]
\item $r_2(\{3\})+\lambda r_0(\{3\})=0$ and $r_2(\{3\})+\alpha r_1(\{1,3\})=0$;
\item $r_3(\{0\})-u\,r_1(\{0\})=0$ and $r_3(\{1\})+v\,r_0(\{1\})=30\eta\,r_0(\{1\})$;
\item $h_{03}-\kappa h_{13}=0$;
\item the coefficients of $a$, of $b$ and of $d$ in the polynomial $\sum_iw_iH_i$ vanish:
\[
 w_1h_{10}+w_2h_{20}+w_3h_{30}=0,\qquad w_0h_{01}+w_2h_{21}+w_3h_{31}=0,\qquad
 w_0h_{03}+w_1h_{13}+w_2h_{23}=0 .
\]
\end{enumerate}
Finally $r_2(\{1\})+\lambda r_0(\{1\})+\mu r_3(\{1\})\ge0$,
$r_1(\{0,1\})+\theta r_3(\{0,3\})\ge0$ and $r_1(\{2\})+\theta r_3(\{2\})\ge0$.
\end{lemma}
\begin{proof}
The bounds for the quotients are elementary; for instance
$\lambda-\tfrac32=(-2e-3e')/(2(2+e'))$ if $r_2(\{3\})=-3+e$ and $r_0(\{3\})=2+e'$, and
$\kappa-3=(3e'-e)/(2-e')$ if $h_{03}=-6+e$, $h_{13}=-2+e'$ with $|e|,|e'|\le2\eta$. For $\mu$, the first formula gives
$|\lambda-\tfrac32|\le5\eta/(2(2-\eta))\le1.3\,\eta$, hence
$|r_2(\{1\})+\lambda r_0(\{1\})|\le|3-2\lambda|+\eta+\lambda\eta\le5.2\,\eta$ and
$\mu\le5.2\,\eta/(1-\eta)\le6\eta$. (T1)--(T3) and the
three final inequalities are the definitions of $\lambda,\alpha,u,v,\kappa,\mu,\theta$, read with
the signs $r_3(\{1\})>0$, $r_3(\{0,3\})>0$, $r_3(\{2\})>0$. For (T4), the three equations form a
linear system for $(w_0,w_1,w_2)$,
\[
 \begin{pmatrix}0&h_{10}&h_{20}\\ h_{01}&0&h_{21}\\ h_{03}&h_{13}&h_{23}\end{pmatrix}
 \begin{pmatrix}w_0\\w_1\\w_2\end{pmatrix}=\begin{pmatrix}-25h_{30}\\-25h_{31}\\0\end{pmatrix},
\]
whose determinant is $\Delta$; the formulas of Definition~\ref{ex:const} are its solution by
Cramer's rule, so (T4) holds identically in the $56$ entries wherever $\Delta\ne0$. For the base
table the matrix is $M^{\circ}$ with rows $(0,0,-5)$, $(5,0,-4)$, $(-6,-2,6)$, the right side is
$(-50,-25,0)$, $\Delta=50$ and the solution is $(3,21,10)$. The inverse of $M^{\circ}$ has rows
$(-\tfrac4{25},\tfrac15,0)$, $(-\tfrac3{25},-\tfrac35,-\tfrac12)$, $(-\tfrac15,0,0)$, with largest
absolute row sum $\tfrac{61}{50}$. Each entry of the matrix $M$ of a table in $\mathcal N_\eta$
differs from $M^{\circ}$ by at most $2\eta$ (the two zeros on the diagonal are exact), and the
right side by at most $50\eta$, so that
$M(w-w^{\circ})=(\text{right side})-(\text{right side})^{\circ}-(M-M^{\circ})w^{\circ}$ has entries
of absolute value at most $50\eta+2\eta\cdot34=118\eta$. Since
$\|(M^{\circ})^{-1}(M-M^{\circ})\|_\infty\le\tfrac{61}{50}\cdot6\eta$, the matrix $M$ is invertible
and $|w_i-w_i^{\circ}|\le\tfrac{61}{50}\cdot118\,\eta/(1-8\eta)\le150\eta$.
\end{proof}

\subsection{Certain quitters, absorption and a bound on the odds}\label{ex:sec:cert}

For a player $i$ and a point $q=(q_j)_{j\ne i}\in[0,1]^3$ let $\pi_{-i}(S)$ be computed from the
probabilities $q_j$, and define for a table $r$
\[
 \Gamma_i(q)=\sum_{S\not\ni i}\pi_{-i}(S)\bigl[\varrho_i(S)-r_i(S\cup\{i\})\bigr],\qquad
 \varrho_i(S)=r_i(S)\ (S\ne\emptyset),\quad \varrho_i(\emptyset)=\min_{K\ni i}r_i(K),
\]
and for $j\ne i$, with the product $\pi_{-ij}$ over the two remaining players,
\[
 \Delta_{ij}(q)=\sum_{S\not\ni i,j}\pi_{-ij}(S)\bigl[r_j(S\cup\{i,j\})-r_j(S\cup\{i\})\bigr].
\]
$\Gamma_i$ is a lower bound for the gain of a player $i$ who is prescribed to quit surely and
instead continues once and quits at the next date; $\Delta_{ij}$ is the difference between the
payoffs of player $j$ from quitting and from continuing at a date at which $i$ quits surely. Both
are affine in each $q_k$, and $\Delta_{ij}$ does not depend on $q_j$.

\begin{lemma}[Computer-assisted; base table]\label{ex:cert}
For the base table, for every player $i$ and every $q\in[0,1]^3$ at least one of the following
holds: $\Gamma_i(q)>\tfrac15$; or $(1-q_j)\Delta_{ij}(q)>\tfrac15$ for some $j\ne i$; or
$-q_j\Delta_{ij}(q)>\tfrac15$ for some $j\ne i$.
\end{lemma}
\begin{proof}
For each $i$ the cube $[0,1]^3$ is covered by closed boxes with dyadic rational corners, obtained
by repeated bisection: $15$, $36$, $14$ and $19$ boxes for $i=0,1,2,3$, that is $84$ boxes. On each
box one of the following is verified in exact rational arithmetic: the minimum of $\Gamma_i$ over
the eight corners exceeds $\tfrac15$; or, for some $j$ with $q_j$ ranging over $[L_j,U_j]$ in the
box, $(1-U_j)$ times the minimum of $\Delta_{ij}$ over the corners exceeds $\tfrac15$, or $L_j$ times
the minimum of $-\Delta_{ij}$ over the corners exceeds $\tfrac15$. Because $\Gamma_i$ and
$\Delta_{ij}$ are affine in each variable, their extreme values on a box are attained at corners,
so the verified inequality holds at every point of the box. The program is described in
Appendix~\ref{app:code}.
\end{proof}

\begin{lemma}\label{ex:nocert}
In an equilibrium of a game with table $r\in\mathcal N_\eta$ and any $\nu$, $p_i(t)<1$ for every
player $i$ at every reached date $t$. Consequently every date is reached.
\end{lemma}
\begin{proof}
Each bracket in $\Gamma_i$ and $\Delta_{ij}$ is a difference of two entries, or of an entry and a
minimum of entries, so these functions differ from those of the base table by at most $2\eta$. By
Lemma~\ref{ex:cert} one of the three alternatives holds at $q=(p_j(t))_{j\ne i}$ with
$\tfrac15-2\eta>0$ in place of $\tfrac15$. Suppose $p_i(t)=1$.

If $\Gamma_i(q)>0$, let player $i$ continue at $t$ and quit at $t+1$. If a nonempty set $S$ of
other players quits at $t$ the payoff is $r_i(S)$; otherwise the game ends at $t+1$ with a set that
contains $i$, and the payoff is at least $\varrho_i(\emptyset)$. Since
$Y_i(t)=\sum_S\pi_{-i}(S)r_i(S\cup\{i\})$, the gain is at least $\Gamma_i(q)>0$, against
Lemma~\ref{ex:splice}. If $(1-q_j)\Delta_{ij}(q)>0$, then $q_j<1$, and because the game ends at $t$
whatever $j$ does, quitting at $t$ gives player $j$ exactly $\Delta_{ij}$ more than continuing; so
quitting for sure gains $(1-q_j)\Delta_{ij}>0$. If $-q_j\Delta_{ij}(q)>0$, then continuing for sure
gains $-q_j\Delta_{ij}>0$. Each case contradicts Lemma~\ref{ex:splice}. The last assertion follows
by induction on $t$.
\end{proof}

\begin{lemma}\label{ex:absorb}
Let $r\in\mathcal N_\eta$, let $\nu_i<0$ for some $i$, and consider an equilibrium. Then:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\Prm(\tau=\infty)=0$; conditional on any date being reached the game ends with probability
one;
\item every $Y(t)$ is an average of vectors $r(S)$; in particular
$Y_0,Y_3\in[-4-\eta,3+\eta]$, $Y_1,Y_2\in[-4-\eta,4+\eta]$, and
$Y_1\le r_1(\{3\})$, the largest payoff of player $1$;
\item $\sum_t h(t)=\infty$, and there are infinitely many dates that are not idle.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\pi_\infty=\Prm(\tau=\infty)$ and suppose $\pi_\infty>0$. All dates are reached
(Lemma~\ref{ex:nocert}), and the probability $\pi_t$ of $\tau=\infty$ given that $t$ is reached
increases to one. Then $Y_i(t)\to\nu_i<0$, while the payoff of player $i$ from quitting at $t$,
$\sum_S\pi_{-i}(S)r_i(S\cup\{i\})$, has absolute value at most $(4+\eta)(1-\pi_t)\to0$, since
$r_i(\{i\})=0$ and $\pi_{-i}(\emptyset)\ge\pi_t$. For large $t$ this contradicts
Lemma~\ref{ex:splice}. So $\pi_\infty=0$, which is (i), and (ii) follows with the extreme entries
of the base table. For (iii), $\prod_t(1-h(t))=\pi_\infty=0$ with all $h(t)<1$.
\end{proof}

\begin{lemma}[Bound on the odds]\label{ex:cap}
In the situation of Lemma~\ref{ex:absorb}, $p_i(t)<\tfrac{255}{256}$ for all $i$ and $t$; all odds
are smaller than $255$.
\end{lemma}
\begin{proof}
Suppose $p_i(t)\ge\tfrac{255}{256}$ and let $q=(p_j(t))_{j\ne i}$. As in the proof of
Lemma~\ref{ex:nocert}, one of the three alternatives holds for the table $r$ with
$\tfrac15-2\eta$. All payoffs and values below lie in $[-4-\eta,4+\eta]$ by
Lemma~\ref{ex:absorb}; $Q_k$ and $N_k$ denote the payoffs of player $k$ from quitting and from
continuing at $t$, as in the proof of Lemma~\ref{ex:rel}.

If $\Gamma_i(q)>\tfrac15-2\eta$: the plan ``continue at $t$, quit at $t+1$'' gives player $i$ at
least $\sum_S\pi_{-i}(S)\varrho_i(S)=Q_i+\Gamma_i(q)$, while
$Y_i=Q_i+(1-p_i)(N_i-Q_i)\le Q_i+\tfrac{9}{256}$. The gain is at least
$\tfrac15-2\eta-\tfrac9{256}>0$.

For $j\ne i$ we have $Q_j-N_j=p_i\Delta_{ij}(q)+(1-p_i)\Xi$, where $\Xi$ is a difference of two
averages of payoffs and values; since $|\Delta_{ij}|,|\Xi|\le8+2\eta$,
$|Q_j-N_j-\Delta_{ij}(q)|\le\tfrac{17}{256}$. If $(1-p_j)\Delta_{ij}(q)>\tfrac15-2\eta$, then
$Q_j-Y_j=(1-p_j)(Q_j-N_j)\ge\tfrac15-2\eta-\tfrac{17}{256}>0$. If
$-p_j\Delta_{ij}(q)>\tfrac15-2\eta$, then $N_j-Y_j=p_j(N_j-Q_j)\ge\tfrac15-2\eta-\tfrac{17}{256}>0$.
Each case contradicts Lemma~\ref{ex:splice}.
\end{proof}

\paragraph{Convention for the rest of the appendix.} We fix $\eta$ with $0<\eta\le\eta_*$, a table
$r\in\mathcal N_\eta$, a vector $\nu$ with a negative coordinate, and we suppose that an
equilibrium in independent strategies exists; the aim is a contradiction. Idle dates do not change
the value ($Y=X$), so we delete them: from now on $n=1,2,\dots$ numbers the dates that are not
idle (infinitely many by Lemma~\ref{ex:absorb}), $Y(n)$ is the value at the $n$-th of them and
$X(n)=Y(n+1)$. The relations (R1)--(R4) hold at every date $n$, with odds in $[0,255)$, so that
Lemma~\ref{ex:pert} applies; all values lie in the intervals of Lemma~\ref{ex:absorb}(ii); and
\begin{equation}\label{ex:eq:div}
 \sum_nh(n)=\infty,\qquad \prod_nD(n)=\infty,\qquad \sum_n\sigma(n)=\infty,
\end{equation}
the last because $\log D\le\sigma$. ``Late'' means: for all sufficiently large $n$. The odds
$a,b,c,d$, the numbers $D$, $h$, $\sigma$ and the polynomials always refer to the date under
discussion.

\subsection{Two bounds on the values}\label{ex:sec:walls}

\begin{proposition}\label{ex:wall2}
$Y_2(n)>0$ for every $n$. No date has support $\{2\}$, $\{0,2\}$, $\{1,2\}$ or $\{0,1,2\}$.
\end{proposition}
\begin{proof}
Put $S=a+b+d$ and $K=A_2+C_2$, so that $H_2=2A_2-K$. For the base table,
\begin{align*}
 A_2^{\circ}&=-2a-b-3ab+\bigl[3(1-a)+(1-2a)b\bigr]d,\\
 C_2^{\circ}&=3a+3b+4ab-(1-a)(3-4b)d,\qquad
 K^{\circ}=a+(2+a)b+(5-6a)bd .
\end{align*}

\emph{Step 1: if player $2$ is inactive at a date and $Y_2\le0$, then $C_2>0$, hence
$X_2=DY_2-C_2<DY_2$.} Suppose $C_2\le0$. By (R3), $A_2\le D_{-2}Y_2\le0$. If the support is
$\{0\}$, $\{1\}$ or $\{0,1\}$, then $C_2$ has the coefficients $r_2(\{0\}),r_2(\{1\}),r_2(\{0,1\})
\ge3-\eta$ and is positive. If the support is $\{3\}$, then $A_2=r_2(\{2,3\})d>0$. In the remaining
cases $\{0,3\}$, $\{1,3\}$, $\{0,1,3\}$, Lemma~\ref{ex:pert} gives
$A_2^{\circ}\le\varepsilon\min\{1,S\}$ and $C_2^{\circ}\le\varepsilon\min\{1,S\}$. We claim
$K^{\circ}\ge a+b$. This is clear if $a=0$ or $b=0$. At support $\{0,1,3\}$ players $1$ and $3$
are active, so $2a+b+5ab=H_3^{\circ}\le X_3+\varepsilon\le3+2\varepsilon$ and
$(2+a)d=-H_1^{\circ}\le-X_1+\varepsilon\le4+2\varepsilon$, whence $d\le2+\varepsilon$. If
$(1-a)(3-4b)\le0$, then $C_2^{\circ}\le\varepsilon$ gives $3a+3b\le\varepsilon$, which makes that
product positive; so the product is positive, and since $a>1$, $b>\tfrac34$ would give
$2a+b+5ab>6$, we have $a<1$ and $b<\tfrac34$. Then
$3a+3b+4ab\le(2+\varepsilon)(1-a)(3-4b)+\varepsilon\le2(1-a)(3-4b)+4\varepsilon$, that is,
$9a+(11-4a)b\le6+4\varepsilon$, so $a<\tfrac34$, $5-6a>0$ and $K^{\circ}\ge a+b$. Now
$a+b\le K^{\circ}=A_2^{\circ}+C_2^{\circ}\le2\varepsilon S\le1530\,\varepsilon<\tfrac14$. For
$a,b\le\tfrac14$ the coefficient of $d$ in $A_2^{\circ}$ is at least $\tfrac94$ and
$2a+b+3ab\le\tfrac94(a+b)$, so $A_2^{\circ}\le\varepsilon S$ gives
$d\le a+b+\tfrac49\varepsilon S$. Hence $S\le2(a+b)+\tfrac49\varepsilon S\le5\varepsilon S$, which is
impossible since $S>0$.

\emph{Step 2: if player $2$ is active at a date with support other than $\{2\}$ and $Y_2\le0$,
then $K>0$, hence $X_2=H_2=2A_2-K<2A_2=2D_{-2}Y_2\le2Y_2$.} Here $S>0$ and
$A_2=D_{-2}Y_2\le0$, so $A_2^{\circ}\le\varepsilon\min\{1,S\}$. Again $K^{\circ}\ge a+b$: this is
clear unless $a,b,d$ are all positive, that is, unless the support is $\{0,1,2,3\}$. In that case
all players are active, $H_1^{\circ}\ge X_1-\varepsilon\ge-4-2\varepsilon$ and
$H_2^{\circ}\ge-4-2\varepsilon$. Suppose $a\ge\tfrac56$. From
$H_1^{\circ}=(2a+1)c-[(6a-2)c+a+2]d$,
\begin{equation}\label{ex:eq:dcap}
 d\le\frac{(2a+1)c+4+2\varepsilon}{(6a-2)c+a+2}\le
 \max\Bigl\{\frac{2a+1}{6a-2},\frac{4+2\varepsilon}{a+2}\Bigr\}<\frac32 .
\end{equation}
If $a\ge1$, then $H_2^{\circ}=6(1-a)d-5a+b[(2a-3)d-7a-4]\le-5$, because the bracket is negative
(for $a>\tfrac32$ use $d<\tfrac32$); this contradicts $H_2^{\circ}\ge-4-2\varepsilon$. So $a<1$,
and for $\tfrac56\le a<1$ we get $(6a-5)bd\le\tfrac32b$ and $K^{\circ}\ge a+(a+\tfrac12)b\ge a+b$;
for $a<\tfrac56$ the claim is clear. If $a+b>\tfrac14$, then $K\ge K^{\circ}-2\varepsilon>0$. If
$a+b\le\tfrac14$, then as in Step 1 $d\le a+b+\tfrac49\varepsilon S$, so $a+b\ge S/3$ and
$K\ge K^{\circ}-2\varepsilon S\ge(\tfrac13-2\varepsilon)S>0$.

\emph{Step 3: $Y_2(n)\ge0$ for all $n$.} Suppose $Y_2(n_0)<0$. At a date with $Y_2<0$ the support
is not $\{2\}$, since there $Y_2=A_2=0$. By Steps 1 and 2, $-X_2>\min\{D,2\}(-Y_2)\ge
(1+\tfrac h2)(-Y_2)$. By induction $-Y_2(n)\ge-Y_2(n_0)\prod_{n_0\le k<n}(1+\tfrac12h(k))$, which is
unbounded by \eqref{ex:eq:div}; this contradicts Lemma~\ref{ex:absorb}(ii).

\emph{Step 4: $Y_2(n)>0$.} Suppose $Y_2(n_0)=0$. By Steps 1 and 2 a date with $Y_2=0$ and support
other than $\{2\}$ has $X_2<0$, against Step 3. So date $n_0$ has support $\{2\}$, and then
$X_2=H_2=0$: by induction all dates $n\ge n_0$ have support $\{2\}$. The game then ends with
player $2$ quitting alone, and $Y_1(n)=r_1(\{2\})\le-3+\eta$. But quitting at date $n$ gives
player $1$ the payoff $p_2r_1(\{1,2\})\ge-2-\eta$, against (R3).

Finally, a date with support $\{2\}$ would have $Y_2=0$, and at the supports $\{0,2\}$, $\{1,2\}$,
$\{0,1,2\}$ all coefficients of $X_2=H_2$ are at most $-4+2\eta$ (those of $H_2^{\circ}$ are
$-5,-4,-7$), so $X_2<0$.
\end{proof}

\begin{proposition}\label{ex:wall3}
$Y_3(n)>-\tfrac16$ for every $n$.
\end{proposition}
\begin{proof}
Let $M=\sup_n(-Y_3(n))\le4+\eta$ and suppose $M\ge\tfrac16$. Consider a date with $Y_3<0$. Its
support is not $\{3\}$ (there $Y_3=A_3=0$) and contains player $2$: otherwise $Y_3\ge Q_3$ and
$A_3$ has the coefficients $r_3(\{0,3\}),r_3(\{1,3\}),r_3(\{0,1,3\})\ge1-\eta$. By
Proposition~\ref{ex:wall2} the support also contains $3$; it is one of $\{2,3\}$, $\{0,2,3\}$,
$\{1,2,3\}$, $\{0,1,2,3\}$, and players $2$ and $3$ are active: $Y_3=Q_3$, $X_3=H_3\ge-M$,
$X_2=H_2>0$. Write
\begin{gather*}
 A_3^{\circ}=P-Qc,\qquad H_3^{\circ}=R-S_3c,\\
 P=a+2b+3ab,\quad Q=4+3a+4b,\quad R=2a+b+5ab,\quad S_3=7+2a+4b+2ab .
\end{gather*}
\emph{Bounds on $a$ and $b$.} If $a>0$, then $a<1$: at support $\{0,1,2,3\}$ this was shown in
Step 2 of the preceding proof (which used only the bounds on $X_1$ and $X_2$), and at $\{0,2,3\}$,
$H_2^{\circ}=6(1-a)d-5a\ge-\varepsilon$. Moreover player $0$ is then active, so
$H_0^{\circ}\ge-4-2\varepsilon$, that is, $6d\le4+5b+2\varepsilon$, and $H_2^{\circ}\ge-\varepsilon$
gives $6(1-a)d\ge5a+4b-\varepsilon$ because the bracket $(3-2a)d+7a+4$ that multiplies $-b$ in
$H_2^{\circ}$ is at least $4$. Together, $a(9+5b)\le4+b+3\varepsilon$ and
\[
 a\le\tfrac49+\varepsilon<\tfrac{89}{200}.
\]
Also $b<2$: for $b\ge2$, $H_2^{\circ}\ge-\varepsilon$ would read
$d\,[6(1-a)-(3-2a)b]\ge5a+(7a+4)b-\varepsilon>0$ with a bracket that is at most $-2a\le0$.

\emph{The bound.} From $H_3^{\circ}\ge-M-\varepsilon$ we get $c\le c_*+\varepsilon/7$ with
$c_*=(M+R)/S_3$. The function $Q_3^{\circ}=(P-Qc)/((1+a)(1+b)(1+c))$ is decreasing in $c$, with a
derivative of absolute value at most $(P+Q)/((1+a)(1+b))\le6$. Hence, with Lemma~\ref{ex:pert},
$Y_3=Q_3\ge Q_3^{\circ}|_{c=c_*}-2\varepsilon$, and
\[
 Q_3^{\circ}\big|_{c=c_*}+M=
 \frac{M(1+a)(1+b)(S_3+M+R)+PS_3-Q(M+R)}{(1+a)(1+b)(S_3+M+R)} .
\]
The numerator is the polynomial
\begin{multline*}
 (7M+6)\,a^2b^2+(11M-7)\,a^2b+(4M-4)\,a^2+(12M-4)\,ab^2+(M^2+23M-2)\,ab\\
 +(M^2+8M-1)\,a+(5M+4)\,b^2+(M^2+8M+10)\,b+M^2+3M
\end{multline*}
(the identity is confirmed by a short program in exact arithmetic, which also checks that the
coefficients increase with $M$ and evaluates the three bounds below at $a=\tfrac49$, see
Appendix~\ref{app:code}; at $a=\tfrac{89}{200}$ the three bounds are
$\tfrac{29}6-2a=\tfrac{1183}{300}$, $\tfrac{409}{36}-\tfrac{31}6a^2>10$ and
$-\tfrac{10}3a^2+\tfrac{13}{36}a+\tfrac{19}{36}=\tfrac{511}{18000}>\tfrac1{40}$). All coefficients increase with $M$, so for
$M\ge\tfrac16$ the numerator is at least its value at $M=\tfrac16$. There, for
$0\le a\le\tfrac{89}{200}$: the terms with $b^2$ sum to at least
$b^2(\tfrac{29}6-2a)\ge0$, the terms with $b$ to at least $b(\tfrac{409}{36}-\tfrac{31}6a^2)\ge0$,
and the remaining terms, $-\tfrac{10}3a^2+\tfrac{13}{36}a+\tfrac{19}{36}$, form a concave function
whose values at $a=0$ and $a=\tfrac{89}{200}$ exceed $\tfrac1{40}$. The denominator is smaller
than $150$ for $a<\tfrac{89}{200}$, $b<2$, $M\le4+\eta$. Therefore every date with $Y_3<0$
satisfies $Y_3\ge-M+\tfrac1{6000}-2\varepsilon$, and so $M\le M-\tfrac1{6000}+2\varepsilon<M$, a
contradiction.
\end{proof}

\subsection{Eventual activity of player 3}\label{ex:sec:active3}\label{ex:sec:cone}

The aim of this section is Proposition~\ref{ex:active3}: at all late dates player $3$ is active.
With the constants $\lambda,\mu,\alpha,u,v$ of Definition~\ref{ex:const} and the number $\omega$
of Definition~\ref{ex:eta} put, for $V\in\R^4$,
\[
 G(V)=V_2+\lambda V_0+\mu V_3,\qquad \Phi(V)=V_3-uV_1+vV_0 ,
\]
and define the two regions
\begin{align*}
 \mathcal C&=\bigl\{V:\ V_0>-\tfrac13,\ V_1>-\tfrac{19}{10},\ V_2>0,\ V_3>0,\
 V_2+\alpha V_1>0,\ V_3+\tfrac34V_1>0,\ G(V)>0\bigr\},\\
 \mathcal O&=\bigl\{V:\ V_0\ge0,\ V_2>0,\ V_3\ge0,\ V_1+\omega V_3\ge0\bigr\}.
\end{align*}
A value $Y(n)$ is a \emph{positive anchor} if $Y(n)\in\mathcal C$ and $\Phi(Y(n))>0$. By (T1) and
(T2) of Lemma~\ref{ex:tuned},
\begin{equation}\label{ex:eq:scores}
 G(r(\{3\}))=0,\qquad G(r(\{1\}))\ge0,\qquad \Phi(r(\{0\}))=0,\qquad
 \Phi(r(\{1\}))=30\eta\,r_0(\{1\})<0 ,
\end{equation}
identically in the table; these four coefficients are the ones without a margin for the base
table.

\paragraph{Two systems without solutions.}

\begin{lemma}[Stability of a system without solutions]\label{ex:closed}
Let $\mathcal Y=\prod_{k=1}^m[0,K_k]$ be a box in $\R^m$, let $\vartheta^{\circ}\in\R^N$, and let
$g_1,\dots,g_l$ be real polynomials in $(y,\vartheta)\in\R^m\times\R^N$ with $g_k(0,\vartheta)=0$
for all $\vartheta$. Let $\ell_k(y)$ be the part of $g_k(y,\vartheta^{\circ})$ that is linear in
$y$. Assume
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $y=0$ is the only point of $\mathcal Y$ with $g_k(y,\vartheta^{\circ})\ge0$ for all $k$;
\item $y=0$ is the only point of $[0,\infty)^m$ with $\ell_k(y)\ge0$ for all $k$.
\end{enumerate}
Then there is $\rho>0$ such that for every $\vartheta$ with $|\vartheta-\vartheta^{\circ}|_\infty
\le\rho$, $y=0$ is the only point of $\mathcal Y$ with $g_k(y,\vartheta)\ge0$ for all $k$.
\end{lemma}
\begin{proof}
Otherwise there are $\vartheta_n\to\vartheta^{\circ}$ and $y_n\in\mathcal Y\setminus\{0\}$ with
$g_k(y_n,\vartheta_n)\ge0$ for all $k$. Since $\mathcal Y$ is compact we may assume $y_n\to y_*$.
If $y_*\ne0$, continuity gives $g_k(y_*,\vartheta^{\circ})\ge0$ for all $k$, against (i). If
$y_*=0$, let $s_n$ be the sum of the coordinates of $y_n$ and assume, after passing to a
subsequence, that $y_n/s_n\to e$, a point of the compact simplex
$\{e\ge0,\ \sum_ke_k=1\}$. The monomials of $g_k$ of degree at least two in $y$ are bounded by a
constant times $s_n^2$ on bounded sets, and the coefficients of the linear part depend continuously
on $\vartheta$; hence $g_k(y_n,\vartheta_n)/s_n\to\ell_k(e)$, so that $\ell_k(e)\ge0$ for all $k$
with $e\ne0$, against (ii).
\end{proof}

\begin{lemma}[The base system]\label{ex:guard0}
Let $a,b,c,d\ge0$ and $0\le T\le\tfrac{19}{10}$ satisfy
\[
 H_1^{\circ}\ge-T,\qquad H_2^{\circ}\ge\tfrac32T,\qquad H_3^{\circ}\ge\tfrac34T .
\]
Then $a=b=c=d=T=0$.
\end{lemma}
\begin{proof}
Put $D_1=(6a-2)c+a+2$ and $J=5a+1-(2a+4)c$. The three inequalities read
\begin{align}
 (2a+1)c+T&\ge D_1\,d,\label{ex:eq:g1}\\
 6(1-a)d&\ge5a+b\bigl[(3-2a)d+7a+4\bigr]+\tfrac32T,\label{ex:eq:g2}\\
 bJ+2a&\ge(2a+7)c+\tfrac34T.\label{ex:eq:g3}
\end{align}
\emph{(a) $a<1$.} If $a\ge1$, then $D_1>0$ and \eqref{ex:eq:g1} gives
$d\le\max\{(2a+1)/(6a-2),\,T/(a+2)\}\le\tfrac34$; then $(3-2a)d\ge-\tfrac32a$, the bracket in
\eqref{ex:eq:g2} is positive, and the right side of \eqref{ex:eq:g2} is at least $5a>0$ while the
left side is at most $0$.

\emph{(b) $c<1$ and $J>0$.} If $c\ge1$, then $J\le3a-3<0$ and $2a-(2a+7)c\le-7$, against
\eqref{ex:eq:g3}. If $J\le0$, then $c\ge(5a+1)/(2a+4)>2a/(2a+7)$, because
$(5a+1)(2a+7)-2a(2a+4)=6a^2+29a+7>0$; so $(2a+7)c>2a\ge2a+bJ$, against \eqref{ex:eq:g3}.

\emph{(c) $D_1\ge\max\{2a+1,\tfrac32\}$, hence $d\le c+\tfrac23T$ by \eqref{ex:eq:g1}.} For
$a\ge\tfrac13$ this is clear from $D_1\ge a+2$ and $a<1$. For $a<\tfrac13$ use
$c<(5a+1)/(2a+4)$:
\[
 D_1-(2a+1)>\frac{(6a-2)(5a+1)+(1-a)(2a+4)}{2a+4}=\frac{28a^2-6a+2}{2a+4}>0,\quad
 D_1-\tfrac32>\frac{32a^2+a}{2a+4}\ge0 .
\]
\emph{(d)} By \eqref{ex:eq:g2} and (c),
$(7a+4)b\le6(1-a)d-5a-\tfrac32T\le6(1-a)c-5a+(\tfrac52-4a)T$. By \eqref{ex:eq:g3} and
$0<J\le5a+1$, $(5a+1)b\ge(2a+7)c-2a+\tfrac34T$. Multiplying the first by $5a+1$, the second by
$7a+4$ and subtracting,
\begin{equation}\label{ex:eq:g4}
 (44a^2+33a+22)\,c+(11a-3)\,a+\bigl(20a^2-\tfrac{13}4a+\tfrac12\bigr)T\le0 ,
\end{equation}
where the coefficient of $T$ is positive. If $c\ge a/7$, then $22c\ge3a$, so the left side of
\eqref{ex:eq:g4} is at least $11a^2+(22c-3a)+\tfrac{7}{32}T$ with three nonnegative terms
(the coefficient of $T$ is at least $\tfrac12-\tfrac{169}{1280}>\tfrac7{32}$), and \eqref{ex:eq:g4}
forces $a=c=T=0$; then \eqref{ex:eq:g1} gives $d=0$ and
\eqref{ex:eq:g2} gives $b=0$. If $c<a/7$, then $a>0$ and $D_1\ge a+2-2c>2$, so $d\le c+\tfrac12T$
and the first bound improves to $(7a+4)b\le6(1-a)c-5a+(\tfrac32-3a)T$. As the left side is
nonnegative, $\tfrac32T\ge5a-6c>\tfrac{29}7a$. The subtraction now gives \eqref{ex:eq:g4} with the
coefficient $15a^2+\tfrac34a+\tfrac32$ of $T$, and its left side is larger than
$-3a+\tfrac32T>0$: a contradiction.
\end{proof}

\begin{lemma}[First system]\label{ex:guard}
There is $\rho_G>0$, depending on the base table only, such that for every table
$r\in\mathcal N_{\rho_G}$ and every $\alpha'$ with $|\alpha'-\tfrac32|\le\rho_G$ there are no
$(a,b,c,d)\in[0,255]^4\setminus\{0\}$ and $T\in[0,\tfrac{19}{10}]$ with
\[
 H_1\ge-T,\qquad H_2\ge\alpha'T,\qquad H_3\ge\tfrac34T .
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{ex:closed} with $y=(a,b,c,d,T)$, $\mathcal Y=[0,255]^4\times[0,\tfrac{19}{10}]$,
$\vartheta=(r,\alpha')$, $\vartheta^{\circ}=(r^{\circ},\tfrac32)$ and $g_1=H_1+T$,
$g_2=H_2-\alpha'T$, $g_3=H_3-\tfrac34T$. Assumption (i) is Lemma~\ref{ex:guard0}. For (ii),
\[
 \ell_1=c-2d+T,\qquad \ell_2=-5a-4b+6d-\tfrac32T,\qquad \ell_3=2a+b-7c-\tfrac34T,
\]
and $3\ell_1+\ell_2+2\ell_3=-a-2b-11c$. If all $\ell_k\ge0$ with nonnegative variables, then
$a=b=c=0$, then $\ell_3\ge0$ gives $T=0$ and $\ell_1\ge0$ gives $d=0$. A solution with
$(a,b,c,d)\neq0$ is a nonzero point of $\mathcal Y$.
\end{proof}

\begin{lemma}[Second system]\label{ex:orthant}
There is $\rho_O>0$, depending on the base table only, such that for every table
$r\in\mathcal N_{\rho_O}$ and every $\omega'\in[0,\rho_O]$ there is no
$(a,b,c,d)\in[0,255]^4\setminus\{0\}$ with
\[
 H_1+\omega'H_3\ge0,\qquad H_2\ge0,\qquad H_3\ge0 .
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{ex:closed} with $y=(a,b,c,d)$, $\mathcal Y=[0,255]^4$, $\vartheta=(r,\omega')$,
$\vartheta^{\circ}=(r^{\circ},0)$ and $g_1=H_1+\omega'H_3$, $g_2=H_2$, $g_3=H_3$. Assumption (i) is Lemma~\ref{ex:guard0} with $T=0$, and (ii) is
the computation in the proof of Lemma~\ref{ex:guard} with $T=0$.
\end{proof}

By (N2), (N3) and $|\alpha-\tfrac32|\le2\eta$, Lemma~\ref{ex:guard} applies to our table with
$\alpha'=\alpha$, and Lemma~\ref{ex:orthant} with $\omega'=\omega$.

\paragraph{Predecessors and backward invariance of $\mathcal C$.}

\begin{lemma}\label{ex:pred}
If $X(n)\in\mathcal C$, the support of date $n$ is one of
$\{0\},\{1\},\{0,1\},\{0,3\},\{1,3\},\{0,1,3\}$.
\end{lemma}
\begin{proof}
By Proposition~\ref{ex:wall2} the support contains $3$ or does not contain $2$. Support $\{3\}$
has $X_3=H_3=0$, and $\{2,3\}$ has $X_3=h_{32}c<0$ ($h_{32}=-7\pm2\eta$); both contradict
$X_3>0$. At $\{0,2,3\}$ the players $0,2,3$ are active, and the signs of the coefficients (for
the base table $H_0^{\circ}=-c-6d-3cd$, $H_2^{\circ}=-5a+6d-6ad$, $H_3^{\circ}=2a-7c-2ac$) give
$X_0\le-(6-2\eta)d$, $X_2\le-(5-2\eta)a+(6+2\eta)d$, $X_3\le(2+2\eta)a$. Hence
\[
 G(X)\le-\bigl(5-2\eta-\mu(2+2\eta)\bigr)a+\bigl(6+2\eta-\lambda(6-2\eta)\bigr)d<0 ,
\]
against $G(X)>0$. At $\{1,2,3\}$ and $\{0,1,2,3\}$ the players $1,2,3$ are active. With
$T=\max\{0,-X_1\}<\tfrac{19}{10}$ the conditions $X_2+\alpha X_1>0$, $X_2>0$,
$X_3+\tfrac34X_1>0$, $X_3>0$ give $H_1\ge-T$, $H_2\ge\alpha T$, $H_3\ge\tfrac34T$, which is
excluded by Lemma~\ref{ex:guard}.
\end{proof}

\begin{lemma}[Backward invariance]\label{ex:back}
If $X(n)\in\mathcal C$, then $Y(n)\in\mathcal C$. If the support of date $n$ is $\{0\}$, $\{1\}$
or $\{0,1\}$, then $Y(n)\in\mathcal C$ whether or not $X(n)\in\mathcal C$.
\end{lemma}
\begin{proof}
$Y_2>0$ always holds (Proposition~\ref{ex:wall2}). We go through the six supports of
Lemma~\ref{ex:pred}; $p_j$ are the quit probabilities.

\emph{Support $\{0\}$.} $Y_0=0$; by (R3), $Y_1\ge p_0r_1(\{0,1\})\ge-(1+\eta)p_0$ and
$Y_3\ge p_0r_3(\{0,3\})\ge(1-\eta)p_0>0$; by (R1) and $X_2>0$, $Y_2\ge p_0r_2(\{0\})\ge(3-\eta)p_0$.
So $Y_1>-\tfrac{19}{10}$, $Y_2+\alpha Y_1\ge(3-\eta-\alpha(1+\eta))p_0>0$,
$Y_3+\tfrac34Y_1\ge(\tfrac14-2\eta)p_0>0$ and $G(Y)=Y_2+\mu Y_3>0$.

\emph{Support $\{1\}$.} $Y_1=0$, $Y_0\ge p_1r_0(\{0,1\})>0$, $Y_3\ge p_1r_3(\{1,3\})>0$, and
all conditions follow since $\lambda>0$, $\mu\ge0$.

\emph{Support $\{0,1\}$.} $Y_0=p_1r_0(\{0,1\})>0$, $Y_1=p_0r_1(\{0,1\})\ge-(1+\eta)p_0$, and by
(R3) $Y_3\ge Q_3\ge(1-\eta)p_0$, since the payoffs $r_3(\{0,3\}),r_3(\{1,3\}),r_3(\{0,1,3\})$ are
at least $1-\eta$. So $Y_3+\tfrac34Y_1>0$ and $G(Y)>0$. By (R1), $DY_2\ge B_2$, where $B_2$ has
coefficients at least $3-\eta$ at $a$, $b$, $ab$, and $DY_1=-(1\pm\eta)a(1+b)$; hence
$D(Y_2+\alpha Y_1)\ge(3-\eta-\alpha(1+\eta))(a+ab)+(3-\eta)b>0$.

\emph{Support $\{0,3\}$, $X\in\mathcal C$.} Here $X_0=h_{03}d$ with $h_{03}=-6\pm2\eta$ and
$X_3=h_{30}a$ with $h_{30}=2\pm2\eta$, so $X_0>-\tfrac13$ and $X_3\le3+\eta$ give
\[
 d<0.056,\qquad a<1.51 .
\]
Then $Y_0=r_0(\{0,3\})p_3\ge-(4+\eta)d>-\tfrac13$; $Y_3=r_3(\{0,3\})p_0>0$; and
$Y_1\ge Q_1\ge Q_1^{\circ}-2\eta$ with $Q_1^{\circ}=-p_0+2p_3-5p_0p_3\ge-1-5p_3>-\tfrac{19}{10}$.
Next, by (R1), (R3) and $b=0$, $D(Y_2+\alpha Y_1)\ge X_2+B_2+\alpha A_1$, and in $B_2+\alpha A_1$
the coefficient of $d$ is $r_2(\{3\})+\alpha r_1(\{1,3\})=0$ by (T1), the coefficient of $a$ is
$\tfrac32\pm6\eta$ and that of $ad$ is $-3\pm11\eta$; so
$D(Y_2+\alpha Y_1)\ge X_2+a(\tfrac32-3d-20\eta)>0$. Similarly
$4D(Y_3+\tfrac34Y_1)\ge4r_3(\{0,3\})a(1+d)+3A_1\ge a+6d-8ad-7\eta(a+d+ad)>0$. Finally, by (R1)
and \eqref{ex:eq:scores},
\[
 DG(Y)=G(X)+G(r(\{0\}))a+G(r(\{0,3\}))ad\ge G(X)+a(3-3d-30\eta)>0,
\]
because $G(r^{\circ}(\{0\}))=3$ and $G(r^{\circ}(\{0,3\}))=-3$ for $\lambda=\tfrac32,\mu=0$.

\emph{Support $\{1,3\}$, $X\in\mathcal C$.} Here $X_1=h_{13}d$ with $h_{13}=-2\pm2\eta$ and
$X_3=h_{31}b$ with $h_{31}=1\pm2\eta$, so $d<0.96$ and $b<3.01$. $Y_1=r_1(\{1,3\})p_3>0$ and
$Y_3=r_3(\{1,3\})p_1>0$, which gives all conditions except those on $Y_0$ and $G$. By (R1) and
\eqref{ex:eq:scores}, $DG(Y)=G(X)+G(r(\{1\}))b+G(r(\{1,3\}))bd>0$, since
$G(r^{\circ}(\{1,3\}))=\tfrac{17}2$. For $Y_0$: if $b\le d$, (R1) gives
\[
 D\bigl(Y_0+\tfrac13\bigr)=X_0+\tfrac13+B_0+\tfrac13(b+d+bd)
 \ge X_0+\tfrac13-\tfrac53b+\tfrac73d+\tfrac{10}3bd-\eta(b+d+bd)>0 ;
\]
if $b>d$, (R3) gives
$D(Y_0+\tfrac13)\ge A_0+\tfrac13(1+b)(1+d)\ge\tfrac13+\tfrac{10}3b-\tfrac{11}3d+\tfrac{10}3bd
-\eta(b+d+bd)>\tfrac13-\tfrac13d-10\eta>0$.

\emph{Support $\{0,1,3\}$, $X\in\mathcal C$.} Players $0,1,3$ are active, and by
Lemma~\ref{ex:pert}
\[
 X_0=5b-6d\pm\varepsilon,\qquad X_1=-(2+a)d\pm\varepsilon,\qquad X_3=2a+b+5ab\pm\varepsilon .
\]
From $X_3\le3+\eta$ and $X_1>-\tfrac{19}{10}$,
\begin{equation}\label{ex:eq:box11}
 a<1.51,\qquad b<3.01,\qquad d<0.96 ,
\end{equation}
and $X_0>-\tfrac13$ gives $5b>6d-\tfrac13-\varepsilon$. We check the conditions in turn.

$Y_0>-\tfrac13$: $(1+b)(1+d)(Y_0+\tfrac13)=A_0+\tfrac13(1+b)(1+d)
\ge\tfrac13+\tfrac{10}3b(1+d)-\tfrac{11}3d-\varepsilon$, and with the lower bound for $b$ this is at
least $\tfrac19+\tfrac19d+4d^2-3\varepsilon>0$.

$Y_1>-\tfrac{19}{10}$: $(1+a)(1+d)(Y_1+\tfrac{19}{10})\ge\tfrac{19}{10}+\tfrac9{10}a+\tfrac{39}{10}d
-\tfrac{21}{10}ad-\varepsilon$; the polynomial is affine in each variable and its values at the four
corners of $[0,1.51]\times[0,0.96]$ are at least $1.9$.

$Y_3>0$: $A_3$ has positive coefficients.

$Y_2+\alpha Y_1>0$: by (R1), (R3) and $X_2>-\alpha X_1=-\alpha H_1$,
$D(Y_2+\alpha Y_1)>-\alpha H_1+B_2+\alpha(1+b)A_1$. For the base table and $\alpha=\tfrac32$ the
right side is
\[
 \Pi^{\circ}=3d-\tfrac32ad+\tfrac32a+b\bigl[3+\tfrac52a+(7-10a)d\bigr],
\]
and by Lemma~\ref{ex:pert} the right side is at least $\Pi^{\circ}-\varepsilon(a+b+d)$. If
$a\le\tfrac43$, then $3d-\tfrac32ad\ge d$ and the bracket, which is affine in $d$, is at least
$\min\{3,\,9.72-7.1a\}\ge\tfrac14$, so $\Pi^{\circ}\ge d+\tfrac32a+\tfrac14b$. If $a>\tfrac43$,
then $b\le(3+2\varepsilon-2a)/(1+5a)<\tfrac1{20}<\tfrac1{25}a$, the bracket is at least $-1.01$,
and $\Pi^{\circ}\ge0.73\,d+1.45\,a$. In both cases $\Pi^{\circ}\ge\tfrac14(a+b+d)$.

$Y_3+\tfrac34Y_1>0$: for the base table
\[
 Q_3^{\circ}+\tfrac34Q_1^{\circ}=\frac{a+6d-8ad}{4(1+a)(1+d)}+\frac{2b}{1+b},
\]
and $Y_3+\tfrac34Y_1$ differs from this by at most $2\eta(p_0+p_1+p_3)$ (Lemma~\ref{ex:pert}). If
$d\le\tfrac18$: $a+6d-8ad\ge\tfrac15(a+d)$ (for $d\le\tfrac1{16}$ it is at least $\tfrac12a+6d$,
otherwise at least $6d\ge\tfrac38$), the denominator is at most $12$, and $2b/(1+b)\ge0.49\,b$
by \eqref{ex:eq:box11}; the sum is at least $\tfrac1{60}(a+b+d)$. If $d>\tfrac18$: the first
fraction is decreasing in $a$, hence at least its limit $(1-8d)/(4(1+d))$; and
$5b>6d-\tfrac13-\varepsilon$ gives $b\ge\tfrac23d-\varepsilon$ for $d\le\tfrac13$ and
$b\ge d-\varepsilon$ for $d\ge\tfrac13$. In the first case the sum is at least
\[
 \frac{4d}{3+2d}+\frac{1-8d}{4(1+d)}-2\varepsilon=\frac{3-6d}{4(3+2d)(1+d)}-2\varepsilon\ge\frac1{20}-2\varepsilon ,
\]
in the second at least $2d/(1+d)+(1-8d)/(4(1+d))-2\varepsilon=1/(4(1+d))-2\varepsilon\ge\tfrac18-2\varepsilon$.

$G(Y)>0$: by (R1) and \eqref{ex:eq:scores}, $DG(Y)=G(X)+\sum_SG(r(S))z_S$ over the nonempty
$S\subseteq\{0,1,3\}$; the scores of $\{1\}$ and $\{3\}$ are nonnegative and zero, those of
$\{0,1\}$, $\{1,3\}$, $\{0,1,3\}$ are positive (base values $\tfrac{17}2,\tfrac{17}2,\tfrac12$),
and the remaining two give $a(3-3d-30\eta(1+d))>0$ since $d<0.96$.
\end{proof}

\paragraph{The potential $\Phi$.}

\begin{lemma}\label{ex:phi}
Let $X(n)\in\mathcal C$. If $\Phi(X(n))\le0$, then $\Phi(Y(n))\le0$. If $\Phi(X(n))>0$, then
\[
 \Phi(Y(n))\le\Bigl(1-\frac{h(n)}{2200}\Bigr)\Phi(X(n)).
\]
\end{lemma}
\begin{proof}
By (R1), $\Phi(Y)=(1-h)\Phi(X)+\Sigma$ with $\Sigma=\sum_{S\ne\emptyset}\Phi(r(S))\pi(S)$. It
suffices to show, for each support of Lemma~\ref{ex:pred}: either $\Sigma\le0$; or $\Phi(X)>0$ and
$\Sigma\le(1-\tfrac1{2200})h\Phi(X)$. For the base table and $u=1$, $v=\tfrac12$ the scores
$\Phi^{\circ}(r^{\circ}(S))$ are
\[
 \{0\}:0,\quad\{1\}:0,\quad\{0,1\}:\tfrac12,\quad\{3\}:-3,\quad\{0,3\}:2,\quad\{1,3\}:\tfrac32,
 \quad\{0,1,3\}:\tfrac{17}2 .
\]
By Lemma~\ref{ex:tuned}, $\Phi(r(S))=\Phi^{\circ}(r^{\circ}(S))+30\eta\,r_0(S)\pm19\eta$ (the term
$30\eta\,r_0(S)$ comes from the shift in $v$), and by \eqref{ex:eq:scores} the scores of $\{0\}$ and
$\{1\}$ are $0$ and negative.

\emph{Supports $\{0\}$ and $\{1\}$:} $\Sigma\le0$.

\emph{Support $\{0,1\}$:} $\Sigma\le\Phi(r(\{0,1\}))p_0p_1\le0.51\,p_0p_1$. On the other hand
$X_0=h_{01}b\ge4.99\,b$, $X_1=h_{10}a\le2\eta a$ and, by (R4), $X_3\ge H_3\ge1.99\,a$; so
$\Phi(X)\ge1.98\,a+2.49\,b\ge1.98\,p_1$, and with $h\ge p_0$ we get
$\Sigma\le\tfrac13h\Phi(X)$.

\emph{Support $\{0,3\}$:} $\Sigma=p_3\bigl[(1-p_0)\Phi(r(\{3\}))+p_0\Phi(r(\{0,3\}))\bigr]
\le p_3\bigl[-3+5p_0+30\eta(2-6p_0)+20\eta\bigr]$. Since $X_3=h_{30}a\le3+\eta$,
$p_0\le(3+\eta)/(5-\eta)\le\tfrac35+\tfrac12\eta$. For $p_0\ge0.55$ the bracket is at most
$\tfrac52\eta-39\eta+20\eta<0$, and for $p_0<0.55$ it is at most $-\tfrac14+80\eta<0$. So
$\Sigma\le0$; here the shift $30\eta$ in $v$ is used.

\emph{Support $\{1,3\}$:} the score of $\{1\}$ is negative, so
$\Sigma\le p_3[(1-p_1)\Phi(r(\{3\}))+p_1\Phi(r(\{1,3\}))]\le p_3[-3+\tfrac92p_1+110\eta]$. If
$p_1\le\tfrac35$, $\Sigma\le0$. If $p_1>\tfrac35$, then $b>\tfrac32$, $X_3=h_{31}b>1.49$,
$X_1=h_{13}d<0$ and $X_0>-\tfrac13$, so $\Phi(X)>1.49-\tfrac13v>1.3$; and $b<3.01$ gives
$p_1<0.752$, so $\Sigma\le0.4\,p_3\le0.4\,h\le\tfrac13h\Phi(X)$.

\emph{Support $\{0,1,3\}$:} all of $0,1,3$ are active, so the coordinates $0,1,3$ of $X$ and $Y$
are $H_i$ and $Q_i$. For the base table, with $\Phi^{\circ}=V_3-V_1+\tfrac12V_0$,
\[
 \Phi^{\circ}(H^{\circ})-\Phi^{\circ}(Q^{\circ})=\frac{N_\Phi}{2(1+a)(1+b)(1+d)},\qquad
 \Phi^{\circ}(H^{\circ})=2a+\tfrac72b+5ab+(a-1)d,
\]
where $N_\Phi$ is the polynomial
\begin{multline*}
 N_\Phi=4a^2+7b^2+6d+2bd-2ad-2bd^2-2d^2+10ab+14a^2b+17ab^2+10a^2b^2+6a^2d+7b^2d\\
 +4abd+16a^2bd+17ab^2d+10a^2b^2d+2a^2d^2+2a^2bd^2 .
\end{multline*}
Only three of its terms are negative, and $-2ad\ge-a^2-d^2$, $2bd-2bd^2\ge0$,
$6d-3d^2\ge3d$ for $d\le1$; hence $N_\Phi\ge a^2+b^2+d$. On the box \eqref{ex:eq:box11} the
denominator is at most $40$, so the base difference is at least $\tfrac1{40}(a^2+b^2+d)$. The same
difference for the base table equals $h\Phi^{\circ}(H^{\circ})-\Sigma^{\circ}$, where
$\Sigma^{\circ}$ is the sum $\Sigma$ for the base scores; in $\Sigma^{\circ}$ the sets $\{0\}$,
$\{1\}$ do not contribute, and in $\Sigma$ they contribute nothing positive. The other sets have
total probability at most $p_3+p_0p_1\le d+ab$, and their scores differ from the base scores by at
most $150\eta$; so $\Sigma\le\Sigma^{\circ}+150\eta(a^2+b^2+d)$. Further,
$|\Phi(X)-\Phi^{\circ}(H^{\circ})|\le4\varepsilon\sigma$ by Lemmas~\ref{ex:pert}
and~\ref{ex:tuned}, and $h\le\sigma$, $\sigma^2\le3(a^2+b^2+d)$. Therefore
\[
 \Phi(X)-\Phi(Y)=h\Phi(X)-\Sigma\ \ge\ \bigl(\tfrac1{40}-13\varepsilon\bigr)(a^2+b^2+d)\ \ge\
 \tfrac1{41}(a^2+b^2+d)>0 .
\]
This gives the first assertion. If $\Phi(X)>0$, then
$h\Phi(X)\le\sigma(17\sigma+4\varepsilon\sigma)\le52(a^2+b^2+d)$, because
$\Phi^{\circ}(H^{\circ})\le17\sigma$ on the box; hence
$\Phi(X)-\Phi(Y)\ge\tfrac1{41\cdot52}h\Phi(X)\ge\tfrac1{2200}h\Phi(X)$.
\end{proof}

\begin{lemma}\label{ex:anchor}
Only finitely many values $Y(n)$ are positive anchors.
\end{lemma}
\begin{proof}
Suppose there are infinitely many. Given any $m$, choose an anchor $Y(n)$ with $n>m$. From
$X(n-1)=Y(n)\in\mathcal C$, Lemma~\ref{ex:back} gives $Y(n-1)\in\mathcal C$, and so on down to
$m$. Hence $Y(m)\in\mathcal C$ and $X(m)\in\mathcal C$ for every $m$, and Lemma~\ref{ex:phi}
applies at every date. Fix an anchor $Y(n_0)$. If $\Phi(Y(m))>0$, then $\Phi(X(m))>0$ by the first
part of Lemma~\ref{ex:phi}, and $\Phi(Y(m+1))=\Phi(X(m))\ge\Phi(Y(m))/(1-h(m)/2200)$ by the second.
By induction $\Phi(Y(m))\ge\Phi(Y(n_0))\prod_{n_0\le k<m}(1-h(k)/2200)^{-1}$, which is unbounded by
\eqref{ex:eq:div}, while $|\Phi|\le11$ on the values.
\end{proof}

\paragraph{The region $\mathcal O$.}

\begin{lemma}\label{ex:exitO}
Let $X(n)\in\mathcal O$. Then the support of date $n$ is one of the six sets $\{0\}$, $\{1\}$,
$\{0,1\}$, $\{3\}$, $\{1,3\}$, $\{0,1,3\}$, and:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item if the support is $\{1\}$, $\{0,1\}$, $\{1,3\}$ or $\{0,1,3\}$, then $Y(n)$ is a positive
anchor; a date with support $\{1\}$ or $\{0,1\}$ has this property whether or not
$X(n)\in\mathcal O$;
\item if the support is $\{3\}$, then $Y(n)\in\mathcal O$;
\item if the support is $\{0\}$, then $Y(n)\in\mathcal O$ or $Y(n)$ is a positive anchor.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Supports.} $\{0,3\}$ has $X_0=h_{03}d<0$; $\{0,2,3\}$ has $X_0=H_0<0$ (negative
coefficients); $\{2,3\}$ has $X_3=h_{32}c<0$; at $\{1,2,3\}$ and $\{0,1,2,3\}$ the players $1,2,3$
are active and $X\in\mathcal O$ would give $H_1+\omega H_3\ge0$, $H_2>0$, $H_3\ge0$, which
Lemma~\ref{ex:orthant} excludes. The supports with $2$ and without $3$ do not occur.

\emph{(i), supports $\{1\}$ and $\{0,1\}$.} $Y\in\mathcal C$ by Lemma~\ref{ex:back}. At $\{1\}$:
$Y_1=0$, and $Y_3,Y_0>0$ as shown there, so $\Phi(Y)=Y_3+vY_0>0$. At $\{0,1\}$:
$Y_0>0$, $Y_1<0$, $Y_3>0$, so $\Phi(Y)>0$.

\emph{(i), supports $\{1,3\}$ and $\{0,1,3\}$.} Players $1$ and $3$ are active. The coefficients
of $H_1$ at $a$, $d$, $ad$ are $\pm2\eta$, $-2\pm2\eta$, $-1\pm2\eta$, so $X_1\le2\eta a-1.99\,d$;
and $X_3=H_3\le3+\eta$ gives $a<1.51$, $b<3.01$ and $X_3\le2.01\,a+8.6\,b$. With
$2\eta\le\omega\le10^{-3}$ the condition $X_1+\omega X_3\ge0$ yields
\begin{equation}\label{ex:eq:thin}
 d\le\tfrac1{100}(a+b)\le0.0452 .
\end{equation}
Since $X\in\mathcal O$ and $\lambda>0,\mu\ge0$, we have $G(X)>0$. We verify $Y\in\mathcal C$ and
$\Phi(Y)>0$. At $\{1,3\}$: $Y_1=r_1(\{1,3\})p_3>0$, $Y_3=r_3(\{1,3\})p_1>0$,
$DG(Y)=G(X)+G(r(\{1\}))b+G(r(\{1,3\}))bd>0$, and by (R3)
$DY_0\ge A_0\ge(3-\eta)b-(4+\eta)d>0$; this gives $Y\in\mathcal C$, and
$\Phi(Y)\ge(2-\eta)p_1-u(2+\eta)p_3>0$ because $p_3\le d\le\tfrac1{100}b\le\tfrac{4.01}{100}p_1$.
At $\{0,1,3\}$: $Y_0=Q_0\ge-(4+\eta)p_3>-\tfrac13$, $Y_1=Q_1\ge Q_1^{\circ}-2\eta\ge-1-5p_3-2\eta
>-\tfrac{19}{10}$, $Y_3>0$; the condition $Y_3+\tfrac34Y_1>0$ follows as in the case
$d\le\tfrac18$ of the proof of Lemma~\ref{ex:back}; by (R1), (R3), (T1) and $X_2>0$,
\[
 D(Y_2+\alpha Y_1)>B_2+\alpha(1+b)A_1\ge\tfrac32a+3b+\tfrac52ab-3ad+7bd-10abd-\varepsilon(a+b)
 \ge1.3\,a+2.6\,b>0 ;
\]
and $DG(Y)\ge G(X)+a(3-3d-30\eta(1+d))>0$ as before. So $Y\in\mathcal C$. Finally, for the base
table $\Phi^{\circ}(Q^{\circ})=2p_0+\tfrac72p_1-4p_3+5p_0p_3+2p_1p_3$, and $\Phi(Y)$ differs from
it by at most $200\eta(p_0+p_1+p_3)$; by \eqref{ex:eq:thin},
$4p_3\le\tfrac4{100}(2.51\,p_0+4.01\,p_1)$, so $\Phi(Y)\ge1.8\,p_0+3.3\,p_1>0$.

\emph{(ii)} At $\{3\}$: $Y_3=0$; by (R1), $Y_0=p_3r_0(\{3\})+(1-p_3)X_0>0$ and
$Y_1=p_3r_1(\{3\})+(1-p_3)X_1>0$, because $X_3=0$ and $X\in\mathcal O$ give $X_1\ge0$.

\emph{(iii)} At $\{0\}$: $Y_0=0$, $Y_3\ge p_0r_3(\{0,3\})>0$. If $Y\notin\mathcal O$, then
$Y_1+\omega Y_3<0$, so $Y_1<0$ and $\Phi(Y)=Y_3-uY_1>0$, while $Y\in\mathcal C$ by
Lemma~\ref{ex:back}.
\end{proof}

\begin{proposition}\label{ex:active3}
There is $n_1$ such that for all $n\ge n_1$: the support of date $n$ contains player $3$,
$Y(n)\notin\mathcal O$, and $Y(n)$ is not a positive anchor.
\end{proposition}
\begin{proof}
By Lemma~\ref{ex:anchor} there is $n_A$ such that $Y(n)$ is not a positive anchor for $n\ge n_A$.

\emph{$Y(n)\in\mathcal O$ for only finitely many $n$.} Suppose not, and let $n\ge n_A$. Choose
$m>n$ with $Y(m)\in\mathcal O$. For $k=m-1,m-2,\dots,n$ in turn, $X(k)=Y(k+1)\in\mathcal O$, and
since $Y(k)$ is not a positive anchor, Lemma~\ref{ex:exitO} shows that the support of date $k$ is
$\{0\}$ or $\{3\}$ and that $Y(k)\in\mathcal O$. Hence all dates $n\ge n_A$ have support $\{0\}$
or $\{3\}$. A $\{0\}$-date has $X_3\ge H_3=h_{30}a>0$ by (R4), and a $\{3\}$-date has $Y_3=0$; so
a $\{0\}$-date is never followed by a $\{3\}$-date, and from some date on the support is constant,
$\{0\}$ or $\{3\}$. By Lemma~\ref{ex:absorb} the game then ends with that player quitting alone.
If it is player $0$, then $Y_3(n)=r_3(\{0\})<0$ at these dates, against
$Y_3\ge p_0r_3(\{0,3\})>0$. If it is player $3$, then $Y_2(n)=r_2(\{3\})<0$, against
Proposition~\ref{ex:wall2}.

\emph{Conclusion.} Let $n_1\ge n_A$ be such that $Y(n)\notin\mathcal O$ for $n\ge n_1$, and let
$n\ge n_1$. If date $n$ had support $\{0\}$ or $\{0,1\}$, then $X_0=H_0\ge0$ (it is $0$, or
$h_{01}b>0$), $X_2>0$, and by (R4) $X_3\ge H_3\ge(2-2\eta)a$ and $X_1\ge H_1=h_{10}a\ge-2\eta a$,
so that $X_1+\omega X_3\ge(\omega(2-2\eta)-2\eta)a\ge0$ by (N3): thus $Y(n+1)=X(n)\in\mathcal O$,
which is excluded. If date $n$ had support $\{1\}$, $Y(n)$ would be a positive anchor
(Lemma~\ref{ex:exitO}(i)). The supports that contain $2$ but not $3$ do not occur.
\end{proof}

\subsection{A linear form with weights that depend on the table; no late date has full support}\label{ex:sec:weights}

From now on a date is \emph{late} if $n\ge n_1$, with $n_1$ from Proposition~\ref{ex:active3}. By
that proposition and Proposition~\ref{ex:wall2}, the support of a late date is one of
\[
 \{3\},\ \{0,3\},\ \{1,3\},\ \{0,1,3\},\ \{2,3\},\ \{0,2,3\},\ \{1,2,3\},\ \{0,1,2,3\}.
\]
Let $w$ be the weights of Definition~\ref{ex:const} and
\[
 L(V)=w_0V_0+w_1V_1+w_2V_2+w_3V_3 .
\]
By Lemma~\ref{ex:tuned}, $|w_i-w_i^{\circ}|\le150\eta$ with $w^{\circ}=(3,21,10,25)$, so the weights
are positive. The weights of the base table cannot be kept for nearby tables: the polynomial
$\sum_iw_i^{\circ}H_i$ would then contain the monomials $a$, $b$, $d$ with coefficients of size
$\eta$ and of either sign, and these are not dominated by the remaining terms when $c$ is small.
With the weights $w$ these three coefficients vanish identically, by (T4).

\begin{lemma}[Bounds on the odds at supports that contain players $2$ and $3$]\label{ex:odds}
At every date with the stated support:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\{2,3\}$: $c<\tfrac1{40}$;
\item $\{0,2,3\}$: $a<0.45$, $c<0.16$, $d<0.668$ and $d\ge0.83\,a$;
\item $\{1,2,3\}$: $b<2+3\eta$, $c\le\tfrac{13}{90}+\varepsilon$ and $b\le1.51\,d$;
\item $\{0,1,2,3\}$: $a<\tfrac45$, $b\le2$, $c<\tfrac35$, $d\le\tfrac73+\varepsilon$ and
$d\ge0.83\,a+0.66\,b$.
\end{enumerate}
\end{lemma}
\begin{proof}
At these supports players $2$ and $3$ are active, so $X_2=H_2>0$ and $X_3=H_3>-\tfrac16$
(Propositions~\ref{ex:wall2} and~\ref{ex:wall3}); an active player $0$ or $1$ has
$X_i=H_i\ge-4-\eta$. We use Lemma~\ref{ex:pert} in the form $H_i=H_i^{\circ}\pm\varepsilon
\min\{1,\sigma_{-i}\}$.

(a) $H_3=h_{32}c$ with $h_{32}\le-7+2\eta$, so $c<\tfrac16/(7-2\eta)<\tfrac1{40}$.

(b) Here $H_0^{\circ}=-c-6d-3cd$, $H_2^{\circ}=-5a+6d-6ad$, $H_3^{\circ}=2a-7c-2ac$. From
$H_0\ge-4-\eta$: $6d\le4+2\varepsilon$, so $d<0.668$. From $H_2>0$:
$5a+6ad<6d+\varepsilon(a+d)$; hence $(5-\varepsilon)a<(6+\varepsilon)d$, which gives $d\ge0.83\,a$,
and $a(5+6d-\varepsilon)<(6+\varepsilon)d$, which gives $a<6.01\cdot0.668/9.007<0.45$ because the
quotient $6.01\,d/(5+6d-\varepsilon)$ increases with $d$. From $H_3>-\tfrac16$:
$7c<2a+\tfrac16+\varepsilon$, so $c<0.16$.

(c) Here $H_2=h_{21}b+h_{23}d+\gamma bd$ with $h_{21}=-4\pm2\eta$, $h_{23}=6\pm2\eta$,
$\gamma=-3\pm2\eta$, and $H_3^{\circ}=b-7c-4bc$. From $H_2>0$:
$d\,[6+2\eta-(3-2\eta)b]>(4-2\eta)b>0$, so $b<(6+2\eta)/(3-2\eta)<2+3\eta$, and
$(6+2\eta)d>(4-2\eta)b$ gives $b\le1.51\,d$. From $H_3>-\tfrac16$:
$c<(b+\tfrac16+\varepsilon)/(7+4b)$, which increases with $b$ and is at most
$\tfrac{13}{90}+\varepsilon$ for $b\le2+3\eta$.

(d) All four players are active. Suppose $a\ge\tfrac45$. As in \eqref{ex:eq:dcap},
$H_1^{\circ}\ge-4-2\varepsilon$ gives
$d\le\max\{(2a+1)/(6a-2),(4+2\varepsilon)/(a+2)\}<1.43$, both quotients being decreasing in $a$.
Then the bracket $(2a-3)d-7a-4$ that multiplies $b$ in $H_2^{\circ}$ is negative, and
$H_2^{\circ}\le6(1-a)d-5a\le6\cdot\tfrac15\cdot1.43-4<-2$, against $H_2^{\circ}\ge-\varepsilon$. So
$a<\tfrac45$. Now $3-2a>0$ and $H_2>0$ reads, with the error of Lemma~\ref{ex:pert},
\begin{equation}\label{ex:eq:h2full}
 b\,\bigl[(3-2a)d+7a+4\bigr]+5a\le6(1-a)d+\varepsilon\min\{1,a+b+d\}.
\end{equation}
Since $6(1-a)\le2(3-2a)$, \eqref{ex:eq:h2full} gives $(b-2)(3-2a)d+4b\le\varepsilon$, so $b\le2$.
Dropping $b(3-2a)d\ge0$ and $7ab\ge0$ in \eqref{ex:eq:h2full} gives
$(5-\varepsilon)a+(4-\varepsilon)b\le(6+\varepsilon)d$, so $d\ge0.83\,a+0.66\,b$. From
$H_0^{\circ}=5b-c-6d-3cd-5bcd\ge-4-2\varepsilon$: $6d\le5b+4+2\varepsilon\le14+2\varepsilon$.
Finally, with $R=2a+b+5ab$ and $S_3=7+2a+4b+2ab$ as in the proof of
Proposition~\ref{ex:wall3}, $H_3^{\circ}=R-S_3c>-\tfrac16-\varepsilon$ gives
\begin{equation}\label{ex:eq:cstar}
 c<c_*+\tfrac17\varepsilon,\qquad c_*=\frac{R+\tfrac16}{S_3},
\end{equation}
and $\tfrac35S_3-R-\tfrac16=\tfrac{121}{30}-\tfrac45a+\tfrac75b-\tfrac{19}5ab\ge
\tfrac{121}{30}-\tfrac{16}{25}-1.64\,b\ge0.11$ for $a<\tfrac45$, $b\le2$; as $S_3<20$, this gives
$c_*\le\tfrac35-\tfrac{0.11}{20}$ and $c<\tfrac35$.
\end{proof}

\begin{lemma}[Positive values at the supports $\{0,3\}$, $\{1,3\}$, $\{0,1,3\}$]\label{ex:Lrec}
At every date with support $\{0,3\}$, $\{1,3\}$ or $\{0,1,3\}$,
\[
 L(Y)\ \ge\ \tfrac17\,(p_0+p_1+p_3)>0 .
\]
\end{lemma}
\begin{proof}
Write $P=p_0+p_1+p_3$ and $\Sigma_2=\sum_{S\ne\emptyset}r_2(S)\pi(S)$. By (R3), $Y_i\ge Q_i$ for
every $i$; by (R1) and $X_2>0$, $Y_2\ge\Sigma_2$. The weights being positive,
\[
 L(Y)\ge f:=w_0Q_0+w_1Q_1+w_2\Sigma_2+w_3Q_3\qquad\text{and}\qquad
 L(Y)\ge g:=w_0Q_0+w_1Q_1+w_2Q_2+w_3Q_3 .
\]
Let $f^{\circ}$ and $g^{\circ}$ be the same expressions for the base table and the weights
$w^{\circ}$, at the same probabilities. Each of $Q_i$, $\Sigma_2$ is a sum of payoffs weighted
with the probabilities of nonempty quitting sets, whose total is at most $P$; so each has absolute
value at most $(4+\eta)P$ and differs from its base value by at most $\eta P$. Hence
\begin{equation}\label{ex:eq:fg}
 |f-f^{\circ}|\le\bigl(59\,\eta+3\cdot150\,\eta\,(4+\eta)\bigr)P\le2000\,\eta P,\qquad
 |g-g^{\circ}|\le2000\,\eta P .
\end{equation}
\emph{The form $f^{\circ}$.} Expanding,
\[
 f^{\circ}=34p_0+89p_1-20p_0p_1+p_3\,\phi,\qquad \phi=-75p_0+52p_1-120p_0p_1 .
\]
We claim $f^{\circ}\ge3(p_0+p_1)$. At the support $\{1,3\}$, $p_0=0$ and $f^{\circ}\ge89p_1$. At the
other two supports players $0$ and $3$ are active. From $X_3=H_3\le3+\eta$, where $H_3$ has the
base form $2a+b+5ab$, we get $a<1.51$, $b<3.01$, that is, $p_0<0.61$ and $p_1<0.76$. From
$X_0=H_0\ge-4-\eta$ with $H_0=h_{01}b+h_{03}d+\gamma bd$, $h_{01}=5\pm2\eta$,
$h_{03}=-6\pm2\eta$, $|\gamma|\le2\eta$, we get $d\le\tfrac16(4+5b)+400\eta$, and since
$d\mapsto d/(1+d)$ is increasing with slope at most one,
\[
 p_3\le\bar u+400\eta,\qquad \bar u=\frac{4+5b}{10+5b}=\frac{4+p_1}{10-5p_1}.
\]
If $\phi\ge0$, then $f^{\circ}\ge34p_0+89p_1-20p_0p_1\ge34p_0+76p_1$. If $\phi<0$, then
$f^{\circ}$ is at least its value at $p_3=\bar u+400\eta$; here $|\phi|\le195p_0$, and
\[
 (10-5p_1)\,f^{\circ}\big|_{p_3=\bar u}=40p_0+p_1\bigl(1098-925p_0-393p_1-20p_0p_1\bigr)
 \ge40p_0+220p_1 ,
\]
because the bracket is at least $1098-925\cdot0.61-393\cdot0.76-20\cdot0.61\cdot0.76>220$. So
$f^{\circ}\ge4p_0+22p_1-195\cdot400\,\eta\,p_0\ge3(p_0+p_1)$.

\emph{The form $g^{\circ}$.} At $p_0=p_1=0$ the four payoffs from quitting are
$(-4p_3,\,2p_3,\,3p_3,\,0)$ for the base table, so $g^{\circ}=60p_3$ there. Changing $(p_0,p_1)$
from $(0,0)$ to their actual values changes each $Q_i^{\circ}$ by at most $8(p_0+p_1)$: the two
distributions of the quitting set of the other players can be coupled so that they differ only
when player $0$ or $1$ quits, and two payoffs of the base table differ by at most $8$. The weights
$w^{\circ}$ sum to $59$. Hence $g^{\circ}\ge60p_3-472(p_0+p_1)$.

\emph{Conclusion.} By \eqref{ex:eq:fg},
\[
 L(Y)\ge\tfrac{399}{400}f+\tfrac1{400}g\ge\Bigl(\tfrac{1197}{400}-\tfrac{472}{400}\Bigr)(p_0+p_1)
 +\tfrac{60}{400}p_3-2000\,\eta P\ge\tfrac17P .
\]
\end{proof}

\begin{lemma}[Full support]\label{ex:Lfull}
At every date with support $\{0,1,2,3\}$,
\[
 L(X)\le-79\,c-66\,a^2-8\,b^2<0 .
\]
\end{lemma}
\begin{proof}
All players are active, so $L(X)=\sum_iw_iH_i$, a polynomial in the odds whose coefficients of $a$,
$b$ and $d$ are zero by (T4). For the base table and the weights $w^{\circ}$ the polynomial is
\[
 \Lambda^{\circ}=-157c+55ab-81ad-(30-20a)bd+33cd-126acd-15bcd-8ac-100bc-50abc .
\]
Each coefficient of $\sum_iw_iH_i$ differs from that of $\Lambda^{\circ}$ by at most
$3\cdot150\eta\cdot(8+2\eta)+59\cdot2\eta\le2^{16}\eta$, and the coefficients of $a$, $b$, $d$ are
equal (to zero). On the set described by Lemma~\ref{ex:odds}(d) the sum of the monomials other
than $a$, $b$, $d$ is at most $c(1+a)(1+b)(1+d)+ab+ad+(1+a)bd\le19c+ab+ad+2bd$, so that
$L(X)\le\Lambda^{\circ}+\varepsilon(c+ab+ad+bd)$. In $\Lambda^{\circ}$ the terms with $c$ are at most
$-157c+33cd\le-(157-77-33\varepsilon)c$ since $d\le\tfrac73+\varepsilon$, and
$(30-20a)\ge14$. Hence
\[
 L(X)\le-79.9\,c+55.1\,ab-80\,ad-13\,bd .
\]
With $d\ge0.83a+0.66b$: $-80ad\le-66.4a^2-52.8ab$ and $-13bd\le-10.7ab-8.5b^2$. The
coefficient of $ab$ becomes $55.1-52.8-10.7<0$, which proves the claim; $c>0$ at this support.
\end{proof}

\begin{lemma}\label{ex:Pneg}
At every date with support $\{3\}$, $\{2,3\}$, $\{0,2,3\}$, $\{1,2,3\}$ or $\{0,1,2,3\}$,
\[
 L(X)<D\,L(Y).
\]
\end{lemma}
\begin{proof}
By (R1), $L(X)-D\,L(Y)=-\sum_{S\ne\emptyset}L(r(S))\,z_S=:\mathcal P$. Each coefficient
$L(r(S))$ differs from $L^{\circ}(r^{\circ}(S))=w^{\circ}\cdot r^{\circ}(S)$ by at most
$59\eta+3\cdot150\eta(4+\eta)\le2^{16}\eta$, so $\mathcal P\le\mathcal P^{\circ}+\varepsilon
\sigma$ by Lemma~\ref{ex:pert}, where $\mathcal P^{\circ}$ is the polynomial of the base table
with $w^{\circ}$. We bound $\mathcal P^{\circ}$ with Lemma~\ref{ex:odds}.

$\{3\}$: $\mathcal P^{\circ}=-60d$.

$\{2,3\}$: $\mathcal P^{\circ}=-21c-60d+49cd\le-21c-58d$, since $c<\tfrac1{40}$.

$\{0,2,3\}$: $\mathcal P^{\circ}=16a-21c+18ac+d(-60+20a+49c+72ac)\le16a-12.9c-37d
\le-0.6a-12.9c-17d$, by $a<0.45$, $c<0.16$ and $20d\ge16.6a$.

$\{1,2,3\}$: $\mathcal P^{\circ}=-49b-21c+46bc+d(-60-141b+49c+18bc)\le-42b-21c-47d$, by
$c<0.15$ and $b<2.01$.

$\{0,1,2,3\}$: $\mathcal P^{\circ}=P_0+dP_1$ with
\begin{align*}
 P_0&=16a-49b-21c+22ab+18ac+46bc-89abc,\\
 P_1&=-60+20a+49c+72ac+b\,(-141+40a+18c+110ac).
\end{align*}
By $a<\tfrac45$ and $c<\tfrac35$: $-49+22a+46c<0$ and $-21+18a\le-6.6$, so
$P_0\le16a-6.6c$. The polynomial $P_1$ is increasing in $c$, with a coefficient of $c$ of at most
$49+72a+18b+110ab<320$. By \eqref{ex:eq:cstar}, $P_1\le P_1|_{c=c_*}+46\varepsilon$, and
\begin{multline*}
 6S_3\,\bigl(P_1|_{c=c_*}+20\bigr)=(-1631+1020a+1104a^2)+b\,(-6570+2216a+4200a^2)\\
 +b^2\,(-3276+468a+3780a^2).
\end{multline*}
The three brackets increase with $a$, and at $a=\tfrac45$ their values are $-\tfrac{2711}{25}$,
$-\tfrac{10546}5$ and $-\tfrac{2412}5$. So the right side is at most $-108$ for $a\le\tfrac45$,
and with $6S_3<120$ we get $P_1\le-20.9+46\varepsilon\le-20.8$. Therefore, by
$20d\ge16.6a+13.2b$,
\[
 \mathcal P^{\circ}\le16a-6.6c-20.8d\le-0.6a-13.2b-6.6c-0.8d .
\]
In each case $\mathcal P^{\circ}\le-\tfrac12\sigma$, so $\mathcal P\le-(\tfrac12-\varepsilon)\sigma<0$.
\end{proof}

\begin{proposition}\label{ex:Lpos}
$L(Y(n))\ge0$ for every $n\ge n_1$, and no date $n\ge n_1$ has support $\{0,1,2,3\}$.
\end{proposition}
\begin{proof}
Suppose $L(Y(n_0))<0$ with $n_0\ge n_1$. If $n\ge n_0$ and $L(Y(n))<0$, the support of date $n$ is
not $\{0,3\}$, $\{1,3\}$ or $\{0,1,3\}$ by Lemma~\ref{ex:Lrec}; so it is one of the five supports
of Lemma~\ref{ex:Pneg}, and $-L(Y(n+1))=-L(X(n))>D(n)\,(-L(Y(n)))$. By induction
$-L(Y(n))\ge-L(Y(n_0))\prod_{n_0\le k<n}D(k)$, which is unbounded by \eqref{ex:eq:div}, while $L$
is bounded on the values. This proves the first statement. If a date $n\ge n_1$ had support
$\{0,1,2,3\}$, then $L(Y(n+1))=L(X(n))<0$ by Lemma~\ref{ex:Lfull}.
\end{proof}

\subsection{\texorpdfstring{The support $\{0,1,3\}$ occurs at arbitrarily late dates}{The support \{0,1,3\} occurs at arbitrarily late dates}}\label{ex:sec:late}

By Proposition~\ref{ex:Lpos}, a late date has one of the seven supports
$\{3\}$, $\{0,3\}$, $\{1,3\}$, $\{0,1,3\}$, $\{2,3\}$, $\{0,2,3\}$, $\{1,2,3\}$. At these dates we
shall use, without further mention: $a<1.51$ and $b<3.01$ if player $2$ is inactive (from
$X_3=H_3\le3+\eta$), the bounds of Lemma~\ref{ex:odds} if player $2$ is active, and $X_2>0$,
$X_3>-\tfrac16$.

\begin{lemma}\label{ex:sump3}
$\sum_np_3(n)=\infty$.
\end{lemma}
\begin{proof}
Suppose the sum is finite. Since the odds are below $255$, $d\le256\,p_3$ and $\sum_nd(n)<\infty$.
All dates below are late.

\emph{Step 1: $\sum_np_2(n)<\infty$.} Let $\xi_n=\max\{0,-Y_3(n)\}$. Consider a date at which
player $2$ is active. From $H_2>0$ and $H_2^{\circ}=-5a-4b+6d-7ab-6ad-3bd+2abd$, where
$2abd=0\le3.3\,d$ because a late date does not have the support $\{0,1,2,3\}$
(Proposition~\ref{ex:Lpos}), we get $(5-\varepsilon)a+(4-\varepsilon)b\le(9.3+\varepsilon)d$, so
$a+b\le2.4\,d$. Then $2a+b+5ab\le2a+5b\le12\,d$ and
\[
 X_3=H_3\le12\,d-7c+\varepsilon(a+b+c)\le12.1\,d-6.9\,c .
\]
In $Y_3=Q_3=\sum_{S}r_3(S\cup\{3\})\pi_{-3}(S)$ the set $S=\{2\}$ has the payoff
$r_3(\{2,3\})=-4\pm\eta$ and probability between $p_2(1-p_0-p_1)$ and $p_2$, and the other sets
contain player $0$ or $1$, have total probability at most $p_0+p_1\le2.4\,d$ and payoffs in
$[-4-\eta,3+\eta]$. Hence
\[
 -4.01\,c-9.7\,d\ \le\ Y_3\ \le\ -3.99\,p_2+17\,d .
\]
The first inequality gives $c\ge(\xi_n-9.7d)/4.01$, so
$\xi_{n+1}\ge-X_3\ge1.7\,\xi_n-30\,d$; the second gives $3.99\,p_2\le\xi_n+17\,d$. At a date
at which player $2$ is inactive, $Y_3=Q_3\ge0$, because the payoffs $r_3(\{0,3\})$,
$r_3(\{1,3\})$, $r_3(\{0,1,3\})$ are positive; so $\xi_n=0$. Thus
$\xi_{n+1}\ge1.7\,\xi_n-30\,d(n)$ at every late date, and summation gives
$0.7\sum_{n_1\le n\le N}\xi_n\le\xi_{N+1}+30\sum_nd(n)$. So $\sum_n\xi_n<\infty$ and
$\sum_np_2(n)<\infty$.

\emph{Step 2: $\sum_np_0(n)<\infty$.} By (R4), $X_1\ge H_1$, and
$H_1^{\circ}=c-2d+2ac-ad+2cd-6acd\ge-(2+a+6ac)d\ge-6.4\,d$, so
$X_1\ge-6.5\,d-\varepsilon(a+c)$. Let $\Sigma_1=\sum_{S\ne\emptyset}r_1(S)\pi(S)$. If neither
player $2$ nor player $3$ quits, the payoff of player $1$ is $r_1(\{0\})$ or $r_1(\{0,1\})$, at
most $-1+\eta$, when player $0$ quits, and $0$ when player $1$ quits alone. Hence
$\Sigma_1\le-(1-\eta)p_0+(5+\eta)(p_2+p_3)$. By (R1), $X_1-Y_1=hX_1-\Sigma_1$, so
\[
 Y_1(n+1)-Y_1(n)\ \ge\ (1-\eta)p_0-\varepsilon(a+c)-6.5\,d-5.1\,(p_2+p_3)
 \ \ge\ 0.99\,p_0-6\,p_2-1700\,p_3 ,
\]
where we used $a\le2.51\,p_0$ and $c\le1.6\,p_2$. Summation over $n$, with $Y_1$ bounded, gives
$\sum_np_0(n)<\infty$.

\emph{Step 3.} Let $\delta_n=\sum_{m\ge n}(p_0+p_2+p_3)(m)$, so $\delta_n\to0$. Given that date
$n$ is reached, the game ends with probability one (Lemma~\ref{ex:absorb}), and the probability
that one of the players $0,2,3$ belongs to the quitting set is at most $\delta_n$; otherwise player
$1$ quits alone. Hence $Y_0(n)\le r_0(\{1\})+8\,\delta_n\le-2+\eta+8\,\delta_n$. On the other hand, by
(R3), $Y_0(n)\ge Q_0(n)\ge-(4+\eta)(p_2+p_3)(n)\ge-5\,\delta_n$, because the only quitting set of
the other players without $2$ and $3$ is $\{1\}$, and $r_0(\{0,1\})>0$. For large $n$ these two
bounds contradict each other.
\end{proof}

Let $\theta$ be the number of Definition~\ref{ex:const} and
\[
 \Psi(V)=V_1+\theta V_3 .
\]
For a date, the \emph{score} is $\mathcal S=\sum_{S\ne\emptyset}\Psi(r(S))\,z_S$; by (R1),
\begin{equation}\label{ex:eq:psiscore}
 D\,\Psi(Y)=\Psi(X)+\mathcal S .
\end{equation}
By the definition of $\theta$ (Lemma~\ref{ex:tuned}),
\begin{equation}\label{ex:eq:theta}
 r_1(\{0,1\})+\theta\,r_3(\{0,3\})\ge0,\qquad \Psi(r(\{2\}))=r_1(\{2\})+\theta\,r_3(\{2\})\ge0 .
\end{equation}
Both hold with equality for the base table, where $\theta=1$; this is why $\theta$ has to depend on
the table.

\begin{lemma}[Dates with player $0$ or without player $1$]\label{ex:psiin}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item At a date with support $\{0,3\}$: $\Psi(Y)\ge(2-5p_0-10\eta)\,p_3$.
\item At a date with support $\{0,1,3\}$: $\Psi(Y)\ge(2-5p_0-10\eta)\,p_3+1.9\,p_1$.
\item At a date with support $\{3\}$: $\Psi(X)\le\Psi(Y)$.
\item At a date with support $\{2,3\}$ or $\{0,2,3\}$: $\mathcal S\ge d>0$.
\item At a date with $\mathcal S\ge0$: if $\Psi(X)>0$ then $\Psi(Y)>0$, and if $\Psi(Y)\le0$ then
$\Psi(X)\le\Psi(Y)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i), (ii). By (R3), $Y_1\ge Q_1$ and $Y_3=Q_3$, with
\begin{align*}
 Q_1&=r_1(\{0,1\})p_0(1-p_3)+r_1(\{1,3\})(1-p_0)p_3+r_1(\{0,1,3\})p_0p_3,\\
 Q_3&=r_3(\{0,3\})p_0(1-p_1)+r_3(\{1,3\})(1-p_0)p_1+r_3(\{0,1,3\})p_0p_1 .
\end{align*}
In $Q_1+\theta Q_3$ we write $p_0(1-p_1)=p_0(1-p_3)+p_0p_3-p_0p_1$ and use the first inequality of
\eqref{ex:eq:theta} for the terms with $p_0(1-p_3)$. This gives
\begin{multline*}
 \Psi(Y)\ge p_3\bigl[r_1(\{1,3\})(1-p_0)+(r_1(\{0,1,3\})+\theta r_3(\{0,3\}))p_0\bigr]\\
 +\theta p_1\bigl[r_3(\{1,3\})(1-p_0)+(r_3(\{0,1,3\})-r_3(\{0,3\}))p_0\bigr].
\end{multline*}
For the base table and $\theta=1$ the brackets are $2-5p_0$ and $2$; the first changes by at most
$10\eta$ and $\theta$ times the second is at least $1.9$.

(iii) Here $Y_3=X_3=0$, and by (R1) $X_1-Y_1=p_3(X_1-r_1(\{3\}))\le0$
(Lemma~\ref{ex:absorb}(ii)).

(iv) At $\{2,3\}$, $\mathcal S=\Psi(r(\{2\}))c+\Psi(r(\{3\}))d+\Psi(r(\{2,3\}))cd
\ge(4-\eta)d-(3+20\eta)cd\ge3.9\,d$ by \eqref{ex:eq:theta} and $c<\tfrac1{40}$. At $\{0,2,3\}$,
the base scores of $\{0\},\{2\},\{0,2\},\{3\},\{0,3\},\{2,3\},\{0,2,3\}$ are
$-2,0,0,4,-2,-3,-1$, so by \eqref{ex:eq:theta} and Lemma~\ref{ex:pert} (all monomials other than
$c$ contain $a$ or $d$)
\[
 \mathcal S\ge-2a+4d-2ad-3cd-acd-\varepsilon(a+d).
\]
From $H_2>0$, as in the proof of Lemma~\ref{ex:odds}(b), $5a\le6(1-a)d+\varepsilon(a+d)$. Hence
$-2a\ge-2.4(1-a)d-\varepsilon(a+d)$ and
\[
 \mathcal S\ge d\,\bigl[1.6+0.4a-(3+a)c\bigr]-2\varepsilon(a+d)\ge1.04\,d-5\varepsilon d\ge d,
\]
by $a<0.45$, $c<0.16$ and $a\le1.21\,d$.

(v) By \eqref{ex:eq:psiscore}, $D\Psi(Y)\ge\Psi(X)$ and $D\ge1$.
\end{proof}

\begin{lemma}[Dates with player $1$ and without player $0$]\label{ex:psiout}
Consider a date with support $\{1,3\}$ or $\{1,2,3\}$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\Psi(X)\le\Psi(Y)-p_3$.
\item If $Y_0<0$, then $\Psi(X)\le-\tfrac1{40}d$; moreover $b<1.34$ at $\{1,3\}$ and $b<1.64$ at
$\{1,2,3\}$.
\item If the support is $\{1,2,3\}$ and $Y_3<0$, then $\Psi(X)\le-d$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(i) at $\{1,3\}$.} Players $1$ and $3$ are active: $X_1=h_{13}d$, $X_3=h_{31}b$,
$Y_1=r_1(\{1,3\})p_3$, $Y_3=r_3(\{1,3\})p_1$, and for the base table and $\theta=1$,
$\Psi(X)-\Psi(Y)=b-2p_1-2d-2p_3$. Hence
\[
 \Psi(X)-\Psi(Y)\le b-2p_1-2d-2p_3+20\eta(b+d).
\]
If $b\le\tfrac34$, then $p_1\ge\tfrac47b$ and $b-2p_1\le-\tfrac17b$; the claim follows. If
$b>\tfrac34$, we use that player $0$ is inactive: by (R4) and Lemma~\ref{ex:absorb}(ii),
$3+\eta\ge X_0\ge H_0=h_{01}b+h_{03}d+\gamma bd$ with $|\gamma|\le2\eta$, so
\[
 6.01\,d\ge5b-3 ,\qquad\text{in particular } d>0.12 .
\]
If $\tfrac34<b<1$, then $b-2p_1=b(b-1)/(1+b)<0$ and
$\Psi(X)-\Psi(Y)\le-2d-2p_3+20\eta(1+d)\le-2p_3$. If $b\ge1$, then $p_1\ge\tfrac12$ and
$b-2p_1\le b-1\le\tfrac15(6.01\,d-2)$, so
$\Psi(X)-\Psi(Y)\le-0.79\,d-0.4-2p_3+20\eta(b+d)\le-2p_3$.

\emph{(i) at $\{1,2,3\}$.} Players $1,2,3$ are active, so $\Psi(X)=H_1+\theta H_3$ and
$\Psi(Y)=Q_1+\theta Q_3$. First let $b=d=0$ in these expressions: then $H_1=h_{12}c$,
$H_3=h_{32}c$, $Q_1=r_1(\{1,2\})p_2$, $Q_3=r_3(\{2,3\})p_2$ and, since
$h_{12}+\theta h_{32}=\bigl(r_1(\{1,2\})+\theta r_3(\{2,3\})\bigr)-\Psi(r(\{2\}))$,
\[
 E_0(c):=\bigl[\Psi(X)-\Psi(Y)\bigr]_{b=d=0}
 =-\Psi(r(\{2\}))\,c+\bigl(r_1(\{1,2\})+\theta r_3(\{2,3\})\bigr)\frac{c^2}{1+c}\ \le\ 0,
\]
by \eqref{ex:eq:theta} and $r_1(\{1,2\})+\theta r_3(\{2,3\})\le-5$. This holds for every table in $\mathcal N_\eta$,
and it is the reason for the second term in the definition of $\theta$: for the base table
$E_0(c)=-6c^2/(1+c)$ has no term of first order, and $c$ need not be small compared with
$b+d$. The remainder $\Psi(X)-\Psi(Y)-E_0(c)$ consists of the monomials of $H_1+\theta H_3$ that
contain $b$ or $d$, and of $-(Q_1-Q_1|_{p_3=0})-\theta(Q_3-Q_3|_{p_1=0})$, where
\begin{align*}
 Q_1-Q_1|_{p_3=0}&=p_3\bigl[r_1(\{1,3\})(1-p_2)+(r_1(\{1,2,3\})-r_1(\{1,2\}))p_2\bigr],\\
 Q_3-Q_3|_{p_1=0}&=p_1\bigl[r_3(\{1,3\})(1-p_2)+(r_3(\{1,2,3\})-r_3(\{2,3\}))p_2\bigr].
\end{align*}
Each of its coefficients differs from the base coefficient by at most $30\eta$, so the remainder
is at most its base value $R^{\circ}$ plus $\varepsilon(b+d)$, and
\[
 R^{\circ}=b-2p_1-2d-2p_3-4bc+2cd+2p_1p_2-3p_2p_3\le b-2p_1-2d-2p_3+2cd ,
\]
because $p_1p_2\le bc$. By Lemma~\ref{ex:odds}(c), $b-2p_1=b(b-1)/(1+b)\le0.34\,b\le0.52\,d$ and
$2cd\le0.3\,d$. Therefore $\Psi(X)-\Psi(Y)\le-1.18\,d-2p_3+\varepsilon(b+d)\le-2p_3$.

\emph{(ii) at $\{1,3\}$.} By (R3), $Q_0\le Y_0<0$, so $A_0=r_0(\{0,1\})b+r_0(\{0,3\})d
+r_0(\{0,1,3\})bd<0$, that is, $(3-\eta)\,b\,(1+d)<(4+\eta)d$. Hence $b<1.34$ and $b\le1.35\,d$,
and $\Psi(X)=h_{13}d+\theta h_{31}b\le-(2-2\eta)d+(1+10\eta)\cdot1.35\,d\le-\tfrac12d$.

\emph{(ii) at $\{1,2,3\}$.} Again $A_0<0$, and
$A_0^{\circ}=3b+2c+2bc+3bd-d\,(4+3c+2bc)$. By Lemma~\ref{ex:pert},
$A_0^{\circ}<\varepsilon(b+c+d)$, so
\begin{equation}\label{ex:eq:a0neg}
 (3-\varepsilon)\,b\,(1+d)+(2-\varepsilon)c<d\,(4+3c+2bc+\varepsilon).
\end{equation}
Dividing by $1+d$ and using $c\le\tfrac{13}{90}+\varepsilon$ we get
$b\,(3-2c-\varepsilon)<4+3c+\varepsilon$, so $b<1.64$. Using $b<2+3\eta$ on the right side of
\eqref{ex:eq:a0neg} we get $b\le\bigl(\tfrac13(4+7c)+2\varepsilon\bigr)d$ and $c\le2.6\,d$.
Now $\Psi(X)=H_1+\theta H_3$ and $H_1^{\circ}+H_3^{\circ}=b-6c-2d-4bc+2cd$, so
\[
 \Psi(X)\le b-2d+2cd+\varepsilon(b+c+d)\le d\,\Bigl[\frac{4+7c}3-2+2c\Bigr]+8\varepsilon d
 =d\,\frac{13c-2}3+8\varepsilon d\le-\frac d{40},
\]
since $13c-2\le-\tfrac{11}{90}+13\varepsilon$.

\emph{(iii)} Here $Y_3=Q_3<0$, so $A_3=r_3(\{1,3\})b+r_3(\{2,3\})c+r_3(\{1,2,3\})bc<0$, that is,
$c\,(4+\eta)(1+b)>(2-\eta)b$, and $c>(1-\eta)c_0$ with $c_0=b/(2(1+b))$. Since
$b-(6+4b)c_0=-b(2+b)/(1+b)\le-b$, we have $b-(6+4b)c\le-0.99\,b$, and also
$b-(6+4b)c\le b-6c$; hence $b-(6+4b)c\le-\tfrac12(b+c)$ (use the first bound if $c\le b$ and the
second if $c>b$). Therefore
\[
 \Psi(X)\le\bigl[b-(6+4b)c\bigr]-2(1-c)d+\varepsilon(b+c+d)\le-\tfrac12(b+c)-1.7\,d
 +\varepsilon(b+c+d)\le-d .
\]
\end{proof}

\begin{proposition}\label{ex:reach}
Infinitely many dates have support $\{0,1,3\}$.
\end{proposition}
\begin{proof}
Suppose that no date $n\ge n_2$ has support $\{0,1,3\}$, where $n_2\ge n_1$. Call a date
$n\ge n_2$ \emph{outer} if its support is $\{1,3\}$ or $\{1,2,3\}$ and \emph{inner} if its support
is $\{3\}$, $\{0,3\}$, $\{2,3\}$ or $\{0,2,3\}$; an inner date is a \emph{$0$-date} if player $0$
is active. We write $m(k)=-X_0(k)=-Y_0(k+1)$.

\emph{Step 1: which supports can follow each other.} By the equations $Y_3=Q_3$ and $X_3=H_3$ of an
active player $3$: at $\{3\}$, $Y_3=X_3=0$; at $\{2,3\}$, $Y_3<0$ and $X_3<0$; at $\{0,3\}$ and
$\{1,3\}$, $Y_3>0$ and $X_3>0$. Hence a $\{3\}$-date is followed by a date with support $\{3\}$,
$\{0,2,3\}$ or $\{1,2,3\}$; a $\{2,3\}$-date by $\{2,3\}$, $\{0,2,3\}$ or $\{1,2,3\}$; and a
$\{0,3\}$-date by $\{0,3\}$, $\{0,2,3\}$, $\{1,3\}$ or $\{1,2,3\}$.

\emph{Step 2: stretches of $\{3\}$-dates and of $\{2,3\}$-dates.} Let the dates $k'\le k<k''$ all
have support $\{3\}$, or all have support $\{2,3\}$. Then
\begin{equation}\label{ex:eq:prel}
 \sum_{k'\le k<k''}p_3(k)\le0.34\;Y_2(k'').
\end{equation}
At a $\{3\}$-date, (R1) gives $X_2-Y_2=p_3(X_2-r_2(\{3\}))\ge(3-\eta)p_3$, because $X_2>0$; summing
and using $Y_2(k')>0$ gives \eqref{ex:eq:prel}. At a $\{2,3\}$-date, $Y_2=r_2(\{2,3\})p_3$ and
$X_2=h_{23}d$ with $r_2(\{2,3\})=3\pm\eta$, $h_{23}=6\pm2\eta$; so two consecutive
$\{2,3\}$-dates satisfy $p_3(k+1)\ge1.99\,d(k)\ge1.99\,p_3(k)$, and
$\sum_{k'\le k<k''}p_3(k)\le2.02\,d(k''-1)\le0.34\,X_2(k''-1)$. In particular, there is no infinite
stretch of either kind: for $\{3\}$-dates because $\sum p_3=\infty$ (Lemma~\ref{ex:sump3}) and
$Y_2$ is bounded, for $\{2,3\}$-dates because $p_3<1$. Moreover, if date $k''$ has support
$\{0,2,3\}$ or $\{1,2,3\}$, then $Y_2(k'')=Q_2\le(3+\eta)p_3(k'')$, because the payoffs
$r_2(\{0,2\})$ and $r_2(\{1,2\})$ of the outcomes in which player $3$ continues are negative; so
the sum in \eqref{ex:eq:prel} is at most $1.03\,p_3(k'')$.

\emph{Step 3: the numbers $m(k)$.} At a $0$-date, $X_0=H_0$, and all coefficients of $H_0$ are
negative ($H_0^{\circ}=-6d$ at $\{0,3\}$ and $-c-6d-3cd$ at $\{0,2,3\}$); so
$m(k)\ge5.99\,d(k)>0$. Let $k$ be an inner date with $m(k-1)>0$. If $k$ is a $0$-date, then
$m(k-1)=-Q_0(k)\le(4+\eta)p_3(k)$, because the payoff $r_0(\{0,2\})$ of the outcome in which
player $3$ continues is positive; so $m(k)\ge m(k-1)+d(k)$. If $k$ has support $\{3\}$ or
$\{2,3\}$, then by (R1) $m(k)=D\,m(k-1)+B_0$, with $B_0=r_0(\{3\})d\ge1.9\,d$, respectively
$B_0=r_0(\{2\})c+r_0(\{3\})d+r_0(\{2,3\})cd\ge1.9\,d$; again $m(k)\ge m(k-1)+d(k)$.
Consequently, if $k_1$ is a $0$-date and the dates $k_1,\dots,k_2$ are inner, then
\begin{equation}\label{ex:eq:mbudget}
 m(k_2)>0\qquad\text{and}\qquad\sum_{k_1\le k\le k_2}d(k)\le m(k_2)\le4+\eta .
\end{equation}

\emph{Step 4: infinitely many dates are outer.} Otherwise all dates from some date on are inner.
If one of them is a $0$-date, \eqref{ex:eq:mbudget} bounds $\sum d$ over all later dates,
against Lemma~\ref{ex:sump3}. If none is, then by Step 1 they all have the same support, $\{3\}$
or $\{2,3\}$, against Step 2.

\emph{Step 5: blocks.} Let $n_2\le o_0<o_1<\cdots$ be the outer dates. The $j$-th \emph{block}
($j\ge1$) consists of the inner dates $o_{j-1}<k<o_j$ and of the outer date $o_j$. We claim that
for every block
\begin{equation}\label{ex:eq:block}
 \sum_{o_{j-1}<k\le o_j}p_3(k)\le6\,p_3(o_j)\qquad\text{and}\qquad
 \Psi\bigl(X(o_j)\bigr)\le\Psi\bigl(Y(o_{j-1}+1)\bigr)-\tfrac1{40}\,p_3(o_j).
\end{equation}
Since $Y(o_{j-1}+1)=X(o_{j-1})$, summation of \eqref{ex:eq:block} over $j$ gives
$\Psi(X(o_j))\le\Psi(X(o_0))-\tfrac1{240}\sum_{o_0<k\le o_j}p_3(k)\to-\infty$ by
Lemma~\ref{ex:sump3}, while $\Psi$ is bounded on the values. This contradiction proves the
proposition; it remains to prove \eqref{ex:eq:block}. Write $o=o_j$, $k'=o_{j-1}+1$ and
$E=Y(k')$.

\emph{Case 1: the block has no inner date.} Then $k'=o$, and Lemma~\ref{ex:psiout}(i) gives both
statements.

\emph{Case 2: the block has inner dates, none of which is a $0$-date.} By Step 1 they all have
support $\{3\}$, or all have support $\{2,3\}$, and date $o$ has support $\{1,2,3\}$. By Step 2 the
sum of $p_3$ over the block is at most $2.03\,p_3(o)$. If the inner dates have support $\{3\}$,
$\Psi$ does not increase along them (Lemma~\ref{ex:psiin}(iii)), so
$\Psi(X(o))\le\Psi(Y(o))-p_3(o)\le\Psi(E)-p_3(o)$. If they have support $\{2,3\}$ and
$\Psi(E)\le0$, the same holds by Lemma~\ref{ex:psiin}(iv),(v). If they have support $\{2,3\}$ and
$\Psi(E)>0$, then $Y_3(o)=X_3(o-1)<0$ and Lemma~\ref{ex:psiout}(iii) gives
$\Psi(X(o))\le-d(o)<\Psi(E)-p_3(o)$.

\emph{Case 3: the block contains a $0$-date.} Let $k_1$ be the first one. By
\eqref{ex:eq:mbudget}, $Y_0(o)=-m(o-1)<0$, and since $Y_0(o)\ge Q_0(o)\ge-(4+\eta)p_3(o)$ (at an
outer date the outcomes in which player $3$ continues give player $0$ the positive payoffs
$r_0(\{0,1\})$, $r_0(\{0,2\})$, $r_0(\{0,1,2\})$), we get $m(o-1)\le(4+\eta)p_3(o)$. If
$k_1>k'$, the dates $k'\le k<k_1$ all have support $\{3\}$, or all have support $\{2,3\}$, and
date $k_1$ has support $\{0,2,3\}$, by Step 1; so by Step 2 their sum of $p_3$ is at most
$1.03\,p_3(k_1)\le1.03\,d(k_1)\le0.18\,m(k_1)\le0.18\,m(o-1)$. With \eqref{ex:eq:mbudget} the sum
of $p_3$ over the inner dates of the block is at most $1.18\,m(o-1)\le4.8\,p_3(o)$, which gives the first statement of
\eqref{ex:eq:block}. For the second, Lemma~\ref{ex:psiout}(ii) applies at date $o$:
\begin{equation}\label{ex:eq:recneg}
 \Psi(X(o))\le-\tfrac1{40}d(o)\le-\tfrac1{40}p_3(o).
\end{equation}
\emph{Case 3a: no inner date of the block has support $\{0,3\}$.} Then every inner date has a
nonnegative score: by Lemma~\ref{ex:psiin}(iv) at the supports $\{2,3\}$ and $\{0,2,3\}$, and at a
$\{3\}$-date because $\mathcal S=r_1(\{3\})d>0$. If $\Psi(E)>0$, \eqref{ex:eq:recneg} gives the claim. If $\Psi(E)\le0$, then
$\Psi(Y(o))\le\Psi(E)$ by Lemma~\ref{ex:psiin}(v), and Lemma~\ref{ex:psiout}(i) gives
$\Psi(X(o))\le\Psi(E)-p_3(o)$.

\emph{Case 3b: some inner date has support $\{0,3\}$.} Let $k_2$ be the first such date and let
$k_3\ge k_2$ be the last date of the stretch of consecutive $\{0,3\}$-dates that begins at $k_2$.
We show $\Psi(E)>0$; with \eqref{ex:eq:recneg} this gives the claim. By Step 1, date $k_3+1$ has
support $\{0,2,3\}$, $\{1,3\}$ or $\{1,2,3\}$, and $Y_0(k_3+1)=h_{03}d(k_3)<0$. Its value $Y_3$ is
at most $(1+\eta)p_0$ with $p_0<\tfrac{0.45}{1.45}$ in the first case, and at most $(2+\eta)p_1$ in
the other two, with $b<1.34$ respectively $b<1.64$ by Lemma~\ref{ex:psiout}(ii). In all cases
$Y_3(k_3+1)<(2+\eta)\tfrac{1.64}{2.64}<1.243$, and since $Y_3(k_3+1)=X_3(k_3)=h_{30}a(k_3)$,
\[
 a(k_3)<0.63 .
\]
For two consecutive $\{0,3\}$-dates, $h_{30}a(k)=X_3(k)=Y_3(k+1)=r_3(\{0,3\})p_0(k+1)$, so
$a(k)=\bar\alpha\,p_0(k+1)<a(k+1)$. Hence $a(k_2)\le a(k_3)<0.63$ and
$p_0(k_2)<\tfrac{0.63}{1.63}<0.387$, and Lemma~\ref{ex:psiin}(i) gives
$\Psi(Y(k_2))\ge(0.065-10\eta)p_3(k_2)>0$. The dates $k'\le k<k_2$ have the supports $\{3\}$,
$\{2,3\}$, $\{0,2,3\}$ and nonnegative scores; by Lemma~\ref{ex:psiin}(v), applied backwards
from $\Psi(X(k_2-1))=\Psi(Y(k_2))>0$, we get $\Psi(E)>0$. The constants $1.64$, $0.63$ and $0.065$ are
absolute: they depend neither on $\eta$, nor on the table in $\mathcal N_\eta$, nor on the
equilibrium or the date.
\end{proof}

\subsection{\texorpdfstring{What follows a date with support $\{0,1,3\}$}{What follows a date with support \{0,1,3\}}}\label{ex:sec:succ}

All dates in this section are late. By Propositions~\ref{ex:active3} and~\ref{ex:Lpos}, at a late
date the support is one of the seven sets listed at the beginning of
Section~\ref{ex:sec:late}, $L(Y)\ge0$, and $Y\notin\mathcal O$. The aim is
Proposition~\ref{ex:grammar}.

\begin{lemma}[A date with support $\{0,2,3\}$]\label{ex:gate02}
At a date with support $\{0,2,3\}$,
\begin{equation}\label{ex:eq:rec02}
 p_0\le\tfrac12+\eta,\qquad p_3\ge(1-4\eta)\,\frac{5p_0}{6-7p_0}\ge0.83\,p_0 .
\end{equation}
If moreover $Y_3>0$, then $p_2\le(\tfrac14+\eta)p_0$ and, with $\kappa$ from
Definition~\ref{ex:const},
\[
 Y_0-\kappa Y_1\le-\tfrac17(p_0+p_3)<0 .
\]
\end{lemma}
\begin{proof}
Write $s=p_0$, $w=p_2$, $v=p_3$. Player $2$ is active, so
$X_2=H_2=h_{20}a+h_{23}d+\gamma ad$, where $(h_{20},h_{23},\gamma)=(-5,6,-6)\pm2\eta$, and $X_2>0$
by Proposition~\ref{ex:wall2}. Multiplying $H_2>0$ by $(1-s)(1-v)$ gives
$v\,(6-7s+8\eta)>(5-2\eta)s$. As $v<1$, this implies $s<(6+8\eta)/(12-2\eta)\le\tfrac12+\eta$, and
then $6-7s>2.49$ and $v\ge(1-4\eta)v_0$ with $v_0=5s/(6-7s)\ge\tfrac56s$. This is
\eqref{ex:eq:rec02}. If $Y_3=Q_3>0$, then
$(1+\eta)s(1-w)>(4-\eta)w(1-s)+(3-\eta)sw$, that is, $w\,(4-\eta+\eta s)<(1+\eta)s$, so
$w\le(\tfrac14+\eta)s$.

For the base table,
\[
 \Gamma:=Q_0^{\circ}-3Q_1^{\circ}=3s+8w-18sw+v\,(-10+15s-10w+21sw).
\]
Let $0<s\le0.501$ and $0\le w\le0.251\,s$. The coefficient of $v$ is affine in $w$; at $w=0$ it is
$-10+15s\le-2.48$ and at $w=0.251s$ it is at most $-10+12.49s+5.28s^2\le-2.41$. So $\Gamma$
decreases in $v$ at a rate of at least $2.4$ and at most $20$. Next, $\Gamma(s,w,v_0)$ is affine in
$w$, and
\[
 \Gamma(s,0,v_0)=\frac{s\,(54s-32)}{6-7s},\qquad
 \Gamma\bigl(s,\tfrac s4,v_0\bigr)=\frac{s\,(-20+\tfrac12s+\tfrac{231}4s^2)}{6-7s} .
\]
Both numerators are at most $-4.9\,s$ and $6-7s\le6$, so $\Gamma(s,w,v_0)\le-0.81\,s$ for
$0\le w\le\tfrac s4$; the derivative in $w$ is at most $8$, so $\Gamma(s,w,v_0)\le-0.8\,s$ for
$w\le(\tfrac14+\eta)s$. With $v\ge(1-4\eta)v_0$ and $v_0\le2.01\,s$,
\[
 \Gamma(s,w,v)\le-0.79\,s-2.4\max\{0,v-v_0\}.
\]
If $v\le4s$, the right side is at most $-0.79\,s\le-0.158\,(s+v)$. If $v>4s$, then
$v_0\le0.503\,v$ and the right side is at most $-1.19\,v\le-0.158\,(s+v)$. Finally, by (R3),
$Y_0=Q_0$ and $Y_1\ge Q_1$, so with Lemmas~\ref{ex:pert} and~\ref{ex:tuned}
\[
 Y_0-\kappa Y_1\le Q_0-\kappa Q_1\le\Gamma+30\eta(s+w+v)\le-0.158\,(s+v)+38\eta(s+v)
 \le-\tfrac17(s+v).
\]
\end{proof}

\begin{lemma}[A date with support $\{1,2,3\}$]\label{ex:gate12}
At a date with support $\{1,2,3\}$ and $Y_3>0$: $p_2\le0.501\,p_1$, $Y_3\le(2+\eta)p_1$ and
\[
 Y_1\ge0.13\,p_1\ge\tfrac1{20}\,Y_3>0 .
\]
\end{lemma}
\begin{proof}
$Y_3=Q_3=r_3(\{1,3\})p_1(1-p_2)+r_3(\{2,3\})(1-p_1)p_2+r_3(\{1,2,3\})p_1p_2$, with payoffs
$2,-4,-4$ up to $\eta$. So $Y_3\le(2+\eta)p_1$, and $Y_3>0$ gives $(4-\eta)p_2<(2+\eta)p_1$.
Further $Y_1=Q_1=r_1(\{1,2\})p_2(1-p_3)+r_1(\{1,3\})(1-p_2)p_3+r_1(\{1,2,3\})p_2p_3$ with payoffs
$-2,2,3$ up to $\eta$, so $Y_1\ge-(2+\eta)p_2+(2-\eta)p_3\ge1.99\,p_3-1.01\,p_1$. By
Lemma~\ref{ex:odds}(c), $d\ge0.66\,b$ and $b<2.01$. Hence
\[
 1.99\,p_3-1.01\,p_1\ge\frac{1.3134\,b}{1+0.66\,b}-\frac{1.01\,b}{1+b}
 =\frac{b\,(0.3034+0.6468\,b)}{(1+0.66\,b)(1+b)}\ge\frac{0.3034}{2.33}\,p_1\ge0.13\,p_1 .
\]
\end{proof}

\begin{lemma}[Values after the supports $\{0,1,3\}$ and $\{1,3\}$]\label{ex:src}
The following inequalities hold.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item At a date with support $\{0,1,3\}$: $X_3\ge1.99\,a+0.99\,b>0$, $X_1\le2\eta a-1.99\,d$ and
$X_0-\kappa X_1\ge4.9\,b-7\eta a$.
\item At a date with support $\{1,3\}$: $X_3=h_{31}b>0$, $X_1=h_{13}d<0$ and
$X_0-\kappa X_1\ge4.9\,b>0$.
\end{enumerate}
\end{lemma}
\begin{proof}
At these supports $H_0=h_{01}b+h_{03}d+\gamma_0bd$ and $H_1=h_{10}a+h_{13}d+\gamma_1ad$, with
$h_{01}=5\pm2\eta$, $|\gamma_0|\le2\eta$, $|h_{10}|\le2\eta$, $h_{13}=-2\pm2\eta$,
$\gamma_1=-1\pm2\eta$, and $H_3$ has the coefficients $2,1,5$ up to $2\eta$ at $a$, $b$, $ab$. The
statements on $X_3=H_3$ and $X_1=H_1$ follow. By (R4), $X_0\ge H_0$, and by (T3) the terms with
$d$ alone cancel in $H_0-\kappa H_1$:
\[
 X_0-\kappa X_1\ge H_0-\kappa H_1=h_{01}b+\gamma_0bd-\kappa h_{10}a-\kappa\gamma_1ad
 \ge(5-2\eta-510\eta)\,b-7\eta a ,
\]
since $\kappa\gamma_1<0$, $d<255$ and $\kappa\le3.1$.
\end{proof}

\begin{lemma}\label{ex:neg13}
No late date has support $\{1,3\}$ and $Y_0<0$.
\end{lemma}
\begin{proof}
Let $m$ be such a date, with odds $b,d$. As in the proof of Lemma~\ref{ex:psiout}(ii),
$(3-\eta)\,b\,(1+d)<(4+\eta)d$, hence $4+\eta-(3-\eta)b>0$ and
\begin{equation}\label{ex:eq:dlow}
 d>\frac{(3-\eta)\,b}{4+\eta-(3-\eta)\,b}.
\end{equation}
By Lemma~\ref{ex:src}(ii), $X_3(m)>0$, $X_1(m)<0$ and $X_0(m)-\kappa X_1(m)>0$. Consider date
$m+1$. Its support is not $\{3\}$ or $\{2,3\}$, because $Y_3(m+1)>0$; not $\{1,3\}$, because there
$Y_1=r_1(\{1,3\})p_3>0$; not $\{1,2,3\}$, by Lemma~\ref{ex:gate12}; not $\{0,2,3\}$, by
Lemma~\ref{ex:gate02}. So it is $\{0,3\}$ or $\{0,1,3\}$. Let $s=p_0(m+1)>0$ and $v=p_3(m+1)$.

Since $h_{31}b=Y_3(m+1)=Q_3(m+1)\ge(1-\eta)s$ (the payoffs $r_3(\{1,3\})$, $r_3(\{0,1,3\})$ exceed
$r_3(\{0,3\})$), we have $b\ge(1-4\eta)s$. The right side of \eqref{ex:eq:dlow} increases with
$b$, and $4-3s>1$; a short computation gives
\[
 -X_1(m)=-h_{13}d\ge(2-2\eta)d>(1-21\eta)\,\frac{6s}{4-3s}\ \ge\ 1.49\,s .
\]
On the other hand, by (R3), $Y_1(m+1)\ge Q_1=-s+(2-5s)v\pm\eta(s+v)$. We show that
$Q_1>X_1(m)$ in all cases, which contradicts $Y_1(m+1)=X_1(m)$.

If $s\le0.39$, then $(2-5s)v\ge\eta v$ and $Q_1\ge-(1+\eta)s>-1.49\,s$. If $0.39<s\le0.4$, then
$Q_1\ge-s-\eta(s+1)\ge-1.01\,s$. Let $s>0.4$, so that $2-5s<0$. If date $m+1$ has support
$\{0,3\}$, then $X_0=h_{03}d(m+1)\ge-4-\eta$ gives $v\le\tfrac25+\eta$, and
\[
 Q_1-X_1(m)\ \ge\ \frac45-3s+\frac{6s}{4-3s}-140\,\eta=\frac{9s^2-\tfrac{42}5s+\tfrac{16}5}{4-3s}-140\,\eta>0,
\]
because the quadratic is at least $1.24$. If date $m+1$ has support $\{0,1,3\}$ and odds
$a',d'$ of players $0,3$, then $-4-\eta\le X_1=H_1\le a'\,(2\eta-(1-2\eta)d')-(2-2\eta)d'$ (proof of
Lemma~\ref{ex:src}); for $d'\ge1$ the first term is negative, so $d'\le2+5\eta$ in all cases,
$v\le\tfrac23+2\eta$, and
\[
 Q_1-X_1(m)\ \ge\ \frac43-\frac{13}3s+\frac{6s}{4-3s}-140\,\eta
 =\frac{39s^2-46s+16}{3\,(4-3s)}-140\,\eta>0,
\]
because the quadratic is at least $2.43$.
\end{proof}

\begin{lemma}\label{ex:succ11}
A late date with support $\{0,1,3\}$ is followed by a date with support $\{0,3\}$ or
$\{0,1,3\}$.
\end{lemma}
\begin{proof}
Let date $n$ have support $\{0,1,3\}$ and use Lemma~\ref{ex:src}(i). Since $Y_3(n+1)=X_3(n)>0$,
the support of date $n+1$ is not $\{3\}$ or $\{2,3\}$.

If it were $\{0,2,3\}$, then $1.99\,a(n)\le X_3(n)=Q_3(n+1)\le(1+\eta)p_0(n+1)$, hence
$Y_0(n+1)-\kappa Y_1(n+1)=X_0(n)-\kappa X_1(n)\ge-7\eta a(n)\ge-4\eta\,p_0(n+1)$, against
Lemma~\ref{ex:gate02}.

If it were $\{1,2,3\}$, then $Y_1(n+1)=X_1(n)\le2\eta a(n)\le1.1\,\eta X_3(n)=1.1\,\eta\,Y_3(n+1)$,
against Lemma~\ref{ex:gate12}.

If it were $\{1,3\}$, then $Y_1(n+1)=r_1(\{1,3\})p_3(n+1)>0$ and $Y_3(n+1)>0$, $Y_2(n+1)>0$. Since
$Y(n+1)\notin\mathcal O$, necessarily $Y_0(n+1)<0$, against Lemma~\ref{ex:neg13}.
\end{proof}

\paragraph{Runs of dates with support $\{0,3\}$.} A \emph{run} is a maximal sequence of
consecutive late dates with support $\{0,3\}$. For a run we number its dates $t=1,\dots,N$, write
$a_t,d_t$ for the odds of players $0$ and $3$, and put
\[
 A=a_N,\qquad B=d_N,\qquad W_t=\prod_{u>t}(1+a_u)(1+d_u)\ \ (0\le t\le N),\qquad
 S_k(q)=\sum_{j=0}^{k-1}q^j .
\]
Recall $\bar\alpha=r_3(\{0,3\})/h_{30}=\tfrac12\pm\eta$ and
$\bar\beta=r_0(\{0,3\})/h_{03}=\tfrac23\pm\eta$.

\begin{lemma}[Closed form of a run]\label{ex:run}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For $1\le t<N$: $a_t=\bar\alpha\,a_{t+1}/(1+a_{t+1})$ and
$d_t=\bar\beta\,d_{t+1}/(1+d_{t+1})$. Every run is finite.
\item $B\le\tfrac23+\eta$ and $A<1.51$; the value after the run is $E=X$ at its last date, with
$E_0=h_{03}B<0$ and $E_3=h_{30}A>0$.
\item With $k=N-t$: $a_t=A\bar\alpha^k/(1+AS_k(\bar\alpha))$,
$d_t=B\bar\beta^k/(1+BS_k(\bar\beta))$ and
$W_t=(1+AS_k(\bar\alpha))(1+BS_k(\bar\beta))$. Consequently
$\sum_t(a_t+d_t)\le3.1\,(A+B)$ and $W_0\,a_1\le12.7\,A$.
\item Let $\Sigma_a=\sum_tW_ta_t$, $\Sigma_d=\sum_tW_td_t$, $\Sigma_{ad}=\sum_tW_ta_td_t$. Then
\[
 \Sigma_a=A\sum_{k=0}^{N-1}\bar\alpha^k\bigl(1+BS_k(\bar\beta)\bigr),\qquad
 \Sigma_d=B\sum_{k=0}^{N-1}\bar\beta^k\bigl(1+AS_k(\bar\alpha)\bigr),\qquad
 \Sigma_{ad}=AB\,S_N(\bar\alpha\bar\beta),
\]
and, with $S_q=S_N(q)$,
\begin{equation}\label{ex:eq:upsilon}
 \bigl|\,r_1(\{0\})\Sigma_a+r_1(\{3\})\Sigma_d+r_1(\{0,3\})\Sigma_{ad}+\Upsilon_N\bigr|
 \le300\,\eta\,(A+B),
\end{equation}
where $\Upsilon_N=A\,S_{1/2}-4B\,S_{2/3}+AB\,\bigl(3S_{1/2}-8S_{2/3}+8S_{1/3}\bigr)$. The bound is
uniform in $N$.
\item The value of player $1$ after the run is
$E_1=W_0\,Y_1(1)-r_1(\{0\})\Sigma_a-r_1(\{3\})\Sigma_d-r_1(\{0,3\})\Sigma_{ad}$, where $Y_1(1)$
is the value of player $1$ at the first date of the run.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Players $0$ and $3$ are active at both dates: $h_{30}a_t=X_3(t)=Y_3(t+1)=r_3(\{0,3\})p_0(t+1)$
and $h_{03}d_t=X_0(t)=Y_0(t+1)=r_0(\{0,3\})p_3(t+1)$. In particular
$a_{t+1}>a_t/\bar\alpha\ge1.99\,a_t$, and since $a_t<1.51$ a run is finite.

(ii) $h_{03}B=X_0\ge-4-\eta$ and $h_{30}A=X_3\le3+\eta$.

(iii) The recurrence for $1/a_t$ is linear: $1/a_t=\bar\alpha^{-1}(1+1/a_{t+1})$, which gives
$1/a_{N-k}=\bar\alpha^{-k}(1/A+S_k(\bar\alpha))$. Then
$1+a_{N-k}=(1+AS_{k+1}(\bar\alpha))/(1+AS_k(\bar\alpha))$, and the product over the dates after $t$
telescopes to $1+AS_k(\bar\alpha)$; the same holds for $d$. Since $S_k(\bar\alpha)\le2.05$ and
$S_k(\bar\beta)\le3.04$, we get $\sum_ta_t\le2.05\,A$, $\sum_td_t\le3.04\,B$, and
$W_0\,a_1=(1+a_1)(1+d_1)\,W_1a_1\le2.51\cdot1.67\cdot A\,(1+3.04\,B)\le12.7\,A$.

(iv) The three formulas follow from (iii). For the comparison with the base ratios we use
$|q^j-q_{\circ}^j|\le j\,x^{j-1}|q-q_{\circ}|$ for $0\le q,q_{\circ}\le x$ and
$\sum_jjx^{j-1}=(1-x)^{-2}$, with $x=0.51$, $0.67$, $0.34$ for the three ratios
$\bar\alpha$, $\bar\beta$, $\bar\alpha\bar\beta$ and $|\bar\alpha\bar\beta-\tfrac13|\le1.2\,\eta$:
\[
 \sum_k|\bar\alpha^k-2^{-k}|\le4.2\,\eta,\quad |S_k(\bar\alpha)-S_k(\tfrac12)|\le4.2\,\eta,\quad
 \sum_k|\bar\beta^k-(\tfrac23)^k|\le9.2\,\eta,\quad |S_k(\bar\beta)-S_k(\tfrac23)|\le9.2\,\eta,
\]
and $|S_N(\bar\alpha\bar\beta)-S_N(\tfrac13)|\le2.8\,\eta$, for all $k$ and $N$. Let
$\Sigma_a^{\circ}$, $\Sigma_d^{\circ}$, $\Sigma_{ad}^{\circ}$ be the three sums with the ratios
$\tfrac12$, $\tfrac23$ and the same $A$, $B$. Then, by (ii),
\begin{align*}
 |\Sigma_a-\Sigma_a^{\circ}|&\le A\,\bigl[4.2\,\eta\,(1+3.04\,B)+2\cdot9.2\,\eta\,B\bigr]\le26\,\eta A,\\
 |\Sigma_d-\Sigma_d^{\circ}|&\le B\,\bigl[9.2\,\eta\,(1+2.05\,A)+3\cdot4.2\,\eta\,A\bigr]\le57\,\eta B,
\end{align*}
and $|\Sigma_{ad}-\Sigma_{ad}^{\circ}|\le2.8\,\eta AB\le4.3\,\eta B$; also
$\Sigma_a\le6.3\,A$, $\Sigma_d\le12.5\,B$, $\Sigma_{ad}\le2.3\,B$. With
$S_k(\tfrac12)=2(1-2^{-k})$ and $S_k(\tfrac23)=3(1-(\tfrac23)^k)$,
\[
 \Sigma_a^{\circ}=A\bigl[(1+3B)S_{1/2}-3BS_{1/3}\bigr],\qquad
 \Sigma_d^{\circ}=B\bigl[(1+2A)S_{2/3}-2AS_{1/3}\bigr],\qquad \Sigma_{ad}^{\circ}=AB\,S_{1/3},
\]
so that $\Sigma_a^{\circ}-4\Sigma_d^{\circ}+3\Sigma_{ad}^{\circ}=\Upsilon_N$. As the payoffs
$r_1(\{0\})$, $r_1(\{3\})$, $r_1(\{0,3\})$ are $-1$, $4$, $-3$ up to $\eta$, the left side of
\eqref{ex:eq:upsilon} is at most
$\eta(6.3A+14.8B)+26\eta A+4\cdot57\eta B+3\cdot4.3\eta B\le300\,\eta(A+B)$.

(v) Player $1$ is inactive in the run, so (R1) reads $Y_1(t+1)=(1+a_t)(1+d_t)Y_1(t)-B_1(t)$
with $B_1=r_1(\{0\})a_t+r_1(\{3\})d_t+r_1(\{0,3\})a_td_t$; iterate.
\end{proof}

\begin{lemma}\label{ex:no02}
A late date with support $\{0,3\}$ is not followed by a date with support $\{0,2,3\}$.
\end{lemma}
\begin{proof}
Let the first date have odds $A,B$ and the value $E=X$ after it; put $m=-E_0=-h_{03}B>0$ and
$E_3=h_{30}A>0$. Player $2$ is inactive there, so by (R4)
$E_2\ge H_2=h_{20}A+h_{23}B+\gamma AB$, where $(h_{20},h_{23},\gamma)=(-5,6,-6)\pm2\eta$.
Substituting $A=E_3/h_{30}$ and $B=m/(-h_{03})$, with $h_{30}=2\pm2\eta$, $h_{03}=-6\pm2\eta$ and
$m\le4+\eta$, we obtain
\begin{equation}\label{ex:eq:lam}
 E_2-m+\tfrac12(m+5)E_3\ \ge\ -10\,\eta\,(m+E_3).
\end{equation}
Suppose the next date has support $\{0,2,3\}$ and probabilities $s,w,v$ of players $0,2,3$. There
all of $0,2,3$ are active, and for the base table $Q_0^{\circ}=2w-4v-wv$,
$Q_2^{\circ}=-2s+3v-4sv$, $Q_3^{\circ}=s-4w$. Hence $m=-Q_0=4v-2w+wv\pm\eta(w+v)$, so that
$m\le4.01\,v$; further
$0<E_3=Q_3\le s-4w+\eta(s+w)$, $E_2=Q_2\le-2s+3v-4sv+\eta(s+v)$, and
$\tfrac12mE_3\le2.03\,sv$. Adding up, with the lower bound for $m$ in the term $-m$,
\[
 E_2-m+\tfrac12(m+5)E_3\le-v+\tfrac12s-8w+5\eta(s+w+v).
\]
By Lemma~\ref{ex:gate02}, $s\le1.205\,v$ and $w\le0.26\,s$, so the right side is at most
$-0.39\,v$, while $m+E_3\le5.3\,v$. This contradicts \eqref{ex:eq:lam}.
\end{proof}

\begin{lemma}\label{ex:no12}
A run whose first date is preceded by a date with support $\{0,1,3\}$ is not followed by a date
with support $\{1,2,3\}$.
\end{lemma}
\begin{proof}
Let date $n$ have support $\{0,1,3\}$ and odds $a_*,b_*,d_*$, let the run consist of the dates
$n+1,\dots,n+N$, and suppose that date $o=n+N+1$ has support $\{1,2,3\}$, with odds $b,c,d$ and
probabilities $p_1,p_2,p_3$. We use the notation of Lemma~\ref{ex:run}; $Y(o)=E$.

\emph{Step 1: $E_1\le(1+160\eta)E_3$.} By Lemma~\ref{ex:src}(i),
$Y_1(n+1)=X_1(n)\le2\eta a_*$ and $1.99\,a_*\le X_3(n)=Y_3(n+1)=r_3(\{0,3\})p_0(n+1)$, so
\begin{equation}\label{ex:eq:y1in}
 Y_1(n+1)\le1.02\,\eta\,a_1 .
\end{equation}
By Lemma~\ref{ex:run}(iii)--(v), $E_1\le13\,\eta A+\Upsilon_N+300\,\eta(A+B)$. Since
$E_3=h_{30}A=Q_3(o)\le(2+\eta)p_1<2+\eta$, we have $A\le1+2\eta$. In $\Upsilon_N$ the coefficient
of $B$ is
\[
 -4S_{2/3}+A\,(3S_{1/2}-8S_{2/3}+8S_{1/3})\le-4S_{2/3}+3A\,S_{1/2}\le-(4-3A)\,S_{1/2}\le-(1-6\eta),
\]
because $S_{1/3}\le S_{1/2}\le S_{2/3}$ and $S_{1/2}\ge1$. So
$\Upsilon_N\le2A-(1-6\eta)B$, the terms with $B$ are negative in total, and
$E_1\le(2+313\,\eta)A\le(1+160\,\eta)E_3$. No relation between $A$ and $B$ was used.

\emph{Step 2: $d\le(1+1000\eta)b$ and $d\ge0.66\,b$.} With the formulas for $Q_1$ and $Q_3$ in the
proof of Lemma~\ref{ex:gate12},
$E_1=Y_1(o)\ge-(2+\eta)p_2+(2-\eta)p_3$ and $E_3=Y_3(o)\le(2+\eta)p_1-(4-\eta)p_2$. With Step 1
the terms with $p_2$ can be dropped, and $p_3\le(1+304\,\eta)p_1$. Since $b<2.01$, this gives
$d=p_3/(1-p_3)\le(1+1000\,\eta)\,b$. The lower bound is Lemma~\ref{ex:odds}(c).

\emph{Step 3: $b\le0.16$ and $c\le\tfrac1{40}b$.} Since $Y_0(o)=E_0<0$ and player $0$ is inactive,
(R1) gives $X_0=D\,Y_0-B_0<-B_0$, and players $1,2,3$ are active. Hence
\[
 L(X(o))\le-w_0B_0+w_1H_1+w_2H_2+w_3H_3 .
\]
For the base table and $w^{\circ}$ the right side is the polynomial
\[
 -9b+12d-39bd+c\,(-163+42d-106b-9bd),
\]
and by Lemma~\ref{ex:pert} the actual right side exceeds it by at most $\varepsilon(b+c+d)$. By
Step 2, $42d\le106\,b$, $12d-9b\le3.01\,b$ and $39\,bd\ge25.7\,b^2$, so
\[
 L(X(o))\le4b-25b^2-160c .
\]
By Proposition~\ref{ex:Lpos}, $L(X(o))=L(Y(o+1))\ge0$. Hence $b\le0.16$ and $c\le\tfrac1{40}b$.

\emph{Step 4: the value after date $o$.} From Step 3, with $H_3^{\circ}=b-7c-4bc$,
$H_1^{\circ}=c-2d+2cd$ and Lemma~\ref{ex:pert}:
\[
 0.8\,b\le X_3(o)\le1.001\,b<0.17,\qquad X_1(o)\le-1.28\,b<0,\qquad \Psi(X(o))\le-\tfrac14b<0 .
\]
Moreover, by (R4) and (T3), $X_0-\kappa X_1\ge H_0-\kappa H_1$, where the terms with $d$ alone
cancel and the base polynomial is $5b-4c-9cd-5bcd$; so $X_0(o)-\kappa X_1(o)\ge4.8\,b>0$.

\emph{Step 5: no support is possible at date $o+1$.} Its value is $Y(o+1)=X(o)$. The supports
$\{3\}$ and $\{2,3\}$ are excluded by $Y_3>0$; $\{1,3\}$ by $Y_1<0$; $\{1,2,3\}$ by
Lemma~\ref{ex:gate12}; $\{0,2,3\}$ by Lemma~\ref{ex:gate02}. At the supports $\{0,3\}$ and
$\{0,1,3\}$, $Y_3=Q_3\ge(1-\eta)p_0$, so $p_0<0.18$, and Lemma~\ref{ex:psiin}(i),(ii) gives
$\Psi(Y(o+1))>0$, against Step 4. By Proposition~\ref{ex:Lpos} no other support occurs at a late
date. This contradiction proves the lemma.
\end{proof}

\begin{proposition}\label{ex:grammar}
There is a late date $n_3$ with support $\{0,1,3\}$ such that every date $n\ge n_3$ has support
$\{0,1,3\}$ or $\{0,3\}$, and the dates $n\ge n_3$ with support $\{0,3\}$ form finite runs, each of
which is preceded and followed by a date with support $\{0,1,3\}$.
\end{proposition}
\begin{proof}
By Proposition~\ref{ex:reach} there is a late date $n_3$ with support $\{0,1,3\}$. By
Lemma~\ref{ex:succ11} a date with support $\{0,1,3\}$ is followed by a date with support
$\{0,1,3\}$ or by a run. A run is finite (Lemma~\ref{ex:run}(i)). The date after a run has a value
with $Y_3>0$ and $Y_0<0$ (Lemma~\ref{ex:run}(ii)); its support is not $\{3\}$ or $\{2,3\}$ by the
sign of $Y_3$, not $\{0,3\}$ because the run is maximal, not $\{1,3\}$ by Lemma~\ref{ex:neg13}, not
$\{0,2,3\}$ by Lemma~\ref{ex:no02}, and, if the run is preceded by a date with support
$\{0,1,3\}$, not $\{1,2,3\}$ by Lemma~\ref{ex:no12}. So it is $\{0,1,3\}$, and the statement
follows by induction.
\end{proof}

\subsection{A linear form that increases without bound}\label{ex:sec:drift}

Let
\[
 F(V)=\tfrac14\,(3V_0-4V_1+5V_3).
\]
This form does not depend on the table. For odds $(a,b,d)$ of players $0,1,3$ let
$u_0=a/(1+a)$, $u_1=b/(1+b)$, $u_3=d/(1+d)$ and
\begin{equation}\label{ex:eq:delta}
 \Delta^{\circ}(a,b,d)=a+9a\,u_0+b+19b\,u_1+\frac{10\,d\,(1-d)}{1+d}-12\,u_1u_3-20\,u_0u_3+4ad+25ab .
\end{equation}
A direct computation shows that $\Delta^{\circ}=4\,[F(H^{\circ})-F(Q^{\circ})]$ at the support
$\{0,1,3\}$ for the base table, where
\[
 H_0^{\circ}=5b-6d,\quad H_1^{\circ}=-(2+a)d,\quad H_3^{\circ}=2a+b+5ab,
\]
\[
 Q_0^{\circ}=\frac{3b-4d+3bd}{(1+b)(1+d)},\quad Q_1^{\circ}=\frac{-a+2d-4ad}{(1+a)(1+d)},\quad
 Q_3^{\circ}=\frac{a+2b+3ab}{(1+a)(1+b)} .
\]

\begin{lemma}[Computer-assisted; base table]\label{ex:cover}
Let $\mathfrak B=[0,\tfrac32]\times[0,3]\times[\tfrac1{20},2]$. There is a finite family of closed
boxes with rational corners whose union is $\mathfrak B$, consisting of $329$ \emph{accepted} and
$94$ \emph{excluded} boxes, such that:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item at every point of an accepted box, $\Delta^{\circ}(a,b,d)>\tfrac1{10}(a+b+d)$;
\item for every excluded box there is a number $\rho>0$ such that one of the following four
inequalities holds at all of its points; we take for $\rho$ the largest such number, which is the
value of the corresponding left or right side at a corner of the box:
\[
 5b-6d\le-4-\rho,\qquad 5b-6d\ge3+\rho,\qquad (2+a)\,d\ge4+\rho,\qquad 2a+b+5ab\ge3+\rho .
\]
\end{enumerate}
We write $\rho_F>0$ for the smallest of these $94$ numbers. Its value is $\rho_F=\tfrac1{80}$.
\end{lemma}
\begin{proof}
The family is produced by bisection of $\mathfrak B$, always halving a longest side, to depth at
most $19$; all corners are rational and all tests are made in exact rational arithmetic. A box
$[a_-,a_+]\times[b_-,b_+]\times[d_-,d_+]$ is excluded if one of
$5b_+-6d_-<-4$, $5b_--6d_+>3$, $(2+a_-)d_->4$, $2a_-+b_-+5a_-b_->3$ holds; the left sides are the
extreme values over the box of the four functions in (ii), which are monotone in each variable.
For an excluded box the number $\rho$ of (ii) is the largest of the four differences
$-4-(5b_+-6d_-)$, $(5b_--6d_+)-3$, $(2+a_-)d_--4$, $(2a_-+b_-+5a_-b_-)-3$, and the smallest of
these numbers over the $94$ excluded boxes is $\tfrac1{80}$. A
box is accepted if
\begin{multline*}
 a_-+9a_-u(a_-)+b_-+19b_-u(b_-)+\min\{\tau(d_-),\tau(d_+)\}-12\,u(b_+)u(d_+)\\
 -20\,u(a_+)u(d_+)+4a_-d_-+25a_-b_--\tfrac1{10}(a_++b_++d_+)>0,
\end{multline*}
where $u(x)=x/(1+x)$ and $\tau(x)=10x(1-x)/(1+x)$. The left side is a lower bound for
$\Delta^{\circ}-\tfrac1{10}(a+b+d)$ on the box: $u$ is increasing, and
$\tau(x)=10\,(2-x-2/(1+x))$ is concave, so that its minimum over an interval is attained at an
end point. The program is described in Appendix~\ref{app:code}.
\end{proof}

The lemma is a statement about the base table only. The next lemma shows how it is used for the
tables of the neighbourhood: on accepted boxes the inequality (i) has the room between
$\tfrac1{10}$ and $\tfrac1{11}$, and excluded boxes are excluded with the margin
$\rho_F=\tfrac1{80}$, to which condition (N4) of Definition~\ref{ex:eta} refers.

\begin{lemma}[Dates with support $\{0,1,3\}$]\label{ex:F11}
At every date with support $\{0,1,3\}$,
\[
 F(X)-F(Y)\ge\tfrac1{44}\,(a+b+d).
\]
\end{lemma}
\begin{proof}
Players $0,1,3$ are active, so $X_i=H_i$ and $Y_i=Q_i$ for $i=0,1,3$. With $\sigma=a+b+d$,
Lemma~\ref{ex:pert} gives $|H_i-H_i^{\circ}|\le\varepsilon\min\{1,\sigma\}$ and
$|Q_i-Q_i^{\circ}|\le\eta\sigma$, hence
\begin{equation}\label{ex:eq:f11}
 4\,[F(X)-F(Y)]\ge\Delta^{\circ}(a,b,d)-13\,\varepsilon\,\sigma .
\end{equation}
\emph{Small $d$.} Let $d\le\tfrac1{20}$. In \eqref{ex:eq:delta} we use $u_0\le a$, $u_1\le b$,
$u_3\le d$ in the two negative terms, drop $9au_0$, $19bu_1$, $25ab$, and use
$10(1-d)/(1+d)\ge9$:
\[
 \Delta^{\circ}\ge a\,(1-20d+4d)+b\,(1-12d)+9d\ge\tfrac15a+\tfrac25b+9d\ge\tfrac15\sigma .
\]
This holds for all $a,b\ge0$, and with \eqref{ex:eq:f11} the claim follows.

\emph{Larger $d$.} Let $d>\tfrac1{20}$. The values after the date lie in the intervals of
Lemma~\ref{ex:absorb}(ii): $X_0\in[-4-\eta,3+\eta]$, $X_1\ge-4-\eta$, $X_3\le3+\eta$. With
$|X_i-H_i^{\circ}|\le\varepsilon$ this gives
\begin{equation}\label{ex:eq:adm}
 -4-2\varepsilon\le5b-6d\le3+2\varepsilon,\qquad(2+a)\,d\le4+2\varepsilon,\qquad
 2a+b+5ab\le3+2\varepsilon ,
\end{equation}
so that $a\le\tfrac32+\varepsilon$, $b\le3+2\varepsilon$, $d\le2+\varepsilon$. Let
$(a',b',d')=(\min\{a,\tfrac32\},\min\{b,3\},\min\{d,2\})\in\mathfrak B$; the two points differ by at
most $\varepsilon$, $2\varepsilon$, $\varepsilon$ in the three coordinates. Between them the four
functions in Lemma~\ref{ex:cover}(ii) change by at most $16\varepsilon$, $16\varepsilon$,
$6\varepsilon$ and $35\varepsilon$. If $(a',b',d')$ were in an excluded box, one of the four
inequalities would hold at $(a,b,d)$ with $\rho_F-35\,\varepsilon$ in place of $\rho$, and since
$\rho_F-35\,\varepsilon\ge35\,\varepsilon>2\,\varepsilon$ by (N4) this contradicts \eqref{ex:eq:adm}. So $(a',b',d')$ lies in an
accepted box, and $\Delta^{\circ}(a',b',d')>\tfrac1{10}(a'+b'+d')$. On the set
$[0,1.51]\times[0,3.01]\times[0,2.01]$ the partial derivatives of $\Delta^{\circ}$ are bounded
in absolute value by $114$, $70$ and $49$:
\begin{align*}
 \partial_a\Delta^{\circ}&=1+9\,\frac{2a+a^2}{(1+a)^2}-\frac{20\,u_3}{(1+a)^2}+4d+25b,\qquad
 \partial_b\Delta^{\circ}=1+19\,\frac{2b+b^2}{(1+b)^2}-\frac{12\,u_3}{(1+b)^2}+25a,\\
 \partial_d\Delta^{\circ}&=10\,\frac{1-2d-d^2}{(1+d)^2}-\frac{12\,u_1+20\,u_0}{(1+d)^2}+4a .
\end{align*}
Hence $\Delta^{\circ}(a,b,d)\ge\Delta^{\circ}(a',b',d')-303\,\varepsilon$, and by \eqref{ex:eq:f11},
using $\sigma>\tfrac1{20}$,
\[
 4\,[F(X)-F(Y)]\ge\tfrac1{10}\sigma-304\,\varepsilon-13\,\varepsilon\sigma
 \ge\bigl(\tfrac1{10}-6100\,\varepsilon\bigr)\sigma\ge\tfrac1{11}\sigma ,
\]
because $6100\,\varepsilon\le0.0061<\tfrac1{110}$ by (N1).
\end{proof}

\begin{lemma}[Complete runs]\label{ex:Frun}
Let the dates $n+1,\dots,n+N$ form a run, and let the dates $n$ and $n+N+1$ have support
$\{0,1,3\}$. With the notation of Lemma~\ref{ex:run},
\[
 F\bigl(X(n+N)\bigr)-F\bigl(Y(n+1)\bigr)\ \ge\ \tfrac1{24}\,(A+B)\ \ge\ \tfrac1{75}\sum_{t=1}^N(a_t+d_t).
\]
\end{lemma}
\begin{proof}
Write $Y(1)=Y(n+1)$, $E=X(n+N)$, $p_{0,1}=p_0(n+1)$, $p_{3,1}=p_3(n+1)$, and $S_q=S_N(q)$.

\emph{The entering value of player $1$.} Let $a_*,b_*,d_*$ be the odds of date $n$. As in the
proof of \eqref{ex:eq:y1in}, $2\eta a_*\le1.02\,\eta a_1$. Player $0$ is active at dates $n$ and $n+1$, so
$h_{01}b_*+h_{03}d_*+\gamma_0b_*d_*=X_0(n)=Y_0(n+1)=r_0(\{0,3\})p_{3,1}$, where
$h_{01}b_*+\gamma_0b_*d_*\ge(5-512\eta)b_*\ge0$; hence
$(6+2\eta)d_*\ge(4-\eta)p_{3,1}$. Since $X_1(n)=H_1\le2\eta a_*-(2-2\eta)d_*$ (proof of
Lemma~\ref{ex:src}),
\begin{equation}\label{ex:eq:y1in2}
 Y_1(1)=X_1(n)\le1.02\,\eta\,a_1-1.333\,p_{3,1}.
\end{equation}
\emph{The last odds.} $B\le\tfrac23+\eta$ by Lemma~\ref{ex:run}(ii). For $A$ we use the date
$n+N+1$, with odds $a',b'$ of players $0,1$: its value satisfies
$h_{30}A=Y_3=Q_3\le Q_3^{\circ}+2\eta$ with $Q_3^{\circ}=p_0'+2p_1'$, and by the last inequality
of \eqref{ex:eq:adm}, which holds at every date with support $\{0,1,3\}$,
$b'\le(3+2\varepsilon-2a')/(1+5a')$. Since
\[
 \frac32-\frac{a'}{1+a'}-\frac{2\,(3-2a')}{4+3a'}=\frac{9a'+11a'^2}{2\,(1+a')(4+3a')}\ge0,
\]
we get $Q_3^{\circ}\le\tfrac32+2\varepsilon$ and
\begin{equation}\label{ex:eq:Acap}
 A\le\tfrac34+2\varepsilon .
\end{equation}
\emph{The gain.} By Lemma~\ref{ex:run}(ii),(v), with $E_0=h_{03}B$, $E_3=h_{30}A$,
$Y_0(1)=r_0(\{0,3\})p_{3,1}$, $Y_3(1)=r_3(\{0,3\})p_{0,1}$,
\begin{multline*}
 4\,[F(E)-F(Y(1))]=3\,(E_0-Y_0(1))+5\,(E_3-Y_3(1))-4\,(W_0-1)\,Y_1(1)\\
 +4\bigl[r_1(\{0\})\Sigma_a+r_1(\{3\})\Sigma_d+r_1(\{0,3\})\Sigma_{ad}\bigr].
\end{multline*}
By \eqref{ex:eq:upsilon} the last term is at least $-4\Upsilon_N-1200\,\eta(A+B)$, and
$-4\Upsilon_N=-4S_{1/2}A+16S_{2/3}B+C_NAB$ with
\[
 C_N=-12S_{1/2}+32S_{2/3}-32S_{1/3}.
\]
The first two terms are at least $-18B+12p_{3,1}+10A-5p_{0,1}-16\eta(A+B)$. By
\eqref{ex:eq:y1in2} and $W_0a_1\le12.7A$,
$-4(W_0-1)Y_1(1)\ge5.332\,(W_0-1)\,p_{3,1}-52\,\eta A$. Altogether
\begin{multline}\label{ex:eq:rungain}
 4\,[F(E)-F(Y(1))]\ge(10-4S_{1/2})A+(16S_{2/3}-18)B+C_NAB+12\,p_{3,1}-5\,p_{0,1}\\
 +5.332\,(W_0-1)\,p_{3,1}-1300\,\eta(A+B).
\end{multline}
\emph{$N=1$.} Here $S_q=1$, $C_1=-12$, $a_1=A$, $d_1=B$, $W_0-1=A+B+AB$, and
$5.332\,(W_0-1)p_{3,1}\ge5.332\,AB$. The right side of \eqref{ex:eq:rungain} is at least
\[
 A+\frac{5A^2}{1+A}+B\Bigl(\frac{12}{1+B}-2-6.668\,A\Bigr)-1300\,\eta(A+B)
 \ge A+0.19\,B-1300\,\eta(A+B),
\]
because $12/(1+B)\ge7.199$ and $6.668\,A\le5.002$ by \eqref{ex:eq:Acap}.

\emph{$N=2$.} Here $S_{1/2}=\tfrac32$, $S_{2/3}=\tfrac53$, $S_{1/3}=\tfrac43$, $C_2=-\tfrac{22}3$
and $p_{0,1}\le a_1\le\bar\alpha A\le0.501\,A$. Dropping the terms with $p_{3,1}$, the right side
of \eqref{ex:eq:rungain} is at least
$4A+\tfrac{26}3B-\tfrac{22}3AB-2.51\,A-1300\,\eta(A+B)\ge1.49\,A+3.16\,B-1300\,\eta(A+B)$,
by \eqref{ex:eq:Acap}.

\emph{$N\ge3$.} Here $S_{1/2}\le2$, $S_{2/3}\ge\tfrac{19}9$, and $C_N\ge C_3=\tfrac13$, because
for $k\ge3$ the increment $-12\cdot2^{-k}+32\,(\tfrac23)^k-32\,(\tfrac13)^k$ is at least
$16\,(\tfrac23)^k-12\cdot2^{-k}>0$. Further $p_{0,1}\le a_1\le\bar\alpha^2A\le0.26\,A$. The right
side of \eqref{ex:eq:rungain} is at least
$2A+\tfrac{142}9B-1.3\,A-1300\,\eta(A+B)\ge0.7\,A+15\,B-1300\,\eta(A+B)$.

In all cases $4\,[F(E)-F(Y(1))]\ge\tfrac16(A+B)$, and
$\sum_t(a_t+d_t)\le3.1\,(A+B)$ by Lemma~\ref{ex:run}(iii).
\end{proof}

\subsection{Proof of Proposition~\ref{ex:main} and of Theorem~\ref{thm:exact}}\label{ex:sec:final}

\begin{proof}[Proof of Proposition~\ref{ex:main}\textup{(ii)}]
Let $\eta\le\eta_*$, $r\in\mathcal N_\eta$, let $\nu$ have a negative coordinate, and suppose that
an equilibrium in independent strategies exists. All statements of
Sections~\ref{ex:sec:cert}--\ref{ex:sec:drift} apply. Let $n_3$ be the date of
Proposition~\ref{ex:grammar}. The dates $n\ge n_3$ are divided into consecutive blocks, each of
which is either a single date with support $\{0,1,3\}$ or a complete run between two dates with
support $\{0,1,3\}$. If a block consists of the dates $k,\dots,k'$, then by
Lemmas~\ref{ex:F11} and~\ref{ex:Frun}
\[
 F\bigl(Y(k'+1)\bigr)-F\bigl(Y(k)\bigr)\ \ge\ \tfrac1{75}\sum_{k\le n\le k'}\sigma(n),
\]
where $\sigma(n)$ is the sum of the odds of date $n$. Summation over the blocks gives
$F(Y(n))\to\infty$ along the first dates of the blocks, because $\sum_n\sigma(n)=\infty$ by
\eqref{ex:eq:div}. But $|F|\le\tfrac14(3+4+5)(4+\eta)$ on the values, by
Lemma~\ref{ex:absorb}(ii). This contradiction shows that no equilibrium exists.
\end{proof}

Part (i) of Proposition~\ref{ex:main} was proved after its statement. Theorem~\ref{thm:exact}
follows with $\delta_1=\eta_*$.

\begin{remark}[The neighbourhood, and what the computations certify]\label{ex:rem:nbhd}
The number $\eta_*$ is the largest $\eta$ that satisfies (N1)--(N4) of Definition~\ref{ex:eta}.
Condition (N1), $\eta\le2^{-48}\cdot10^{-6}$, is explicit, and the estimates that are written out
with numerical constants use only (N1), with three exceptions that are named where they occur:
\eqref{ex:eq:thin} and the proof of Proposition~\ref{ex:active3} use (N3), and the proof of
Lemma~\ref{ex:F11} uses (N4). Conditions (N2) and (N3) come from Lemmas~\ref{ex:guard}
and~\ref{ex:orthant}; each is an application of Lemma~\ref{ex:closed} to a system that has no
nonzero solution for the base table on a compact box and none at first order, and the numbers
$\rho_G$ and $\rho_O$ are not evaluated. They enter in Lemmas~\ref{ex:pred} and~\ref{ex:exitO} and in
Proposition~\ref{ex:active3}. Condition (N4) refers to the smallest margin
$\rho_F=\tfrac1{80}$ of the excluded boxes of Lemma~\ref{ex:cover}; it follows from (N1), because
$70\,\varepsilon\le7\cdot10^{-5}<\tfrac1{80}$, and it enters in Lemma~\ref{ex:F11}. Hence
$\eta_*=\min\{2^{-48}\cdot10^{-6},\ \tfrac12\rho_G,\ \tfrac12\omega\}$. Since $\rho_G$ and $\rho_O$
are not evaluated, no radius is claimed for the neighbourhood of
Theorem~\ref{thm:exact}: the theorem asserts that some $\delta_1>0$ works.

Three statements are verified by programs, all for the base table and in exact rational
arithmetic. Lemma~\ref{ex:cert} certifies, on $84$ boxes that cover the cubes of quit
probabilities, a gain above $\tfrac15$ for some player; the statement for nearby tables
(Lemmas~\ref{ex:nocert} and~\ref{ex:cap}) follows because a change of the table by $\eta$ changes
each gain by at most $2\eta$. In the proof of Proposition~\ref{ex:wall3} the program confirms
the polynomial identity for the numerator and the monotonicity of its coefficients in $M$; the
three numerical inequalities are evaluated in the text; nearby
tables are covered by the margin $\tfrac1{6000}$ against the error $2\varepsilon$.
Lemma~\ref{ex:cover} certifies the inequality $\Delta^{\circ}>\tfrac1{10}(a+b+d)$ on $329$ boxes
and the failure of the bounds on the values, with a margin of at least $\tfrac1{80}$, on $94$ boxes; nearby tables are
covered in Lemma~\ref{ex:F11}. No other step of the proof relies on a computation that is not
written out.
\end{remark}

\section{The closing equations and the certificates of Theorem 2}\label{app:shoot}

This appendix gives the formulas of the closing cycle (Section~\ref{ap:sec:formulas}), the closing equations and what the computations prove about them (Sections~\ref{ap:sec:cert} and~\ref{ap:sec:cubecert}), the proof of Proposition~\ref{ap:prop:ift} (Section~\ref{ap:sec:ift}), and the cycle and the computation behind Proposition~\ref{ap:prop:strip} (Section~\ref{ap:sec:second}). The notation is that of Section~\ref{sec:approx}. For a vector $p\in[0,1)^4$ we write $z_i=p_i/(1-p_i)$ for the odds and $D=\prod_i(1+z_i)$; multiplying the first relation of \eqref{ap:eq:link} and the definition of $Q_i$ by the appropriate products of $1+z_k$ gives, for a link $(y,p,x)$,
\begin{equation}\label{ap:eq:odds}
D\,y_i=x_i+\sum_{\emptyset\ne S\subseteq J}r_i(S)\prod_{k\in S}z_k\quad\text{for every }i,\qquad
x_i=\sum_{\emptyset\ne S\subseteq J\setminus\{i\}}\bigl(r_i(S\cup\{i\})-r_i(S)\bigr)\prod_{k\in S}z_k\quad\text{if }p_i>0 .
\end{equation}
The first is the first relation of \eqref{ap:eq:link} for a player who is not active, and for an active player it is equivalent to it given $Q_i(p)=y_i$; the second expresses, for an active player, that quitting and continuing pay the same.

\subsection{The formulas of the cycle}\label{ap:sec:formulas}

\begin{proof}[Proof of Lemma~\ref{ap:lem:back}]
Let $z_0=a$, $z_3=g$, $D=(1+a)(1+g)$, and write $\Delta_0=r_0(\{0,3\})-r_0(\{3\})$ and $\Delta_3=r_3(\{0,3\})-r_3(\{0\})$, so that $\sigma=r_0(\{0,3\})/\Delta_0$ and $\rho=r_3(\{0,3\})/\Delta_3$. \emph{The active players.} $Q_0(\pi)=r_0(\{0,3\})\,g/(1+g)=\Delta_0\,\sigma g/(1+g)=\Delta_0g'=E_0(a',g')$, and likewise $Q_3(\pi)=r_3(\{0,3\})\,a/(1+a)=\Delta_3a'=E_3(a',g')$. By the second relation of \eqref{ap:eq:odds} the continuation values that make players $0$ and $3$ indifferent are $\Delta_0g=E_0(a,g)$ and $\Delta_3a=E_3(a,g)$. \emph{The other players.} Let $j\in\{1,2\}$ and let $V$ stand for $H$ or $C$. Since $1+a'/(1-\rho)=\bigl(1+a/(1-\rho)\bigr)/(1+a)$ and the same holds for $g$, we have $D\,G(a',g')=G(a,g)$. Moreover $D\,a'=\rho a(1+g)$, $D\,g'=\sigma g(1+a)$ and $D\,a'g'=\rho\sigma\,ag$. Hence
\begin{multline*}
D\,E_j(a',g')-r_j(\{0\})a-r_j(\{3\})g-r_j(\{0,3\})ag\\
=G(a,g)V+\bigl(\rho\lambda_j-r_j(\{0\})\bigr)a+\bigl(\sigma\mu_j-r_j(\{3\})\bigr)g+\bigl(\rho\lambda_j+\sigma\mu_j+\rho\sigma\kappa_j-r_j(\{0,3\})\bigr)ag ,
\end{multline*}
and by \eqref{ap:eq:lmn} the three brackets are $\lambda_j$, $\mu_j$ and $\kappa_j$. So the right-hand side is $E_j(a,g)$, which is the first relation of \eqref{ap:eq:odds}. In a closing cycle the remaining condition of a link, for players $1$ and $2$, is the inequality of (C1). Finally $a_k\le\rho^ka_0$ and $g_k\le\sigma^kg_0$ tend to zero, and $E$ is continuous with $E(0,0)=(0,H,C,0)$.
\end{proof}

For the base table the inequalities of (C1), multiplied by $(1+a_k)(1+g_k)$ and written with $(a,g)=(a_k,g_k)$, read
\begin{equation}\label{ap:eq:backguards}
G(a,g)H+2a-10g-5ag\ge0\qquad\text{and}\qquad G(a,g)C-a+3g+6ag\ge0 ,
\end{equation}
with $G(a,g)=(1+2a)(1+3g)$.

\paragraph{The dates with support $\{0,1,3\}$, base table.} Let $(s,t,u)$ be the quit probabilities of players $0,1,3$. Then
\[
Q_0=3t-4(1-t)u,\qquad Q_1=-s+(2-5s)u,\qquad Q_3=s+2t,
\]
and by \eqref{ap:eq:odds} the values after the date are, in terms of the odds,
\begin{equation}\label{ap:eq:exit11}
x_0=5z_1-6z_3,\qquad x_1=-(2+z_0)z_3,\qquad x_3=2z_0+z_1+5z_0z_1 .
\end{equation}
Conversely, let the values $(y_0,y_1,y_3)$ of the three players before the date be given. The equation $Q_3=y_3$ gives $t=(y_3-s)/2$, then $Q_0=y_0$ gives $u=(3t-y_0)/(4(1-t))$, and substituting both into $Q_1=y_1$ and multiplying by $4(2-y_3+s)=8(1-t)$ gives the quadratic equation
\begin{equation}\label{ap:eq:quad}
11s^2-Ls-M=0,\qquad L=14+11y_3+4y_1-10y_0,\quad M=8y_1-4y_1y_3-6y_3+4y_0 .
\end{equation}
The cycle uses the root
\begin{equation}\label{ap:eq:branch}
s=\frac{-2M}{L+\sqrt{L^2+44M}},\qquad t=\frac{y_3-s}{2},\qquad u=\frac{3t-y_0}{4(1-t)} ,
\end{equation}
at which the derivative of the quadratic is $-\sqrt{L^2+44M}$. The value of player $2$, who is not active, is carried through the date by the first relation of \eqref{ap:eq:odds}.

\paragraph{The date of player $2$ and the stretch, base table.} Let $y$ be the value before the date at which only player $2$ is active, with $y_2=0$, and let $p$ be its quit probability. The values after the date are $\bigl((y_0-3p)/(1-p),\,(y_1+3p)/(1-p),\,0,\,(y_3-3p)/(1-p)\bigr)$, since $r(\{2\})=(3,-3,0,3)$; the choice $p=y_3/3$ makes the last coordinate zero. The payoffs of players $0,1,3$ from quitting at this date are $2p$, $-2p$ and $-4p$, so the link requires
\begin{equation}\label{ap:eq:sologuards}
y_0-2p\ge0,\qquad y_1+2p\ge0,\qquad y_3+4p\ge0 .
\end{equation}
On the stretch $r(\{3\})=(2,4,-3,0)$, so that \eqref{ap:eq:V} reads $V(x)=\bigl(u_0-2x,\,u_1-4x,\,3x,\,0\bigr)/(1-x)$, $U=u_0/2$, and (C4) reads
\begin{equation}\label{ap:eq:close}
\frac{u_1-4U}{1-U}=H,\qquad\frac{3U}{1-U}=C .
\end{equation}

\subsection{The closing equations and the first certificate}\label{ap:sec:cert}

\paragraph{The map $F$.} For the base table, let $a,b,d>0$ be the odds of players $0,1,3$ at the first date with support $\{0,1,3\}$, and let $p^{(1)}$ be the corresponding vector of probabilities. Define successively:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item $w^{(1)}_i=Q_i(p^{(1)})$ for $i\in\{0,1,3\}$; $a_0=w^{(1)}_3/2$ and $g_0=-w^{(1)}_0/6$, so that the coordinates $0$ and $3$ of $E(a_0,g_0)$ are $w^{(1)}_0$ and $w^{(1)}_3$; and $H=\bigl(w^{(1)}_1-2a_0+12g_0+6a_0g_0\bigr)/G(a_0,g_0)$, so that $E_1(a_0,g_0)=w^{(1)}_1$. The numbers $a_0$ and $g_0$ are the odds of players $0$ and $3$ at the latest date of the backward sequence.
\item For $j=1,\dots,14$: $w^{(j+1)}_i$ for $i\in\{0,1,3\}$ by \eqref{ap:eq:exit11}, and, for $j\le13$, $p^{(j+1)}$ from $w^{(j+1)}$ by \eqref{ap:eq:branch}. The coordinate $2$ is carried along as an affine function of the unknown $C$: $w^{(1)}_2=G(a_0,g_0)C-6a_0+9g_0$, and each date multiplies the coefficient of $C$ by the reciprocal of the probability that nobody quits at that date.
\item $C$ is the solution of $w^{(15)}_2=0$; the coefficient of $C$ in this affine equation is positive.
\item $p_*=w^{(15)}_3/3$, $u_0=(w^{(15)}_0-3p_*)/(1-p_*)$, $u_1=(w^{(15)}_1+3p_*)/(1-p_*)$, $U=u_0/2$, and
\[
F(b,d)=\Bigl(\frac{u_1-4U}{1-U}-H,\ \frac{3U}{1-U}-C\Bigr).
\]
\end{enumerate}
By construction, and by Lemma~\ref{ap:lem:back} and the formulas of Section~\ref{ap:sec:formulas}, a zero of $F$ at which the quantities below have the stated signs is a closing cycle: all equalities of (C1) to (C4) hold identically in $(a,b,d)$ except \eqref{ap:eq:close}, which is $F=0$.

\begin{lemma}[First certificate; computer-assisted]\label{ap:lem:cert1}
Let $a=0.0019830864450165807$, and let
\begin{align*}
b^\circ&=0.00322337295643428846997647576943424720928127537188910139,\\
d^\circ&=0.00305540586879786015527995453169184234722817669576676080 .
\end{align*}
On the square $\mathcal B=\{|b-b^\circ|\le10^{-30},\ |d-d^\circ|\le10^{-30}\}$ the map $F$ is defined and continuously differentiable, it has exactly one zero in $\mathcal B$, and its Jacobian determinant lies in $[-482848398.2836,-482848398.2835]$ on $\mathcal B$. At every point of $\mathcal B$:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=2pt]
\item $a_0>0$, $g_0>0$, $H>0$ and $C>0$;
\item at each of the fourteen dates the three quit probabilities lie strictly between $0$ and $1$, the radicand $L^2+44M$ and the denominator $L+\sqrt{L^2+44M}$ of \eqref{ap:eq:branch} are positive, and the value of player $2$ exceeds its payoff from quitting;
\item the two inequalities \eqref{ap:eq:backguards} hold strictly for $(a_k,g_k)$, $k=0,\dots,23$, and $H-10g_{24}-5a_{24}g_{24}>0$, $C-a_{24}>0$;
\item $0<p_*<1$, the three inequalities \eqref{ap:eq:sologuards} hold strictly, $u_0>0$, $u_1>0$, $0<U<1$, and the two numbers $(u_1-4U)/(1-U)$ and $3U/(1-U)$ are positive;
\item the probability that nobody quits during one passage through the cycle lies strictly between $0$ and $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
A program evaluates $F$ and its partial derivatives on $\mathcal B$ in interval arithmetic: every number is an interval whose endpoints are integers divided by $10^{80}$, every operation rounds outward, a square root is enclosed by integer square roots, and a division by an interval that contains zero stops the program. For the uniqueness of the zero the program forms a fixed rational matrix $M_0$, an approximate inverse of the Jacobian matrix on the square, verifies that $M_0$ is invertible, that the rows of $I-M_0\,DF$ have absolute sums smaller than $1$ on $\mathcal B$, and that $\xi\mapsto\xi-M_0F(\xi)$ maps $\mathcal B$ into its interior, using the value of $F$ at the centre and the mean value theorem. So this map is a contraction of $\mathcal B$ in the maximum norm; its unique fixed point is the unique zero of $F$ in $\mathcal B$, because $M_0$ is invertible. The enclosure of the determinant of $DF$ is computed from the enclosures of the four partial derivatives. The inequalities (a) to (e) are comparisons of the lower endpoint of an interval with zero. All tests are comparisons of integers; decimal output is not used in any test. The formulas that the program evaluates are those of Section~\ref{ap:sec:formulas}, which are proved there; the program does not verify them. Appendix~\ref{app:code} lists the program.
\end{proof}

A second program, written in another language, with endpoints in $10^{-60}\mathbb Z$, the square of half-width $10^{-20}$ around the same centre and a fixed decimal matrix $M_0$, performs the same tests and passes them; it evaluates the same formulas, so it is a second implementation and not a second derivation.

\begin{proof}[Proof of Proposition~\ref{ap:prop:base}, existence of the cycle]
Take the zero of $F$ in $\mathcal B$. The equalities of (C1) to (C4) hold by construction. (C2): each date is a link because of \eqref{ap:eq:exit11}, \eqref{ap:eq:branch}, the propagation of coordinate $2$ and (b). (C3) and (C4): by (d), \eqref{ap:eq:sologuards} and \eqref{ap:eq:close}; the two closing values are $H$ and $C$, positive by (a). (C1) for $k\le23$ is (c). For $k\ge24$, $G\ge1$, $H>0$, $C>0$ and $a_k\le a_{24}$, $g_k\le g_{24}$ give $G(a_k,g_k)H+2a_k-10g_k-5a_kg_k\ge H-10g_{24}-5a_{24}g_{24}>0$ and $G(a_k,g_k)C-a_k+3g_k+6a_kg_k\ge C-a_{24}>0$. The digits displayed after the proposition are those of this zero, evaluated in multiprecision arithmetic; they agree with the enclosures that the certificates print and are not used in a proof. The bounds (K) for the base table are part of Lemma~\ref{ap:lem:cert2} below, whose cube contains the base table. For orientation: the probabilities that no opponent of player $0$, $1$, $2$, $3$ quits during one passage through the cycle are $0.136$, $0.129$, $0.090$ and $0.121$ to three digits, so the number $q$ of Lemma~\ref{ap:lem:crit} could be taken much smaller than the bound $0.64$ of Lemma~\ref{ap:lem:const}.
\end{proof}

\subsection{The certificate on the cube}\label{ap:sec:cubecert}

For a general table the construction of the map $F$ is the same, with the formulas of Section~\ref{ap:sec:cycle} in place of their base values: $a_0=w^{(1)}_3/\Delta_3$ and $g_0=w^{(1)}_0/\Delta_0$ with $\Delta_3=r_3(\{0,3\})-r_3(\{0\})$ and $\Delta_0=r_0(\{0,3\})-r_0(\{3\})$; $H$ and the affine dependence on $C$ from \eqref{ap:eq:E}; $p_*=w^{(15)}_3/r_3(\{2\})$; the values after the date of player $2$ from the first relation of \eqref{ap:eq:odds}; $U=u_0/r_0(\{3\})$; and $F$ from (C4). At a date with support $\{0,1,3\}$ the payoffs from quitting are $Q_0=c_{01}t+c_{03}u+c_{013}tu$, $Q_1=c_{10}s+c_{13}u+c_{103}su$, $Q_3=c_{30}s+c_{31}t+c_{301}st$ with $c_{ik}=r_i(\{i,k\})$ and $c_{ikl}=r_i(\{i,k,l\})-c_{ik}-c_{il}$. Solving $Q_3=y_3$ for $t$ and $Q_0=y_0$ for $u$ as functions of $s$ and substituting into $Q_1=y_1$ gives a quadratic equation $\mathsf As^2+\mathsf Bs+\mathsf C=0$ whose coefficients are polynomials in the entries and in $y$; at the base table $(\mathsf A,\mathsf B,\mathsf C)=(-11,L,M)$. The cycle uses the root $s=-2\mathsf C/(\mathsf B+\sqrt{\mathsf B^2-4\mathsf A\mathsf C})$.

\begin{lemma}[Certificate on the cube; computer-assisted]\label{ap:lem:cert2}
Let $a$, $b^\circ$, $d^\circ$ be as in Lemma~\ref{ap:lem:cert1} and let $\mathcal B'=\{|b-b^\circ|\le8\times10^{-17},\ |d-d^\circ|\le8\times10^{-17}\}$. For every table $r$ with $\|r-r^\circ\|\le7\times10^{-25}$ the map $F$ of $r$ is defined on $\mathcal B'$ and has exactly one zero there, and at every point of $\mathcal B'$:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=2pt]
\item $0<\rho<\frac7{10}$, $0<\sigma<\frac7{10}$, $0<a_0<\frac1{100}$, $0<g_0<\frac1{100}$, and the three quit probabilities of the first date with support $\{0,1,3\}$ exceed $\frac1{1000}$;
\item at each of the fourteen dates the three quit probabilities lie strictly between $0$ and $1$, $\mathsf B>0$ and $\mathsf B^2-4\mathsf A\mathsf C>0$, and the value of player $2$ exceeds its payoff from quitting;
\item for $k=0,\dots,23$ and $j\in\{1,2\}$, $E_j(a_{k+1},g_{k+1})>Q_j(\pi^{(k)})$; and for $V=H$ with $j=1$ and $V=C$ with $j=2$, $V>|\lambda_j|a_{24}+|\mu_j|g_{24}+|\kappa_j|a_{24}g_{24}+5(a_{24}+g_{24})$;
\item $0<p_*<1$; at the date of player $2$ the values of players $0,1,3$ exceed their payoffs from quitting; $u_0>0$, $u_1>0$, $0<U<1$, $H>0$, $C>0$;
\item $0.0006<H<0.001$, $1.88<C<1.89$, $p_*>0.36$ and $0.38<U<0.39$;
\item the probability that nobody quits during one passage through the cycle lies strictly between $0$ and $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
A program of the same kind as in Lemma~\ref{ap:lem:cert1}, with endpoints in $10^{-60}\mathbb Z$, in which each of the $56$ free entries is the interval of half-width $7\times10^{-25}$ around its base value and the four own rewards $r_i(\{i\})$ are exactly zero. The contraction test is carried out with a fixed decimal matrix $M_0$ and with the enclosures of $F$ at the centre and of $DF$ on $\mathcal B'$ over all tables of the cube; hence it holds for each table separately. The program reports the bound $0.474$ for the row sums of $|I-M_0\,DF|$. The seven inequalities of (e) are tested by the same program as strict inequalities between enclosures. Run with the radius $8\times10^{-25}$ in the place of $7\times10^{-25}$, the program stops at a test that fails.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ap:prop:cube}, and of the bounds \textup{(K)} in Proposition~\ref{ap:prop:base}]
The sign conditions \eqref{ap:eq:signs} hold on the cube, since they hold for the base table with a margin of at least $1$. Take the zero of $F$ in $\mathcal B'$. As in the proof of Proposition~\ref{ap:prop:base}, (b), (d) and the construction give (C2), (C3), (C4). (C1) for $k\le23$ is the first part of (c). For $k\ge24$: $G\ge1$ and $V>0$ give $E_j(a_{k+1},g_{k+1})\ge V-|\lambda_j|a_{k+1}-|\mu_j|g_{k+1}-|\kappa_j|a_{k+1}g_{k+1}$; the payoff from quitting satisfies $Q_j(\pi^{(k)})\le5(a_k+g_k)$, since every entry is at most $5$ in absolute value and somebody else quits with probability at most $a_k+g_k$; and the odds decrease in $k$. So the second part of (c) gives (C1). The bounds (K) are (a) and (e).
\end{proof}

\subsection{Persistence}\label{ap:sec:ift}

\begin{proof}[Proof of Proposition~\ref{ap:prop:ift}]
Consider $F$ as a function of $(b,d)$ and of the $56$ free entries of $r$, near the zero $(b^*,d^*)$ of Lemma~\ref{ap:lem:cert1} and the base table. It is a composition of the following maps, each continuously differentiable near the point in question. The quantities $\rho,\sigma,\lambda_j,\mu_j,\kappa_j$ and $G$ are rational in the entries with denominators $\Delta_3$, $\Delta_0$, $1-\rho$, $1-\sigma$, $1-\rho\sigma$, which do not vanish near the base table. The payoffs from quitting and the relations \eqref{ap:eq:odds} are polynomial in the entries and rational in the probabilities, with denominators $1-p_i>0$. Each of the thirteen inversions solves the system $Q_0=y_0$, $Q_1=y_1$, $Q_3=y_3$ for $(s,t,u)$; at the base solution the Jacobian determinant of $(s,t,u)\mapsto(Q_0,Q_1,Q_3)$ is not zero, because the elimination of Section~\ref{ap:sec:formulas} solves for $t$ with the coefficient $2$, for $u$ with the coefficient $-4(1-t)\ne0$, and leaves an equation in $s$ whose derivative at the root is $-\sqrt{L^2+44M}/(8(1-t))\ne0$ by Lemma~\ref{ap:lem:cert1}(b). By the implicit function theorem the solution $(s,t,u)$ is a continuously differentiable function of $y$ and of the entries. The remaining steps divide by $r_3(\{2\})$, $r_0(\{3\})$, $1-p_*$, $1-U$ and by a product of probabilities of survival, all nonzero.

The Jacobian determinant of $F$ with respect to $(b,d)$ at $(b^*,d^*)$ and the base table is not zero, by Lemma~\ref{ap:lem:cert1}. By the implicit function theorem there are $\delta'>0$ and a continuous map $r\mapsto(b(r),d(r))$ on $\{\|r-r^\circ\|<\delta'\}$ with $F=0$ and $(b(r^\circ),d(r^\circ))=(b^*,d^*)$. All quantities of the construction are continuous in $r$ along this map. At the base table the finitely many inequalities of Lemma~\ref{ap:lem:cert2}(a) to (e) hold strictly, with $\frac7{10}$ and $\frac1{100}$ in (a); hence they hold for $\|r-r^\circ\|<\delta$ with some $0<\delta\le\min\{\delta',1\}$, and so do the sign conditions \eqref{ap:eq:signs}. As in the proof of Proposition~\ref{ap:prop:cube} they imply (C1) to (C4) and the bounds (K).
\end{proof}

The proof uses the two certificates at the base table only. It does not give a value of $\delta$.

\subsection{The second cycle and the certificate on the strip}\label{ap:sec:second}

For the tables $r^{\tau,e}$ of Section~\ref{sec:bench} the cycle is parametrized from its end. Let $\mathsf u,\mathsf w>0$ be the odds of players $0$ and $1$ at the date with support $\{0,1\}$. With $r_1(\{0,1\})=-1+\tau$, the values of players $0$ and $1$ before this date are $3\mathsf w/(1+\mathsf w)$ and $-(1-\tau)\mathsf u/(1+\mathsf u)$, and their values after it are $5\mathsf w$ and $\tau\mathsf u$, by \eqref{ap:eq:odds}. The value of player $2$ after this date is set to zero, and the value $\zeta$ of player $3$ after it is determined by $\mathsf u$, $\mathsf w$ and the odds of player $0$ at the last date with support $\{0,1,3\}$, which are fixed at $0.182407370108286$.
 The date of player $2$, with quit probability $\zeta/3$, and the stretch of player $3$ are as in Section~\ref{ap:sec:formulas}; they return the pair $(H',C')$. From the values before the date with support $\{0,1\}$ the cycle is then followed backwards in time through the ten dates with support $\{0,1,3\}$, the two dates with support $\{0,3\}$ and the two dates with support $\{0,1,3\}$: at a date with support $\{0,1,3\}$ the values $(x_0,x_1,x_3)$ after the date determine its odds through the active players' relations in \eqref{ap:eq:odds}, which reduce to a quadratic equation for the odds of player $0$,
\begin{gather*}
(10+5x_0+30\tau)\,z_0^2+(20+11x_0-5x_3-30x_1+6\tau)\,z_0+(2x_0-10x_3-6x_1)=0,\\
z_3=\frac{\tau z_0-x_1}{2+z_0},\qquad z_1=\frac{x_0+6z_3}{5},
\end{gather*}
of which the cycle uses the root $z_0=-2\mathsf E/(\mathsf B+\sqrt{\mathsf B^2-4\mathsf K\mathsf E})$ in the notation $\mathsf Kz_0^2+\mathsf Bz_0+\mathsf E=0$; at a date with support $\{0,3\}$ the odds are $z_0=x_3/2$ and $z_3=-x_0/6$. The values before the first of these fourteen dates determine $a_0$, $g_0$, $H$ and $C$ as in Section~\ref{ap:sec:cert}, and the closing equations are $F_\tau(\mathsf u,\mathsf w)=(H'-H,C'-C)=0$. In the backward sequence, the first inequality of \eqref{ap:eq:backguards} becomes $G(a,g)H+(2-\tau)a-10g-5ag\ge0$, because the payoff of player $1$ from quitting involves $r_1(\{0,1\})$; the second is unchanged.

\begin{lemma}[Certificate on the strip; computer-assisted]\label{ap:lem:cert3}
For each integer $n$ with $-400\le n\le160$ and every $\tau$ in the cell $[(2n-1)10^{-6},(2n+1)10^{-6}]$, the map $F_\tau$ has exactly one zero in a square of half-width $5\times10^{-7}$ around a centre that depends on $n$, and at this zero the $205$ strict inequalities described in the proof of Proposition~\ref{ap:prop:strip} hold, with $e_{2,\{0,1,2\}}=e_{2,J}=0.001$ in the payoff of player $2$ from quitting. The cells cover $[-0.000801,0.000321]$.
\end{lemma}

\begin{proof}
A program in interval arithmetic with endpoints in $10^{-75}\mathbb Z$ and outward rounding. On each cell $\tau$ is an interval; every quantity is enclosed both by direct interval evaluation and by its value at the centre of the cell plus enclosures of its partial derivatives over the cell times the deviations, and the two enclosures are intersected. The contraction test is that of Lemma~\ref{ap:lem:cert1}, for all $\tau$ of the cell at once; the centres are decimal numbers found numerically, and a centre is accepted only through this test. All the squares lie in the region $\mathsf u>0.13$, $\mathsf w>0.30$, so that the two unknowns are positive. The $561$ cells have common endpoints, which are compared as exact fractions. The equalities of the links hold identically by the construction of the cycle, as shown in Section~\ref{ap:sec:formulas} and above; the program tests the inequalities. The smallest lower bound of a tested quantity over all cells is $1.4\times10^{-6}$.
\end{proof}

\section{Computer-assisted steps and programs}\label{app:code}

The programs are in the folder \texttt{code} of the repository named in Section~\ref{sec:how}. The file \texttt{code/README.md} gives, for each program, its command, the statement that it supports and the last line that it prints. The payoff table of the game is the file \texttt{code/payoffs\_201\_9668.json}. The saved output of a program is in the folder \texttt{code/outputs}, in the file with the name of the program and the ending \texttt{.txt}; for the three JavaScript programs that have a Python program of the same name, \texttt{\_js} is added to the name. The programs for steps of proofs use exact rational arithmetic, or interval arithmetic in which the endpoints are integers divided by a fixed power of ten and every rounding is outward; none uses floating-point numbers for a step of a proof. A \emph{cover by boxes} is a finite family of products of intervals whose union contains a stated set of quit probabilities or odds; on each box the program verifies an inequality. A \emph{contraction test} shows that a map $F$ of two unknowns has exactly one zero in a square: with a fixed invertible matrix $M_0$ it verifies, on the whole square, that the rows of $I-M_0\,DF$ have absolute sums smaller than one and that $\xi\mapsto\xi-M_0F(\xi)$ maps the square into its interior. The reduction of each step to such a computation is done by hand in the statement named in the first column.

Table~\ref{fr:tabC1} lists the steps on which the proof of Theorem~\ref{thm:exact} depends, Table~\ref{fr:tabC2} those on which the proofs of Theorem~\ref{thm:approx} and Proposition~\ref{ap:prop:strip} depend, and Table~\ref{fr:tabC4} those on which the proof of Proposition~\ref{bn:prop:family} depends. Table~\ref{fr:tabC3} lists computations that are stated in the text and on which no proof depends, or which can be checked by hand. Each entry of the last column ends with the names of the programs.

\begin{table}[ht]
\centering
\caption{Computer-assisted steps of the proof of Theorem~\ref{thm:exact}.}\label{fr:tabC1}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.57\textwidth}@{}}
\toprule
Step and statement & Used in & What is covered; counts; arithmetic; programs\\
\midrule
Nobody quits with probability one at a reached date (base table): Lemma~\ref{ex:cert} & Step~1 of Section~\ref{sec:overview}; Lemmas~\ref{ex:nocert} and~\ref{ex:cap} & For each player assumed to quit with probability one, the cube $[0,1]^3$ of the quit probabilities of the other three players: covers of $15$, $36$, $14$ and $19$ boxes, $84$ in total, obtained by bisection to depths $6$, $8$, $6$ and $9$. On each box some player gains more than $\frac15$ by a change of its action at that date; the gains are affine in each variable and are evaluated at the vertices. Exact rational arithmetic. Program: \texttt{cover\_no\_certain\_quitter.py}.\\
Increase of $F$ at a date with support $\{0,1,3\}$ (base table): Lemma~\ref{ex:cover} & Step~7 of Section~\ref{sec:overview}; Lemma~\ref{ex:F11} & The box $[0,\frac32]\times[0,3]\times[\frac1{20},2]$ of the odds $(a,b,d)$ of players $0$, $1$, $3$: on $329$ boxes, $4$ times the increase of $F$ for the base table exceeds one tenth of the sum of the odds; $94$ boxes are excluded because one of the four bounds on the values after the date fails on them. Bisection to depth at most $19$. The program also asserts seven arithmetic identities and inequalities, among them the three values at $d=\frac1{20}$ that the proof of Lemma~\ref{ex:F11} uses for small odds of player $3$. The formula for the increase is compared with the one-date equations on a grid of $27$ points, which suffices by degree. Exact rational arithmetic; two programs in two languages with the same counts. Programs: \texttt{cover\_increase\_F.py}, \texttt{cover\_increase\_F.js}.\\
Lower bound $Y_3>-\frac16$ on the value of player $3$ (base table): proof of Proposition~\ref{ex:wall3} & Step~2 of Section~\ref{sec:overview}; Proposition~\ref{ex:wall3} & An identity for one polynomial in two odds and a parameter, on a grid of $27$ points, which suffices by degree; its values at two points; sign conditions on its coefficients; $32$ checks in exact rational arithmetic. Can be checked by hand. Program: \texttt{check\_value3\_bound.py}.\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Computer-assisted steps of the proofs of Theorem~\ref{thm:approx} and Proposition~\ref{ap:prop:strip}.}\label{fr:tabC2}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.57\textwidth}@{}}
\toprule
Step and statement & Used in & What is covered; counts; arithmetic; programs\\
\midrule
Closing cycle of the base table: Lemma~\ref{ap:lem:cert1} & Propositions~\ref{ap:prop:base} and~\ref{ap:prop:ift} & The square of half-width $10^{-30}$ around the stated centre in the two unknowns: contraction test, enclosure of the determinant, and the strict inequalities (a) to (e) of the lemma, among them those of $14$ dates with support $\{0,1,3\}$ and of $24$ dates of the backward sequence with two inequalities, one for each of the players $1$ and $2$, for all earlier dates. Intervals with endpoints in $10^{-80}\mathbb Z$, rounded outward. Program: \texttt{certify\_base\_cycle.py}.\\
The same, second implementation & none (confirmation of Lemma~\ref{ap:lem:cert1}) & The square of half-width $10^{-20}$ around the same centre; the same tests on the same formulas. Endpoints in $10^{-60}\mathbb Z$. Program: \texttt{certify\_base\_cycle.js}.\\
Closing cycle for all tables of the cube: Lemma~\ref{ap:lem:cert2} & Proposition~\ref{ap:prop:cube}; Theorem~\ref{thm:approx}; bounds (K) & All tables whose $56$ free entries are within $7\times10^{-25}$ of the base table, as intervals, and the square of half-width $8\times10^{-17}$ in the two unknowns: contraction test for all tables at once (row sums at most $0.474$) and the strict inequalities (a) to (f) of the lemma. Endpoints in $10^{-60}\mathbb Z$. With the radius $8\times10^{-25}$ the program stops at the test that the square is mapped into itself; that output is saved as \texttt{certify\_cube\_8e-25.txt}. Program: \texttt{certify\_cube.js}.\\
Second cycle on the strip: Lemma~\ref{ap:lem:cert3} & Proposition~\ref{ap:prop:strip} & $561$ cells of length $2\times10^{-6}$ that cover $-0.000801\le\tau\le0.000321$; in each cell a contraction test on a square of half-width $5\times10^{-7}$ and $205$ strict inequalities, with the two entries of player $2$ at their upper end $0.001$. Endpoints in $10^{-75}\mathbb Z$. Smallest tested margin above $1.4\times10^{-6}$. The second program reads the output of the first and checks the number of cells, that every cell passed with $205$ tests, and that neighbouring cells have a common endpoint, compared as fractions. Programs: \texttt{certify\_strip.js}, \texttt{check\_strip\_cells.py}.\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Computer-assisted steps of the proof of Proposition~\ref{bn:prop:family}.}\label{fr:tabC4}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.57\textwidth}@{}}
\toprule
Step and statement & Used in & What is covered; counts; arithmetic; programs\\
\midrule
Nobody quits with probability one at a reached date: Lemma~\ref{ex:cert} & Lemma~\ref{bn:basic} & The cover by $84$ boxes of Table~\ref{fr:tabC1}, for the base table. On each box the gain exceeds $\frac15$, and the proof uses this margin with $\eta=\frac1{100}$ as in Lemma~\ref{ex:nocert}. Program: \texttt{cover\_no\_certain\_quitter.py}.\\
Lower bound $Y_3>-\frac16$ on the value of player $3$: proof of Proposition~\ref{ex:wall3} & Lemma~\ref{bn:wall3} & The polynomial computation of Table~\ref{fr:tabC1}, for the base table; the terms that the nine entries add are bounded in the text. Can be checked by hand. Program: \texttt{check\_value3\_bound.py}.\\
Increase of $F$ at a date with support $\{0,1,3\}$ (family): Lemma~\ref{bn:cover} & Lemma~\ref{bn:F11} & The box $[0,\frac32]\times[0,3]\times[\frac1{20},2]$ of the odds $(a,b,d)$ of players $0$, $1$, $3$: on $329$ boxes, $4$ times the increase of $F$ for the base table exceeds one tenth of the sum of the odds; $94$ boxes are excluded because at all of their points one of $5b-6d<-4$, $5b-6d>3$, $(2+a)d-\frac1{100}a>4$, $2a+b+5ab>3$ holds; $85$ of them are excluded by the first inequality and $9$ by the fourth. Bisection to depth at most $19$. The programs are those of Lemma~\ref{ex:cover} with the third test changed. Exact rational arithmetic; two programs in two languages with the same counts. Programs: \texttt{cover\_increase\_F\_family.py}, \texttt{cover\_increase\_F\_family.js}.\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Computations on which no proof depends, or which can be checked by hand.}\label{fr:tabC3}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.57\textwidth}@{}}
\toprule
Computation & Where & What is computed; programs\\
\midrule
Table~\ref{tab:game} & Section~\ref{sec:game} & Comparison of the printed table, entry by entry, with the payoff file of the game, and the facts about the table that are stated in Sections~\ref{sec:intro} to~\ref{sec:game}, with the signs of the entries that Section~\ref{sec:approx} uses; $16$ checks. Program: \texttt{check\_payoff\_table.py}.\\
Formulas of the closing cycles & Appendix~\ref{app:shoot} & Symbolic verification, from the table, of the formulas of Sections~\ref{ap:sec:formulas}, \ref{ap:sec:cubecert} and~\ref{ap:sec:second}: the backward sequence for a general table, the dates with support $\{0,1,3\}$ and their quadratic equations, also for a general table, the date of player $2$, the stretch, the identities \eqref{ap:eq:surplus}, and the formulas of the second cycle. These can be checked by hand. Program: \texttt{check\_cycle\_formulas.py}.\\
Three example profiles & Table~\ref{ap:tab:examples} & Regret at date $1$ and the largest regret over all dates of the period, rounded upward, of three periodic profiles with rational quit probabilities, in exact rational arithmetic; the profiles are the files \texttt{example\_period52.json}, \texttt{example\_period79.json} and \texttt{example\_period107.json}. No proof depends on it. Program: \texttt{regret\_example\_profiles.py}.\\
Profiles $\sigma_{N,\eta}$ & Section~\ref{ap:sec:examples}; Proposition~\ref{ap:prop:base} & Multiprecision evaluation of the closing cycle of the base table and of the regret of the profiles for $\varepsilon$ from $\frac12$ to $10^{-12}$, and for six nearby tables. Illustration; no proof depends on it. Program: \texttt{cycle\_profiles\_mp.py}, with the module \texttt{cycle\_mp.py}.\\
Identities and constants of Appendix~\ref{app:bench} & Appendix~\ref{app:bench} & Symbolic verification, from the table with the nine entries as symbols, of the formulas \eqref{bn:eq:change} at all fifteen sets, of the polynomial identities used in Sections~\ref{bn:sec:walls} to~\ref{bn:sec:drift}, and of the numerical constants stated there: $468$, $46$, $64$ and $53$ checks in exact arithmetic, $631$ in all, none failed. These are checks of identities and of constants; they can be verified by hand, and no proof depends on them. Two of the programs also run random searches, three in all; these are controls and prove nothing. The programs need the Python package \texttt{sympy}. Programs: \texttt{check\_family\_values.py}, \texttt{check\_family\_activity.py}, \texttt{check\_family\_forms.py}, \texttt{check\_family\_successors.py}, with the module \texttt{check\_family\_common.py}.\\
Escape-game test & Section~\ref{sec:lit} & $80$ systems of polynomial equations and inequalities, decided by the solver Z3 in two encodings; no certificate. No proof depends on it. Program: \texttt{check\_escape\_game.py}.\\
\bottomrule
\end{tabular}
\end{table}

\clearpage

\section{Exact nonexistence on a nine-coordinate box}\label{app:bench}

Theorem~\ref{thm:exact} holds on a neighbourhood of the base table whose size is not computed. In
this appendix we prove the absence of an exact equilibrium on an explicit set of tables: the family
of Section~\ref{sec:bench}, in which nine entries vary and the other $47$ keep their base values.
The proof follows Appendix~\ref{app:exact} step by step. A step of that appendix in which none of
the nine entries occurs is cited; every step in which one of them occurs is proved again, with
explicit constants. The two numbers of Definition~\ref{ex:eta} that are not evaluated in
Appendix~\ref{app:exact} are not used here: the two systems of Lemmas~\ref{ex:guard}
and~\ref{ex:orthant} are replaced by one system that is treated by hand (Lemma~\ref{bn:guard}).
The cover of Lemma~\ref{ex:cover} is replaced by a cover with a wider test of exclusion
(Lemma~\ref{bn:cover}). The notation is that of Appendix~\ref{app:exact}, and $J=\{0,1,2,3\}$ as
in Section~\ref{sec:bench}.

\subsection{Statements and conventions}\label{bn:sec:setup}

Recall the tables $r^{\tau,e}$ of Section~\ref{sec:bench}:
$r^{\tau,e}_1(\{0,1\})=-1+\tau$, $r^{\tau,e}_i(S)=r^{\circ}_i(S)+e_{i,S}$ for the eight pairs
$(i,S)$ with $i\in J$ and $S\in\{\{0,1,2\},J\}$, and all other entries as in the base table.

\begin{proposition}[One coordinate]\label{bn:prop:line}
Let $|\tau|\le\tfrac1{100}$ and let $r$ be the table that differs from the base table only in the
entry $r_1(\{0,1\})=-1+\tau$. For every $\nu\in\R^4$ with $\nu_i<0$ for some $i$, the game
$(r,\nu)$ has no Nash equilibrium in independent strategies.
\end{proposition}

\begin{proposition}[Nine coordinates]\label{bn:prop:box}
Let $r$ be a table that differs from the base table only in the nine entries
\[
 r_1(\{0,1\}),\qquad r_i(\{0,1,2\})\ \ (i\in J),\qquad r_i(J)\ \ (i\in J),
\]
each by at most $0.001$; that is, $r=r^{\tau,e}$ with $|\tau|\le0.001$ and $|e_{i,S}|\le0.001$ for
all eight pairs $(i,S)$. For every $\nu\in\R^4$ with $\nu_i<0$ for some $i$, the game $(r,\nu)$
has no Nash equilibrium in independent strategies.
\end{proposition}

When $\nu_i\ge0$ for every $i$, the profile in which nobody ever quits is an equilibrium, for every
table (Proposition~\ref{ex:main}(i)). Both propositions are special cases of the following
statement, which is what we prove.

\begin{proposition}\label{bn:prop:family}
Let $|\tau|\le\tfrac1{100}$ and $|e_{i,S}|\le\tfrac1{1000}$ for all eight pairs $(i,S)$, and let
$\nu\in\R^4$ have a negative coordinate. Then the game $(r^{\tau,e},\nu)$ has no Nash equilibrium
in independent strategies.
\end{proposition}

\paragraph{Conventions.} Throughout this appendix
\[
 \delta=\tfrac1{100},\qquad \zeta=\tfrac1{1000},\qquad e_i=e_{i,\{0,1,2\}},\qquad f_i=e_{i,J}
 \qquad(i\in J),
\]
$|\tau|\le\delta$, $|e_i|\le\zeta$, $|f_i|\le\zeta$, the table is $r=r^{\tau,e}$, and $\nu$ has a
negative coordinate. A table of this kind is called a table \emph{of the family}. The polynomials
$A_i,B_i,C_i,H_i$ of Section~\ref{ex:sec:setup} are those of $r$, and the same symbols with the
mark $^{\circ}$ are those of the base table, which are listed there. The nine entries enter them as
follows; this is read off from the definitions.
\begin{equation}\label{bn:eq:change}
\begin{aligned}
 H_0&=H_0^{\circ}+bc\,(e_0+f_0d), & A_0&=A_0^{\circ}+bc\,(e_0+f_0d),\\
 H_1&=H_1^{\circ}+\tau a+ac\,(e_1+f_1d), & A_1&=A_1^{\circ}+\tau a+ac\,(e_1+f_1d),\\
 H_2&=H_2^{\circ}+ab\,(e_2+f_2d), & A_2&=A_2^{\circ}+ab\,(e_2+f_2d),\\
 H_3&=H_3^{\circ}+(f_3-e_3)\,abc, & A_3&=A_3^{\circ}+f_3\,abc,
\end{aligned}
\end{equation}
$C_i=C_i^{\circ}$ for $i=0,1,2$, and $B_i=B_i^{\circ}+abc\,(e_i+f_id)$ for $i\ne1$,
$B_1=B_1^{\circ}+\tau ab+abc\,(e_1+f_1d)$. Two consequences are used all the time.
\begin{enumerate}[label=\textup{(F\arabic*)},nosep]
\item The entry $\tau$ occurs only in $H_1$, $A_1$ and $Q_1=A_1/D_{-1}$, at the supports that
contain player $0$, and in $B_1$ at the supports that contain players $0$ and $1$. At a support
without player $0$ it does not occur at all.
\item At a support other than $\{0,1,2\}$ and $J$ the eight entries $e_i,f_i$ occur only in
polynomials of a player who is not active: of player $0$ at $\{1,2\}$ and $\{1,2,3\}$, of player
$1$ at $\{0,2\}$ and $\{0,2,3\}$, and of player $2$ at $\{0,1\}$ and $\{0,1,3\}$. The supports
$\{0,1,2\}$, $\{0,2\}$ and $\{1,2\}$ do not occur (Lemma~\ref{bn:wall2}), and $J$ does not occur at
late dates (Proposition~\ref{bn:Lpos}).
\end{enumerate}
When a statement of Appendix~\ref{app:exact} is proved there by estimates in which the table enters
only through entries and polynomials that, by \eqref{bn:eq:change}, are the same for $r$ and for
the base table, its proof applies to $r$ with $\eta=0$ and $\varepsilon=0$; we then say that the
statement \emph{holds with $\eta=0$}, and we name the entries on which it depends. The statements
of Appendix~\ref{app:exact} are formulated for the tables of $\mathcal N_\eta$ with
$\eta\le\eta_*$, and a table of the family need not be one of them; so each time we refer to the
proof and not only to the statement.

\paragraph{The constants of Definition~\ref{ex:const}.} For a table of the family
$\lambda=\alpha=\tfrac32$, $\mu=0$, $u=1$, $\kappa=3$, $\bar\alpha=\tfrac12$ and
$\bar\beta=\tfrac23$, as for the base table, because the entries that define them are not among
the nine. We take $v=\tfrac12$ (the shift $30\eta$ of Definition~\ref{ex:const} is not needed
here, see the proof of Lemma~\ref{bn:phi}), and
\begin{equation}\label{bn:eq:consts}
 \omega=\tfrac1{200},\qquad \theta=1+\max\{-\tau,0\},\qquad \chi=\tfrac{21}2\max\{\tau,0\} .
\end{equation}
So $G(V)=V_2+\tfrac32V_0$ and $\Phi(V)=V_3-V_1+\tfrac12V_0$, the regions $\mathcal C$ and
$\mathcal O$ are those of Section~\ref{ex:sec:active3} with $\alpha=\tfrac32$ and
$\omega=\tfrac1{200}$, and $\Psi(V)=V_1+\theta V_3$. In place of the weights $w$ of
Definition~\ref{ex:const} we use the linear form
\begin{equation}\label{bn:eq:L}
 L(V)=3V_0+21V_1+10V_2+(25-\chi)\,V_3 ,
\end{equation}
which differs from the form of the base table in one weight and only for $\tau>0$; the three
statements about it (Lemmas~\ref{bn:Lrec}, \ref{bn:Lfull} and~\ref{bn:Pneg}) are proved in full.
The identities \eqref{ex:eq:scores} hold with equality:
$G(r(\{3\}))=G(r(\{1\}))=\Phi(r(\{0\}))=\Phi(r(\{1\}))=0$, and \eqref{ex:eq:theta} holds:
\begin{equation}\label{bn:eq:theta}
 r_1(\{0,1\})+\theta\,r_3(\{0,3\})=\tau+\max\{-\tau,0\}\ge0,\qquad
 \Psi(r(\{2\}))=3\max\{-\tau,0\}\ge0 .
\end{equation}

\subsection{Certain quitters, absorption, and bounds on the values}\label{bn:sec:cert}

\begin{lemma}\label{bn:basic}
Consider an equilibrium in independent strategies of the game $(r,\nu)$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Every date is reached, $p_i(t)<\tfrac{255}{256}$ for all $i$ and $t$, the game ends with
probability one, and $\sum_th(t)=\infty$.
\item Every $Y(t)$ is an average of vectors $r(S)$. Hence
$Y_0,Y_3\in[-4,3]$, $Y_2\in[-4,4]$ and $Y_1\in[-4-\zeta,4]$. If no date $m\ge t$ has support $J$,
then $Y_1(t)\ge-4$.
\end{enumerate}
\end{lemma}
\begin{proof}
The table $r$ belongs to $\mathcal N_\eta$ with $\eta=\tfrac1{100}$. The proofs of
Lemmas~\ref{ex:nocert}, \ref{ex:absorb} and~\ref{ex:cap} use the number $\eta$ only through the
inequalities $\tfrac15-2\eta>0$, $\tfrac15-2\eta-\tfrac{9}{256}>0$ and
$\tfrac15-2\eta-\tfrac{17}{256}>0$, through the bound $4+\eta$ on the absolute values of the
entries, and through the bound $\tfrac{17}{256}$ for $\tfrac1{256}(16+4\eta)$; all of these hold
for $\eta=\tfrac1{100}$. They rest on Lemma~\ref{ex:cert}, which is a statement about the base
table. This gives (i) and the first sentence of (ii). The intervals follow from the entries:
those of the base table lie in $[-4,3]$ for players $0$ and $3$ and in $[-4,4]$ for players $1$
and $2$; the entries at $\{0,1,2\}$ are $2+e_0$, $3+e_1$, $-3+e_2$, $2+e_3$ and stay inside these
intervals, the entries at $J$ are $-2+f_0$, $-4+f_1$, $-2+f_2$, $f_3$, of which only
$r_1(J)\ge-4-\zeta$ can leave them, and $r_1(\{0,1\})=-1+\tau$. The set $J$ can quit only at a date
with support $J$; if there is no such date from $t$ on, $Y(t)$ is an average of vectors $r(S)$ with
$S\ne J$.
\end{proof}

As in Appendix~\ref{app:exact} we suppose from now on that an equilibrium in independent
strategies exists, delete the idle dates, and number the remaining dates $n=1,2,\dots$; the
relations (R1)--(R4) of Lemma~\ref{ex:rel} hold at every date (that lemma holds for every table),
all odds are below $255$, and \eqref{ex:eq:div} holds. The aim is a contradiction.

\subsection{Two bounds on the values, and bounds on the odds}\label{bn:sec:walls}

At a date with support $J$ the polynomials of players $1$ and $2$ are, by \eqref{bn:eq:change},
\begin{align}
 H_1&=(2a+1+e_1a)\,c-\bigl[(6a-2-f_1a)\,c+a+2\bigr]\,d+\tau a,\label{bn:eq:h1}\\
 H_2&=6(1-a)\,d-5a-b\,E_2,\qquad E_2=(3-2a-f_2a)\,d+(7-e_2)\,a+4 .\label{bn:eq:h2}
\end{align}

\begin{lemma}\label{bn:dcap}
Consider a date with support $J$. If $a\ge\tfrac45$, then $d<\tfrac{36}{25}$ and $E_2>0$. If
$X_2\ge-4$, then $a<1$. If $X_2>0$, then $a<\tfrac45$, $E_2>4$ and $6(1-a)d>5a+4b$.
\end{lemma}
\begin{proof}
All players are active, so $H_1=X_1\ge-4-\zeta$ by Lemma~\ref{bn:basic}. Let $a\ge\tfrac45$. Then
$6a-2-f_1a>0$, and \eqref{bn:eq:h1} gives
\[
 d\le\frac{(2a+1+\zeta a)\,c+4+\zeta+\delta a}{(6a-2-\zeta a)\,c+a+2}
 \le\max\Bigl\{\frac{2a+1+\zeta a}{6a-2-\zeta a},\ \frac{4+\zeta+\delta a}{a+2}\Bigr\} .
\]
Both quotients decrease in $a$, and at $a=\tfrac45$ they are smaller than $0.93$ and $1.432$. So
$d<\tfrac{36}{25}$. If $3-2a-f_2a\ge0$, then $E_2\ge4$; otherwise
$(2a-3+f_2a)\,d<\tfrac{36}{25}(2.001\,a-3)<(7-\zeta)a+4$, so $E_2>0$. Hence
$H_2\le6(1-a)d-5a$, which is at most $-5$ for $a\ge1$ and at most
$\tfrac65\cdot\tfrac{36}{25}-4<0$ for $\tfrac45\le a<1$. This proves the second and the third
statement, since $X_2=H_2$; and for $a<\tfrac45$ we have $3-2a-f_2a>0$, so $E_2>4$, and $H_2>0$
gives $6(1-a)d>5a+4b$.
\end{proof}

\begin{lemma}\label{bn:wall2}
$Y_2(n)>0$ for every $n$. No date has support $\{2\}$, $\{0,2\}$, $\{1,2\}$ or $\{0,1,2\}$.
\end{lemma}
\begin{proof}
We follow the proof of Proposition~\ref{ex:wall2}. Put $K=A_2+C_2$, so that $H_2=2A_2-K$. By
\eqref{bn:eq:change} and the formulas for the base table given there,
\begin{equation}\label{bn:eq:K}
 K=a+2b+(1+e_2)\,ab+(5-6a+f_2a)\,bd,\qquad C_2=3a+3b+4ab-(1-a)(3-4b)\,d .
\end{equation}
\emph{Step 1: if player $2$ is inactive at a date and $Y_2\le0$, then $C_2>0$, hence
$X_2=DY_2-C_2<DY_2$.} Suppose $C_2\le0$. By (R3), $A_2\le D_{-2}Y_2\le0$, so $K\le0$. At the
supports $\{0\}$, $\{1\}$, $\{0,1\}$, $C_2=3a+3b+4ab>0$. At $\{3\}$, $A_2=3d>0$. At $\{0,3\}$ and
$\{1,3\}$, $K=a$ and $K=2b+5bd$. At $\{0,1,3\}$, $C_2\le0$ requires $(1-a)(3-4b)>0$; since $a>1$ and
$b>\tfrac34$ contradict $2a+b+5ab=X_3\le3$, we have $a<1$ and $b<\tfrac34$. Player $1$ is active,
so $\tau a-(2+a)d=H_1\ge-4-\zeta$ and $d\le(4+\zeta+\delta a)/(2+a)\le2+\tfrac12\zeta$. Then
$3a\le(1-a)(3-4b)d\le3(1-a)(2+\tfrac12\zeta)$ gives $a<0.667$, so $5-6a+f_2a>0$ and $K>0$ by
\eqref{bn:eq:K}. In every case we have a contradiction.

\emph{Step 2: if player $2$ is active at a date with support other than $\{2\}$ and $Y_2\le0$,
then $K>0$, hence $X_2=H_2=2D_{-2}Y_2-K<2Y_2$.} The support is not $\{2,3\}$, because there
$Y_2=3d/(1+d)>0$. At $\{0,2\}$, $\{1,2\}$, $\{0,1,2\}$, $\{0,2,3\}$ and $\{1,2,3\}$ the last term
of $K$ in \eqref{bn:eq:K} is zero or equal to $5bd$, and $K>0$. At $J$, $X_2=2D_{-2}Y_2-K$ and $X_2\ge-4$, so $a<1$
by Lemma~\ref{bn:dcap}. If $a<\tfrac45$, then $5-6a+f_2a>0$ and $K>0$. If $\tfrac45\le a<1$, then
$d<\tfrac{36}{25}$ and $(6a-5-f_2a)\,bd\le(1+\zeta)\tfrac{36}{25}\,b<2b$, so $K>a>0$.

\emph{Steps 3 and 4.} With Steps 1 and 2, Steps 3 and 4 of the proof of
Proposition~\ref{ex:wall2} apply word for word; they use \eqref{ex:eq:div}, the boundedness of
$Y_2$, and the entries $r_1(\{2\})=-3$ and $r_1(\{1,2\})=-2$, which are those of the base table.
So $Y_2(n)>0$ for all $n$. A date with support $\{2\}$ would have $Y_2=0$, and at $\{0,2\}$,
$\{1,2\}$, $\{0,1,2\}$ we have $X_2=H_2=-5a-4b-(7-e_2)ab<0$.
\end{proof}

\begin{lemma}\label{bn:wall3}
$Y_3(n)>-\tfrac16$ for every $n$.
\end{lemma}
\begin{proof}
We follow the proof of Proposition~\ref{ex:wall3}. Let $M=\sup_n(-Y_3(n))\le4$ and suppose
$M\ge\tfrac16$. Consider a date with $Y_3<0$. Its support is not $\{3\}$ (there $Y_3=0$), and it
contains player $2$: otherwise $Y_3\ge Q_3$ and $A_3=a+2b+3ab\ge0$. By Lemma~\ref{bn:wall2} it is
one of $\{2,3\}$, $\{0,2,3\}$, $\{1,2,3\}$, $J$, and players $2$ and $3$ are active:
$Y_3=Q_3$, $X_3=H_3\ge-M$, $X_2=H_2>0$. By \eqref{bn:eq:change},
\begin{gather*}
 A_3=P-Q'c,\qquad H_3=R-S'c,\qquad P=a+2b+3ab,\qquad R=2a+b+5ab,\\
 Q'=4+3a+4b-f_3ab,\qquad S'=7+2a+4b+(2+e_3-f_3)\,ab .
\end{gather*}
\emph{Bounds on $a$ and $b$.} We claim $a<\tfrac49$ and $b<2$. If $a>0$, then $a<1$: at $J$ by
Lemma~\ref{bn:dcap}, and at $\{0,2,3\}$ because $H_2=6(1-a)d-5a>0$. Player $0$ is then active, so
$H_0\ge-4$; at $\{0,2,3\}$, $H_0=-c-6d-3cd$, and at $J$,
$H_0=5b-(1-e_0b)\,c-6d-3cd-(5-f_0)\,bcd$ with $1-e_0b>0$ (the odds are below $255$); in both cases $6d\le4+5b$. Moreover
$6(1-a)d>5a+4b$, at $J$ by Lemma~\ref{bn:dcap} and at $\{0,2,3\}$ by $H_2>0$. Together,
$5a+4b<(1-a)(4+5b)$, that is, $a\,(9+5b)<4+b$ and $a<\tfrac49$. If $b\ge2$, then $H_2>0$ reads
$d\,[6(1-a)-(3-2a-f_2a)\,b]>5a+((7-e_2)a+4)\,b>0$ (with $a=0$ at $\{1,2,3\}$), while the bracket
is at most $6(1-a)-2(3-2a-\zeta a)\le0$. So $b<2$.

\emph{The bound.} From $H_3\ge-M$ we get $c\le c_M=(M+R)/S'$. The function
$Q_3=(P-Q'c)/((1+a)(1+b)(1+c))$ is decreasing in $c$, because $P\ge0$ and $Q'>0$. Hence
$Y_3=Q_3\ge Q_3|_{c=c_M}$, and
\[
 Q_3\big|_{c=c_M}+M=\frac{N}{(1+a)(1+b)(S'+M+R)},\quad N=M(1+a)(1+b)(S'+M+R)+PS'-Q'(M+R) .
\]
$N$ is affine in $S'$ and in $Q'$. Writing $N^{\circ}$ for its value at $e_3=f_3=0$, which is the
polynomial displayed in the proof of Proposition~\ref{ex:wall3},
\[
 N=N^{\circ}+(e_3-f_3)\,ab\,\bigl[M(1+a)(1+b)+P\bigr]+f_3\,ab\,(M+R) .
\]
The derivative of $N^{\circ}$ in $M$ is at least $23\,ab$ (the coefficient of $ab$ in $N^{\circ}$
is $M^2+23M-2$, and all coefficients increase with $M$), and the derivative of the two additional
terms has absolute value at most $\zeta ab\,[2(1+a)(1+b)+1]<\tfrac1{100}ab$. So $N$ is at least its
value at $M=\tfrac16$. There, by the three inequalities of the proof of
Proposition~\ref{ex:wall3}, which are stated for $0\le a\le\tfrac{89}{200}$,
\[
 N^{\circ}\ge b^2\bigl(\tfrac{29}6-2a\bigr)+b\bigl(\tfrac{409}{36}-\tfrac{31}6a^2\bigr)+\tfrac1{40}
 \ge10\,b+\tfrac1{40},
\]
and for $a<\tfrac49$, $b<2$, $M=\tfrac16$ we have $P<\tfrac{64}9$, $R<\tfrac{22}3$,
$(1+a)(1+b)<\tfrac{13}3$, so that the two additional terms have absolute value at most
$\zeta ab\,\bigl[2\,(\tfrac{13}{18}+\tfrac{64}9)+\tfrac16+\tfrac{22}3\bigr]=\tfrac{139}{6000}\,ab<b$.
Hence $N\ge\tfrac1{40}$. The denominator
is smaller than $150$ for $a<\tfrac49$, $b<2$, $M\le4$. Therefore every date with $Y_3<0$ has
$Y_3\ge-M+\tfrac1{6000}$, which contradicts the definition of $M$.
\end{proof}

The expansion of $N^{\circ}$ is the computer-assisted step of the proof of
Proposition~\ref{ex:wall3}, and the three inequalities are evaluated there; nothing is added to it
here, since the two additional terms of $N$ are read off from the fact that $N$ is affine in $S'$
and $Q'$.

\begin{lemma}[Bounds on the odds]\label{bn:odds}
At every date with the stated support:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\{2,3\}$: $c<\tfrac1{42}$;
\item $\{0,2,3\}$: $a<\tfrac49$, $c<\tfrac{19}{142}$, $d\le\tfrac23$ and $6(1-a)d>5a$;
\item $\{1,2,3\}$: $b<2$, $c<\tfrac{13}{90}$ and $(6-3b)\,d>4b$, so that $\tfrac23b<d$;
\item $J$: $a<\tfrac45$, $b<2$, $c<\tfrac23$, $d<\tfrac73$, $6(1-a)d>5a+4b$, and
$c<c'$ with $c'=(R+\tfrac16)/S'$.
\end{enumerate}
At a date with support $\{0,3\}$, $\{1,3\}$ or $\{0,1,3\}$: $a\le\tfrac32$ and $b\le3$, that is,
$p_0\le\tfrac35$ and $p_1\le\tfrac34$.
\end{lemma}
\begin{proof}
At the four supports of (a)--(d) players $2$ and $3$ are active, so $H_2=X_2>0$ and
$H_3=X_3>-\tfrac16$ by Lemmas~\ref{bn:wall2} and~\ref{bn:wall3}; an active player $0$ has
$H_0\ge-4$. At the supports of (a)--(c) the polynomials of the active players are those of the
base table, by (F1) and (F2).

(a) $H_3=-7c$. (b) $H_0=-c-6d-3cd\ge-4$ gives $d\le\tfrac23$; $H_2=6(1-a)d-5a>0$ gives
$5a<4(1-a)$; $H_3=2a-(7+2a)c>-\tfrac16$ gives $c<(2a+\tfrac16)/(7+2a)$, which increases with
$a$ and equals $\tfrac{19}{142}$ at $a=\tfrac49$. (c) $H_2=-4b+6d-3bd>0$ gives $(6-3b)d>4b>0$;
$H_3=b-(7+4b)c>-\tfrac16$ gives $c<(b+\tfrac16)/(7+4b)$, which increases with $b$ and equals
$\tfrac{13}{90}$ at $b=2$. (d) $a<\tfrac45$ and $6(1-a)d>5a+4b$ by Lemma~\ref{bn:dcap}; $b<2$ and
$6d\le4+5b$ as in the proof of Lemma~\ref{bn:wall3} (the two bounds there use only $H_2>0$ and
$H_0\ge-4$); and $H_3=R-S'c>-\tfrac16$ gives $c<c'$.
Finally
\[
 \tfrac23S'-R-\tfrac16=\tfrac92-\tfrac23a+b\,\bigl(\tfrac53-\tfrac{11}3a\bigr)+\tfrac23(e_3-f_3)\,ab
 \ \ge\ \tfrac{43}{30}-\tfrac1{400}>0
\]
for $a<\tfrac45$, $b<2$ (if the coefficient of $b$ is negative, take $b=2$ and then
$a=\tfrac45$), so $c'<\tfrac23$.

The last statement: players $0$ or $1$, and player $3$, are active, and
$2a+b+5ab=H_3=X_3\le3$.
\end{proof}

\subsection{Eventual activity of player 3}\label{bn:sec:active3}

This section replaces Section~\ref{ex:sec:active3}. The two systems of Lemmas~\ref{ex:guard}
and~\ref{ex:orthant}, whose margins $\rho_G$ and $\rho_O$ are not evaluated, are replaced by the
following lemma.

\begin{lemma}[A system without solutions]\label{bn:guard}
Let $0\le T\le\tfrac{19}{10}$ and $0\le\omega'\le\tfrac1{200}$. No date with support $\{1,2,3\}$
or $J$ satisfies
\begin{equation}\label{bn:eq:sys}
 H_1+\omega'H_3\ge-T,\qquad H_2\ge\tfrac32T,\qquad H_3\ge\tfrac34T .
\end{equation}
\end{lemma}
\begin{proof}
At such a date $c>0$, $b<2$ and $c<\tfrac23$ by Lemma~\ref{bn:odds}. At $J$ also $0<a<\tfrac45$
and $d<\tfrac73$; at $\{1,2,3\}$ we have $a=0$, and the bound on $d$ is used below only in terms
that have the factor $a$. Put, as in the proof of Lemma~\ref{ex:guard0},
$D_1=(6a-2)c+a+2$ and $J_0=5a+1-(2a+4)c$, and
\[
 \mathcal E_1=\tau a+ac\,(e_1+f_1d)+\omega'H_3,\qquad \mathcal E_2=ab\,(e_2+f_2d),\qquad
 J_1=J_0+(f_3-e_3)\,ac .
\]
By \eqref{bn:eq:change} the three inequalities \eqref{bn:eq:sys} read
\begin{align}
 (2a+1)\,c+T+\mathcal E_1&\ge D_1\,d,\label{bn:eq:g1}\\
 6(1-a)\,d+\mathcal E_2&\ge5a+b\,\bigl[(3-2a)d+7a+4\bigr]+\tfrac32T,\label{bn:eq:g2}\\
 bJ_1+2a&\ge(2a+7)\,c+\tfrac34T .\label{bn:eq:g3}
\end{align}
For $\tau=0$, $e=0$, $\omega'=0$ these are \eqref{ex:eq:g1}--\eqref{ex:eq:g3}. Let
$\mathcal E_1^+=\max\{\mathcal E_1,0\}$.

\emph{(a) $0<J_1\le5a+1$.} The upper bound is clear. If $J_1\le0$, then
$c\ge(5a+1)/(2a+4+2\zeta a)>2a/(2a+7)$, because
$(5a+1)(2a+7)-2a(2a+4+2\zeta a)=6a^2+29a+7-4\zeta a^2>0$; then $(2a+7)c>2a\ge2a+bJ_1$, against
\eqref{bn:eq:g3}.

\emph{(b) $D_1\ge\max\{2a+1,\tfrac32\}$, hence $d\le c+\tfrac23(T+\mathcal E_1^+)$ by
\eqref{bn:eq:g1}.} For $a\ge\tfrac13$ this follows from $D_1\ge a+2$ and $a<1$. For $a<\tfrac13$
we use $c<(5a+1)/(2a+4-2\zeta a)$, which is (a):
\[
 D_1-(2a+1)>\frac{28a^2-6a+2-2\zeta a(1-a)}{2a+4-2\zeta a}>0,\qquad
 D_1-\tfrac32>\frac{a\,\bigl(32a+1-2\zeta(a+\tfrac12)\bigr)}{2a+4-2\zeta a}\ge0 ,
\]
since $28a^2-6a+2\ge\tfrac{47}{28}$.

\emph{(c) Bounds for $\mathcal E_1$ and $\mathcal E_2$.} First
$|\mathcal E_2|\le\zeta ab(1+d)\le\tfrac1{150}a$ and $|ac(e_1+f_1d)|\le\tfrac1{450}a$, by the
bounds on $b$, $c$, $d$. Next $H_3=bJ_1+2a-(2a+7)c\le2a+(5a+1)b$. The bracket in \eqref{bn:eq:g2}
is at least $4$, so $b\le\tfrac32(1-a)d+\tfrac14\mathcal E_2$, and with
$(1-a)(5a+1)\le\tfrac95$ and $5a+1\le5$ we get $H_3\le2a+\tfrac{27}{10}d+\tfrac54|\mathcal E_2|$.
With (b) and $2a+1\le\tfrac{13}5$,
\[
 \mathcal E_1\le\Bigl(\tfrac1{100}+\tfrac1{450}+\tfrac1{100}+\tfrac1{24000}\Bigr)a
 +\tfrac{27}{2000}\cdot\tfrac23\Bigl(\tfrac{13}5c+T+\mathcal E_1^+\Bigr),
\]
and solving for $\mathcal E_1^+$,
\begin{equation}\label{bn:eq:E1}
 \mathcal E_1^+\le\tfrac9{400}\,a+\tfrac1{40}\,c+\tfrac1{100}\,T,\qquad
 |\mathcal E_2|\le\tfrac1{150}\,a .
\end{equation}

\emph{(d)} By \eqref{bn:eq:g2} and (b),
$(7a+4)b\le6(1-a)c-5a+(\tfrac52-4a)T+4(1-a)\mathcal E_1^++\mathcal E_2$. By \eqref{bn:eq:g3}
and (a), $(5a+1)b\ge(2a+7)c-2a+\tfrac34T$. Multiplying the former by $5a+1$, the latter by $7a+4$
and subtracting gives, as in \eqref{ex:eq:g4},
\begin{equation}\label{bn:eq:g4}
 (44a^2+33a+22)\,c+(11a-3)\,a+\bigl(20a^2-\tfrac{13}4a+\tfrac12\bigr)T
 \le(5a+1)\bigl[4(1-a)\mathcal E_1^++\mathcal E_2\bigr]\le\tfrac{36}5\mathcal E_1^++5\,|\mathcal E_2| ,
\end{equation}
where the coefficient of $T$ is at least $\tfrac7{32}$.

\emph{Case $c\ge a/6$.} The left side of \eqref{bn:eq:g4} is at least
$11a^2+22c-3a+\tfrac7{32}T\ge4c+\tfrac7{32}T$. By \eqref{bn:eq:E1} and $a\le6c$ the right side
is at most $0.196\,a+0.18\,c+0.072\,T\le1.36\,c+0.072\,T$. As $c>0$, this is a contradiction.

\emph{Case $c<a/6$.} Then $a>0$ and $D_1\ge a+2-2c>2$, so
$d\le c+\tfrac12(T+\mathcal E_1^+)$, and the bound for $(7a+4)b$ improves to
$6(1-a)c-5a+(\tfrac32-3a)T+3(1-a)\mathcal E_1^++\mathcal E_2$. Since $(7a+4)b\ge0$ and
$6c<a$,
\[
 \tfrac32T>4a-3\,\mathcal E_1^+-|\mathcal E_2| .
\]
The subtraction now gives \eqref{bn:eq:g4} with the coefficient $15a^2+\tfrac34a+\tfrac32$ of $T$
and with $3(1-a)$ in place of $4(1-a)$; its left side is at least $-3a+\tfrac32T$ and its right
side at most $\tfrac{27}5\mathcal E_1^++5|\mathcal E_2|$. Hence
\[
 4a-3\,\mathcal E_1^+-|\mathcal E_2|<\tfrac32T\le3a+\tfrac{27}5\mathcal E_1^++5\,|\mathcal E_2|,
 \qquad\text{so}\qquad a<\tfrac{42}5\mathcal E_1^++6\,|\mathcal E_2| .
\]
But $T\le2a+\tfrac{18}5\mathcal E_1^++\tfrac{10}3|\mathcal E_2|$, and with \eqref{bn:eq:E1} and
$c<a/6$ this gives
$\mathcal E_1^+\le(\tfrac9{400}+\tfrac1{240})a+\tfrac1{100}(2.023\,a+\tfrac{18}5\mathcal E_1^+)$,
that is, $\mathcal E_1^+\le0.049\,a$. Then $a<(0.412+0.04)\,a$, which is impossible.
\end{proof}

\begin{lemma}\label{bn:pred}
If $X(n)\in\mathcal C$, the support of date $n$ is one of
$\{0\},\{1\},\{0,1\},\{0,3\},\{1,3\},\{0,1,3\}$. If $X(n)\in\mathcal O$, it is one of
$\{0\},\{1\},\{0,1\},\{3\},\{1,3\},\{0,1,3\}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{bn:wall2} the support contains $3$ or does not contain $2$. At $\{2,3\}$,
$X_3=-7c<0$, which excludes both regions. At $\{0,2,3\}$ the polynomials of the active players
are those of the base table: $X_0=-c-6d-3cd<0$, which excludes $\mathcal O$, and
$G(X)=X_2+\tfrac32X_0\le-5a+6d-9d<0$, which excludes $\mathcal C$. At $\{3\}$, $X_3=0$, which excludes
$\mathcal C$; at $\{0,3\}$, $X_0=-6d<0$, which excludes $\mathcal O$. At $\{1,2,3\}$ and $J$ players $1,2,3$ are active. If
$X\in\mathcal C$, let $T=\max\{0,-X_1\}<\tfrac{19}{10}$; the conditions $X_2>0$,
$X_2+\tfrac32X_1>0$, $X_3>0$, $X_3+\tfrac34X_1>0$ give \eqref{bn:eq:sys} with $\omega'=0$. If
$X\in\mathcal O$, then \eqref{bn:eq:sys} holds with $T=0$ and $\omega'=\omega$. Both are excluded
by Lemma~\ref{bn:guard}.
\end{proof}

\begin{lemma}[Backward invariance]\label{bn:back}
If $X(n)\in\mathcal C$, then $Y(n)\in\mathcal C$. If the support of date $n$ is $\{0\}$, $\{1\}$
or $\{0,1\}$, then $Y(n)\in\mathcal C$ whether or not $X(n)\in\mathcal C$.
\end{lemma}
\begin{proof}
We go through the proof of Lemma~\ref{ex:back}. The entries of players $0$, $2$, $3$ at the
subsets of $\{0,1,3\}$ are those of the base table, and so are those of player $1$ except
$r_1(\{0,1\})=-1+\tau$; in particular $G(Y)>0$ and the bounds on $Y_0$ and $Y_3$ follow at every
support exactly as there, with $\eta=0$, and the support $\{1\}$ and the support $\{1,3\}$ are
covered by that proof with $\eta=0$. It remains to check the three conditions on $Y_1$ at the
supports that contain player $0$. Recall $Y_2>0$, $|\tau|\le\delta$.

\emph{Support $\{0\}$.} $Y_1\ge-(1-\tau)p_0$, $Y_3\ge p_0$ and $Y_2\ge3p_0$, so
$Y_1>-\tfrac{19}{10}$, $Y_2+\tfrac32Y_1\ge(\tfrac32-\tfrac32\delta)p_0>0$ and
$Y_3+\tfrac34Y_1\ge(\tfrac14-\tfrac34\delta)p_0>0$.

\emph{Support $\{0,1\}$.} $Y_1=-(1-\tau)p_0$, $Y_3\ge Q_3=p_0+2p_1$, and by (R1)
$DY_2\ge B_2=3a+3b+4ab$, $DY_1=-(1-\tau)a(1+b)$; so
$D(Y_2+\tfrac32Y_1)\ge\tfrac32(1+\tau)\,a(1+b)+3b+ab>0$ and $Y_3+\tfrac34Y_1>0$.

\emph{Support $\{0,3\}$, $X\in\mathcal C$.} As in the proof of Lemma~\ref{ex:back},
$d<\tfrac1{18}$ and $a\le\tfrac32$. By (R3), $Y_1\ge Q_1\ge-(1-\tau)p_0-4p_3>-\tfrac{19}{10}$.
With $A_1=-(1-\tau)a+2d-4ad$,
\[
 D\bigl(Y_2+\tfrac32Y_1\bigr)\ge X_2+B_2+\tfrac32A_1=X_2+a\bigl(\tfrac32-3d+\tfrac32\tau\bigr)>0,
 \qquad 4D\bigl(Y_3+\tfrac34Y_1\bigr)\ge a\,(1+3\tau-8d)+6d>0 .
\]
\emph{Support $\{0,1,3\}$, $X\in\mathcal C$.} Here $X_0=5b-6d$, $X_1=\tau a-(2+a)d$,
$X_3=2a+b+5ab$. From $X_3\le3$ and $X_1>-\tfrac{19}{10}$ we get $a\le\tfrac32$, $b\le3$ and
$d<(\tfrac{19}{10}+\delta a)/(2+a)\le0.95$, so that \eqref{ex:eq:box11} holds. For $Y_1>-\tfrac{19}{10}$:
\[
 (1+a)(1+d)\bigl(Y_1+\tfrac{19}{10}\bigr)=\tfrac{19}{10}+\bigl(\tfrac9{10}+\tau\bigr)a
 +\tfrac{39}{10}d-\tfrac{21}{10}ad ,
\]
which is affine in each variable and at least $1.9$ at the four corners of
$[0,\tfrac32]\times[0,0.96]$. For $Y_2+\tfrac32Y_1$: by (R1), (R3) and
$X_2>-\tfrac32X_1=-\tfrac32H_1$,
\[
 D\bigl(Y_2+\tfrac32Y_1\bigr)>-\tfrac32H_1+B_2+\tfrac32(1+b)A_1=\Pi^{\circ}+\tfrac32\tau ab ,
\]
with $\Pi^{\circ}\ge\tfrac14(a+b+d)$ as shown in the proof of Lemma~\ref{ex:back}, and
$\tfrac32\delta ab\le\tfrac9{400}b$. For $Y_3+\tfrac34Y_1$: since
$Q_1=Q_1^{\circ}+\tau p_0(1-p_3)$,
\[
 Y_3+\tfrac34Y_1=Q_3^{\circ}+\tfrac34Q_1^{\circ}+\tfrac34\tau p_0(1-p_3),
\]
where the last term has absolute value at most $\tfrac3{400}\min\{a,1\}$, and the proof of
Lemma~\ref{ex:back} shows $Q_3^{\circ}+\tfrac34Q_1^{\circ}\ge\tfrac1{60}(a+b+d)$ for
$d\le\tfrac18$ and $\ge\tfrac1{20}$ for $d>\tfrac18$ (with $\varepsilon=0$; it uses
$5b>6d-\tfrac13$, which is $X_0>-\tfrac13$).
\end{proof}

\begin{lemma}\label{bn:phi}
Let $X(n)\in\mathcal C$. If $\Phi(X(n))\le0$, then $\Phi(Y(n))\le0$. If $\Phi(X(n))>0$, then
$\Phi(Y(n))\le\bigl(1-h(n)/5100\bigr)\,\Phi(X(n))$.
\end{lemma}
\begin{proof}
As in the proof of Lemma~\ref{ex:phi}, $\Phi(Y)=(1-h)\Phi(X)+\Sigma$ with
$\Sigma=\sum_{S\ne\emptyset}\Phi(r(S))\pi(S)$, and the scores $\Phi(r(S))$ of the nonempty subsets
of $\{0,1,3\}$ are those of the base table,
$0,0,\tfrac12,-3,2,\tfrac32,\tfrac{17}2$ in the order of that proof, except
$\Phi(r(\{0,1\}))=\tfrac12-\tau$. We go through the supports of Lemma~\ref{bn:pred}.

\emph{$\{0\}$ and $\{1\}$:} $\Sigma=0$. \emph{$\{0,1\}$:} $\Sigma\le0.51\,p_0p_1$, and
$X_0=5b$, $X_1=\tau a$, $X_3\ge H_3\ge2a+b$, so $\Phi(X)\ge1.99\,a+3.5\,b\ge3.5\,p_1$ and
$\Sigma\le\tfrac13h\Phi(X)$. \emph{$\{0,3\}$:} $\Sigma=p_3\,(-3+5p_0)\le0$, because
$p_0\le\tfrac35$ (Lemma~\ref{bn:odds}); no shift of $v$ is needed. \emph{$\{1,3\}$:} the entries
are those of the base table, and the proof of Lemma~\ref{ex:phi} applies with $\eta=0$.

\emph{$\{0,1,3\}$:} the coordinates $0,1,3$ of $X$ and $Y$ are $H_i$ and $Q_i$, and by
\eqref{bn:eq:change}
\[
 \Phi(X)-\Phi(Y)=\frac{N_\Phi}{2(1+a)(1+b)(1+d)}-\tau a\Bigl(1-\frac1{(1+a)(1+d)}\Bigr),
\]
with the polynomial $N_\Phi$ of the proof of Lemma~\ref{ex:phi}. On the box
\eqref{ex:eq:box11} the fraction is at least $\tfrac1{40}(a^2+b^2+d)$, as shown there, and the
last term has absolute value at most $\delta a\,(a+d+ad)/((1+a)(1+d))\le\delta(a^2+ad)
\le\tfrac32\delta\,(a^2+b^2+d)$. So
\[
 \Phi(X)-\Phi(Y)\ge\tfrac1{100}\,(a^2+b^2+d)>0 .
\]
If $\Phi(X)>0$, then $h\Phi(X)\le\sigma\cdot17\sigma\le51\,(a^2+b^2+d)$, because
$\Phi(X)=2a+\tfrac72b+5ab+(a-1)d-\tau a\le17\sigma$ on the box and $\sigma^2\le3(a^2+b^2+d)$;
hence $\Phi(X)-\Phi(Y)\ge h\Phi(X)/5100$.
\end{proof}

\begin{lemma}\label{bn:exitO}
The statements \textup{(i)}--\textup{(iii)} of Lemma~\ref{ex:exitO} hold, with $\omega=\tfrac1{200}$.
\end{lemma}
\begin{proof}
The supports are given by Lemma~\ref{bn:pred}. For the supports $\{1\}$, $\{0,1\}$ in (i), for
(ii) and for (iii) the proof of Lemma~\ref{ex:exitO} applies with Lemma~\ref{bn:back}; at
$\{0,1\}$, $Y_1=-(1-\tau)p_0<0$. It remains to prove (i) at the supports $\{1,3\}$ and
$\{0,1,3\}$, where $X\in\mathcal O$ is assumed. In both cases $G(X)>0$, $a\le\tfrac32$,
$b\le3$.

\emph{$\{1,3\}$.} $X_1=-2d$ and $X_3=b$, so $X_1+\omega X_3\ge0$ gives $d\le\tfrac1{400}b$. The
entries are those of the base table, and the proof of Lemma~\ref{ex:exitO} applies with $\eta=0$
and this bound in place of \eqref{ex:eq:thin}: $DY_0\ge3b-4d+3bd>0$, and
$\Phi(Y)\ge2p_1-2p_3>0$ because $p_3\le d\le\tfrac1{100}p_1$.

\emph{$\{0,1,3\}$.} $X_1=\tau a-(2+a)d$ and $X_3=2a+b+5ab\le2a+\tfrac{17}2b$, so
$X_1+\omega X_3\ge0$ gives
\begin{equation}\label{bn:eq:thin}
 d\le\tfrac12\bigl(\delta a+\omega(2a+\tfrac{17}2b)\bigr)=\tfrac1{100}\,a+\tfrac{17}{800}\,b\le0.079 .
\end{equation}
Then $Y_0=Q_0\ge-4p_3>-\tfrac13$; $Y_1=Q_1\ge-(1-\tau)p_0-4p_3>-\tfrac{19}{10}$; $Y_3>0$;
$Y_3+\tfrac34Y_1>0$ as in the case $d\le\tfrac18$ of the proof of Lemma~\ref{bn:back}, which does
not use $X\in\mathcal C$; $DG(Y)\ge G(X)+3a-3ad>0$; and by (R1), (R3) and $X_2>0$,
\[
 D\bigl(Y_2+\tfrac32Y_1\bigr)>B_2+\tfrac32(1+b)A_1
 =\tfrac32a+3b+\tfrac52ab-3ad+7bd-10abd+\tfrac32\tau a(1+b)\ge1.2\,a+1.8\,b>0 ,
\]
by \eqref{bn:eq:thin}. So $Y\in\mathcal C$. Finally
\[
 \Phi(Y)=2p_0+\tfrac72p_1-4p_3+5p_0p_3+2p_1p_3-\tau p_0(1-p_3)\ge1.99\,p_0+\tfrac72p_1-4p_3 ,
\]
and by \eqref{bn:eq:thin}, $4p_3\le4d\le0.1\,p_0+0.34\,p_1$ (use $a\le\tfrac52p_0$,
$b\le4p_1$). So $\Phi(Y)>0$.
\end{proof}

\begin{proposition}\label{bn:active3}
There is $n_1$ such that for all $n\ge n_1$: the support of date $n$ contains player $3$,
$Y(n)\notin\mathcal O$, and $Y(n)$ is not a positive anchor.
\end{proposition}
\begin{proof}
Lemma~\ref{ex:anchor} holds with the same proof, with Lemmas~\ref{bn:back} and~\ref{bn:phi} and the
number $5100$ in place of $2200$. The proof of Proposition~\ref{ex:active3} then applies with
Lemma~\ref{bn:exitO}; it uses the entries $r_3(\{0\})=-1$, $r_3(\{0,3\})=1$ and $r_2(\{3\})=-3$,
and, in its last step, the following: at a date with support $\{0\}$ or $\{0,1\}$, $X_0\ge0$,
$X_2>0$, $X_3\ge H_3\ge2a$ and $X_1\ge H_1=\tau a$, so that
$X_1+\omega X_3\ge(\tau+2\omega)\,a\ge0$ by \eqref{bn:eq:consts}.
\end{proof}

\subsection{The linear form \texorpdfstring{$L$}{L}; no late date has support \texorpdfstring{$J$}{J}}\label{bn:sec:weights}

A date is \emph{late} if $n\ge n_1$, with $n_1$ from Proposition~\ref{bn:active3}. The support of a
late date contains player $3$, and by Lemma~\ref{bn:wall2} it is one of the eight sets listed at
the beginning of Section~\ref{ex:sec:weights}. Let $L$ be the form \eqref{bn:eq:L}, with
$\chi=\tfrac{21}2\max\{\tau,0\}\le\tfrac{21}{200}$. The three lemmas of this section replace
Lemmas~\ref{ex:Lrec}, \ref{ex:Lfull} and~\ref{ex:Pneg}; they are proved in full, because the
weights are not those of Definition~\ref{ex:const}.

\begin{lemma}\label{bn:Lrec}
At every date with support $\{0,3\}$, $\{1,3\}$ or $\{0,1,3\}$, $L(Y)>0$.
\end{lemma}
\begin{proof}
Write $s,t,u$ for $p_0,p_1,p_3$. By (R3), $Y_i\ge Q_i$ for $i=0,1,3$, and by (R1) and $X_2>0$,
$Y_2\ge\Sigma_2=\sum_{S\ne\emptyset}r_2(S)\pi(S)$. The weights are positive, so
$L(Y)\ge f:=3Q_0+21Q_1+10\Sigma_2+(25-\chi)Q_3$. Here $Q_0=3t-4(1-t)u$, $Q_3=s+2t$ and
$\Sigma_2$ are those of the base table and $Q_1=-s+(2-5s)u+\tau s(1-u)$. With the form
$f^{\circ}$ of the proof of Lemma~\ref{ex:Lrec},
\[
 f=f^{\circ}+21\,\tau s(1-u)-\chi\,(s+2t),\qquad
 f^{\circ}=34s+89t-20st+u\,\phi,\quad \phi=-75s+52t-120st .
\]
For $\tau\le0$ the two additional terms are at least $-\tfrac{21}{100}s$, and for $\tau>0$ at
least $-\tfrac{21}{200}(s+2t)$. At $\{1,3\}$, $s=0$ and $f\ge(89-\tfrac{21}{100})\,t>0$. At the
other two supports $s>0$, $s\le\tfrac35$, $t\le\tfrac34$ (Lemma~\ref{bn:odds}), and
$X_0=5b-6d\ge-4$ gives $d\le\tfrac16(4+5b)$, that is, $u\le\bar u=(4+t)/(10-5t)$. If $\phi\ge0$,
then $f^{\circ}\ge34s+69t$. If $\phi<0$, then $f^{\circ}$ is at least its value at $u=\bar u$, and
\[
 (10-5t)\,f^{\circ}\big|_{u=\bar u}=40s+t\,\bigl(1098-925s-393t-20st\bigr)\ge40s+\tfrac{957}4\,t ,
\]
so $f^{\circ}\ge4s+23t$. In both cases $f\ge(4-\tfrac{21}{100})s+(23-\tfrac{21}{100})t>0$.
\end{proof}

\begin{lemma}[Support $J$]\label{bn:Lfull}
At every date with support $J$, $L(X)<0$.
\end{lemma}
\begin{proof}
All players are active, so $L(X)=3H_0+21H_1+10H_2+(25-\chi)H_3$. By \eqref{bn:eq:change},
with the polynomial $\Lambda^{\circ}$ of the proof of Lemma~\ref{ex:Lfull},
\[
 L(X)=\Lambda^{\circ}+\bigl(21\,\tau a-\chi H_3\bigr)
 +3bc\,(e_0+f_0d)+21ac\,(e_1+f_1d)+10ab\,(e_2+f_2d)+25\,(f_3-e_3)\,abc .
\]
We use Lemma~\ref{bn:odds}(d). In $\Lambda^{\circ}$ the terms with $c$ are at most
$-157c+33cd\le-80c$, and $30-20a\ge14$, so
$\Lambda^{\circ}\le-80c+55ab-81ad-14bd$; with $d\ge\tfrac16(5a+4b)$,
\[
 \Lambda^{\circ}\le-80\,c-\tfrac{135}2\,a^2-\tfrac{28}3\,b^2-\tfrac{32}3\,ab .
\]
If $\tau\le0$, then $\chi=0$ and $21\tau a\le0$. If $\tau>0$, then $21\tau a=2\chi a$ and, with
$H_3=R-S'c$ in the notation of Lemma~\ref{bn:wall3},
$21\tau a-\chi H_3=-\chi(b+5ab)+\chi S'c\le\tfrac{21}{200}\cdot20\,c$. The four terms with the
entries $e_i,f_i$ are at most
$\zeta\,[(3b+21a)(1+d)\,c+10\,ab\,(1+d)+50\,abc]\le\zeta\,(156\,c+\tfrac{100}3\,ab)$. Altogether
$L(X)\le-77\,c-\tfrac{135}2a^2-\tfrac{28}3b^2-10\,ab<0$, because $c>0$.
\end{proof}

\begin{lemma}\label{bn:Pneg}
At every date with support $\{3\}$, $\{2,3\}$, $\{0,2,3\}$, $\{1,2,3\}$ or $J$,
$L(X)<D\,L(Y)$.
\end{lemma}
\begin{proof}
By (R1), $L(X)-DL(Y)=-\bigl(3B_0+21B_1+10B_2+(25-\chi)B_3\bigr)=:\mathcal P$. By
\eqref{bn:eq:change},
\[
 \mathcal P=\mathcal P^{\circ}+\chi B_3-21\,\tau ab
 -abc\,\bigl[3(e_0+f_0d)+21(e_1+f_1d)+10(e_2+f_2d)+25(e_3+f_3d)\bigr],
\]
where $\mathcal P^{\circ}$ is the polynomial of the proof of Lemma~\ref{ex:Pneg}; at a support
other than $J$ only the term $\chi B_3$ is added, and there $B_3=B_3^{\circ}$. We use
Lemma~\ref{bn:odds} and $\chi\le\tfrac{21}{200}$.

$\{3\}$: $\mathcal P=-60d$. \ $\{2,3\}$: $B_3=3c-4cd$ and
$\mathcal P\le-21c-60d+49cd+3\chi c\le-20c-58d$.

$\{0,2,3\}$: $B_3=-a+3c-ac+ad-4cd-3acd\le3c+ad$, so
$\mathcal P\le16a-21c+18ac+3\chi c+d\,(-60+20a+49c+72ac+\chi a)\le16a-12c-40d$, and
$40d>\tfrac{100}3a$.

$\{1,2,3\}$: $B_3=b+3c+2bd-4cd-4bcd\le b+3c+2bd$, so
$\mathcal P\le(-49+46c+\chi)\,b+(-21+3\chi)\,c+d\,(-60-141b+49c+18bc+2\chi b)\le-42b-20c-47d$.

$J$: $\mathcal P^{\circ}=P_0+dP_1$ with the polynomials $P_0,P_1$ of the proof of
Lemma~\ref{ex:Pneg}. By $a<\tfrac45$ and $c<\tfrac23$: $-49+22a+46c<-\tfrac{11}{15}$ and
$-21+18a\le-\tfrac{33}5$, so $P_0\le16a-\tfrac{11}{15}b-\tfrac{33}5c$. The polynomial $P_1$
increases with $c$, with a coefficient of $c$ of at most $49+72a+18b+110ab<319$. Let
$c_*=(R+\tfrac16)/S_3$ with $S_3=7+2a+4b+2ab$, as in \eqref{ex:eq:cstar}. The identity for
$6S_3(P_1|_{c=c_*}+20)$ in the proof of Lemma~\ref{ex:Pneg} and $6S_3<120$ give
$P_1|_{c=c_*}\le-20.9$ for $a<\tfrac45$. By Lemma~\ref{bn:odds}(d), $c<c'$, and
\[
 c'-c_*=c'\,\frac{(f_3-e_3)\,ab}{S_3}\le\tfrac23\cdot2\zeta\cdot\tfrac{16}{102}<\tfrac1{4000},
\]
since $ab<\tfrac85$ and $S_3\ge7+2ab$. Hence $P_1\le-20.9+\tfrac{319}{4000}\le-20.8$. The
remaining terms: $-21\tau ab\le\tfrac{21}{100}\cdot\tfrac45\,b$ for $\tau<0$ and $\le0$
otherwise; the term with the entries is at most $59\,\zeta\,abc\,(1+d)\le0.095\,c+0.063\,d$; and
for $\tau>0$, by \eqref{bn:eq:change},
\[
 B_3\le b+3c+(2+e_3)\,abc+d\,(a+2b+3ab+f_3abc)\le b+6.21\,c+9.61\,d .
\]
So for $\tau>0$: $\mathcal P\le16a-0.62\,b-5.8\,c-19.7\,d$, and for $\tau\le0$:
$\mathcal P\le16a-0.56\,b-6.5\,c-20.7\,d$. Since $d>\tfrac56a$, in both cases
$\mathcal P<-0.4\,a-0.5\,b-5\,c<0$.
\end{proof}

\begin{proposition}\label{bn:Lpos}
$L(Y(n))\ge0$ for every $n\ge n_1$, and no date $n\ge n_1$ has support $J$. Consequently
$Y_1(n)\ge-4$ for every $n\ge n_1$.
\end{proposition}
\begin{proof}
The proof of Proposition~\ref{ex:Lpos} applies with Lemmas~\ref{bn:Lrec}, \ref{bn:Lfull}
and~\ref{bn:Pneg}: if $L(Y(n_0))<0$ for some $n_0\ge n_1$, then by Lemma~\ref{bn:Lrec} and
Lemma~\ref{bn:Pneg}, $-L(Y(n))\ge-L(Y(n_0))\prod_{n_0\le k<n}D(k)$ for all $n\ge n_0$, which is
unbounded by \eqref{ex:eq:div}; and a date $n\ge n_1$ with support $J$ would have
$L(Y(n+1))=L(X(n))<0$. The last statement is Lemma~\ref{bn:basic}(ii).
\end{proof}

\subsection{\texorpdfstring{The support $\{0,1,3\}$ occurs at arbitrarily late dates}{The support \{0,1,3\} occurs at arbitrarily late dates}}\label{bn:sec:late}

By Proposition~\ref{bn:Lpos} a late date has one of the seven supports $\{3\}$, $\{0,3\}$,
$\{1,3\}$, $\{0,1,3\}$, $\{2,3\}$, $\{0,2,3\}$, $\{1,2,3\}$. At these dates $X_2>0$,
$X_3>-\tfrac16$, the bounds of Lemma~\ref{bn:odds} hold, and by (F1) and (F2) the nine entries
occur only as follows: $\tau$ in $H_1$, $A_1$, $Q_1$ at the supports that contain player $0$, and
in $B_1$ at $\{0,1,3\}$; $e_1,f_1$ in $H_1$, $A_1$, $Q_1$ at $\{0,2,3\}$, where player $1$ is
inactive; $e_0,f_0$ in $H_0$, $A_0$, $Q_0$ at $\{1,2,3\}$, where player $0$ is inactive; and
$e_2,f_2$ in $A_2$ and $H_2$ at $\{0,1,3\}$, where player $2$ is inactive and where these two
polynomials are not used below. All dates in the rest of the appendix are late.

\begin{lemma}\label{bn:sump3}
$\sum_np_3(n)=\infty$.
\end{lemma}
\begin{proof}
We follow the proof of Lemma~\ref{ex:sump3}. Steps 1 and 3 hold with $\eta=0$: Step 1 uses the
polynomials $H_2$, $H_3$, $Q_3$ of the active players $2$ and $3$ at the supports $\{2,3\}$,
$\{0,2,3\}$, $\{1,2,3\}$ and the positive entries $r_3(\{0,3\})$, $r_3(\{1,3\})$,
$r_3(\{0,1,3\})$, and Step 3 uses $r_0(\{1\})=-2$, $r_0(\{0,1\})=3$ and the bounds
$-4\le r_0(S)$, $|r_0(S)-r_0(S')|\le8$. In Step 2 the entry $\tau$ occurs twice. By (R4) and
\eqref{bn:eq:change}, $X_1\ge H_1\ge-6.4\,d-\delta a-\zeta ac(1+d)$. If neither player $2$ nor
player $3$ quits, the payoff of player $1$ is $r_1(\{0\})=-1$ or $r_1(\{0,1\})=-1+\tau$ when
player $0$ quits, and $0$ when player $1$ quits alone; hence
$\Sigma_1\le-(1-\delta)p_0+5(p_2+p_3)$. With $a\le\tfrac52p_0$, $c\le\tfrac53p_2$ and $d<255$,
\[
 Y_1(n+1)-Y_1(n)=hX_1-\Sigma_1\ \ge\ \bigl(1-\delta-\tfrac52\delta\bigr)p_0-C\,(p_2+p_3)
\]
with a constant $C$. Summation gives $\sum_np_0(n)<\infty$, as there.
\end{proof}

\begin{lemma}[Dates with player $0$ or without player $1$]\label{bn:psiin}
With $\theta$ from \eqref{bn:eq:consts} and $\mathcal S=\sum_{S\ne\emptyset}\Psi(r(S))z_S$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item at a date with support $\{0,3\}$: $\Psi(Y)\ge(2-5p_0)\,p_3$;
\item at a date with support $\{0,1,3\}$: $\Psi(Y)\ge(2-5p_0)\,p_3+2p_1$;
\item at a date with support $\{3\}$: $\Psi(X)\le\Psi(Y)$;
\item at a date with support $\{2,3\}$ or $\{0,2,3\}$: $\mathcal S\ge d>0$;
\item at a date with $\mathcal S\ge0$: if $\Psi(X)>0$ then $\Psi(Y)>0$, and if $\Psi(Y)\le0$ then
$\Psi(X)\le\Psi(Y)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i), (ii). The displayed inequality in the proof of Lemma~\ref{ex:psiin} holds for every table
for which \eqref{ex:eq:theta} holds, hence here by \eqref{bn:eq:theta}. Its two brackets are
$2(1-p_0)+(-4+\theta)p_0\ge2-5p_0$ and $2(1-p_0)+2p_0=2$, and $\theta\ge1$.

(iii) and (v) hold with the proofs given there; (iii) uses $Y_1\le4$.

(iv) Let $\theta'=\theta-1\in[0,\delta]$. At $\{2,3\}$,
$\mathcal S=3\theta'c+4d-(3+4\theta')cd\ge(4-\tfrac{3.04}{42})\,d$. At $\{0,2,3\}$ the scores are
those of the base table for $\theta'=0$, and
\[
 \mathcal S=-2a+4d-2ad-3cd-acd+\theta'\,(-a+3c-ac+ad-4cd-3acd) .
\]
By Lemma~\ref{bn:odds}(b), $5a<6(1-a)d$, so $-2a\ge-\tfrac{12}5(1-a)d$, and $a<\tfrac65d$,
$a<\tfrac49$, $c<\tfrac{19}{142}$. Hence
\[
 \mathcal S\ge d\,\bigl[\tfrac85+\tfrac25a-(3+a)c\bigr]-\delta\,\bigl[a(1+c)+(4+3a)cd\bigr]
 \ge1.13\,d-0.03\,d\ge d .
\]
\end{proof}

\begin{lemma}[Dates with player $1$ and without player $0$]\label{bn:psiout}
The statements \textup{(i)}--\textup{(iii)} of Lemma~\ref{ex:psiout} hold.
\end{lemma}
\begin{proof}
At the supports $\{1,3\}$ and $\{1,2,3\}$ the polynomials of the active players are those of the
base table; the changes are the factor $\theta=1+\theta'$ in $\Psi$ and, in (ii) at $\{1,2,3\}$,
the entries $e_0,f_0$ in $A_0$.

\emph{(i) at $\{1,3\}$.} $\Psi(X)-\Psi(Y)=\theta\,(b-2p_1)-2d-2p_3$. If $b<1$, then $b-2p_1<0$. If
$b\ge1$, then, as in the proof of Lemma~\ref{ex:psiout}, $6d\ge5b-3$ (from $X_0\ge H_0=5b-6d$ and
$X_0\le3$), so $\theta\,(b-2p_1)\le(1+\delta)(b-1)\le\tfrac{1.01}5(6d-2)<2d$. In both cases
$\Psi(X)-\Psi(Y)\le-2p_3$.

\emph{(i) at $\{1,2,3\}$.} With $H_1=c-2d+2cd$, $H_3=b-7c-4bc$, $Q_1=-2p_2+2p_3+3p_2p_3$ and
$Q_3=2p_1-4p_2-2p_1p_2$, the decomposition of the proof of Lemma~\ref{ex:psiout} reads
\[
 \Psi(X)-\Psi(Y)=E_0(c)+\theta\,(b-2p_1-4bc+2p_1p_2)-2d-2p_3+2cd-3p_2p_3 ,
\]
with $E_0(c)=-3\theta'c-(2+4\theta)\,c^2/(1+c)\le0$. Since $p_1p_2\le bc$,
$b-2p_1=b(b-1)/(1+b)\le\tfrac13b<\tfrac12d$ and $2cd<\tfrac{13}{45}d$ (Lemma~\ref{bn:odds}(c)),
we get $\Psi(X)-\Psi(Y)\le(\tfrac{1.01}2+\tfrac{13}{45}-2)\,d-2p_3\le-2p_3$.

\emph{(ii) at $\{1,3\}$.} As there, $3b(1+d)<4d$, so $b<\tfrac43$ and $b<\tfrac43d$, and
$\Psi(X)=-2d+\theta b\le-(2-\tfrac43\cdot1.01)\,d\le-\tfrac12d$.

\emph{(ii) at $\{1,2,3\}$.} $Y_0<0$ and (R3) give $A_0<0$, where by \eqref{bn:eq:change}
$A_0=3b+2c+2bc+3bd-d\,(4+3c+2bc)+bc\,(e_0+f_0d)$. So
\[
 3b\,(1+d)+2c+(2+e_0)\,bc<d\,\bigl(4+3c+(2-f_0)\,bc\bigr) .
\]
Dividing by $1+d$ and using $c<\tfrac{13}{90}$: $b\,(3-(2+\zeta)c)<4+3c$, so $b<1.64$. Using
$b<2$ on the right side: $3b<d\,(4+(7+2\zeta)c)$. Moreover $c<(b+\tfrac16)/(7+4b)<0.1333$ for
$b<1.64$. Hence
\[
 \Psi(X)=H_1+\theta H_3\le\theta b-2d+2cd\le d\,\Bigl[\tfrac{1.01}3\bigl(4+7.002\,c\bigr)-2+2c\Bigr]
 \le-0.07\,d\le-\tfrac1{40}d .
\]
\emph{(iii)} As there, $Y_3=Q_3<0$ gives $c>c_0=b/(2(1+b))$, and
$b-(6+4b)c<b-(6+4b)c_0=-b(2+b)/(1+b)<0$. Since
$\Psi(X)=\bigl[b-(6+4b)c\bigr]+\theta'\,\bigl[b-(7+4b)c\bigr]-2(1-c)d$, both brackets are
negative, and $\Psi(X)\le-2(1-\tfrac{13}{90})\,d\le-d$.
\end{proof}

\begin{proposition}\label{bn:reach}
Infinitely many dates have support $\{0,1,3\}$.
\end{proposition}
\begin{proof}
The proof of Proposition~\ref{ex:reach} applies with $\eta=0$ and with
Lemmas~\ref{bn:sump3}, \ref{bn:psiin} and~\ref{bn:psiout} in place of Lemmas~\ref{ex:sump3},
\ref{ex:psiin} and~\ref{ex:psiout}. Besides these lemmas it uses: the polynomials $Q_3$, $H_3$ of
player $3$ at the supports $\{3\}$, $\{2,3\}$, $\{0,3\}$, $\{1,3\}$ (Step 1); the entries of
player $2$ at the subsets of $\{2,3\}$ and the polynomial $Q_2$ at $\{0,2,3\}$ and $\{1,2,3\}$
(Step 2); the polynomials $H_0$, $Q_0$ of an active player $0$ at $\{0,3\}$ and $\{0,2,3\}$, and
$B_0$ at $\{3\}$ and $\{2,3\}$ (Step 3); the bound $X_0\ge-4$; in Case 3, that at a date with
support $\{1,3\}$ or $\{1,2,3\}$ the payoffs $r_0(\{0,1\})=3$, $r_0(\{0,2\})=2$ and
$r_0(\{0,1,2\})=2+e_0$ of player $0$ are positive and the other entries of player $0$ are at least
$-4$; and in Case 3b the polynomial $Q_3$ at $\{0,2,3\}$, $\{1,3\}$ and $\{1,2,3\}$, the bounds
$p_0<\tfrac4{13}$ at $\{0,2,3\}$, $b<\tfrac43$ and $b<1.64$ of
Lemma~\ref{bn:psiout}(ii), and the recurrence $2a(k)=p_0(k+1)$ for consecutive dates with support
$\{0,3\}$. Except for $r_0(\{0,1,2\})$, whose sign is the same, all of these are those of the
base table, by (F1) and (F2).
\end{proof}

\subsection{\texorpdfstring{What follows a date with support $\{0,1,3\}$}{What follows a date with support \{0,1,3\}}}\label{bn:sec:succ}

This section replaces Section~\ref{ex:sec:succ}; $\kappa=3$. By Propositions~\ref{bn:active3}
and~\ref{bn:Lpos}, at a late date $L(Y)\ge0$ and $Y\notin\mathcal O$.

\begin{lemma}[Dates with support $\{0,2,3\}$ and $\{1,2,3\}$]\label{bn:gates}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item At a date with support $\{0,2,3\}$: $p_0<\tfrac12$ and $p_3>5p_0/(6-7p_0)\ge\tfrac56p_0$. If
moreover $Y_3>0$, then $Y_3\le p_0$, $p_2<\tfrac14p_0$ and
$Y_0-3Y_1\le-\tfrac45\,p_0<0$.
\item At a date with support $\{1,2,3\}$ and $Y_3>0$: $Y_3\le2p_1$ and
$Y_1\ge\tfrac13p_1\ge\tfrac16Y_3>0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Write $s,w,v$ for $p_0,p_2,p_3$. The polynomials of the active players $0,2,3$ are those of the
base table; so the first part of the proof of Lemma~\ref{ex:gate02} holds with $\eta=0$:
$v\,(6-7s)>5s$, hence $s<\tfrac12$ and $v>v_0=5s/(6-7s)$; and $Y_3=Q_3=s-4w$, so $Y_3>0$ gives
$w<\tfrac14s$. By \eqref{bn:eq:change}, for the inactive player $1$,
\[
 Q_1=Q_1^{\circ}+\tau\,s(1-w)(1-v)+e_1\,sw(1-v)+f_1\,swv,
\]
so that, by (R3), $Y_0-3Y_1\le Q_0-3Q_1\le\Gamma+3\delta s+3\zeta sw$, with the function
$\Gamma=Q_0^{\circ}-3Q_1^{\circ}$ of the proof of Lemma~\ref{ex:gate02}. For $0<s<\tfrac12$ and
$0\le w\le\tfrac14s$ the coefficient of $v$ in $\Gamma$ is negative, and the two values
$\Gamma(s,0,v_0)$, $\Gamma(s,\tfrac s4,v_0)$ displayed there have numerators at most $-5s$ and
the denominator $6-7s\le6$; as $\Gamma(s,w,v_0)$ is affine in $w$, $\Gamma(s,w,v)\le-\tfrac56s$.
Hence $Y_0-3Y_1\le-(\tfrac56-\tfrac3{100}-\tfrac1{1000})\,s\le-\tfrac45s$.

(ii) The polynomials of the active players $1,2,3$ are those of the base table:
$Y_3=2p_1-4p_2-2p_1p_2\le2p_1$ and $Y_1=-2p_2+2p_3+3p_2p_3$. From $Y_3>0$, $2p_2<p_1$, so
$Y_1\ge2p_3-p_1$. By Lemma~\ref{bn:odds}(c), $d>\tfrac23b$, and
\[
 2p_3-p_1\ge\frac{4b}{3+2b}-\frac{b}{1+b}=\frac{b\,(1+2b)}{(3+2b)(1+b)}\ge\tfrac13\,p_1 .
\]
\end{proof}

\begin{lemma}\label{bn:src}
At a date with support $\{0,1,3\}$: $X_3=2a+b+5ab\ge2a>0$, $X_1=\tau a-(2+a)d\le\delta a$ and
$X_0-3X_1=5b+3ad-3\tau a\ge-3\delta a$. At a date with support $\{1,3\}$: $X_3=b>0$,
$X_1=-2d<0$ and $X_0-3X_1\ge5b>0$.
\end{lemma}
\begin{proof}
The active players have $X_i=H_i$, and at $\{1,3\}$, $X_0\ge H_0=5b-6d$ by (R4); the polynomials
are read off from \eqref{bn:eq:change}.
\end{proof}

\begin{lemma}\label{bn:neg13}
No late date has support $\{1,3\}$ and $Y_0<0$.
\end{lemma}
\begin{proof}
We follow the proof of Lemma~\ref{ex:neg13}. Let $m$ be such a date, with odds $b,d$. As in
Lemma~\ref{bn:psiout}(ii), $3b(1+d)<4d$, so $d>3b/(4-3b)$. By Lemma~\ref{bn:src}, $X_3(m)>0$,
$X_1(m)<0$ and $X_0(m)-3X_1(m)>0$. The support of date $m+1$ is not $\{3\}$ or $\{2,3\}$, because
$Y_3(m+1)>0$; not $\{1,3\}$, because there $Y_1=2p_3>0$; not $\{1,2,3\}$ and not $\{0,2,3\}$, by
Lemma~\ref{bn:gates}. So it is $\{0,3\}$ or $\{0,1,3\}$. Let $s=p_0(m+1)>0$ and $v=p_3(m+1)$.
Since $b=Y_3(m+1)=Q_3(m+1)\ge s$,
\[
 -X_1(m)=2d>\frac{6b}{4-3b}\ge\frac{6s}{4-3s}\ge\tfrac32\,s .
\]
By (R3) and \eqref{bn:eq:change},
$Y_1(m+1)\ge Q_1=-s+(2-5s)v+\tau s(1-v)\ge-(1+\delta)s+(2-5s)v$. We show $Q_1>X_1(m)$, which
contradicts $Y_1(m+1)=X_1(m)$. If $s\le\tfrac25$, then $Q_1\ge-1.01\,s>-\tfrac32s$. Let
$s>\tfrac25$; recall $s\le\tfrac35$. If date $m+1$ has support $\{0,3\}$, then
$X_0=-6d(m+1)\ge-4$ gives $v\le\tfrac25$, and
\[
 Q_1-X_1(m)>\frac45-3s+\frac{6s}{4-3s}-\delta s=\frac{9s^2-\tfrac{42}5s+\tfrac{16}5}{4-3s}-\delta s
 \ \ge\ \tfrac{31}{100}-\tfrac6{1000}>0,
\]
because the quadratic is at least $\tfrac{31}{25}$. If date $m+1$ has support $\{0,1,3\}$, then
$X_1(m+1)=\tau a-(2+a)d\ge-4$ (Proposition~\ref{bn:Lpos}) gives $d(m+1)\le2$ and $v\le\tfrac23$,
and
\[
 Q_1-X_1(m)>\frac43-\frac{13}3s+\frac{6s}{4-3s}-\delta s
 =\frac{39s^2-46s+16}{3\,(4-3s)}-\delta s\ \ge\ \tfrac{95}{468}-\tfrac6{1000}>0,
\]
because the quadratic is at least $\tfrac{95}{39}$.
\end{proof}

\begin{lemma}\label{bn:succ11}
A late date with support $\{0,1,3\}$ is followed by a date with support $\{0,3\}$ or
$\{0,1,3\}$.
\end{lemma}
\begin{proof}
Let date $n$ have support $\{0,1,3\}$ and odds $a,b,d$, and use Lemma~\ref{bn:src}. Since
$Y_3(n+1)=X_3(n)>0$, the support of date $n+1$ is not $\{3\}$ or $\{2,3\}$. If it were
$\{0,2,3\}$, then $2a\le X_3(n)=Y_3(n+1)\le p_0(n+1)$ and
$Y_0(n+1)-3Y_1(n+1)=X_0(n)-3X_1(n)\ge-3\delta a\ge-\tfrac32\delta\,p_0(n+1)$, against
Lemma~\ref{bn:gates}(i). If it were $\{1,2,3\}$, then
$Y_1(n+1)=X_1(n)\le\delta a\le\tfrac12\delta\,Y_3(n+1)$, against Lemma~\ref{bn:gates}(ii). If it
were $\{1,3\}$, then $Y_1(n+1)=2p_3>0$, $Y_3(n+1)>0$ and $Y_2(n+1)>0$; since
$Y(n+1)\notin\mathcal O$, necessarily $Y_0(n+1)<0$, against Lemma~\ref{bn:neg13}.
\end{proof}

\paragraph{Runs.} Runs, and the notation $a_t,d_t$, $A$, $B$, $W_t$, $S_k(q)$, $\Upsilon_N$, are
defined as before Lemma~\ref{ex:run}. At a date with support $\{0,3\}$ the polynomials of the
active players $0$ and $3$, the polynomial $B_1=-a+4d-3ad$ of the inactive player $1$ and the
polynomial $H_2$ of the inactive player $2$ are those of the base table. Hence
Lemma~\ref{ex:run} holds with $\eta=0$: $\bar\alpha=\tfrac12$, $\bar\beta=\tfrac23$,
$B\le\tfrac23$, $A\le\tfrac32$, the closed forms of (iii) and (iv), and
\begin{equation}\label{bn:eq:run}
 E_1=W_0\,Y_1(1)+\Upsilon_N,\qquad E_0=-6B,\qquad E_3=2A,\qquad
 \sum_t(a_t+d_t)\le2A+3B,\qquad W_0\,a_1\le\tfrac{25}6\,A .
\end{equation}
For the last bound: by (iii), $W_0a_1=A\,2^{-(N-1)}\,(1+a_1)\,(1+BS_N(\tfrac23))$; for $N=1$ this
is $A(1+A)(1+B)\le\tfrac52\cdot\tfrac53A$, and for $N\ge2$ it is at most
$\tfrac12A\,(1+\tfrac3{10})\cdot3$, since $a_1\le\tfrac12A/(1+A)\le\tfrac3{10}$.
Lemma~\ref{ex:no02} also holds with $\eta=0$: its proof uses $H_2$ at $\{0,3\}$, the polynomials
$Q_0$, $Q_2$, $Q_3$ of the active players at $\{0,2,3\}$ and the first part of
Lemma~\ref{ex:gate02}, which is Lemma~\ref{bn:gates}(i). So a late date with support $\{0,3\}$
is not followed by a date with support $\{0,2,3\}$.

\begin{lemma}\label{bn:no12}
A run whose first date is preceded by a date with support $\{0,1,3\}$ is not followed by a date
with support $\{1,2,3\}$.
\end{lemma}
\begin{proof}
We follow the proof of Lemma~\ref{ex:no12}, with the same notation: date $n$ has support
$\{0,1,3\}$ and odds $a_*,b_*,d_*$, the run consists of the dates $n+1,\dots,n+N$, and date
$o=n+N+1$ is supposed to have support $\{1,2,3\}$, with odds $b,c,d$; $Y(o)=E$.

\emph{Step 1: $E_1\le1.02\,E_3$.} By Lemma~\ref{bn:src}, $Y_1(n+1)=X_1(n)\le\delta a_*$ and
$2a_*\le X_3(n)=Y_3(n+1)=p_0(n+1)\le a_1$, so $Y_1(n+1)\le\tfrac12\delta a_1$. Since
$E_3=2A=Q_3(o)\le2p_1<2$, we have $A<1$, and as in the proof of Lemma~\ref{ex:no12} the
coefficient of $B$ in $\Upsilon_N$ is at most $-(4-3A)S_{1/2}<0$, so $\Upsilon_N\le2A$. By
\eqref{bn:eq:run}, $E_1\le\tfrac12\delta\cdot\tfrac{25}6A+2A\le1.02\,E_3$.

\emph{Step 2: $\tfrac23b<d\le1.07\,b$.} $E_1=Q_1(o)\ge-2p_2+2p_3$ and
$E_3=Q_3(o)\le2p_1-4p_2$. With Step 1, $p_3\le1.02\,p_1$, and since $b<2$,
$d=p_3/(1-p_3)\le1.02\,b/(1-0.02\,b)\le1.07\,b$. The lower bound is Lemma~\ref{bn:odds}(c).

\emph{Step 3: $b<\tfrac3{20}$ and $c<\tfrac1{40}b$.} Since $Y_0(o)=E_0<0$ and player $0$ is
inactive, (R1) gives $X_0<-B_0$. Players $1,2,3$ are active, and all polynomials involved are
those of the base table. Hence
\begin{align*}
 L(X(o))&\le-3B_0+21H_1+10H_2+(25-\chi)H_3\\
 &=-9b+12d-39bd+c\,(-163+42d-106b-9bd)-\chi\,(b-7c-4bc)\\
 &\le3.84\,b-26\,b^2-161\,c ,
\end{align*}
by Step 2 and $\chi\,(7+4b)\le2$. By Proposition~\ref{bn:Lpos}, $L(X(o))=L(Y(o+1))\ge0$.

\emph{Step 4: the value after date $o$.} $X_3(o)=b-(7+4b)c\ge0.8\,b>0$ and $X_3(o)\le b<\tfrac3{20}$;
$X_1(o)=c-2(1-c)d<0$; $\Psi(X(o))=H_1+\theta H_3\le\theta b-2(1-c)d\le(1.01-\tfrac43\cdot0.99)\,b<0$;
and by (R4) and \eqref{bn:eq:change},
\[
 X_0-3X_1\ge H_0-3H_1=5b-4c-9cd-5bcd+bc\,(e_0+f_0d)\ge4.8\,b>0 .
\]
\emph{Step 5: no support is possible at date $o+1$.} Its value is $X(o)$. The supports $\{3\}$ and
$\{2,3\}$ are excluded by $Y_3>0$; $\{1,3\}$ by $Y_1<0$; $\{1,2,3\}$ and $\{0,2,3\}$ by
Lemma~\ref{bn:gates}. At $\{0,3\}$ and $\{0,1,3\}$, $Y_3=Q_3\ge p_0$, so $p_0<\tfrac3{20}$, and
Lemma~\ref{bn:psiin}(i),(ii) gives $\Psi(Y(o+1))>0$, against Step 4. No other support occurs at
a late date.
\end{proof}

\begin{proposition}\label{bn:grammar}
There is a late date $n_3$ with support $\{0,1,3\}$ such that every date $n\ge n_3$ has support
$\{0,1,3\}$ or $\{0,3\}$, and the dates $n\ge n_3$ with support $\{0,3\}$ form finite runs, each of
which is preceded and followed by a date with support $\{0,1,3\}$.
\end{proposition}
\begin{proof}
The proof of Proposition~\ref{ex:grammar} applies, with Proposition~\ref{bn:reach},
Lemmas~\ref{bn:succ11}, \ref{bn:neg13} and~\ref{bn:no12}, and with Lemmas~\ref{ex:run}
and~\ref{ex:no02} for $\eta=0$.
\end{proof}

\subsection{The linear form \texorpdfstring{$F$}{F}, and the proof of the propositions}\label{bn:sec:drift}

Let $F(V)=\tfrac14(3V_0-4V_1+5V_3)$ and let $\Delta^{\circ}(a,b,d)$ be the function
\eqref{ex:eq:delta}. Lemma~\ref{ex:cover} as it is stated is not sufficient for the family: the
bound $X_1\ge-4$ at a date with support $\{0,1,3\}$ now reads $(2+a)d-\tau a\le4$, and for $\tau>0$
and $a\le\tfrac32$ this bound allows values of $(2+a)d$ up to $4+\tfrac3{200}$, which is more than
the margin $\rho_F=\tfrac1{80}$ of the excluded boxes of that lemma. We use a cover with a wider test instead.

\begin{lemma}[Computer-assisted]\label{bn:cover}
Let $\mathfrak B=[0,\tfrac32]\times[0,3]\times[\tfrac1{20},2]$. There is a finite family of closed
boxes with rational corners whose union is $\mathfrak B$, consisting of $329$ accepted and $94$
excluded boxes, such that:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item at every point of an accepted box, $\Delta^{\circ}(a,b,d)>\tfrac1{10}(a+b+d)$;
\item at every point of an excluded box one of the following four strict inequalities holds:
\[
 5b-6d<-4,\qquad 5b-6d>3,\qquad (2+a)\,d-\tfrac1{100}\,a>4,\qquad 2a+b+5ab>3 .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
The family is produced by bisection of $\mathfrak B$, always halving a longest side, to depth at
most $19$, in exact rational arithmetic. A box $[a_-,a_+]\times[b_-,b_+]\times[d_-,d_+]$ is
excluded if one of $5b_+-6d_-<-4$, $5b_--6d_+>3$, $(2+a_-)d_--\tfrac1{100}a_->4$,
$2a_-+b_-+5a_-b_->3$ holds. The left sides are the extreme values over the box of the four
functions in (ii): each is monotone in each variable on $\mathfrak B$, the third because its
derivative in $a$ is $d-\tfrac1{100}>0$ for $d\ge\tfrac1{20}$. A box is accepted by the test
described in the proof of Lemma~\ref{ex:cover}, which gives (i). The cover is computed as for
Lemma~\ref{ex:cover}, with the third test of exclusion changed; the program finds the same numbers
of boxes, and every excluded box is excluded by the first inequality ($85$ boxes) or by the fourth
($9$ boxes). The programs are \texttt{cover\_increase\_F\_family.py} and, as a second
implementation with the same counts, \texttt{cover\_increase\_F\_family.js}; see
Appendix~\ref{app:code}.
\end{proof}

\begin{lemma}[Dates with support $\{0,1,3\}$]\label{bn:F11}
At every late date with support $\{0,1,3\}$, $F(X)-F(Y)\ge\tfrac3{200}\,(a+b+d)$.
\end{lemma}
\begin{proof}
Players $0,1,3$ are active, so $X_i=H_i$ and $Y_i=Q_i$ for $i=0,1,3$, where $H_0=5b-6d$,
$H_3=2a+b+5ab$, $Q_0$ and $Q_3$ are those of the base table, $H_1=\tau a-(2+a)d$ and
$Q_1=Q_1^{\circ}+\tau a/((1+a)(1+d))$. Hence, with $\sigma=a+b+d$,
\[
 4\,[F(X)-F(Y)]=\Delta^{\circ}(a,b,d)-4\,\tau a\Bigl(1-\frac1{(1+a)(1+d)}\Bigr)
 \ge\Delta^{\circ}(a,b,d)-\tfrac1{25}\,a .
\]
If $d\le\tfrac1{20}$, then $\Delta^{\circ}\ge\tfrac15a+\tfrac25b+9d$, as shown in the proof of
Lemma~\ref{ex:F11} for all $a,b\ge0$, and the right side is at least $\tfrac4{25}\sigma$. Let
$d>\tfrac1{20}$. By Lemma~\ref{bn:basic}(ii) and Proposition~\ref{bn:Lpos},
\[
 -4\le X_0=5b-6d\le3,\qquad X_3=2a+b+5ab\le3,\qquad -4\le X_1=\tau a-(2+a)d ,
\]
so $a\le\tfrac32$, $b\le3$, and $(2+a)d-\tfrac1{100}a\le(2+a)d-\tau a\le4$; in particular
$d\le2$. So $(a,b,d)\in\mathfrak B$, and the point lies in no excluded box of
Lemma~\ref{bn:cover}, since none of the four strict inequalities holds. It lies in an accepted
box, and $4\,[F(X)-F(Y)]>\tfrac1{10}\sigma-\tfrac1{25}a\ge\tfrac3{50}\sigma$.
\end{proof}

\begin{lemma}[Complete runs]\label{bn:Frun}
Let the dates $n+1,\dots,n+N$ form a run, and let the dates $n$ and $n+N+1$ be late dates with
support $\{0,1,3\}$. Then
\[
 F\bigl(X(n+N)\bigr)-F\bigl(Y(n+1)\bigr)\ \ge\ \tfrac1{20}\,(A+B)\ \ge\ \tfrac1{60}\sum_{t=1}^N(a_t+d_t).
\]
\end{lemma}
\begin{proof}
We follow the proof of Lemma~\ref{ex:Frun}; $p_{0,1}$, $p_{3,1}$ are the quit probabilities at the
first date of the run and $Y(1)=Y(n+1)$, $E=X(n+N)$. Let $a_*,b_*,d_*$ be the odds of date $n$. By
Lemma~\ref{bn:src}, $Y_1(1)=X_1(n)\le\delta a_*-2d_*$, with $2a_*\le p_{0,1}\le a_1$ as in the
proof of Lemma~\ref{bn:no12}; and $5b_*-6d_*=X_0(n)=Y_0(1)=-4p_{3,1}$ gives
$d_*\ge\tfrac23p_{3,1}$. So
\[
 Y_1(1)\le\tfrac12\delta\,a_1-\tfrac43\,p_{3,1} .
\]
The last odds satisfy $B\le\tfrac23$ and $A\le\tfrac34$: the latter is \eqref{ex:eq:Acap} with
$\varepsilon=0$, whose proof uses $Q_3=p_0+2p_1$ and $2a+b+5ab\le3$ at date $n+N+1$. By
\eqref{bn:eq:run}, $-4\,(E_1-Y_1(1))=-4(W_0-1)Y_1(1)-4\Upsilon_N$, and
$-4(W_0-1)Y_1(1)\ge\tfrac{16}3(W_0-1)\,p_{3,1}-2\delta\cdot\tfrac{25}6A$. Therefore, exactly as
in \eqref{ex:eq:rungain},
\begin{multline*}
 4\,[F(E)-F(Y(1))]\ge(10-4S_{1/2})A+(16S_{2/3}-18)B+C_NAB+12\,p_{3,1}-5\,p_{0,1}\\
 +\tfrac{16}3\,(W_0-1)\,p_{3,1}-\tfrac1{12}\,A ,
\end{multline*}
with $C_N=-12S_{1/2}+32S_{2/3}-32S_{1/3}$. The three cases of the proof of
Lemma~\ref{ex:Frun}, with $\eta=0$, with $\tfrac{16}3$ in place of $5.332$ and with
$A\le\tfrac34$, $B\le\tfrac23$, give for the sum of the terms other than $-\tfrac1{12}A$ the
lower bounds
\[
 A+\tfrac15B\ \ (N=1),\qquad \tfrac32A+\tfrac{19}6B\ \ (N=2),\qquad
 \tfrac34A+\tfrac{142}9B\ \ (N\ge3) .
\]
In all cases $4\,[F(E)-F(Y(1))]\ge\tfrac23A+\tfrac15B\ge\tfrac15(A+B)$, and
$\sum_t(a_t+d_t)\le3(A+B)$ by \eqref{bn:eq:run}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{bn:prop:family}]
Suppose that an equilibrium in independent strategies exists. Let $n_3$ be the date of
Proposition~\ref{bn:grammar}. As in the proof of Proposition~\ref{ex:main}(ii), the dates
$n\ge n_3$ are divided into consecutive blocks, each of which is a single date with support
$\{0,1,3\}$ or a complete run between two such dates, and by Lemmas~\ref{bn:F11}
and~\ref{bn:Frun}, for a block that consists of the dates $k,\dots,k'$,
\[
 F\bigl(Y(k'+1)\bigr)-F\bigl(Y(k)\bigr)\ \ge\ \tfrac3{200}\sum_{k\le n\le k'}\sigma(n) .
\]
Since $\sum_n\sigma(n)=\infty$ by \eqref{ex:eq:div}, $F(Y(n))$ is unbounded along the first dates
of the blocks. But $|F|\le13$ on the values, by Lemma~\ref{bn:basic}(ii). This contradiction
proves the proposition.
\end{proof}

\begin{proof}[Proof of Propositions~\ref{bn:prop:line} and~\ref{bn:prop:box}]
The table of Proposition~\ref{bn:prop:line} is $r^{\tau,0}$ with $|\tau|\le\tfrac1{100}$, and the
tables of Proposition~\ref{bn:prop:box} are the tables $r^{\tau,e}$ with $|\tau|\le\tfrac1{1000}$
and $|e_{i,S}|\le\tfrac1{1000}$. Both are covered by Proposition~\ref{bn:prop:family}.
\end{proof}

\begin{remark}[What is computed, and what is not claimed]\label{bn:rem}
The proof of Proposition~\ref{bn:prop:family} rests on three finite computations in exact rational
arithmetic. Two are those of Appendix~\ref{app:exact} for the base table: the cover of
Lemma~\ref{ex:cert} by $84$ boxes, used in Lemma~\ref{bn:basic} with the margin
$\tfrac15-\tfrac2{100}$, and the expansion of the polynomial $N^{\circ}$ in the proof of Proposition~\ref{ex:wall3} (the polynomial identity and the monotonicity of its coefficients in $M$; the three numerical inequalities of that proof are evaluated in its text), used in Lemma~\ref{bn:wall3}. The third is the cover of Lemma~\ref{bn:cover}, with
$329$ accepted and $94$ excluded boxes; it replaces the cover of Lemma~\ref{ex:cover}, and no
margin of an excluded box is needed, because on the family the bounds on the values after a date
with support $\{0,1,3\}$ are exact. The numbers $\rho_G$, $\rho_O$, $\rho_F$ and $\eta_*$ of
Definition~\ref{ex:eta} do not occur. All other steps are written out; the polynomial identities
among them can be verified by expansion, and four programs that confirm them and the numerical
constants in exact arithmetic are listed in Appendix~\ref{app:code}
(\texttt{check\_family\_values.py}, \texttt{check\_family\_activity.py},
\texttt{check\_family\_forms.py}, \texttt{check\_family\_successors.py}); no proof depends on
them.

The set of tables of Proposition~\ref{bn:prop:family} is not a neighbourhood of the base table:
$47$ of the $56$ free entries are fixed. The nine entries that vary are those that occur in
Section~\ref{sec:bench}; for a change of any other entry the proof would have to be gone through
again, and several of its inequalities hold for the base table with no margin and are kept here
only because the entries concerned do not change (the identities \eqref{ex:eq:scores}, the
constants $\kappa$, $\bar\alpha$, $\bar\beta$, and the weights of $L$ at $b$ and $d$). The bounds
$\tfrac1{100}$ and $\tfrac1{1000}$ are the values for which the estimates above were carried out;
they are not claimed to be the largest possible.
\end{remark}


\begin{thebibliography}{99}
\providecommand{\doi}[1]{doi: \href{https://doi.org/#1}{\nolinkurl{#1}}}

\bibitem{akrs2024}
G. Ashkenazi-Golan, I. Krasikov, C. Rainer, and E. Solan.
\newblock Absorption paths and equilibria in quitting games.
\newblock \emph{Mathematical Programming}, 203\penalty0 (1--2):\penalty0
  735--762, 2024.
\newblock \doi{10.1007/s10107-022-01807-6}.

\bibitem{akrs2026}
G. Ashkenazi-Golan, I. Krasikov, C. Rainer, and E. Solan.
\newblock The {APS} approach for undiscounted quitting games.
\newblock \emph{International Journal of Game Theory}, 55\penalty0 (1), article
  19, 2026.
\newblock \doi{10.1007/s00182-026-00982-6}.

\bibitem{atashbar2026a}
T. Atashbar.
\newblock A finite certificate for exact-equilibrium nonexistence in cyclic
  quitting games.
\newblock Version v1.1, 10 December 2026a.
\newblock \url{https://github.com/tatashbar/quitting-games-nonexistence-certificate}.
\newblock \doi{10.5281/zenodo.25059771}.

\bibitem{atashbar2026b}
T. Atashbar.
\newblock Logarithmic-period approximation in tournament quitting games.
\newblock Version v1.1, 10 December 2026b.
\newblock \url{https://github.com/tatashbar/tournament-quitting-games-logarithmic-period}.
\newblock \doi{10.5281/zenodo.25059781}.

\bibitem{atashbar2026c}
T. Atashbar.
\newblock Game 201/2: Exact nonexistence and the unattained zero-regret infimum.
\newblock Version v1.0, 10 December 2026c.
\newblock \url{https://github.com/tatashbar/quitting-game-201-2-exact-nonexistence}.
\newblock \doi{10.5281/zenodo.25059071}.

\bibitem{bit2024}
S. Bose, R. Ibsen-Jensen, and P. Totzke.
\newblock Bounded-memory strategies in partial-information games.
\newblock arXiv:2405.09406, version 1, 15 May 2024.
\newblock \url{https://arxiv.org/abs/2405.09406v1}.

\bibitem{cowgill2026}
B. Cowgill.
\newblock Uniform {Nash} payoff in quitting games with planar singleton rewards.
\newblock Manuscript with Lean formalization, GitHub repository
  bocowgill/planar-quitting-games, file PROOF.md at commit 08c9bed, 27 November
  2026.
\newblock \url{https://github.com/bocowgill/planar-quitting-games}.

\bibitem{ftv1997}
J. Flesch, F. Thuijsman, and O.~J. Vrieze.
\newblock Cyclic {Markov} equilibria in stochastic games.
\newblock \emph{International Journal of Game Theory}, 26\penalty0
  (3):\penalty0 303--314, 1997.
\newblock \doi{10.1007/BF01263273}.

\bibitem{gershuni2026}
E. Gershuni.
\newblock {UniformEquilibrium}: a {Lean} development on uniform equilibrium in
  stochastic games.
\newblock GitHub repository elazarg/UniformEquilibrium, file
  UniformEquilibrium/Quitting/Cycles/PerturbedCyclicWeightNoExactCycle.lean at
  commit e96de52, 29 November 2026a.
\newblock \url{https://github.com/elazarg/UniformEquilibrium}.

\bibitem{gershuni2026notes}
E. Gershuni.
\newblock All four first quitters, interior payoffs and the minimum period for a uniform target.
\newblock Note in the GitHub repository elazarg/UniformEquilibrium, file
  math/exports/ALL\_FOUR\_FIRST\_QUITTERS\_AND\_UNBOUNDED\_JOINT\_DATES.md at commit cead5ed, 18 November 2026b;
  further notes in the same folder at commits de17988 (17 November 2026), 12fda96, b414fa1 and 9437db5 (18 November 2026).
\newblock \url{https://github.com/elazarg/UniformEquilibrium}.

\bibitem{schiffner2026lean}
Y.~O. Schiffner.
\newblock Lean 4 formalization for ``{Uniform} equilibrium in finite stochastic
  games''.
\newblock Zenodo, software, version~1, 12 December 2026a.
\newblock \url{https://github.com/yannikoleschiffner-afk/uniform-equilibrium-lean}.
\newblock \doi{10.5281/zenodo.25130585}.

\bibitem{schiffner2026paper}
Y.~O. Schiffner.
\newblock Uniform equilibrium in finite stochastic games.
\newblock SSRN preprint 7816902, 2026b.

\bibitem{schiffner2026quit}
Y.~O. Schiffner.
\newblock Existence of $\varepsilon$-equilibria in quitting games with any number of
  players.
\newblock SSRN preprint 7807698, 2026c.

\bibitem{simon2007}
R.~S. Simon.
\newblock The structure of non-zero-sum stochastic games.
\newblock \emph{Advances in Applied Mathematics}, 38\penalty0 (1):\penalty0
  1--26, 2007.
\newblock \doi{10.1016/j.aam.2006.07.002}.

\bibitem{simon2012}
R.~S. Simon.
\newblock A topological approach to quitting games.
\newblock \emph{Mathematics of Operations Research}, 37\penalty0 (1):\penalty0
  180--195, 2012.
\newblock \doi{10.1287/moor.1110.0524}.

\bibitem{solan1999}
E. Solan.
\newblock Three-player absorbing games.
\newblock \emph{Mathematics of Operations Research}, 24\penalty0 (3):\penalty0
  669--698, 1999.
\newblock \doi{10.1287/moor.24.3.669}.

\bibitem{solan2001}
E. Solan.
\newblock The dynamics of the {Nash} correspondence and $n$-player stochastic
  games.
\newblock \emph{International Game Theory Review}, 3\penalty0 (4):\penalty0
  291--299, 2001.
\newblock \doi{10.1142/S0219198901000488}.

\bibitem{ss2020}
E. Solan and O.~N. Solan.
\newblock Quitting games and linear complementarity problems.
\newblock \emph{Mathematics of Operations Research}, 45\penalty0 (2):\penalty0
  434--454, 2020.
\newblock \doi{10.1287/moor.2019.0996}.

\bibitem{sv2001}
E. Solan and N. Vieille.
\newblock Quitting games.
\newblock \emph{Mathematics of Operations Research}, 26\penalty0 (2):\penalty0
  265--285, 2001.
\newblock \doi{10.1287/moor.26.2.265.10549}.

\bibitem{sv2003}
E. Solan and N. Vieille.
\newblock Quitting games -- {An} example.
\newblock \emph{International Journal of Game Theory}, 31\penalty0
  (3):\penalty0 365--381, 2003.
\newblock \doi{10.1007/s001820200125}.

\end{thebibliography}
\end{document}